\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{enumitem,graphicx}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdflang={en},
 pdftitle={Digital valuation laws and ramified limits of Apéry-like sequences},pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\definecolor{mar}{HTML}{125C60}
\definecolor{tinta}{HTML}{132E3C}
\definecolor{ocre}{HTML}{894722}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Q}{\mathbb Q}

\newcommand{\vp}{v_p}

\newcommand{\hito}[1]{\par\smallskip\noindent\textit{#1}\enspace}

\setlist{nosep,leftmargin=6mm}
\definecolor{dpine}{RGB}{0,104,100}
\definecolor{dsea}{RGB}{35,84,154}
\definecolor{dink}{RGB}{20,49,69}
\definecolor{doak}{RGB}{162,85,19}
\makeatletter
\g@addto@macro\@setauthors{%
  \par\nobreak\vskip .45em
  \noindent\hbox to\textwidth{\hfil\normalfont\small\itshape Research Manuscript\hfil}\par\nobreak}
\makeatother
\begin{document}
\title[Digital valuations and ramified limits]{Digital valuation laws and ramified limits of Apéry-like sequences}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{26 December 2026}
\subjclass[2020]{Primary 11B83, 11B85. Secondary 11S80, 11A63, 11K16}
\keywords{Apéry-like sequences, digit expansions, valuations, automatic sequences, logarithmic density}
\begin{abstract}
If a base-$p$ digit forces a recurrence term to vanish modulo $p$,
how much of the shifted solution survives at higher precision?
For the fifteen sporadic Apéry-like sequences we count seeds of a
given length for which the scalar term or the entire shifted column
survives modulo a fixed power of $p$. The count is eventually an
exponential times a polynomial. We give a uniform onset, degree tests
and conditional limit laws for digit statistics. For homogeneous rows
a short interval of test digits detects the truncated minimum on a
residue class under an explicit size condition. In row C at $41$ two
complementary lifts meet a critical digit at position $29$. For
$(\eta)$ at five a separate analytic limit governs all Taylor orders.
The seeds for which both limiting series have bounded coefficient
valuations have logarithmic density between $0.23628644358770$ and
$0.23628644358841$ and have no natural density. We obtain a count
uniform in arithmetic progressions and a continuation of the
associated Dirichlet series.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\section{Introduction}

Take a seed written in base $p$ and append a digit $d$. In a Lucas
congruence the new scalar residue is the old one multiplied by the
value at $d$. Once that multiplier vanishes, every continuation of
the word gives the same answer modulo $p$. At the next precision
these continuations can separate. Which ones lose exactly one digit
of precision, and which ones lose more?

The counts below refine the question posed by the congruences of Gessel \cite{Ges} and by the divisibility results of Malik and Straub \cite{MS}. In the language of Rowland and Yassawi \cite{RY} and Beukers \cite{Beu}, a finite representation can decide what happens at any fixed precision. A valuation law requires an additional step. One must control the successive choices of a digit as the required precision increases. This is where the position of a root relative to a residue disc matters.

We ask this question both for a term of the holomorphic solution and
for the whole shifted column containing its logarithmic correction.
A zero of the constant term can coexist with a surviving derivative.
There is a further distinction between following one seed up a tower
and counting all the seeds of a given length. We keep the height and
the length independent so that the two questions can be compared.

We use the labels in \eqref{oo:table}. Throughout $p\ge5$ is prime, $v_p(p)=1$ and $v_p(0)=+\infty$. The scalar supercongruence used below is
\begin{equation}\label{main:scalar}
 A(p^r m)\equiv A(p^{r-1}m)\pmod{p^{\lambda r}}
 \qquad (r,m\ge1).
\end{equation}
Here $\lambda=2$ for $\mathrm B,\mathrm C,\mathrm E,\mathrm F,s_{18}$ and $\lambda=3$ otherwise. We take this law and the specified shifted estimates from \cite{PM}. The characteristic-zero recurrence with $A(-1)=0$, $A(0)=1$ is
\[
 (n+1)^e A(n+1)=Q(n)A(n)-R(n)A(n-1),
\]
with $Q,R$ as in Section~\ref{oo:sec}. Shifting all coefficients by $x$ with the same initial data gives $U_n(x)$. The constant term is $A(n)$ and the first derivative is the logarithmic correction $D(n)$. A congruence of series refers to every coefficient. We write $\mathbb Q_p\langle x\rangle$ for series whose coefficients tend to zero and use the minimum valuation for vectors and matrices.

A single example shows what would be lost by suppressing the
shift. In the classical Apéry row $(\gamma)$, the first step gives
\[
 U_1(x)=\frac{(2x+1)(17x(x+1)+5)}{(1+x)^3}
       =5+12x+O(x^2).
\]
Indeed the numerator has linear coefficient $27$ and the inverse
denominator contributes $-3\cdot5$. At $p=5$ the holomorphic
coefficient vanishes modulo $5$ while the logarithmic correction
is $2$ modulo $5$. A count of surviving scalar terms omits this
seed. A count of surviving shifted columns includes it.

\subsection{Three results}
For $p^s\le m<p^{s+1}$ and $b\ge0$ put
\[
 C_{m,b}(X)=U_{p^b m}(p^{b+s}X),\qquad
 g=\#\{0\le j<p:p\nmid A(j)\}.
\]
The normalization puts the nearest possible pole on the boundary
of the closed unit disc. In particular
\[
 C_{m,b}(X)=A(p^bm)+p^{b+s}D(p^bm)X+O(X^2).
\]
Here $s+1$ counts digits of the seed and $b$ counts appended zeros.
A nonzero constant term modulo $p^h$ guarantees a nonzero column.
Even if it vanishes, the linear term or a higher one may survive.
Retaining the rational denominator allows us to test all of these
terms at once.

\begin{introtheorem}\label{iii:main}
Fix a row, $p$, $h\ge1$ and $b\ge0$. For either $C_{m,b}(X)$ or $C_{m,b}(0)$, let $N(s)$ count the indicated seeds for which the chosen quantity is nonzero modulo $p^h$. Then
\[
 (1-gz)^h\sum_{s\ge0}N(s)z^s\in\mathbb Q[z],\qquad
 N(s)=g^s P(s)\quad(s\ge3h^2+h)
\]
with $\deg P\le h-1$. The resulting polynomial is constant as a function of $b$ once $b\ge h$. A single column modulo $p^h$ can be computed in bit cost polynomial in $p,h,s+1$ and the bit length of $b+1$.
\end{introtheorem}

Theorem~\ref{ct:short} gives the algorithm. Theorems~\ref{wt:asym}, \ref{wt:allth} and~\ref{op:main} give the leading terms, degree tests and exact enumeration. The essential distinction from an arbitrary rational counting series is that there is only one possible finite pole. Theorem~\ref{ct:weighted} extends the calculation to matrix weights. Theorem~\ref{ct:limit} describes the relative lengths of free digit strings and fluctuations in their digit frequencies, conditional on the chosen nonvanishing event.

\begin{introtheorem}
Suppose $R(x)=cx^e$, $p\nmid c$ and $p\ge2h+e+1$. Fix $0\le u<p^s$, $b\ge0$. The minimum, truncated at $h$, of
\[
 v_p A\big(p^b(u+p^s n)\big),\qquad n\ge0,
\]
is attained among any $2h+e$ consecutive integers in $[1,p-1]$.
\end{introtheorem}

Theorem~\ref{ct:allwords} proves the assertion by an argument that also bounds the untruncated minimum. For instance, Proposition~\ref{ct:collision} resolves a finite ambiguity invisible on short initial words of row C at 41. At the twenty-ninth digit the two paths arrive at the same critical digit and both minima rise from 29 to 32. The next lifting tests have two choices each.

\begin{introtheorem}
In row $(\eta)$ at five let $\mathcal E$ be the seeds for which both normalized limiting series of Section~\ref{ev6:sec} have bounded coefficient valuations. Write
\[
 \theta=\tfrac12(1+\log_5(1+\sqrt2)).
\]
There is an explicit, continuous, nonconstant one-periodic function $P_*$ such that, uniformly for all $q\ge1$ and $a\in\mathbb Z$,
\[
 \#\{m<X:m\in\mathcal E,\ m\equiv a\bmod q\}
 =\frac Xq P_*(\log_5 X)+O(X^\theta\log(2X)).
\]
The logarithmic density of $\mathcal E$ is the mean of $P_*$. The associated Dirichlet series on each residue class extends meromorphically to $\operatorname{Re}w>\theta$ with infinitely many simple poles.
\end{introtheorem}

Here $P_*(t)=F(6\cdot5^{\{t\}})$ in Theorem~\ref{ev6:classes}. Theorems~\ref{ev6:density} and~\ref{ev6:dirichlet} give the oscillation and the pole statement. The limiting series are obtained from a five-adic hypergeometric expansion with uniform remainder in Theorem~\ref{et:strong}. The estimate is absolute, so on a residue class with growing modulus it gives a relative estimate only when the main term dominates.

\subsection{Context and dependencies}
Malik and Straub \cite{MS} established Lucas congruences for the sporadic sequences. For representations by constant terms and the first shifted digit congruences see \cite{Gor,Straub}. Delaygue \cite{Del} studies divisibility from the base-$p$ digits, and Rowland and Yassawi \cite{RY} construct automata for diagonals modulo prime powers. Higher shifted congruences and logarithmic columns are treated in \cite{PM}. Our questions concern simultaneous control of all Taylor orders, the exact counting denominator, the geometry of residue classes with an extra gain and the limiting distribution of ramified seeds. We include the digit argument also used for the analytic transfer problem, so the counting proofs require no prior construction of a two-dimensional analytic transfer. In particular the ramified argument in Section~\ref{ram:section} supplies its own reduction from the recurrence.
\section*{Proof strategy and dependencies}
A large valuation can arise from the word of digits, from the seed, or from a cancellation at the interface between them. Counting seeds requires a linear form that retains both endpoint contributions. Once its content has been removed, the size of the kernel can be read from its elementary divisors. Passing to distributions before removing that content would erase the exceptional words.

At the prime five in the fifths row the valuation grows on a different scale. Here the leading edge of a product is the useful object. Its normalization leads to a limit for each seed, after which one can again ask for the density of a prescribed order. The obstruction to the ordinary transfer in \cite{I} and the limiting construction in this paper concern different mathematical objects.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.94cm,y=-1.86cm,
    box/.style={rounded corners=2.2pt,inner xsep=2pt,inner ysep=3pt,
     text width=4.18cm,minimum height=1.19cm,align=center,font=\footnotesize,
     line width=.6pt,draw=dpine,fill=dpine!6,text=dink},
    I/.style={box,draw=dsea,fill=dsea!5,dashed},
    R/.style={box,draw=dink,line width=1.1pt,fill=dpine!13},
    S/.style={box,draw=doak,fill=doak!9},
    arrow/.style={-{Stealth[length=1.8mm]},draw=dink,line width=.62pt}]
\node[I] (n1) at (0,0) {\textbf{Digit steps}\\[-1pt]Section~\ref{oo:sec}};
\node[box] (n2) at (1,0) {\textbf{Stabilization}\\[-1pt]Section~\ref{os:sec}};
\node[box] (n3) at (2,0) {\textbf{Endpoint corrections}\\[-1pt]Section~\ref{nz:sec}};
\node[box] (n4) at (0,1) {\textbf{Critical digits}\\[-1pt]Section~\ref{si:sec}};
\node[R] (n5) at (1,1) {\textbf{Seed counts}\\[-1pt]Section~\ref{wt:sec}};
\node[R] (n6) at (2,1) {\textbf{Word lengths}\\[-1pt]Section~\ref{op:sec}};
\node[S] (n7) at (0,3) {\textbf{Ramified edge}\\[-1pt]Section~\ref{ram:section}};
\node[box] (n8) at (1,3) {\textbf{Limit for each seed}\\[-1pt]Section~\ref{et:sec}};
\node[R] (n9) at (2,3) {\textbf{Orders and densities}\\[-1pt]Sections~\ref{et5:sec}--\ref{ev6:extension}};
\draw[arrow] (n1) -- (n2);
\draw[arrow] (n2) -- (n3);
\draw[arrow] (n1) -- (n4);
\draw[arrow] (n2) -- (n5);
\draw[arrow] (n3) -- (n5);
\draw[arrow] (n5) -- (n6);
\draw[arrow] (n7) -- (n8);
\draw[arrow] (n8) -- (n9);
\node[box] (n10) at (0,2) {\textbf{Complementary lifts}\\[-1pt]Props.~\ref{si:example}, \ref{ct:collision}};
\node[box] (n11) at (1,2) {\textbf{Varying the prime}\\[-1pt]Section~\ref{fi:uniformsec}};
\node[box] (n12) at (2,2) {\textbf{Moving intervals}\\[-1pt]Section~\ref{cr:sec}};
\draw[arrow] (n4) -- (n10);
\end{tikzpicture}
\caption{The first three rows concern the digit calculation. The bottom row starts a separate analysis at the ramified prime.}\label{route:III}\end{figure}

\section{Digit matrices for all fifteen recurrences}\label{oo:sec}

We consider every Taylor coefficient of the rational recurrence at the scale determined by the highest digit. Two changes matter for generality. In the three Cooper rows the lower coordinate must be divided by a power of $p$. In the ramified row at five the reduction of a long step has rank one. Both changes can be treated before any division by the expected size of a supercongruence.

\subsection{Conventions and the digit theorem}

Let $p\ge5$ be prime. The recurrence, with a shift $x$, uses
\[
 Q(x)=(2x+1)^{e-2}\big(a x(x+1)+b_0\big),\qquad R(x)=c x^e+d_* x,
\]
\[
 L(x)=
 \begin{pmatrix}
 Q(x)/(x+1)^e & -R(x)/(x+1)^e\\
 1&0
 \end{pmatrix}.
\]
Let $M_n(x)=L(x+n-1)\cdots L(x)$, $M_0=I$. Write the first column as $(U_n(x),U_{n-1}(x))^{\mathsf t}$, with $U_{-1}=0$, $U_0=1$, and put $A(n)=U_n(0)$ and $D(n)=U'_n(0)$. The labels, parameters and scaling data used throughout this section are
\begin{equation}\label{oo:table}
\begin{array}{c|rrrrr|rr}
 &e&a&b_0&c&d_*&\epsilon&\kappa\\\hline
 \mathrm A&2&7&2&-8&0&0&0\\
 \mathrm B&2&9&3&27&0&0&0\\
 \mathrm C&2&10&3&9&0&0&0\\
 \mathrm D&2&11&3&-1&0&0&0\\
 \mathrm E&2&12&4&32&0&0&0\\
 \mathrm F&2&17&6&72&0&0&0\\
 (\gamma)&3&17&5&1&0&0&0\\
 (\alpha)&3&10&4&64&0&0&0\\
 (\delta)&3&7&3&81&0&0&0\\
 (\varepsilon)&3&12&4&16&0&0&0\\
 (\eta)&3&11&5&125&0&0&0\\
 (\zeta)&3&9&3&-27&0&0&0\\
 s_7&3&13&4&-27&3&1&3\\
 s_{10}&3&6&2&-64&4&1&4\\
 s_{18}&3&14&6&192&-12&1&4
\end{array}
\end{equation}
We call the rows with $d_*=0$ homogeneous, referring to $R$. In the remaining three rows $R(x)=d_* x(1-\kappa^2x^2)$. For $i\ge0$ and $0\le d<p$ set
\begin{equation}\label{oo:block}
 J_i=\operatorname{diag}(1,p^{-i\epsilon}),\quad C=\operatorname{diag}(1,p^\epsilon),
 \qquad B_{i,d}(x)=J_iM_{p^id}(p^ix)J_i^{-1}.
\end{equation}
In particular $B_{0,d}=M_d$. Define a sign $\chi$ in the following cases. For a homogeneous row with $p\nmid c$ let $\chi=\pm1$ be congruent to $A(p-1)$ modulo $p$. In the three Cooper rows take respectively $1,1,(\frac{-3}p)$. Write
\[
 f_i(x)=1-\kappa p^ix,\qquad
 D_i(x)=\operatorname{diag}\left(1,\chi^i\frac{f_0(x)}{f_i(x)}\right).
\]
The quotient is taken as $1$ when $i=0$. No sign is needed for $(\eta)$ at five.

Write $v_{\rm G}$ for the Gauss valuation, defined as the minimum coefficient valuation on polynomials and extended to rational functions by subtraction. Translation by an element of $\Zp$ is an isometry since both the translation and its inverse preserve integral polynomials. Inversion of a rational function of valuation zero is allowed in this field regardless of its pointwise zeros. If a denominator is integral with unit constant term, a Gauss congruence implies the same congruence of Taylor series. Conversely a Taylor congruence for two rational expressions with such denominators implies a Gauss congruence by clearing them.

We state the arithmetic inputs precisely. Besides the scalar law \eqref{main:scalar}, we use \cite[Theorem~1.1, Corollary~11.3 at offset zero, Theorem~17.1]{PM}. Put $\ell(m)=\lfloor\log_p m\rfloor$ for $m\ge1$, $\ell(0)=0$. First, for $w=p^i$, $0\le l<w$ and $0\le d<p$,
\begin{align}
 v_p([x^j]U_m(x))&\ge-j\ell(m),\qquad j\ge0,\label{oo:scale}\\
 U_{wd+l}(wx)&\equiv A(l)U_d(x)\pmod p .\label{oo:input}
\end{align}
In particular at $x=0$ this gives the Lucas reduction. Second, for $r,m\ge1$ and $0\le j<e$,
\begin{equation}\label{oo:lowjets}
 v_p\left([y^j]\big(U_{p^rm}(p^r y)-U_{p^{r-1}m}(p^{r-1}y)\big)\right)
 \ge\lambda r-\theta_j-j\ell(b_jm).
\end{equation}
Here $\lambda=2$ in $\mathrm B,\mathrm C,\mathrm E,\mathrm F,s_{18}$ and $3$ otherwise. For $j=0,1$ put $\theta_j=0$, $b_j=1$. For $j=2$ take $b_2=2$ for $(\delta)$, $3$ for $(\eta)$ and $1$ elsewhere. The loss $\theta_2$ is $1$ at $((\eta),5),(s_{10},5),(s_7,7)$ and zero elsewhere. These are exactly the bounds used from \cite[eqs.~(1.7), (11.3)--(11.4), (17.1) and (17.3)]{PM}. The coefficient indexed by $j$ is a Hasse coefficient with the factorial already divided out. The scalar and logarithmic bounds in \eqref{oo:lowjets} use their individual precisions. We also use the three scalar Cooper sums identified below. No prior bound on a normalized Cooper lower entry will be required.

\begin{theorem}[Reduction of a complete digit matrix]\label{oo:reduction}
The entries of $B_{i,d}(x)$ lie in $\Zp[[x]]$. Whenever the sign is defined,
\begin{equation}\label{oo:conj}
 B_{i,d}(x)\equiv D_i(x+d)M_d(x)D_i(x)^{-1}\pmod p .
\end{equation}
For $(\eta)$ at $p=5$, $i\ge1$ and $1\le d<5$ the reduction is $\operatorname{diag}(U_d(x),0)$. In every case $B_{i,0}=I$. These formulas hold both in the residue field of the rational Gauss valuation and coefficientwise at the origin.
\end{theorem}

\subsection{Scalar signs at the Cooper boundary}

The lower coordinate of a Cooper block must first be divided by a power of $p$. The scalar sums at the boundary determine the sign that survives this division.

\begin{lemma}\label{oo:coopersign}
For the three Cooper rows, $w=p^i$, $i\ge1$, one has
\[
             w^{-1}A(w-1)\equiv(1-\kappa)\chi^i\pmod p .
\]
\end{lemma}
\begin{proof}
We compute this value by ordinary finite sums. In $s_{10}$ use
$A(n)=\sum_{h=0}^n\binom nh^4$ from \cite[Theorem~6.5 at $z=0$]{PM}.
Put $b_h=\binom{w-1}{h}^4=\prod_{j=1}^h(1-w/j)^4$. Then $b_h\equiv1\bmod p$ and
\[
 \frac{A(w-1)}w
 =b_{w-1}-\sum_{h=1}^{w-1}\frac hw(b_h-b_{h-1})
 \equiv1+4(w-1)\equiv-3\pmod p,
\]
since $v_p(w/h)>0$ in this range.

For $s_7$ reverse the index in \cite[Theorem~6.5 at $z=0$]{PM} and use the brackets
\[
 [P]_n=\sum_{0\le h\le n/2}P(h)
   \binom nh^2\binom{2n-h}{n-h}\binom{2n-2h}{n},
 \qquad Y_j=[h^j]_n,\qquad Y_0=A(n).
\]
The required relation, valid for $n\ge5$, is
\begin{equation}\label{oo:sevenedge}
 28Y_2=n\big((3-27n^2)A(n-1)+(8n^2-2n)Y_0+(7-35n)Y_1\big).
\end{equation}
For a direct verification put
\[
 a_n(h)=(n-h)^2(n-2h)(n-2h-1),\qquad
 b_n(h)=2h^2(2n-h+1)(2n-2h+1).
\]
The consecutive quotient gives $[\Delta_nP]_n=0$ for
$\Delta_nP=a_n(h)P(h+1)-b_n(h)P(h)$, since the boundary factors vanish for either parity. With $G_j=[h^j]_{n-1}$ use the three equations
\[
 [(2n-1-h)(n-1-2h)h^j]_{n-1}=[h^2(h-1)^j]_n,\qquad 0\le j\le2.
\]
These follow by increasing the left summation index by one to match the right. To spell out the elimination, at parameter $v=n$ or $n-1$ replace $h^4$ first by $h^4-\Delta_v h/12$, then replace $h^3$ by
\[
 -\big((5v^2-13v-2)h^2+(-6v^3+4v^2)h+v^4-v^3\big)/8
    = h^3-\Delta_v1/8 .
\]
The left sides are now linear in $(G_0,G_1,G_2)$ and the right sides in $(Y_0,Y_1,Y_2)$. Eliminating $G_1,G_2$ gives
$3n(3n-1)(3n+1)G_0=(8n^3-2n^2)Y_0-(35n^2-7n)Y_1-28Y_2$, which is \eqref{oo:sevenedge}. For example, multiply the three reduced equations in order by
\[
 \frac{38n^4-69n^3+60n^2-11n+6}{n^2(n-1)},\;
 -\frac{65n^4-271n^3+183n^2-41n+16}{n^2(n-1)^2},\;
 -\frac{12(13n^2-2n+1)}{n^2(n-1)^2}
\]
and add. This is an identity over $\Q$ before any reduction modulo $p$.

Take $n=w$. For $1\le h\le(w-1)/2$,
$\binom wh=(w/h)(-1)^{h-1}(1+O(p))$ by the same product as above. The other two binomials each reduce to one by Lucas, since the upper argument is between $w$ and $2w-1$ and one may take $w$ as the lower argument in both. Thus $Y_1/w\equiv0$ and $Y_2/w^2\equiv(w-1)/2$. Since $A(w)\equiv4\bmod p$, division of \eqref{oo:sevenedge} by $w^2$ gives $A(w-1)/w\equiv-2\bmod p$, also at seven.

For $s_{18}$ put $u=n-2h$ and redefine the bracket by
\[
 [P]_n=\sum_{0\le h\le n/3}
 \frac{(-1)^h P(h)}{2n-3h}
 \binom{2h}h\binom{2n-2h}{n-h}\binom nh\binom{2n-3h}n.
\]
Then $A(n)=[3u]_n$ for $n>0$. Indeed in \cite[eq.~(6.27), Theorem~6.6]{PM} at shift zero the positive-argument and reflected negative-argument contributions have multipliers
$\sum_a w_a(2-3a)=11/27$ and $\sum_a w_a(1-3a)=16/27$, respectively, with $(w_0,w_1,w_2)=(5,-16,1)/54$. The reflected index is $n-h$ and the two adjacent labels interchange. Their sum of binomial factors is
$\binom{2n-3h}n+\binom{2n-3h-1}n=3u\binom{2n-3h}n/(2n-3h)$.
All intermediate terms vanish.

With $Z(n)=(1-4n)A(n-1)/n$ one has for $n\ge5$
\begin{equation}\label{oo:eighteenedge}
 27[u^3]_n=-8n^2(4n+1)Z(n)-n^2(8n+3)A(n).
\end{equation}
Here is a telescoping check. Put
\begin{align*}
 a(h)&=-(2h+1)(n-h)^2\prod_{j=0}^2(n-3h-j),\qquad b(h)=a(n-h),\\
 B(h)&=(2n-2h-1)(2n-3h-1)(2n-3h-2),\\
 P(h+1)&=\frac{3(-6h+8n-3)}{2n(4n-1)(4n+1)B(h)} .
\end{align*}
The bracket weight at $n-1$ divided by that at $n$ is $(n-h)^2(n-3h)/(2B(h))$, with zero allowed at the extra endpoint. Clear denominators to check
\[
 \frac{3(u-1)(n-h)^2(n-3h)}{2B(h)}
 =\frac{27u^3+3un^2(8n+3)}{8n(4n-1)(4n+1)}
    + a(h)P(h+1)-b(h)P(h).
\]
The consecutive weight ratio is $a(h)/b(h+1)$, so the last two terms sum to zero. Indeed $b(0)=0$ and $a(\lfloor n/3\rfloor)=0$, with $B(h),B(h-1)$ nonzero throughout the interval. Multiplication by $8n(4n-1)(4n+1)$ gives \eqref{oo:eighteenedge}.

At $n=w$, $h=0$ contributes $\binom{2w}w^2/2\equiv2$ to $[u^3]_w/w^2$. For $1\le h\le w/3$ use
\[
 \binom{2h}h\binom{2w-2h}{w-h}
 =\binom{2w}w\binom wh^2\bigg/\binom{2w}{2h}
 =\frac{-2w}{h}(1+O(p)).
\]
Indeed $\binom{2w}{2h}=-(w/h)\prod_{j=1}^{2h-1}(1-2w/j)$ and $2h<w$. Also
$(-1)^h\binom wh=-(w/h)(1+O(p))$,
$\binom{2w-3h}w\equiv1$, and $u^3/(2w-3h)=(8h^2/3)(1+O(p))$. Hence
\[
 [u^3]_w/w^2\equiv 2+\tfrac{16}3\lfloor w/3\rfloor
 \equiv\begin{cases}2/9&w\equiv1\bmod3,\\ -14/9&w\equiv2\bmod3.\end{cases}
\]
Use $A(w)\equiv6$ in \eqref{oo:eighteenedge}. The two answers for $A(w-1)/w$ are $-3$ and $3$, respectively. Quadratic reciprocity gives $(-3/p)=(p/3)$, as required.
\end{proof}

\subsection{Reflection and recovery of the complete matrix}

Reversing the interval exchanges the endpoint data. This gives a second relation for the entries that the scalar digit congruence leaves undetermined.

\begin{proof}[Proof of Theorem~\ref{oo:reduction}]
Write $w=p^i$ and use $(F_i,G_i)^{\mathsf t}$ for the first column of $B_{i,1}$. Also write $F_{i,d}=U_{wd}(wx)$, so $F_{i,1}=F_i$. For $h_n(z)=z^{-e}U_n(z)$ the local identity is
\begin{equation}\label{oo:pole}
 h_n(-k+y)=y^{-e}U_k(-y)U_{n-k}(y)+O(y),\qquad 0\le k\le n.
\end{equation}
Indeed after clearing $\prod_{j=1}^n(z+j)^e$, the numerator is a continuant with link products $(z+j)^eR(z+j)$. Cutting the link at $j=k$ costs order at least $e+1$ before division by $y^e$. Reversing the first block uses $Q(-1-z)=(-1)^eQ(z)$ and $R(-z)=(-1)^eR(z)$ and cancels the denominator signs. The same reversal gives $h_n(-n-z)=(-1)^eh_n(z)$. The numerator has degree at most $en$, so $h_n$ is proper.

To see the endpoint signs explicitly, write $U_n(z)=T_n(z)/\prod_{j=1}^n(z+j)^e$.
Here $T_n$ is the determinant with diagonal $Q(z),\ldots,Q(z+n-1)$, unit superdiagonal and subdiagonal $(z+j)^eR(z+j)$, $1\le j<n$. Reversing at $-k+y$ sends the left determinant to $(-1)^{ek}T_k(-y)$ since the link products are even. The first $k$ denominator factors of $h_n$, indexed from $0$ through $k-1$, give the same sign times $\prod_{j=1}^k(j-y)^e$. The remaining factors start with $y^e$. A term crossing the cut has the factor $y^eR(y)$, hence contributes only $O(y)$ to $h_n$. For $k=0,n$ there is no crossing term.

By \eqref{oo:input}, $F_{i,d}\equiv U_d$ for $d<p$.
This holds in Gauss valuation as well, since the possible denominators have factors $1+wx/j$ with $1\le j\le wd<pw$, all integral with unit constant. In particular $F_i$ is a Gauss unit, as $Q$ has nonzero reduction in every row. We may take $i>0$ since the assertion at $i=0$ follows by definition.

In a homogeneous row, \eqref{oo:scale} gives $v_p([x^j]G_i)\ge j$. Its constant reduces to $A(p-1)^i$ by the scalar Lucas property. When $p\nmid c$ the sign follows directly by reversing the scalar recurrence modulo $p$. Put $b_n=A(p-1-n)$. Then $c^n b_n$ satisfies the original recurrence up to index $p-1$, with starting value $b_0$ and zero initial backward term after multiplication by the coefficient $R(0)$. Hence $c^{p-1}=A(p-1)^2$ modulo $p$. In the ramified case $A(1),\ldots,A(4)$ all vanish modulo five by the recurrence, giving $G_i\equiv0$.

The upper right entry follows by taking the first recurrence step separately and using reflection,
\begin{equation}\label{oo:upper}
 (B_{i,1})_{12}(x)=-\frac{w^{2\epsilon-e} R(wx)}{(x+1)^e}G_i(-1-x).
\end{equation}
For the homogeneous rows the determinant is $c^w x^e/(x+1)^e$. For the Cooper rows put
\[
 \widehat\Delta_i(x)=\frac{f_i(x+1)}{f_i(x)}\det B_{i,1}(x).
\]
The extra ratio replaces the progression with offset $-1$ by one with offset $\kappa-1$. Hence
\begin{equation}\label{oo:det}
 \widehat\Delta_i(x)=(-d_*)^w\prod_{j=0}^{w-1}
 \frac{(wx+j)(\kappa(wx+j)+1)(\kappa(wx+j)+\kappa-1)}
 {(wx+j+1)^3}.
\end{equation}
Removing unit constant terms in each progression and dividing the remaining terms by $p$ gives the same progressions for $w/p$. Indeed the offsets $1,\kappa-1$ are permuted upon division, since $p$ is invertible modulo $\kappa=3,4$. The unit products cancel modulo $p$ since each contains every nonzero residue equally often. Thus $\widehat\Delta_i\equiv\widehat\Delta_0$. 

We recover the lower coordinate in the Cooper case by using two more scalar intervals. Multiply the second row by $f_i(x+1)$ and divide the second column by $f_i(x)$, calling the resulting matrix
$\left(\begin{smallmatrix}F_i&H_i\\S_i&V_i\end{smallmatrix}\right)$. Its determinant is $\widehat\Delta_i$. By \eqref{oo:upper},
\[
 S_i(x)=f_i(x+1)G_i(x),\qquad
 H_i(x)=-d_*x(1+x)^{-3} S_i(-1-x).
\]
These operations preserve scalar entries of products at consecutive arguments, by cancellation at each interior endpoint. Direct multiplication gives
\begin{align*}
 H_i(x+1)S_i(x)&=F_{i,2}(x)-F_i(x+1)F_i(x),\\
 H_i(x+1)\widehat\Delta_i(x)S_i(x-1)
 &=F_i(x)F_{i,3}(x-1)-F_{i,2}(x)F_{i,2}(x-1).
\end{align*}
Indeed in the second line one subtracts the product of the two shorter intervals to replace $F_i V_i$ by $F_iV_i-H_iS_i$ at the common step. The right sides reduce to the same expressions at height zero since $3<p$. Both have valuation zero by the left sides at height zero, where $S_0=f_0(x+1)$. The first line and reflection show that $2v_{\rm G}(S_i)=0$.

Every possible denominator factor of $G_i$ has the form $1+wx/j$ for $1\le j<w$, so $S_i$ reduces to a polynomial. The first line and reflection imply that $S_i(x)S_i(-2-x)$ reduces to $S_0(x)S_0(-2-x)$, of degree two. Thus the reduced polynomial has degree one. Dividing the second line by the first and using the determinant congruence gives
\[
 \frac{S_i(x-1)}{S_0(x-1)}\equiv
 \frac{S_i(x)}{S_0(x)}\pmod p .
\]
A quotient of linear polynomials invariant under translation by one is constant, as is seen by cross multiplication. Evaluate $S_i$ at zero. This is permitted by the denominator description, and $f_i(1)\equiv1$, $S_0(0)=1-\kappa$ is a unit. Lemma~\ref{oo:coopersign} gives
\begin{equation}\label{oo:short}
 w^{-1}U_{w-1}(wx)=G_i(x)\equiv S_i(x)
 \equiv\chi^i(1-\kappa(1+x))\pmod p .
\end{equation}
This calculation proves the lower reduction in every degree. Reflection gives the matching upper right entry. Undoing the normalization yields the two off-diagonal entries in \eqref{oo:conj}.

The entries already found and this determinant give \eqref{oo:conj} for $d=1$, including the lower right entry by division by the Gauss unit $F_i$. In the ramified case both off-diagonal entries and the determinant vanish after reduction, so the lower right entry vanishes too.

Multiplication at the arguments $x,x+1,\ldots,x+d-1$ now proves the Gauss assertion. The factors $D_i$ telescope in the rational function field. At five in $(\eta)$, the reduction of $U_d$ equals $\prod_{j=0}^{d-1}U_1(x+j)$ since $R\equiv0$. For coefficientwise reduction note that the only possible poles in the closed unit disc for $B_{i,d}$ are $-1,\ldots,-d$. These are units. The other denominator factors can be normalized to have constant term one and all nonconstant coefficients in $p\Zp$. Thus Gauss integrality, and likewise congruence, passes to the Taylor expansion. Possible zeros of $f_0(x+j)$ at intermediate arguments in the Cooper calculation cause no difficulty since the cancellation precedes the expansion.
\end{proof}

\subsection{Products read from the highest digit}

Let $m\ge1$, $b=v_p(m)$ and $s=\lfloor\log_p m\rfloor$. Write $m=\sum_{i=b}^s d_ip^i$ with $d_b d_s\ne0$. For $b\le i\le s$ and any height $r\ge0$ put
\[
 x_i=p^{s-i}X+\sum_{j=i+1}^s p^{j-i}d_j,\qquad
 \mathcal M_{r,m}(X)=J_{r+b}M_{p^rm}(p^{r+s}X)J_{r+s}^{-1}.
\]
In particular $x_s=X$ and $x_i=p(d_{i+1}+x_{i+1})$ below it. The exact factorization is
\begin{equation}\label{oo:product}
 \mathcal M_{r,m}(X)=
 B_{r+b,d_b}(x_b)C B_{r+b+1,d_{b+1}}(x_{b+1})C
 \cdots C B_{r+s,d_s}(X)
\end{equation}
with a single factor for $b=s$. Indeed each interval of $p^{r+i}d_i$ steps starts at $p^{r+i}x_i$ in the shifted recurrence. At consecutive positions $J_{r+i}J_{r+i+1}^{-1}=C$. This identity also explains why retaining the zero digits between $b$ and $s$ is necessary.

\begin{corollary}[All columns and the lower coordinate]\label{oo:digits}
The matrix $\mathcal M_{r,m}$ is integral in every Taylor degree. The upper left entry satisfies
\begin{equation}\label{oo:lucas}
 U_{p^rm}(p^{r+s}X)\equiv U_{d_s}(X)\prod_{i=b}^{s-1}A(d_i)\pmod p .
\end{equation}
Define $\theta_j(y)=1$ if $j=0$. For $j\ge1$ take $\theta_j(y)=\chi^j f_0(y)$ where there is a sign and $\theta_j(y)=0$ in the ramified case. Then
\[
 p^{-(r+b)\epsilon}U_{p^rm-1}(p^{r+s}X)\equiv
 \begin{cases}
 \theta_{r+s}(d_s+X)\, U_{d_s-1}(X),& b=s,\\[2pt]
 \theta_{r+b}(d_b)\, A(d_b-1)\,
 \displaystyle\prod_{i=b+1}^{s-1}A(d_i)\,U_{d_s}(X),& b<s
 \end{cases}
 \pmod p .
\]
In addition, for every $j\ge0$, $0\le d<p$, and $x\in p\Zp[[X]]$,
\begin{equation}\label{oo:interior}
 (B_{j,d}(x)C)_{11}\equiv A(d)+xD(d)\pmod {p^2},
 \qquad (B_{j,d}(x)C)_{12}\equiv0\pmod {p^2}.
\end{equation}
\end{corollary}
\begin{proof}
Apply Theorem~\ref{oo:reduction} to \eqref{oo:product}. At each digit below the top the argument reduces to zero. For $d>0$ the second column of $M_d(0)$ is zero since $R(0)=0$. The connectors preserve the top coordinate. The top coordinate is therefore multiplied by $A(d)$ at every lower digit, including $d=0$. The last digit $d_b$ gives the lower entry as displayed.

For the first assertion in \eqref{oo:interior} the scalar and logarithmic bounds in \eqref{oo:lowjets} at $d<p$ give
\[
 A(p^jd)\equiv A(d),\qquad p^j D(p^jd)\equiv D(d)\pmod {p^2}
\]
by telescoping. Taylor integrality gives the claim. For the upper right entry and $d>0$ the first step supplies a factor of $R(p^jx)$, so its Taylor expansion starts in degree at least $e$ when $\epsilon=0$ and at least one otherwise. In the latter case $C$ supplies one further power of $p$. The digit zero satisfies both statements directly.
\end{proof}

The same argument handles every fixed offset at the right end of a step. For instance, in \eqref{oo:lucas} appending a digit $d$ at height zero multiplies the reduction by $A(d)$. The lower coordinate at a new nonzero digit is obtained by replacing that last multiplier by $A(d-1)$. For a string of zeros one must use the power of $p$ and the factor $\theta_j$ in the corollary before testing the lower coordinate. This distinction affects all three Cooper rows.

\subsection{The size of the edge coefficients}

In the Cooper rows, taking $r=0$, $m=n$ in Corollary~\ref{oo:digits} and increasing the argument scale if needed gives
\begin{equation}\label{oo:edgeall}
 v_p([X^j]U_{n-1}(p^lX))\ge v_p(n)
 \qquad (n\ge1,\ l\ge\ell(n),\ j\ge0).
\end{equation}
At $i>0$ recall $w=p^i$, $G_i=w^{-1}U_{w-1}(wx)$. We record a bound used again below,
\begin{equation}\label{oo:slope}
 v_p([x^j]G_i)\ge j-1\quad(j\ge1),\qquad G_i\equiv\chi^if_0(x+1)\pmod p .
\end{equation}
For $j<3$ use \eqref{oo:short}. For $j\ge3$ use the partial fractions of $x^{-3}G_i$. Only centers $-k/w$ with $1\le k<w$ contribute to degree $j$ of $G_i$. Write $h=v_p(k)<i$, so $v_p(w-k)=h$. The coefficient of degree $t<3$ in $U_k(-wy)U_{w-k-1}(wy)$ has order at least $h+t$. In fact for $h>0$ use \eqref{oo:edgeall} at $v=i-1$ and then the extra digit of scaling. For $h=0$ use \eqref{oo:scale}. The other factor always has the bound from \eqref{oo:scale}. Expanding the pole of order $3-t$ yields a lower bound
\[
 h+t-i+(j-t)(i-h)=j-1+(j-t-1)(i-h-1)\ge j-1.
\]
All poles of $G_i$ lie outside the closed unit disc. Its convergent Taylor expansion therefore also gives its Gauss reduction.

\section{Uniform stabilization and finite precision in the fifteen rows}\label{os:sec}

At a fixed precision it is possible to replace almost all the matrices in the digit product by a finite list depending only on the prime, the row and the precision. The difficulty lies in the lower coordinate. Three scalar interval lengths, the determinant and a shift relation suffice to reconstruct its change to the required precision.

\subsection{The matrices and the convergence statement}

Use the notation of Section~\ref{oo:sec}. Define
\[
 E_i(x)=\operatorname{diag}(1,f_i(x)),\qquad
 \widehat B_{i,d}(x)=E_i(x+d) B_{i,d}(x) E_i(x)^{-1}.
\]
Only the Cooper rows require these factors. The normalization ensures that the determinant has the same two nonzero progression offsets at every height. Where a sign was defined write $K=\operatorname{diag}(1,\chi)$.

\begin{theorem}[Stabilization of complete blocks]\label{os:stable}
For every signed case in Theorem~\ref{oo:reduction}, every $0\le d<p$ and every $i\ge0$,
\begin{equation}\label{os:block}
 \widehat B_{i+1,d}(x)\equiv K\widehat B_{i,d}(x)K\pmod {p^{i+1}} .
\end{equation}
The congruence holds in Gauss valuation and coefficientwise at zero. In the ramified case $(\eta)$ at five one has
\begin{equation}\label{os:ram}
 B_{i+1,d}(x)\equiv B_{i,d}(x)\pmod{5^{2i}}\qquad(i\ge1).
\end{equation}
For $d>0$ the off-diagonal entries and the bottom right entry in that case have order at least $2i$ at height $i\ge1$.
\end{theorem}

\subsection{The three scalar observations}

Write $F_{i,d}(x)=U_{p^id}(p^ix)$ and $F_i=F_{i,1}$. Set $N=i+1$ and $M=2N-1$. For the signed cases we need the estimate
\begin{equation}\label{os:scalar}
 F_{N,d}-F_{N-1,d}\equiv0\pmod {p^M}\quad(1\le d\le3)
 \qquad\text{in Gauss valuation}.
\end{equation}
For $e=3$ we give a direct argument from the three initial coefficients. Put $w=p^N$, $n=wd$ and consider $x^{-3}(F_{N,d}-F_{N-1,d})$. In \eqref{oo:pole} a common center $-k/w$ with $p\mid k$, $0\le k\le n$, uses the difference of
\[
 U_k(-wy)U_{n-k}(wy)
 \quad\hbox{and}\quad U_{k/p}(-wy/p)U_{(n-k)/p}(wy/p)
\]
through degree two. Put $h=\min(N,v_p(k))$, using $v_p(0)=+\infty$. Both factors have integral scaled coefficients by \eqref{oo:scale}. Each positive index $l$ among $k,n-k$ has $l=p^h u$, with $\lfloor\log_p u\rfloor\le N-h$. The vertical comparison \eqref{oo:lowjets} gives a bound through degree $j<3$ at scale $p^h$ of
\[
 \lambda h-v_p(\mu_0)-j\lfloor\log_p(Bu)\rfloor ,
\]
where $\lambda=2$ for $s_{18}$ and $3$ otherwise, $\mu_0=5$ for $(\eta),s_{10}$, $7$ for $s_7$, and $1$ otherwise. Here $B=2$ for $(\delta)$, $3$ for $(\eta)$ and $1$ otherwise. Passing to scale $w$ adds $j(N-h)$. In the signed cases we obtain at least $2h-1$ for $h\ge1$. Indeed the possible losses are two in $(\delta),(\eta)$, one in $s_7,s_{10}$, and none for $s_{18}$, using $p\ne5$ in $(\eta)$. The index zero contributes no difference. A product difference is handled a factor at a time. At $h=0$ only the first product occurs and its coefficients are integral.

All integral centers, those with $w\mid k$, now have principal coefficients of order at least $M$. At any other center a pole of order $a\ge1$ contributes to the coefficient of $x^j$ in its expansion at zero with order at least
\[
 \max(0,2h-1)+(j+a)(N-h).
\]
For $j\ge1$ this is at least $M$. Hence the rational difference after division by $x^3$ agrees in Gauss valuation with a constant modulo $p^M$. Its reflection under $x\mapsto-d-x$ changes sign and preserves that valuation. The constant vanishes modulo $p^M$ since $p$ is odd. Properness in \eqref{oo:pole} excludes an additional polynomial. This proves \eqref{os:scalar}.

\subsection{The quadratic case via interval determinants}

Suppose $e=2$. Reflection is now even and cannot eliminate the constant term left by the distant poles. We use five interval lengths. Throughout this argument $F_{i,d}$ also denotes $U_{p^id}(p^ix)$ for arbitrary integers $d\ge0$, so $F_{i,0}=1$. By multiplying $d$ consecutive one-step blocks in Theorem~\ref{oo:reduction}, these functions are Gauss integral for every $d$, with reduction $U_d$.

We first prove that there exist $k_d\in p^N\Zp$ such that
\begin{equation}\label{os:qconstants}
 x^{-2}(F_{N,d}-F_{N-1,d})\equiv k_d\pmod{p^{2N}}
 \quad\text{in Gauss valuation},\qquad 0\le d\le5,
\end{equation}
taking $k_0=0$. Use the same common-pole argument as for $e=3$, now with the first two coefficients only. For $wd<p^{N+1}$, both positive indices are $p^h u$ with $\ell(u)\le N-h$ at a common center. Equations \eqref{oo:scale} and \eqref{oo:lowjets} give integral factors and differences of order at least $2h$. At centers present only in the finer expression the factors are integral and $h=0$. If $d=p=5$ the only new issue is the index $p^{N+1}$ at one of the endpoints. The other index is zero and contributes exactly one as a factor. The comparison at height $N+1$, seed one, rescaled down one power of $p$, has precision at least $2(N+1)-j$ for $j=0,1$. Thus every integral center costs no precision modulo $p^{2N}$. At a center with $h<N$ the contribution of a pole of order $a\ge1$ in degree $j\ge0$ has order at least
\[
 2h+(j+a)(N-h)\ \ge\
 \begin{cases}N&j=0,\\2N&j\ge1.\end{cases}
\]
The expansions of these poles converge on the closed unit disc. Taking their constant terms for $k_d$ proves \eqref{os:qconstants}.

For $x_l=x+l$ consider the arrays over the Gauss field
\[
 \mathcal H_i(l,t)=x_l^{-2}F_{i,t-l}(x_l),\qquad 0\le l\le t .
\]
On any rectangle with largest row index at most the smallest column index their rank is at most two. At a cut between the two sets, transport the column $x_l^{-2}e_1$ forward to the cut and the row $e_1^{\mathsf t}$ backward from $t$ to it by right multiplication, using the intervening matrices $B_{i,1}$. Each entry is the resulting pairing. Adjacent two-by-two minors are units. Indeed modulo $p$ all scalar intervals agree with height zero. At that height the initial vectors $L(x_l)e_1/x_l^2,e_1/x_{l+1}^2$ are independent, as are the final rows $e_1^{\mathsf t},e_1^{\mathsf t}L(x_t)$ because $c$ is a unit. Every intervening step has unit determinant. Here $e_1,e_2$ are the two standard columns.

Take rows $0,1,2$ and columns $m,m+1,m+2$ for $m=2,3$. At height zero the cofactor matrix of the resulting three-by-three array is a Gauss unit times $l\,w^{\mathsf t}$, where
\begin{align*}
 l&=(x^2,-Q(x),c(x+1)^2)^{\mathsf t},\\
 w&=(c(x+m+1)^2,-Q(x+m+1),(x+m+2)^2)^{\mathsf t}.
\end{align*}
In fact $l$ is the left null vector since at position two its combination of the three initial vectors is
\[
 L(x+1)\big(L(x)e_1-Q(x)e_1/(x+1)^2\big)
     +c(x+1)^2 e_1/(x+2)^2=0 .
\]
The bracket equals $e_2$. The recurrence at the final three positions gives the right null vector $w$. The adjugate formula gives the asserted outer product, whose multiplier is a unit by any corner cofactor.

If $v=\min_{1\le d\le5}v_p(k_d)<2N$, put $z_d=p^{-v}k_d$, including $z_0=0$. Subtract the two zero determinants at heights $N$ and $N-1$, divide by $p^v$ and reduce modulo $p$. Higher products of differences disappear since $v\ge N\ge1$. By \eqref{os:qconstants} the linear terms use $z_{m+j-i}$, unaffected by translation. The cofactors reduce to the height-zero ones. Cancelling their common unit gives
\[
 \sum_{i,j=0}^2 l_iw_j z_{m+j-i}\equiv0\pmod p,\qquad m=2,3 ,
\]
where components start at index zero. This is a polynomial congruence of degree at most four. Its ten coefficients give the matrix
\[
 \mathcal B_{5(m-2)+h,d}=[x^h]\!
  \sum_{\substack{0\le i,j\le2\\m+j-i=d}}\!l_iw_j ,
 \qquad 0\le h\le4,\quad 1\le d\le5.
\]
For row sets $I=(0,2,4,5,9)$ and $J=(0,2,4,6,7)$ the determinants with all columns and their positive greatest common divisor are
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
Row & $\det \mathcal B_I$ & $\det \mathcal B_J$ & $\gcd$\\ \midrule
A & $-1529856$ & $-191808000$ & $2^9 3^2$\\
B & $-13436928$ & $-856210500$ & $2^2 3^8$\\
C & $4449168$ & $470880000$ & $2^4 3^3$\\
D & $-1496640$ & $-169567500$ & $2^2 3\cdot5$\\
E & $-10551296$ & $-327680000$ & $2^{16}$\\
F & $-257707008$ & $-13956192000$ & $2^8 3^3$\\
\bottomrule
\end{tabular}
\end{center}
For an integer verification take coefficient triples $(j^2,2j,1)$ for $(x+j)^2$ and $(-aj(j+1)-b_0,-a(2j+1),-a)$ for $-Q(x+j)$. Convolve each pair of triples with its indicated scalar multipliers and add the resulting five coefficients in column $m+j-i$ of the appropriate block, omitting column zero. These two minors force $z_d\equiv0\bmod p$ for all $d$ except possibly in row $\mathrm D$ at five, contradicting the minimality of $v$ in all other cases.

In row $\mathrm D$ at five we first show that the five comparisons have precision $25$ when $N=1$. Put $u_{n,j}=[x^j]U_n(x)$, with negative subscripts giving zero. A short exact calculation gives
\[
 (25u_{5d,2}-u_{d,2})_{d=1}^5
 \equiv(375,375,125,500,0)\pmod{625}.
\]
For reproducibility start with $(u_{0,0},u_{0,1},u_{0,2})=(1,0,0)$ and for $n=0,\ldots,24$, $j=0,1,2$ in increasing order use
\begin{align*}
 (n+1)^2u_{n+1,j}
 &= (11n(n+1)+3)u_{n,j}+11(2n+1)u_{n,j-1}+11u_{n,j-2}\\
 &\quad+n^2u_{n-1,j}+2nu_{n-1,j-1}+u_{n-1,j-2}\\
 &\quad-2(n+1)u_{n+1,j-1}-u_{n+1,j-2}.
\end{align*}
Perform division in $\Q$ before reducing. These numbers agree with $k_d$ modulo $25$. Indeed the constant Laurent coefficient at zero receives no contribution from the principal part at zero, and those at $-1,\ldots,-4$ contribute zero modulo $25$. The possible double and simple terms at $-5$ have orders at least four and three, respectively, by the endpoint estimate above. Division by $5^2$ and $5$ still preserves two digits. It follows that $F_{1,d}\equiv F_{0,d}$ modulo $25$ in Gauss valuation. For every higher comparison \eqref{os:qconstants} already gives order at least $N\ge2$, so the arrays in these rectangles agree with height zero modulo $25$ at every height.

If $N\ge2$ and $v\le 2N-2$, repeat the determinant subtraction modulo $25$ after division by $5^v$. All errors from \eqref{os:qconstants} then have order at least two, as do the higher products since $v\ge2$. The height-zero cofactor calculation now gives $\mathcal B z\equiv0\bmod25$. The first minor has five-adic valuation one. Multiplication by its adjugate forces every $z_d$ to vanish modulo five, again a contradiction. This proves \eqref{os:scalar} in all quadratic cases, with the stronger bound $2N$ except possibly for $(\mathrm D,5)$.

\subsection{Recovering an edge up to its sign}

In the signed cases put
\[
 \widehat B_{i,1}(x)=
 \begin{pmatrix}F_i(x)& H_i(x)\\ S_i(x)& V_i(x)\end{pmatrix},
 \qquad \Delta_i(x)=\det\widehat B_{i,1}(x).
\]
Both $S_i$ and $H_i$ are Gauss units by Theorem~\ref{oo:reduction}. By \eqref{oo:upper},
\begin{equation}\label{os:reflection}
 S_i=f_i(x+1)G_i,\qquad
 H_i(x)=-\frac{P(x)}{(1+x)^e}S_i(-1-x),
 \qquad
 P(x)=\begin{cases}c x^e&\epsilon=0,\\d_* x&\epsilon=1.\end{cases}
\end{equation}
The formula also holds at $i=0$. We have $S_i\equiv\chi^i f_0(x+1)\bmod p$ and
\begin{equation}\label{os:slope}
 v_p([x^j]S_i)\ge j-\epsilon\qquad(j\ge0).
\end{equation}
This follows from \eqref{oo:slope} in the Cooper case and \eqref{oo:scale} in the homogeneous case, together with $S_0=f_0(x+1)$.

For the determinant ratio $J(x)=\Delta_N(x)/\Delta_{N-1}(x)$ there exist $\alpha,\beta\in p^N\Zp$ such that
\begin{equation}\label{os:det}
 J(x)\equiv1+\alpha+\beta x\pmod {p^M}.
\end{equation}
In a homogeneous signed row the ratio is $c^{p^N-p^{N-1}}\equiv1\bmod p^N$ by Euler's theorem. In \eqref{oo:det}, cancel the factors with nonunit constant terms after dividing them by $p$, exactly as in the reduction proof. What remains is $(-d_*)^{p^N-p^{N-1}}$ times a quotient of unit progressions. At $x=0$ the quotient is one modulo $p^N$ since each progression traverses the complete unit set modulo $p^N$. A factor divided by its constant is $1+p^N ux$ with $u\in\Zp$. Products and inverses have order at least $jN$ in degree $j$, proving \eqref{os:det}.

Let $R_i(x)=S_{i+1}(x)/S_i(x)$ temporarily. Products of two and three consecutive matrices give
\begin{align}
 H_i(x+1)S_i(x)&=F_{i,2}(x)-F_i(x+1)F_i(x),\label{os:two}\\
 H_i(x+1)\Delta_i(x)S_i(x-1)
 &= F_i(x)F_{i,3}(x-1)-F_{i,2}(x)F_{i,2}(x-1).\label{os:three}
\end{align}
For the latter identity the contribution through the first output of the middle matrix cancels, leaving $F_iV_i-H_i S_i$. The endpoint normalizations cancel between consecutive intervals. Each left side is a Gauss unit. Compare heights $i+1$ and $i$ using \eqref{os:scalar} and \eqref{os:reflection}. From \eqref{os:two} alone, and then by dividing \eqref{os:three} by \eqref{os:two}, we obtain
\begin{equation}\label{os:shift}
 R_i(-x-2) R_i(x)\equiv1,\qquad
 R_i(x)\equiv J(x)R_i(x-1) \pmod{p^M}.
\end{equation}
The products and the congruences here use the Gauss valuation. A quotient by a Gauss unit need not be regular everywhere on the closed unit disc. We next remove precisely this issue.

\begin{lemma}\label{os:polynomial}
Modulo $p^M$ the quotient $R_i$ agrees in Gauss valuation with a polynomial of degree at most $M-1$ whose coefficient of $x^j$ has order at least $j$.
\end{lemma}
\begin{proof}
In the homogeneous case $S_i$ has unit constant term and \eqref{os:slope} with $\epsilon=0$, so its inverse has the same bound by the coefficient recursion. This proves the claim. In a Cooper row the reduction of $S_i$ has one simple root. Hensel lifting in $\Zp$ gives a root $z$ of the convergent series $S_i$. Its translate $S_i(z-1)$ is a unit. Cross-multiply the second congruence of \eqref{os:shift} using the polynomial approximation \eqref{os:det}. The resulting difference is a restricted series of Gauss order at least $M$. Evaluation at $z$ gives $S_{i+1}(z)\equiv0\bmod p^M$. For $j=i,i+1$ put
\[
 V_j^*(x)=\frac{S_j(x)-S_j(z)}{x-z}.
\]
The coefficient of degree $n$ is a sum of $[x^l]S_j$ times $z^{l-1-n}$ for $l\ge n+1$, so has order at least $n$. Both constant coefficients are units by the linear reduction. In Gauss valuation $x-z$ is a unit. Consequently $R_i\equiv V_{i+1}^*/V_i^*\bmod p^M$ and we are back to the homogeneous argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{os:stable}]
Let
\[
 W(x)=1+\alpha x+\tfrac12\beta x(x+1).
\]
Then $W(x)\equiv J(x)W(x-1)\bmod p^M$ and $W\equiv1\bmod p^N$. The quotient $R_i/W$ is invariant under translation by one modulo $p^M$. By Lemma~\ref{os:polynomial} and $W^{-1}\equiv 2-W\bmod p^M$, it is represented by a polynomial of degree at most $M+1$. Expand in the integral monic basis $x^{\underline j}=x(x-1)\cdots(x-j+1)$ including $1$. The forward difference of the $j$th basis polynomial is $j x^{\underline{j-1}}$. Both changes of basis are integral. Thus every nonconstant coefficient in this basis has valuation at least
\[
 M-\lfloor\log_p(M+1)\rfloor\ge N,
\]
since $2N<p^N$ for $p\ge5$. It follows that $R_i$ is constant modulo $p^N$. Its reflection in \eqref{os:shift} forces the square of this constant to be one. Its reduction is $\chi$, so $R_i\equiv\chi\bmod p^N$. This proves the required congruence for $S_i$ and by reflection also for $H_i$. Equation \eqref{os:scalar} gives it for $F_i$. The last entry is determined by $F_i V_i=\Delta_i+H_i S_i$ and $F_i$ is a Gauss unit. The congruence at $d=1$ is proved. Multiplication gives the other digits because the middle signs cancel. The denominators normalized at zero have unit constant terms, as in Theorem~\ref{oo:reduction}.

\smallskip\noindent\emph{The edge at the ramified prime.}
Take $(\eta)$ at $p=5$, $Q(x)=(2x+1)(11x(x+1)+5)$ and $R(x)=125x^3$. For this argument index by the interval size, so that $\widetilde F_{5^a}=F_a$ and $\widetilde E_{5^a}=G_a$. Write
\[
 \widetilde F_w(x)=U_w(wx),\qquad \widetilde E_w(x)=U_{w-1}(wx),\qquad w=5^a.
\]
We first prove
\begin{equation}\label{os:etaedge}
 v_{\rm G}(\widetilde E_w)\ge 2a.
\end{equation}
Both functions are Gauss integral by \eqref{oo:scale} and their denominators. Indeed the poles of $\widetilde E_w$ lie strictly outside the closed unit disc, and multiplying $\widetilde F_w$ by $(1+x)^3$ has the same effect. Put $d=w/5$ when $a\ge1$. The last $d$ steps of the recurrence start at $d x'$ with $x'=5(x+1)-1$. Their first column consists of $\widetilde F_d(x'),\widetilde E_d(x')$. We have
\[
 v_{\rm G}(\widetilde F_d(x'))=-2.
\]
By reflection $\widetilde F_d(-1-y)=((1+y)/y)^3 \widetilde F_d(y)$, and $y=-5(x+1)$. The scalar $\widetilde F_d(0)$ equals $5$ modulo $25$ by \eqref{main:scalar} at seed one. Its higher Taylor coefficients are integral by \eqref{oo:scale}. Thus $\widetilde F_d(y)$ has Gauss order exactly one, since $x+1$ can be used as Gauss variable. This proves the equality.

The determinant of the last $d$ steps is $125^d(x'/(x'+1))^3$ of order $3d-3$. Eliminate the first input from the two output coordinates to obtain
\[
 \widetilde E_w(x)=\frac{\widetilde E_d(x')}{\widetilde F_d(x')}\widetilde F_w(x)
 +\frac{125^d(x'/(x'+1))^3}{\widetilde F_d(x')}U_{w-d-1}(wx).
\]
The last input is integral by the same denominator argument. Starting with $\widetilde E_1=1$, the induction bound for $\widetilde E_d$ remains valid under the substitution $x'$ since its poles are outside the closed unit disc. The two terms have orders at least $2(a-1)+2$ and $3d-1$, both at least $2a$. This proves \eqref{os:etaedge}.

In the single-interval transfer matrix $B_{a,1}=M_w(wx)$, the upper right entry is
\[
 -125\,\frac{x^3}{(x+1)^3} \widetilde E_w(-1-x).
\]
Its order is at least $2a+3$. The upper left entry is a Gauss unit. Indeed its linear coefficient at zero is congruent to $\widetilde F_1'(0)=6$ modulo five by \eqref{oo:lowjets}, and its normalized denominator has unit constant coefficient. The determinant has valuation $3w$, so the lower right entry is integral. In the product for any number of intervals, a contribution to the upper left entry which uses the second coordinate must use both off-diagonal entries. Consequently
\begin{equation}\label{os:etarank}
 U_{wm}(wu)\equiv\prod_{i=0}^{m-1} \widetilde F_w(u+i)
                        \pmod {5^{4a+3}}\qquad\text{in Gauss order}.
\end{equation}

\smallskip\noindent\emph{Recovery from the linear coefficient at seed two.}
Fix $r\ge1$, $q=5^r$, $P=q/5$ and put $B=3r-1$. The first three coefficients of $\widetilde F_q-\widetilde F_P$ have order at least $B$ by \eqref{oo:lowjets}. Apply the pole calculation to $u^{-3}(\widetilde F_q-\widetilde F_P)$. At $0,-1$ the principal coefficients have order at least $B$. At any remaining center with $s=v_5(k)<r$, they have order at least $3s-1$ because the two seeds $M=k/5^s,(q-k)/5^s$ satisfy $\lfloor\log_5(3M)\rfloor\le r-s$. For $s=0$ use \eqref{oo:scale}. In degrees $h\ge2$ the nonintegral centers therefore supply at least $3s-1+3(r-s)=B$ digits. Thus $u^{-3}(\widetilde F_q-\widetilde F_P)$ is affine modulo $5^B$ in Gauss order. Reflection sends this affine polynomial to its negative under $u\mapsto-1-u$, so it is a multiple of $2u+1$. Consequently
\[
 \widetilde F_q(u)-\widetilde F_P(u)\equiv c\,u^3(2u+1)\pmod {5^B}
\]
in Gauss order for some $c\in\mathbb Z_5$. This congruence is valid on Taylor expansion both at $0$ and at $1$, since the only possible integral pole is $-1$.

Use \eqref{os:etarank} at $m=2$ for $w=q,P$, where $4(r-1)+3\ge B$. These congruences also hold as Taylor series at zero since $-1,-2$ are units. The coefficient of $u$ in $U_{2q}(qu)-U_{2P}(Pu)$ is divisible by $5^B$ by \eqref{oo:lowjets} at $j=1$ and seed two, which has $\lfloor\log_5 2\rfloor=0$. The first factor in the product has zero difference through degree one modulo $5^B$. Thus
\[
 c\,[u]\left(\widetilde F_P(u)(u+1)^3(2u+3)\right)\equiv0\bmod 5^B.
\]
The bracketed coefficient is a unit since $\widetilde F_P(0)\equiv0$ and $\widetilde F_P'(0)\equiv1\bmod5$. This forces $c\equiv0\bmod5^B$. In the original height notation this proves
\begin{equation}\label{os:etagauss}
 v_{\rm G}(F_{i+1}-F_i)\ge3(i+1)-1\qquad(i\ge0).
\end{equation}
The upper right entry has valuation at least $2i+3$ by \eqref{oo:upper}. The determinant has valuation $3\cdot 5^i$. As $F_i$ is a Gauss unit the remaining entry has order at least $\min(3\cdot 5^i,4i+3)$. Thus $B_{i,1}$ agrees with $\operatorname{diag}(F_i,0)$ modulo $5^{2i}$ for $i\ge1$. Multiplication proves the assertion for every positive digit, and the case $d=0$ is immediate.
\end{proof}

\begin{corollary}[Scalar comparisons for intervals of arbitrary length]\label{os:long}
For $N\ge1$ and every integer $d\ge1$,
\[
 v_{\rm G}\big(U_{p^Nd}(p^Nx)-U_{p^{N-1}d}(p^{N-1}x)\big)\ge 2N-1.
\]
One may replace $2N-1$ by $2N$ for $e=2$ except at $(\mathrm D,5)$, and by $3N-1$ for $(\eta)$ at five.
\end{corollary}
\begin{proof}
In the ramified case apply \eqref{os:etarank} at the two heights. The errors have orders at least $4(N-1)+3\ge3N-1$, and \eqref{os:etagauss} applies to each factor. In the signed cases the proof of \eqref{os:scalar} gives the stated precision for lengths one through three. Length zero is exact. Use the arrays with entries $F_{i,t-l}(x+l)$ without the initial scaling. The same factorization at a cut gives rank at most two. Adjacent minors have unit determinant since the height-zero matrix has lower left entry one and upper right entry $-R(x)/(x+1)^e$, a Gauss unit for every signed row. At all other heights the scalar reductions are identical by multiplication of \eqref{oo:conj}.

Induct on $d\ge4$ in the rectangle with rows $0,1,2$ and columns $d-2,d-1,d$. All entries except the top right already agree to the stated precision by translation and induction. Replace that one entry in the lower-height rectangle by the corresponding higher-height entry. The new determinant is zero to the required precision by comparison with the higher-height rectangle. It equals the entry difference times a unit cofactor since the unmodified determinant is exactly zero. This proves the induction. For $d\ge p$ the Gauss conclusion alone does not give a Taylor comparison at zero, since a denominator may have a pole in $p\Zp$.
\end{proof}

\subsection{Stronger comparisons at the scalar exponent}

The same five short intervals recover most of the precision lost in the initial argument. The following estimate uses the same arithmetic inputs, including the losses in the quadratic Hasse coefficient.

\begin{theorem}[Propagation of scalar precision]\label{os:full}
For every $N,d\ge1$ the left side in Corollary~\ref{os:long} is at least $\lambda N-\tau$. The loss $\tau$ is given by the following table and is zero for all omitted pairs.
\[
\begin{array}{c|l}
 \tau &(\text{row},p)\\\hline
 1&(\mathrm D,5),\ ((\eta),5),\ (s_7,7),\ (s_{10},5)\\
 2&((\delta),5),\ ((\delta),7),\ ((\eta),7),\ ((\eta),11),\ ((\eta),13).
\end{array}
\]
The same precision holds coefficientwise at zero when $d<p$.
\end{theorem}
\begin{proof}
The ramified pair is covered by Corollary~\ref{os:long}. For every other row it suffices to establish the precision at $1\le d\le5$, by the last induction in that corollary. In the pole comparison for these lengths put
\[
  T=\lambda N-\sigma,\qquad
  \sigma=\begin{cases}0&e=2,\\ \tau&e=3.\end{cases}
\]
Every common center of height $h$ has principal coefficients of order at least $\lambda h-\sigma$. Indeed the positive factor indices $p^hu<p^{N+1}$ have $\ell(u)\le N-h$. In the cubic rows with $b_2>1$, we have $\ell(b_2u)\le N-h$ when $5b_2<p$ by $u\le5p^{N-h}$, and at most $N-h+1$ otherwise. This costs at most two digits and accounts for exactly the second line of the table among the signed rows. For $p=d=5$ and the endpoint index $p^{N+1}$ use \eqref{oo:lowjets} at height $N+1$ and seed one. The scale correction costs at most $e-1\le\lambda$ and the other factor is identically one. At $h=0$ individual integrality suffices.

Therefore
\[
 x^{-e}(F_{N,d}-F_{N-1,d})
 \quad\text{is a polynomial of degree at most }\lambda-2
 \quad\text{modulo }p^T
\]
in Gauss valuation. This follows because the nonintegral centers in degree $j\ge\lambda-1$ give order at least $\lambda h-\sigma+(j+1)(N-h)\ge T$. Reflection under $x\mapsto-d-x$ has sign $(-1)^e$, so we can take the polynomial to have that parity by averaging. For $e=3,\lambda=2$ it vanishes, proving the assertion for $s_{18}$. For $e=2$ the polynomial is constant even when $\lambda=3$. We may use exactly the quadratic determinant argument with $2N$ replaced throughout the target precision by $T$. The nonintegral constant contributions still have order at least $N$. At $(\mathrm D,5)$ for $N=1$ order two has already been proved. For $N\ge2$ the arrays already agree with height zero modulo $25$, so if $v<T-1$ the same determinant subtraction modulo $25$ after division by $5^v$ is valid and gives the same contradiction. This proves the claimed quadratic precision.

It remains to treat signed cubic rows with $\lambda=3$. Write the affine polynomial as $k_d(2x+d)$ and set $k_0=0$. Each $k_d$ is divisible by $p$ since $T\ge1$ and both intervals have the same reduction. Consider the arrays $x_l^{-3}F_{i,t-l}(x_l)$, again with $x_l=x+l$. The rank and adjacent-minor argument is unchanged. At height zero the two null vectors are
\[
 l=(x^3,-Q(x),R(x+1))^{\mathsf t},\qquad
 w=(R(x+m+1),-Q(x+m+1),(x+m+2)^3)^{\mathsf t}.
\]
Indeed $L(x+1)e_2=-R(x+1)e_1/(x+2)^3$ gives the first identity and the terminal recurrence gives the second. If $v=\min_d v_p(k_d)<T$, subtraction of determinants and division by $p^v$ as before would give a nonzero kernel modulo $p$ for the integer matrix
\[
 \mathcal C_{8(m-2)+h,d}
 =[x^h]\!\!\!\sum_{\substack{0\le i,j\le2\\m+j-i=d}}\!\!
 l_iw_j(2x+i+m+j)
 \quad (m=2,3,\ 0\le h\le7,\ 1\le d\le5).
\]
The last factor is $2(x+i)+(m+j-i)$ from translating the affine polynomial to its interval start. The positive Smith factors are
\[
\begin{array}{c|rrrrr@{\qquad}c|rrrrr}
(\gamma)&1&2&2&2&48 &(\alpha)&1&2&4&8&768\\
(\delta)&1&2&2&2&1296 &(\varepsilon)&1&2&8&32&1536\\
(\eta)&1&2&2&2&500 &(\zeta)&1&2&6&18&972\\
s_7&1&2&2&2&6&s_{10}&1&2&4&8&48
\end{array}
\]
For a direct reproducible calculation start with the zero $16$ by $5$ matrix. For $m=2,3$ and each $i,j=0,1,2$ put $d=m+j-i$ and skip $d=0$. Multiply the two displayed polynomial components and the linear factor by ordinary convolution, and add all eight coefficients in order to column $d$ beginning at row $8(m-2)$. To check the table without Smith reduction put $g_0=1$, and for $k=1,\ldots,5$ set $g_k$ equal to the gcd of
\[
 \left|\sum_{\pi\in S_k}\operatorname{sgn}(\pi)
             \prod_{a=1}^{k}\mathcal C_{I_a,J_{\pi(a)}}\right|
\]
over all increasing $k$-tuples $I$ from $0,\ldots,15$ and $J$ from $1,\ldots,5$. The five entries are $g_k/g_{k-1}$. For a check on the indexing, the total number of minors of positive size in one row of the table is
$\sum_{k=1}^5\binom{16}k\binom5k=\binom{21}5-1=20\,348$.
In the order read across each line the eight values of $g_5$ are
$384,49\,152,10\,368,786\,432,4\,000,209\,952,48,3\,072$.
Only the fifth value has a prime divisor above three. It belongs to $(\eta)$ at five, precisely the ramified case already treated separately. Thus $g_5$ is prime to $p$ in every signed case. Hence a five-row minor is a unit, giving the contradiction. The Taylor statement follows by clearing the normalized denominators for $d<p$.
\end{proof}

\subsection{Arbitrary seeds and all heights}

To apply the one-digit comparison to a seed with several digits, we must first check that the changes of basis agree where successive blocks meet.

\begin{corollary}\label{os:all}
For $m,b,s,x_i$ as in \eqref{oo:product} let
\[
 \widehat{\mathcal M}_{r,m}(X)=
 E_{r+b}(x_b+d_b)\mathcal M_{r,m}(X)E_{r+s}(X)^{-1}.
\]
In every signed case, coefficientwise in $\Zp[[X]]$,
\begin{equation}\label{os:heights}
 \widehat{\mathcal M}_{r+1,m}\equiv
 K\widehat{\mathcal M}_{r,m}K\pmod{p^{r+b+1}}\qquad(r\ge0).
\end{equation}
In particular $K^r\widehat{\mathcal M}_{r,m}K^r$ has a limit, with error of order at least $r+b+1$ in the coefficient supremum norm. In the ramified case $\mathcal M_{r,m}$ has a limit with only the top left entry possibly nonzero, with error of order at least $2(r+b)$ when $r+b\ge1$.
\end{corollary}
\begin{proof}
In \eqref{oo:product} the endpoint factors telescope because $x_i=p(x_{i+1}+d_{i+1})$ and the connectors are diagonal. Thus the normalized product replaces every factor by $\widehat B$. Substitution of $x_i$ is legitimate for the top digit by the Taylor statement, and for every other digit since $x_i\in p\Zp[[X]]$. Apply Theorem~\ref{os:stable} using the minimum precision, attained at the lowest nonzero digit. The connectors commute with $K$ and $K^2=I$. In the ramified case the positive top digit forces the limiting matrix to have the stated shape. Completeness for the supremum norm follows by taking the coefficient limits since all the estimates are uniform in the Taylor order.
\end{proof}

The hats leave the scalar entry unchanged. Without them the Cooper rows still satisfy the signed congruence to precision $p^{r+b}$ by $f_j\equiv1\bmod p^j$ for $j\ge1$. Convergence and a rate do not by themselves give analytic interpolation in the height variable.

\subsection{A uniform finite test for the whole matrix}

The length of a rational product grows with the seed. The pole estimates give a way to test its reduction using a number of Taylor coefficients independent of that length.

\begin{theorem}[A Taylor window independent of the length]\label{os:window}
Let $h\ge1$, $a_*=d_s$ and
\[
 \mathcal D_{a_*}(X)=\prod_{l=1}^{a_*}(1+X/l)^e.
\]
Modulo $p^h$, every entry of $\mathcal D_{a_*}\mathcal M_{r,m}$ is a polynomial. In positions $11,12,21,22$, respectively, its degree is at most
\[
 e(a_*+1)+h-2,\quad e(a_*+1)+h-1,\quad
 e(a_*+1)+h-1,\quad e(a_*+1)+h .
\]
Testing the entire scalar series for vanishing modulo $p^h$ requires only the coefficients of orders zero through $e(a_*+1)+h-2$.
\end{theorem}
\begin{proof}
Set $l=r+s$, $u=r+b$, $W=p^l$, $n=p^r m$, $z=WX$. For $n=1$ the claim follows by inspection. For $n\ge2$ the four entries of $\mathcal M_{r,m}$ are
\[
 \begin{pmatrix}
 z^e h_n(z)&-p^{l\epsilon}R(z)h_{n-1}(1+z)\\
 p^{-u\epsilon}z^e h_{n-1}(z)&
 -p^{(l-u)\epsilon}R(z)h_{n-2}(1+z)
 \end{pmatrix}.
\]
Here $h_j$ is the proper function in \eqref{oo:pole}. In each entry take out the displayed polynomial multiplier divided by $W^e$, using the principal parts of the remaining $W^e h_j$ in the variable $X$. For entries $11,12,21,22$ the multipliers have minimum valuations at least $0,-l\epsilon,-u\epsilon,-(l+u)\epsilon$ respectively. Each has degree at most $e$.

At center $-k/W$ the two local factors for those entries have index pairs
\[
 (k,n-k),\quad(k-1,n-k),\quad(k,n-k-1),\quad(k-1,n-k-1)
\]
respectively, using only centers for which both indices are nonnegative. Their arguments are $-Wy,Wy$. All such factors are integral by \eqref{oo:scale}. In a Cooper row, through degree two, an index $k-1$ gives order at least $\min(l,v_p(k))$ and an index $n-k-1$ gives at least $\min(u,v_p(k))$. Indeed $v_p(n)=u$, and for each positive index before decrement one can apply \eqref{oo:edgeall} at its actual valuation, since $n<p^{l+1}$. Thus every integral center fully compensates the negative valuations of the multipliers. Center zero, where present, cancels with $X^e$. All other integral centers are among $-1,\ldots,-a_*$. After multiplication by $\mathcal D_{a_*}$ these contributions have degree at most $ea_*+e-1$.

At a nonintegral center put $t=l-v_p(k)>0$. The possible loss after including both local factors is at most $ct$, where $c$ in this paragraph is $0,1,1,2$ respectively. In the expansion of a pole of order $j\ge1$ the coefficient of degree $v$ gains $(v+j)t$ digits. Thus we may discard $v\ge h+c-1$ before multiplying by the polynomial factors of total degree at most $ea_*+e$. This gives exactly the four bounds, since the denominator used to clear the integral centers has unit constant.
\end{proof}

\begin{theorem}[Finite states with values in a series ring]\label{os:auto}
Fix $p$, a row, $h\ge1$ and $r\ge0$. The map from positive seeds $m$ to $\mathcal M_{r,m}(X)\bmod p^h$, including all Taylor orders at once, can be evaluated by a finite automaton on the canonical base-$p$ expansion of $m$. The set of possible outputs is finite. The height may also be supplied by appending $r$ zeros to the word for $m$ and using the height-zero machine.
\end{theorem}
\begin{proof}
By Theorem~\ref{os:window} the output is determined by four coefficient lists through $ep+h$, together with the highest digit for the denominator. To recover the series multiply the truncated lists by $\mathcal D_{a_*}$, discard coefficients above the respective bounds and divide by $\mathcal D_{a_*}$. Thus arithmetic for reading the word can take place in the finite ring
\[
 \mathcal R=(\Z/p^h\Z)[X]/(X^{ep+h+1}).
\]
It suffices to handle height zero because $\mathcal M_{r,m}=\mathcal M_{0,p^r m}$ as an exact identity.

The matrices $B_{i,d}$ modulo $p^h$ require only the position data
\[
 \pi(i)=
 \begin{cases}
 i,& i<h,\\
 h+((i-h)\bmod 2),&i\ge h.
 \end{cases}
\]
This follows by applying \eqref{os:block} twice, removing the hats at positions at least $h$, or by \eqref{os:ram}. For a position of type $\pi(i)$ one may tabulate the actual rational matrices at that representative position. At the first step use $x_s=X$. Subsequently use $x_{i-1}=p(d_i+x_i)$. All these substitutions have either zero or nilpotent constant term. In fact all powers of a subsequent argument of exponent at least $h$ vanish modulo $p^h$. The indicated coefficient precision thus suffices for substitution and multiplication.

Read the digits from the top. At the first step the current product is $B_{s,d_s}(X)$. At every later digit left multiply the product by $B_{i,d_i}(x_i)C$. Save the current product whenever $d_i\ne0$. The most recently saved product is precisely \eqref{oo:product} after the last digit has been read. Trailing zeros have been counted in the positions yet do not force an extraneous connector into the answer.

The positions need not be supplied. Guess the finitely many types $\pi(i)$ as the word is read. Check that the preceding type is the successor of the new one and the last type is zero. The successor on the displayed list increments up to $h+1$ and sends $h+1$ to $h$. Backward induction from the end gives exactly one valid type assignment. Storing the set of all currently possible states makes this procedure deterministic. At the end retain the one with final type zero. All registers take values in finite sets, giving the assertion.
\end{proof}

For example one can count the seeds of each length whose scalar, logarithmic or entire normalized series vanishes modulo $p^h$ by the corresponding terminal-state test. The generating function in the length is rational. Indeed after the initial nonzero digit, let $T$ count transitions between states over all $p$ possible digits and let $\mathbf v,\mathbf w$ be the initial count row and accepting column. The count at length $j\ge1$ is $\mathbf v T^{j-1}\mathbf w$. The construction may have a large number of states. It gives uniform finiteness and exactness without any estimate of minimal state complexity.

\section{Computing a complete column from short products}\label{ct:shortsec}

The finite-state construction above does not impose a practical bound on the size of the table of digit matrices. We give an alternative algorithm. It also works at the prime at which the homogeneous determinant degenerates on reduction.

\begin{theorem}[A polynomial bit bound]\label{ct:short}
For any of the fifteen rows and $p\ge5$ let a seed be given by $s+1$ base-$p$ digits, the height $r$ in binary and $h\ge1$. One can compute the entire matrix $\mathcal M_{r,m}(X)$ modulo $p^h$, as four polynomials divided by $\mathcal D_{d_s}(X)$, in bit cost polynomial in the numerical values $p,h,s+1$ and the bit length of $r+1$. This computation needs neither an analytic transfer in the current index nor a table of precomputed scalar values.
\end{theorem}

\begin{proof}
Write $P_i(x)=(1+x)^e B_{i,1}(x)$. All poles of $P_i$ are outside the closed unit disc. In fact the only possible pole there before clearing was contributed by the final factor of $M_{p^i}(p^ix)$, at $x=-1$. Theorem~\ref{oo:reduction} gives $P_i\in\operatorname{Mat}_2(\Zp\langle x\rangle)$. Put $\ell=e+\epsilon$. The initial matrix $P_0$ is polynomial of degree at most $e$. Splitting the product into $p$ consecutive blocks gives
\begin{equation}\label{ct:recur}
 P_{i+1}(x)=\frac{J_1\big(P_i(px+p-1)\cdots P_i(px)\big)J_1^{-1}}
 {p^e\prod_{j=1}^{p-1}(px+j)^e}.
\end{equation}
The change of basis costs at most $\epsilon$ digits, so precision $k+\ell$ on the input suffices for precision $k$ on the output. To justify the algorithm in the presence of division, separate the outer diagonal factors until after multiplying the matrices and the unit part of the inverse denominator. Each desired entry then calls for division by a power of $p$ between $p^{e-\epsilon}$ and $p^{e+\epsilon}$. The exact numerator has this divisibility, by integrality of $P_{i+1}$. Calculating it modulo $p^{k+\ell}$ is sufficient for these divisions.

In a substitution $px+j$ the degree-$n$ coefficient of an integral restricted series has order at least $n$, by expansion at $j$. The same assertion holds for $(px+j)^{-e}$ when $p\nmid j$. Thus before division all degrees at least $k+\ell$ may be discarded, and the polynomial of degree less than $k+\ell$ obtained after division represents the entire output modulo $p^k$. In particular the bound on the polynomial size is independent of the degree of the original rational functions. For the next substitution use the entire polynomial at the allocated precision. Since the discarded series is uniformly small on the whole unit disc, translation by a unit before the next scaling does not invalidate the calculation.

By Theorem~\ref{os:stable} it suffices to use positions through $h+1$, retaining the parity above the stable threshold. Compute the successive $P_i$ at precisions $h+(h+1-i)\ell$ for $0\le i\le h+1$, starting with the exact $P_0$. All intermediate degrees and absolute precisions are $O(h+1)$. For $d>0$ recover
\[
 B_{i,d}(x)=
 \frac{P_i(x+d-1)\cdots P_i(x)}{\prod_{j=1}^d(x+j)^e}.
\]
The denominator has unit constant term at every argument required by the digital product. At the top this means $x=X$, while all other arguments belong to $p\Zp[[X]]$. In the finite ring of Theorem~\ref{os:auto} they are computed by the single digit update of that theorem. Thus at each position the cost consists of at most $p-1$ polynomial substitutions and matrix multiplications, and one scalar series inversion through degree $ep+h$. Theorem~\ref{os:window} recovers the rational answer. Coefficients in the computation can be kept modulo powers of $p$ of bit length $O((h+1)\log p)$, using modular arithmetic for translation and truncated multiplication. Even ordinary polynomial algorithms therefore have the asserted bit bound. Only comparisons, small additions and parity are required on the height input.
\end{proof}

\begin{remark}
For the upper left entry it will be convenient to write
\[
 \Phi_{b,m}(X)=U_{p^bm}(p^{b+s}X),\qquad
 [X^0]\Phi_{b,m}=A(p^bm),\qquad
 [X]\Phi_{b,m}=p^{b+s}D(p^bm).
\]
Here $b$ denotes the extra height, whether or not $m$ is prime to $p$. The algorithm computes a representation of all coefficients simultaneously. Given an additional large index $j$, one can in particular compute $[X^j]\Phi_{b,m}$ at a cost polynomial also in the bit length of $j+1$. Beyond the numerator degree the coefficients satisfy the homogeneous linear recurrence of order $\deg\mathcal D_{d_s}$ obtained by multiplying by the denominator. Use repeated squaring of its companion matrix on the preceding coefficient vector.
\end{remark}

The program \texttt{countblocks.py} compares all four entries in \eqref{ct:recur} against direct exact products in $600$ instances. These use all fifteen rows at $p=5,7$, heights zero through three, arguments $0,1,2,p,p+1$ and final precision five. We use the same recursion below to verify two words of length nineteen at $p=41$.

\section{One-digit polynomials and independence of endpoint corrections}\label{nz:sec}

This section answers two questions about the one-digit functions in the preceding constructions. Can the highest digit kill the entire series? Can different endpoint contributions cancel identically when the seed consists of just one digit? The second problem is subtler. At order two there are actual cancellations. Starting at order three, four separate endpoint functions are linearly independent over the prime field. This includes arbitrarily high orders divisible by the characteristic.

\subsection{Nonvanishing in all fifteen rows}

Use $Q,R,e,a,b_0,c,d_*$ from \eqref{oo:table}. Put
\[
 D_j(X)=\prod_{i=1}^j(X+i)^e,\qquad F_j(X)=D_j(X)U_j(X),\qquad
 W(X)=X^eR(X).
\]
Thus $F_0=1$, $F_1=Q(X)$, and
\[
 F_{j+1}=Q(X+j)F_j-W(X+j)F_{j-1}.
\]
For $j<p$, $D_j$ has invertible constant term. All polynomial reductions in this section are over $\mathbb F_p$.

\begin{theorem}[Highest digit]\label{nz:nonzero}
For every row in \eqref{oo:table}, every prime $p\ge5$ and every $0\le j<p$, the polynomial $F_j$ has degree at most $ej$ and nonzero reduction. In particular, some Taylor coefficient of $U_j$ through degree $ej$ is a unit, including when $A(j)\equiv0\bmod p$.
\end{theorem}
\begin{proof}
The degree bound follows by induction. Write $s=2^{e-2}a$. If $p\mid c$ the only case is $(\eta)$ at five, where $W=0$ after reduction and every factor $Q(X+i)$ is a nonzero polynomial. If $p\mid a$, then $b_0,c$ are units. The degree of $Q$ is now $e-2$. Iterating the recurrence expands $F_j$ over tilings of $j$ consecutive sites by singletons of weight $Q(X+i)$ and pairs of weight $-W(X+i)$ at the link $i$. At length $2n$ the maximal degree occurs only for the all-pair tiling. At length $2n+1$ exactly $n+1$ tilings have a single singleton, all with leading coefficient $(-c)^n 2^{e-2} b_0$. Their sum is nonzero since $n+1<p$.

Suppose $p\nmid ac$. Divide $F_j$ by $\prod_{i=0}^{j-1}Q(X+i)$ in $\mathbb F_p(X)$ and denote the quotient by $H_j$. Then $H_0=H_1=1$ and
\[
 H_{j+1}=H_j+w(X+j)H_{j-1},\qquad w(y)=-\frac{W(y)}{Q(y-1)Q(y)}.
\]
The limit at infinity is $w_0=-c/s^2$. The rational function $w$ is nonconstant. Indeed the contents of $c Q(y-1)Q(y)-s^2 W(y)$ over the integers are given below, in the order of \eqref{oo:table}.
\[
\begin{array}{c|rrrrrr|rrrrrr|rrr}
 &\mathrm A&\mathrm B&\mathrm C&\mathrm D&\mathrm E&\mathrm F&
 \gamma&\alpha&\delta&\varepsilon&\eta&\zeta&s_7&s_{10}&s_{18}\\\hline
 &8&243&9&1&512&72&1&256&81&256&125&243&3&64&192
\end{array}
\]
The sole prime factor at least five is excluded by the case under consideration. Thus $w(X+j)=w_0+\rho X^{-t}+O(X^{-t-1})$ for some $t\ge1$ and $\rho\ne0$ independent of $j$. Define $h_0=h_1=1$, $h_{j+1}=h_j+wh_{j-1}$ as polynomials in $w$. The recurrence gives
\[
 H_j=h_j(w_0)+\rho h_j'(w_0)X^{-t}+O(X^{-t-1}).
\]
For distinct roots $\alpha,\beta$ of $u^2-u-w$ at $w_0$ use
\[
 h_j(w)=\frac{\alpha^{j+1}-\beta^{j+1}}{\alpha-\beta}.
\]
If $j=p-1$, the numerator there is $(\alpha-\beta)^p\ne0$. If $j<p-1$ any zero is simple, since neither root vanishes, $p\nmid j+1$ and $(\alpha/\beta)'=1/((\alpha-\beta)\beta^2)$. This proves nonvanishing except possibly at a double root. There $h_j(w_0)=(j+1)2^{-j}$, which suffices for $j<p-1$. The prime divisors at least five of $s^2-4c$ leave exactly three pairs. At $j=p-1$ direct substitution into the polynomial recurrence gives
\[
\begin{array}{c|c|l}
\text{row}&p& F_{p-1}\bmod p\\\hline
\mathrm D&5&1\\
s_7&7&-2X^4-3X^3+2X^2+3X\\
s_{10}&5&X^2-X .
\end{array}
\]
Finally $D_j(0)$ is a unit, so clearing it does not change the first nonzero degree.
\end{proof}

\subsection{Separation of four endpoint terms}

Fix $1\le m<p$ and put $Y=X+m$, $f=F_m(X)$, $g=F_{m-1}(X)$ and $g_1=F_{m-1}(X+1)$. For a positive integer $L$ and $\sigma\in\{1,-1\}$ write
\[
 P_\sigma=(Y^L+\sigma X^L)f,\qquad
 C_\sigma=Y^{L+e}g+\sigma X^{L+e}g_1.
\]
Neither polynomial can vanish. For $P_\sigma$ this follows by evaluating its first factor at zero. If $C_\sigma=0$, the order of $g$ at zero is at least $L+e$. At $X=-j$ with $1\le j<m$, both $X$ and $Y$ are units in the local ring. Since $g_1(X)=g(X+1)$, the same identity equates the multiplicities of $g$ at $-j$ and $1-j$. Induction gives this lower bound at all $m$ distinct points. This contradicts $\deg g\le e(m-1)$. The same argument works with $L=0$ for the edge term.

\begin{theorem}[Independence of endpoints]\label{nz:ind}
For every row in \eqref{oo:table}, prime $p\ge5$, digit $1\le m<p$ and integer $L\ge3$, the following four polynomials are linearly independent over $\mathbb F_p$.
\begin{equation}\label{nz:four}
 Y^L f,\qquad X^L f,\qquad Y^{L+e}g,\qquad X^{L+e}g_1.
\end{equation}
At $L=2$ they are independent except for the cases below. In each exceptional case the rank is three with sole relation, up to scalars, $C_{-1}=kP_{-1}$.
\[
\begin{array}{c|c|c|c}
 \text{row}&p&m&k\\\hline
 \mathrm D&5&1,2,3,4&2\\
 \mathrm D&7&2&2\\
 \mathrm F&5&1&1\\
 (\eta)&5&4&1
\end{array}
\]
\end{theorem}

Dividing \eqref{nz:four} by $D_m$ converts the first three functions into $Y^L U_m$, $X^L U_m$ and $Y^L U_{m-1}$, respectively. The fourth is $X^{L+e} U_{m-1}(X+1)/(X+1)^e$. In a homogeneous row with $p\nmid c$ it equals $-X^L(M_m)_{12}/c$. This interpretation explains why it is useful to retain all four functions separately. When the four are independent, every nonzero combination of these fractions has a nonzero coefficient through degree $em+L$.

\begin{proof}[Proof of Theorem~\ref{nz:ind}]
Reversal of the continuant gives $F_j(-j-X)=(-1)^{ej}F_j(X)$. Under $X\mapsto-Y$, each of the two pairs in \eqref{nz:four} is exchanged with the same sign $(-1)^{em+L}$. The two characters split since $p$ is odd. It suffices to exclude, or list, relations
\begin{equation}\label{nz:rel}
 Y^L(Y^e g-k f)+\sigma X^L(X^e g_1-k f)=0,\qquad k\in\mathbb F_p^\times .
\end{equation}
For $L>em$ the first parentheses would be divisible by $X^L$ and hence zero identically. The second must then vanish too, contradicting the edge argument at $L=0$. This already gives a bounded test for each fixed prime. We give the additional argument needed to handle unbounded primes and orders together.

\hito{Small ranges.}
For $5\le p\le43$ and for $m\le4$ we check $2\le L\le em$ directly. In the former range use both signs and compare the two polynomials after multiplying each by the leading coefficient of the other. In the latter range compute the integer gcd of all $2\times2$ minors of their coefficient columns. Every such gcd for $m\le4$ is nonzero and supported on primes at most $43$. The direct tests give exactly the displayed exceptions. We now take $p>43$ and $4<m<p$.

\hito{Removing common zeros before shifting.}
Set
\[
 T(y)=\begin{pmatrix}Q(y)&-W(y)\\1&0\end{pmatrix},\qquad
 H(X)=T(X+m-1)\cdots T(X)=
 \begin{pmatrix}f&-W(X)g_1\\ g&*\end{pmatrix}.
\]
Write $h=\min(\operatorname{ord}_0 f,\operatorname{ord}_0 g)$ in characteristic $p$. We claim $h\le1$ and that every entry of the second column is divisible by $X^{4+h}$. In the homogeneous case all $T(i)$ for $1\le i<m$ are invertible, so $h=0$ and the second column is divisible by $X^{2e}$.

For a Cooper row, let $r_1<r_2$ be the two representatives in $[1,p-1]$ of $\pm1/\kappa$, with $r_1+r_2=p$. The intervening continuant $F_{r_2-r_1}(r_1)$ is zero by reversal, since the length is odd and $e=3$. We first prove $F_{r_1}(0)\ne0$ modulo $p$. The short edge formula \eqref{oo:short} with $i=1$ gives
\[
 p^{-1}F_{p-1}(pX)\equiv ((p-1)!)^3\chi\big(1-\kappa(1+X)\big)\pmod{p,X^2}.
\]
In particular $F_{p-1}$ modulo $p$ has order exactly one at zero. The continuant identity, valid before reduction, is
\begin{align*}
 F_{p-1}(X)
 &=F_{r_1}(X)F_{p-1-r_1}(X+r_1)\\
 &\quad-W(X+r_1)F_{r_1-1}(X)F_{p-2-r_1}(X+r_1+1).
\end{align*}
The second factor in the first product vanishes at zero modulo $p$ by cutting at $r_2$ and using the intervening continuant. If $F_{r_1}(0)$ vanished too, the first product at $pX$ would be zero modulo $p^2$. But $r_1=(p\pm1)/\kappa$, so that $W(r_1+pX)/p$ reduces to a nonzero multiple of $X+1/\kappa$ since the root is simple. This would make the displayed affine polynomial proportional to $X+1/\kappa$, impossible since its root is $-(\kappa-1)/\kappa$. This proves the claim about $F_{r_1}(0)$.

Up to the second crossing $m\le r_2$ the first column is therefore nonzero at zero. Indeed the rank-one matrix $T(r_1)$ acts by the nonzero first coordinate at that index. For $m>r_2$ the product of the matrices from $r_1$ through $r_2$ vanishes at zero, since the intermediate continuant vanishes and both endpoint matrices have zero second column. The first column has common order exactly one, since a higher order would propagate to $F_{p-1}$ by the recurrence. The same zero product occurs in the factors to the left of $T(X)$, gaining an additional power beyond the initial $X^4$ in the second column. This proves the claim in every row.

\hito{A uniform obstruction using only four shifts.}
Put $t=\min(4,L)$. From \eqref{nz:rel} we have $Y^e g-k f\equiv0\bmod X^{L+h}$, since $X^e g_1-k f$ has order at least $h$. In particular both $f,g$ have order $h$. Modulo $X^t$, the matrix $X^{-h}H(X)$ is a scalar unit times the rank-one matrix
\[
 \binom{Y^e}{k}(1,0).
\]
At each backward shift by one, use $H(X-1)=T(Y-1)^{-1}H(X)T(X-1)$. Instead of dividing, multiply by the adjugate on the left. This introduces a scalar determinant, which may vanish at zero. We keep this factor throughout, so that each new identity is necessary even at a singular shift.

Here are the exact integer polynomials for this computation, taking $m,k$ as indeterminates. Start with $(u,v)=(Y^e,k)$ and $(a',b')=(1,0)$. At step $j=1,\ldots,4$ write $z=X-j$, $w=Y-j$ and form
\begin{align*}
 h'&=Q(z)a'+b', & t'&=-u+Q(w)v,\\
 A_j&=h'(t'-kR(w)v), & B_j&=R(w)v(kh'-z^e a').
\end{align*}
Here the primes in $a',b',h',t'$ are part of the notation. Update simultaneously to
\[
 (u,v)\leftarrow(W(w)v,t'),\qquad (a',b')\leftarrow(h',-W(z)a').
\]
Then \eqref{nz:rel} implies
\begin{equation}\label{nz:back}
 w^L A_j-\sigma z^L B_j\equiv0\pmod{X^t}.
\end{equation}
Indeed the first column after this step, up to the initial unit and modulo $X^t$, is $(W(w)v,t')^{\mathsf t} h'$, using the values before the update. The upper right entry is $-W(z)W(w)v a'$. In the original polynomial matrix this entry is $-W(z)g_1(z)$, where $g_1(z)=F_{m-1}(z+1)$, with the same scalar factors as the first column. Cancelling $W(z)$ at this stage is legitimate because the new second column is formed by multiplying the previous first column by $-W(z)$, before truncation. Thus the error in the second column also has this factor. Substitution in the shifted relation gives $w^e$ times \eqref{nz:back}. Its constant multiplier $(m-j)^e$ is nonzero.

\hito{Removing the dependence on the order.}
For $L=2,3$ keep \eqref{nz:back} as it stands. For $L\ge4$ the identities imply
\begin{align}
 \mathcal U_j-L\mathcal V_j&\equiv0\bmod X^3,\label{nz:log}\\
 \mathcal U_j&=wz\big((\partial_X A_j)B_j-A_j\partial_X B_j\big),
 &\mathcal V_j&=m A_j B_j.\notag
\end{align}
To see this, differentiate \eqref{nz:back}, multiply by $wzB_j$ and eliminate the term $\sigma z^L$ by the undifferentiated congruence. The resulting common factor $w^L$ is a unit. No division by $L$, $A_j$ or $B_j$ is involved. This turns the entire infinite range $L\ge4$ into a fixed polynomial problem.

There are two special residues in the Cooper rows for the elimination below, $m=1\pm1/\kappa$ in $\mathbb F_p$. When $L\ge4$ and $m$ is one of these residues, the first shift in \eqref{nz:back} at zero forces $k Q(m-1)=m^e$ because $R(m-1)=0$ and $Q(-1)$ is a unit. Thus a zero denominator in this constraint is already impossible. Substitute $k=m^e/Q(m-1)$ in the rational polynomials at $m=1\pm1/\kappa$. Both $A_j,B_j$ vanish at zero, first by this constraint and then because both updated $u,v$ vanish there. Write $a_i=[X^i]A_j$, $b_i=[X^i]B_j$. By \eqref{nz:log} the four pairs
\[
 \big((m-j)(-j)(a_2b_1-a_1b_2),\;m a_1b_1\big),\qquad 1\le j\le4,
\]
must have rank at most one. The gcds of the numerators of their six minors over the rationals are
\[
 \begin{array}{c|rr}
 &1-1/\kappa&1+1/\kappa\\\hline
 s_7&2^{27}&2^{30}\\
 s_{10}&3^{17}&5^9\\
 s_{18}&3^8\,5^2&3^5\,5^9
 \end{array}
\]
by direct substitution. These cases are therefore impossible for $p>43$.

\hito{Integer elimination certificate.}
We give the full finite calculation to specify how the large-prime assertion is verified. Index lists from zero and use derivatives evaluated at zero, including the zeroth derivative. Form the list $S$ of polynomials in $(m,k)$ as follows.
\begin{itemize}
\item For $L=2$ use derivatives $0,1$ of $w^2 A_j-\sigma z^2 B_j$ for $j=1,2,3,4$ in that order, taking derivatives in increasing order within each $j$.
\item For $L=3$ use derivatives $0,1,2$ of $w^3 A_j-\sigma z^3 B_j$ for $j=1,2$.
\item For $L\ge4$ list the derivatives $0,1,2$ of the pairs $(\mathcal U_j,\mathcal V_j)$ for $j=1,2$. Use as $S$ the determinants of pairs of rows indexed by
$(0,1),(0,2),(1,2),(3,4),(3,5)$, in that order. Divide each determinant by the highest monomial $m^a k^b$ dividing all its terms.
\end{itemize}
In each instance all members of $S$ have to vanish at the proposed pair. Form $R_{ij}=\operatorname{Res}_k(S_i,S_j)$, a polynomial in $m$. Ignore zero resultants. Remove all factors $m-j$ for $0\le j\le4$. In the last list only, also remove all factors $\kappa(m-1)\pm1$ in Cooper rows. Remove from the content all prime factors $\le43$. Write $R'_{ij}$ for the result. A common solution modulo $p$ forces the vanishing of every $R'_{ij}$ because none of the removed factors vanishes in the remaining cases. To see why specialization is harmless, form the Sylvester matrix over $\mathbb Z[m]$ using the original degrees in $k$. For degrees $a,b$, its rows are the coefficient vectors in ascending order of the first polynomial times $1,k,\ldots,k^{b-1}$ and the second times $1,k,\ldots,k^{a-1}$. At a common zero $(m_0,k_0)$ the vector
$(1,k_0,\ldots,k_0^{a+b-1})^{\mathsf t}$
lies in the kernel after specialization. The degrees used here have positive sum. This proves the needed implication even if leading terms disappear. After the indicated divisions the same vector argument, now at $m_0$, applies to the second elimination whenever the anchor has positive degree. We never infer the existence of a common zero from a vanishing resultant.

The polynomial $R'_{01}$ is nonzero. For degree zero it is $\pm1$. Otherwise form the integer gcd
\[
 H_*=\gcd_{(i,j)}\operatorname{Res}_m(R'_{01},R'_{ij}),
\]
using all $i<j$ in the first two lists, and $(2,3),(1,3),(0,3),(0,4)$ in the last. In all positive-degree cases the part of $H_*$ coprime to the primes through $43$ is one. For reproducibility, the five degrees of $R'_{01}$ are as follows. The subscripts in the headings refer to the sign $\sigma$.
\[
\begin{array}{c|rrrrr}
 &2_-&2_+&3_-&3_+&\ge4\\\hline
 \mathrm A,\mathrm D,\mathrm F&2&3&6&7&26\\
 \mathrm B&2&0&6&7&21\\
 \mathrm C&0&0&5&6&22\\
 \mathrm E&2&3&6&7&21\\
 (\gamma),(\eta)&5&6&5&6&42\\
 (\alpha),(\delta)&5&6&5&6&38\\
 (\varepsilon)&4&5&4&4&35\\
 (\zeta)&4&6&4&6&42\\
 s_7,s_{10},s_{18}&9&10&12&13&71
\end{array}
\]
For example, a direct way to check these calculations uses fraction-free elimination for the first Sylvester determinant. With previous pivot $d$ (initially $1$) and current pivot $u_{ii}$, replace each entry $u_{rs}$ below and to the right by
$(u_{ii}u_{rs}-u_{ri}u_{is})/d$
using the old entries, and then set $d=u_{ii}$. Interchange rows for a nonzero pivot when necessary. The minor identity for a bordered determinant gives exact division, which can also be checked at each step. A zero pivot column in the remaining square block gives zero determinant. An overall change of sign has no effect on the test.

The integer arithmetic in \texttt{nonzero.py} implements precisely these recursions, stopping the gcd calculation once the indicated part is one. The remaining check per row is $15\,408$ direct comparisons of two polynomials for $e=2$ or $23\,376$ for $e=3$ at primes through $43$, supplemented by $32$ or $52$ short-length integer gcds, respectively. Since a common solution would force $p\mid H_*$, this completes the proof.
\end{proof}

\begin{remark}[What this test decides]
At a single homogeneous order $L\ge3$, a linear combination of the four functions in \eqref{nz:four} vanishes if and only if its four coefficients vanish. For a sum of several orders the four-term independence at each separate order need not separate the sum. There is still an exact finite test. If the highest order used is $L_*$, clearing $D_m$ gives a polynomial of degree at most $em+L_*$. Thus vanishing through this degree is equivalent to vanishing of the whole combination. No conclusion about the existence of arithmetic constants multiplying these functions is needed for the polynomial argument.
\end{remark}

\section{The number of seeds at arbitrary precision}\label{wt:sec}
At precision one the scalar count is particularly simple. The
leading digit has $g-1$ choices because zero is excluded and
$A(0)=1$. Each of the other $s$ digits has $g$ choices. Appending
$b$ zeros leaves the product unchanged, so the answer is
$(g-1)g^s$. This explains the exponential in Theorem~\ref{iii:main}.
At higher precision we have to find where digits that were excluded
by this first count can be inserted, and how the adjacent coordinate
changes the cost of each insertion.

The accuracy can be any positive integer. We first give pointwise results simultaneous in the seed, height and accuracy. Our asymptotic counts then keep the accuracy fixed. We use only the finite blocks of Section~\ref{oo:sec}.

\subsection{The weights attached to a single digit}
Keep $p\ge5$ and one of the fifteen rows. Define
\[
 \mathcal G=\{0\le j<p:A(j)\not\equiv0\bmod p\},
 \qquad g=|\mathcal G|,\qquad
 \mathcal Z=\{0,\ldots,p-1\}\setminus\mathcal G.
\]
Zero belongs to $\mathcal G$. Call the members of $\mathcal Z$ vanishing digits. Put
\begin{equation}\label{wt:k}
 l_j(Y)=\overline{A(j)/p}+\overline{D(j)}Y\quad(j\in\mathcal Z),\qquad
 K=\#\{(j,a)\in\mathcal Z\times\mathcal G:l_j(a)\ne0\}.
\end{equation}
Bars denote reductions modulo $p$. For $g\ge2$, $K=0$ is equivalent to the vanishing of both coefficients of every $l_j$. The only case with $g=1$ is $(\eta)$ at five. Indeed $A(1)=b_0$, the only possible exception besides this one is $(\gamma)$ at five, and there $A(2)=73$. For $(\eta)$ at five the recurrence gives $A(j)\equiv0$ for $1\le j<5$.

Use the minimum valuation $v_{\rm G}$ of the coefficients of a series, with $v_{\rm G}(0)=+\infty$. Write
\[
 m=\sum_{i=0}^s d_ip^i,\qquad d_s\ne0,\qquad
 w(m)=\#\{0\le i<s:d_i\in\mathcal Z\}.
\]
The top digit is excluded from $w$. Use $b\ge0$ for an additional height.

\begin{theorem}[Shifted valuation and first possible residue]\label{wt:val}
For every $b\ge0$, $m\ge1$,
\begin{align}
 v_{\rm G}(U_{p^b m}(p^{b+s}X))&\ge w(m),\notag\\
 v_p(A(p^b m))&\ge w(m)+\mathbf1_{\{d_s\in\mathcal Z\}} .
 \label{wt:bound}
\end{align}
Put $y_i=\lfloor m/p^{i+1}\rfloor+p^{s-i-1}X$ for $i<s$ and
\[
 S=\operatorname{diag}(1,p),\qquad
 V_i=p^{-\mathbf1_{\{d_i\in\mathcal Z\}}}
 S B_{b+i,d_i}(p y_i) C S^{-1}.
\]
Then $V_i$ is integral. With $e_1=(1,0)^{\mathsf t}$,
\begin{equation}\label{wt:valform}
 p^{-w(m)}U_{p^b m}(p^{b+s}X)\equiv
 \left(e_1^{\mathsf t}\overline V_0\cdots\overline V_{s-1}e_1\right)
 \overline{U_{d_s}(X)}\pmod p .
\end{equation}
The one-digit series is never zero. Thus equality in the first line of \eqref{wt:bound} holds exactly when the polynomial in parentheses is nonzero.
\end{theorem}

\begin{proof}
The block identity of Section~\ref{oo:sec} with zero blocks inserted at any leading positions on the low side gives
\[
 J_b M_{p^b m}(p^{b+s}X)J_{b+s}^{-1}
 = B_{b,d_0}(p y_0)C\cdots B_{b+s-1,d_{s-1}}(p y_{s-1})C
 B_{b+s,d_s}(X).
\]
At $s=0$ take the last factor only. For a positive digit $j$, put $H=B_{i,j}(py)C$. The estimates of Section~\ref{oo:sec} give
\begin{equation}\label{wt:entries}
 H_{11}=A(j)+pyD(j)+O(p^2),\quad
 H_{21}\in\Zp[[X]],\quad H_{12},H_{22}\in p^2\Zp[[X]].
\end{equation}
Indeed the right column starts in degree $e$ for a homogeneous recurrence, and at least one for a mixed recurrence. In the latter case $C$ supplies one more power. This uses Taylor integrality after the two diagonal rescalings. At $j=0$ the whole factor is $C$. Conjugation by $S$ multiplies the lower left entry by $p$ and divides the upper right by $p$. Hence it produces a matrix divisible by $p$ at each vanishing digit and integral everywhere else. Inserting these conjugations gives the exact product $\prod V_i$ with last column $S B_{b+s,d_s}(X)e_1$ after dividing by $p^{w(m)}$ and taking the first row. This column reduces to $e_1\overline{U_{d_s}(X)}$. Now use the one-digit nonvanishing result in Section~\ref{nz:sec}. At $X=0$ the top scalar supplies another factor of $p$ if $d_s\in\mathcal Z$.

The reduced matrices at a positive member of $\mathcal G$ are $A(j)e_1e_1^{\mathsf t}$, and at zero they are $\bar C$. At a member of $\mathcal Z$ their form is
\begin{equation}\label{wt:reduced}
 \overline V_i=
 \begin{pmatrix}
 l_{d_i}(\overline y_i)&\rho_i\,\overline y_i^{\,2}\\
 \tau_i&0
 \end{pmatrix}
 \quad\text{in the homogeneous order-two case}.
\end{equation}
For a homogeneous cubic the upper right entry is zero, and for a mixed row it is $\rho_i\overline y_i$. The constants are the reductions of the relevant Taylor coefficients of $B_{b+i,d_i}$ by definition of $V_i$. This proves the polynomial assertion.
\end{proof}

For a homogeneous cubic \eqref{wt:valform} is especially simple. Each vanishing digit contributes $l_{d_i}(\overline y_i)$, each other lower digit contributes $A(d_i)$, and the top contributes $U_{d_s}(X)$. The argument of the uppermost affine factor, when present, is $d_s+X$. Substitution of $d_s$ alone can miss a nonzero Taylor coefficient.

\subsection{An asymptotic with its leading constant}

For $h\ge1$ let $N_h(s;b)$ count integers $p^s\le m<p^{s+1}$ such that the first series of Theorem~\ref{wt:val} is nonzero modulo $p^h$. Write $N_h^0(s;b)$ for the analogous scalar count. Nonzero modulo $p^h$ means that at least one coefficient has valuation strictly less than $h$.

\begin{theorem}[Counts for the fifteen rows]\label{wt:asym}
Put $r=h-1$. Uniformly in the additional height $b\ge0$,
\begin{align}
 N_h(s;b)&=(p-1)\binom{s}{r}K^r g^{s-2r}
                  +O_{p,h}((s+1)^{r-1}g^s),\label{wt:series}\\
 N_h^0(s;b)&=(g-1)\binom{s}{r}K^r g^{s-2r}
                  +O_{p,h}((s+1)^{r-1}g^s).\label{wt:scalar}
\end{align}
At $r=0$ take $K^0=1$ and both errors zero. If $K>0$ and $h$ is fixed, the first formula is an equivalence with positive leading coefficient, and so is the second when $g>1$. For all $s,h,b$,
\[
 (p-1)g^s\le N_h(s;b)\le
 (p-1)\sum_{j=0}^{\min(s,h-1)}
        \binom sj(p-g)^j g^{s-j}.
\]
In particular $N_h(s;b)^{1/s}\to g$ even in singular cases. When $g=p$ every seed survives already modulo $p$.
\end{theorem}

\begin{proof}
The inequalities follow by counting all words with no vanishing lower digits and all words with at most $r$ of them. The words with fewer than $r$ contribute $O_{p,h}((s+1)^{r-1}g^s)$ if $r\ge1$. A surviving word with $r$ occurrences must give a nonzero reduction in \eqref{wt:valform}. At the scalar level the top digit must also lie in $\mathcal G$.

Discard words with an occurrence in position $s-1$ or with two consecutive occurrences. There are at most $O_h((s+1)^{r-1})$ choices of the marked positions in these cases, with at most $O_{p,h}(g^s)$ digit choices per marking. In the remaining words the $r$ ordered pairs consisting of a marked digit and its immediately higher neighbor are disjoint and lie below the top. For each such pair $(j,a)$ the product of the two reduced matrices has first row $l_j(a)A(a)e_1^{\mathsf t}$. Indeed a positive $a$ contributes a rank-one projection times $A(a)$, and for $a=0$ the upper right entry at $j$ vanishes by the factor $\overline y_i$ in \eqref{wt:reduced} and its variants. Every unmarked, unpaired lower digit preserves the first row up to a nonzero factor. Thus the reduction survives exactly when each marked pair has $l_j(a)\ne0$. Each pair gives $K$ choices. The other $s-2r$ lower digits give $g^{s-2r}$ choices. The number of admissible sets of positions is $\binom{s-r}{r}=\binom{s}{r}+O_h((s+1)^{r-1})$ for large $s$. The top digit has $p-1$ choices for the series and $g-1$ for the scalar. At $r=0$ use \eqref{wt:valform} directly.
\end{proof}

\subsection{Closed formulas at precision two}

In addition to $K$, define
\[
 J_0=\#\{j\in\mathcal Z:l_j\ne0\text{ as a polynomial}\},
 \qquad t_0=\#\{j\in\mathcal Z:l_j(0)\ne0\},\quad K_+=K-t_0.
\]
\begin{corollary}\label{wt:two}
For every row, $b\ge0$, $s\ge1$, put $B_s=g^s+(s-1)K g^{s-2}$, omitting the second summand at $s=1$. Then
\begin{align*}
 N_2(s;b)&=(p-1)(B_s+J_0g^{s-1}),\\
 N_2^0(s;b)&=(g-1)B_s+K_+g^{s-1}+t_0g^s .
\end{align*}
At $s=0$ the counts are $p-1$ and $g-1+t_0$.
\end{corollary}
\begin{proof}
For the series there can be at most one lower mark. No mark gives $g^s$ lower words. A single mark at a position $i<s-1$ pairs with a good neighbor, giving $K$ choices and $g^{s-2}$ completions per position by the proof above. At $s-1$ a single mark gives $l_j(d_s+X)$, nonzero precisely for the $J_0$ digits, regardless of the positive top. The scalar instead needs the top good when there is a lower mark. Its pair at $s-1$ has $K_+$ choices since the good neighbor cannot be zero. Finally a marked top with no lower mark gives a scalar of order one exactly when $l_{d_s}(0)\ne0$. Indeed the top column after conjugation is divisible by $p$ and its first entry after division reduces to $A(d_s)/p$ by vertical precision two. All good lower factors in \eqref{wt:valform} preserve the first row up to a unit. This also proves the one-digit statement.
\end{proof}
\begin{example}
For $(\zeta)$ at $11$ the two marks are $4,6$ and
$l_4(Y)=6+8Y$, $l_6(Y)=10+7Y$ in the prime field. Both roots are good digits. Hence $g=9$, $K=16$, $K_+=14$, $J_0=t_0=2$. At length two the counts are $110,104$ out of $110$. At length three they are $1150,1064$ out of $1210$. In particular a scalar test discards $86$ seeds at this length for which a coefficient still survives. The program \texttt{two.py} checks the scalar formula directly against integer recurrences for $135$ row, prime and length triples.
\end{example}

\hito{Growing precision.}
If $g<p$, assign the uniform distribution to words of length $s+1$ with nonzero top digit, and put $\theta=(p-g)/p$. For each $0<x<\theta$,
\[
 \Pr\{\exists b\ge0:\ v_{\rm G}(U_{p^bm}(p^{b+s}X))\le xs\}
 \le \exp\left(-s\left[x\log\frac x\theta+
        (1-x)\log\frac{1-x}{1-\theta}\right]\right).
\]
Indeed $w$ is a sum of $s$ independent Bernoulli variables with parameter $\theta$. For $0<t<1$ the probability that $w\le xs$ is bounded by $(1-\theta+\theta t)^s t^{-xs}$. Taking $t=x(1-\theta)/(\theta(1-x))$ proves the claim, since the deterministic bound uses the same $w$ for every $b$. Simultaneous divisibility thus grows at least linearly with the seed length outside an exponentially small set.

\subsection{When the main coefficient vanishes}\label{wt:41}
A run is a maximal consecutive interval of vanishing digits. Digit zero breaks a run.

\begin{theorem}[A different growth law at forty-one]\label{wt:sing}
For row $\mathrm C$ at $p=41$ the unique vanishing digit is $20$ and $l_{20}=0$. If the runs in positions $0,\ldots,s-1$ have lengths $t_1,\ldots,t_a$, then
\begin{equation}\label{wt:run}
 v_{\rm G}(U_{41^b m}(41^{b+s}X))\ge
 2\sum_{j=1}^a\left\lceil\frac{t_j}2\right\rceil.
\end{equation}
For every fixed $h\ge1$, uniformly in $b\ge0$,
\[
 N_h(s;b)\asymp_h N_h^0(s;b)\asymp_h
     40^s(s+1)^{\lfloor(h-1)/2\rfloor}.
\]
\end{theorem}

\begin{proof}
Iteration at $0\le j<41$ gives the unique vanishing digit, $A(20)/41^2\equiv17$, $D(20)/41\equiv32$ and $A(19)\equiv5\bmod41$. Use the original factors $H$ of \eqref{wt:entries} without conjugating by $S$. Expand the first row of their product by paths in the two coordinates, in increasing order of digit position. A digit zero is the identity. At a positive digit every transition ending in state two costs at least two powers of $41$. At a mark the transition from one to one also costs at least two by \eqref{wt:entries}.

Charge one unit of cost two to each mark except those traversed from two to one. Such a mark can use the cost of the preceding positive digit if that digit was unmarked. If the preceding positive digit was also marked and adjacent, use a single cost for these two marks, forming a disjoint pair. If it was marked but separated by zeros, the preceding transition ended in state two and cost at least four, because the second column is divisible by $(41y_i)^2$ and $y_i\equiv0\bmod41$. This covers both marks. No cost is used twice, since a transition ending in state two is never an exit to state one. This proves \eqref{wt:run}. At $X=0$ the top digit can also be counted by the same proof.

Write $v=\lfloor(h-1)/2\rfloor$. A surviving word has at most $v$ runs, each of length at most $2v$. Choosing their starts and lengths gives the required upper bound. For the lower bound take exactly $v$ runs of length two and a nonvanishing top digit. There are $\gg_h (s+1)^v40^s$ such words for large $s$. To attain cost $2v$ each run must be paired internally. This forces consecutive transitions $1\to2\to1$. All other steps stay at one. For the first marked digit $H_{12}/41^2$ is a unit. Indeed $\det B_{i,20}(41y)$ equals $9^{20\cdot41^i}(41y)^2/(20+41y)^2$, of order two since $y\equiv20$. The product $H_{11}H_{22}$ has order at least four. At the next mark $H_{21}$ is a unit by \eqref{oo:conj} and the value at $19$. Thus the unique minimal path survives even at $X=0$. This proves the lower estimate.
\end{proof}

\subsection{The exact growth exponent in all singular cases}\label{wt:all}
The argument for $41$ extends to a classification. We do not assume every alternative occurs.

\begin{theorem}[The degree at every prime]\label{wt:allth}
For $\mathcal Z\ne\varnothing$ define $\sigma$ in order.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $K>0$, put $\sigma=1$.
\item If $K=0$ and $e=2$, put $\sigma=2$.
\item In the remaining cases $e=3$, the row is homogeneous, $p\nmid c$, and $A(j)/p^2,D(j)/p$ are integral for $j\in\mathcal Z$. Put
\[
 Q_j^*(Y)=\overline{A(j)/p^2}+\overline{D(j)/p}Y+
                    \overline{[x^2]U_j(x)}Y^2.
\]
If $Q_j^*(a)\ne0$ for some $j\in\mathcal Z$, $a\in\mathcal G$, put $\sigma=2$. Otherwise put $\sigma=3$.
\end{enumerate}
Then uniformly in $b\ge0$,
\begin{equation}\label{wt:allrate}
 N_h(s;b)\asymp_{p,h}g^s(s+1)^{\lfloor(h-1)/\sigma\rfloor}.
\end{equation}
For $g>1$ the same estimate holds for $N_h^0(s;b)$. If $\mathcal Z$ is empty the counts are both $(p-1)p^s$.
\end{theorem}
\begin{proof}
The case $K>0$ was proved in Theorem~\ref{wt:asym}. In every Cooper row \eqref{oo:short} at $i=1$ gives $A(p-1)/p\equiv\chi(1-\kappa)\ne0$. Thus $l_{p-1}(0)\ne0$. For $(\eta)$ at five, $A(1)/5=1$ suffices. Consequently at $K=0$ with at least one mark the row is homogeneous and $p\nmid c$. The digits $0,p-1$ both lie in $\mathcal G$ by scalar reflection. Every mark is critical, meaning both coefficients of $l_j$ are zero.

Use the path expansion above. At a positive digit a transition ending in state two has cost at least $e$. At a mark a transition from one to one costs at least two. The charging argument of Theorem~\ref{wt:sing} proves the same run estimate, since for a mark immediately followed by a zero digit the second column is divisible by $p^{2e}$. Thus at most $\lfloor(h-1)/2\rfloor$ runs survive. Their lengths are bounded by $h-1$ by \eqref{wt:bound}.

For any chosen mark $j$, a run $j,j$ can be traversed at exact cost $e$. At the lower position $H_{12}$ has valuation $e$. Indeed $\det H=c^{p^i j}(p y)^e/(j+p y)^e$ has order $e$ for $y\equiv j$, while $H_{11}H_{22}$ has order at least $2+e$. At the higher mark $H_{21}$ is a unit because $A(j-1)$ cannot vanish together with $A(j)$ by invertibility of the ordinary steps at $1,\ldots,j-1$ modulo $p$. For $e=2$ the proof at forty-one applies with $\lfloor(h-1)/2\rfloor$ such pairs and any top in $\mathcal G\setminus\{0\}$.

Now let $e=3$. At a mark the entry $H_{11}/p^2$ reduces to $Q_j^*(\bar y)$ independently of position, by scalar vertical precision three, derivative precision two, and \eqref{oo:conj} for the quadratic term. If some $Q_j^*(a)$ is nonzero for $a\in\mathcal G$, insert $\lfloor(h-1)/2\rfloor$ disjoint copies of $j,a$ in the lower word with all remaining digits in $\mathcal G$. Take a nonzero good top. These give distinct words, with $\gg_{p,h}s^{\lfloor(h-1)/2\rfloor}g^s$ choices. The path staying at one is uniquely minimal. In fact a transition to two at any positive digit costs three, and before returning to one can at most save another mark's cost if initiated at a mark and continued across a gap. Across a gap consisting only of zeros, initiation at the earlier mark costs at least six, exceeding four. Across a positive gap any further step ending at two pays another three. Equivalently the charging argument uses strictly more than two per isolated mark as soon as a second coordinate is used. This proves the lower bound.

Suppose instead all those values vanish. At the last mark of each run ending before $s-1$ a transition staying at one now costs at least three. A transition ending at two also costs at least three, and an exit from two can be charged to the preceding positive digit. If that preceding digit is the last mark of another run, its second column costs at least six because of the intervening zeros. Thus each run ending before $s-1$ can be charged three disjoint valuation units. There are at most $\lfloor(h-1)/3\rfloor$ such runs. A run ending at $s-1$ has bounded length and its position is fixed once its length is chosen. This proves the upper bound in case $\sigma=3$.

For the matching lower bound insert $\lfloor(h-1)/3\rfloor$ runs $j,j$ separated on both sides by at least one positive good digit, with all further digits good and the top positive. The implied constant may depend on the fixed number of prescribed neighbors. Each last mark costs at least three in the charging argument. Equality requires the first mark to initiate a transition to state two and the last to exit. Otherwise the first mark must be paid for separately, since a positive good neighbor separates the pairs. The unique path has nonzero leading coefficient even on scalar evaluation, as verified by the determinant calculation. This finishes the classification.
\end{proof}

\section{Exact polynomial dependence on the word length}\label{op:sec}

The general finite automaton yields rational counting series, which in principle could have several exponential rates and periodic fluctuations. For the scalar and the full shifted solution one can determine the possible denominator completely. The argument preserves the output up to multiplication by a unit. This weaker equivalence is enough to test all the coefficients simultaneously and to test their initial segments.

\begin{theorem}[Exact counts after a finite length]\label{op:main}
Use the seed counts defined in Section~\ref{wt:sec}. For every $h\ge1$ and $b\ge0$ both series in $z$
\[
 \sum_{s\ge0} N_h(s;b)z^s,\qquad \sum_{s\ge0}N_h^0(s;b)z^s
\]
have denominators dividing $(1-gz)^h$. In particular for $s\ge3h^2+h$ each corresponding count equals $g^s$ times a polynomial in $s$ with rational coefficients of degree at most $h-1$. The same statement holds if one counts nonvanishing modulo $p^h$ of any fixed initial segment of the Taylor coefficients, meaning the segment is not identically zero. The polynomials are computable by a finite enumeration. They are independent of $b$ once $b\ge h$.
\end{theorem}

\subsection{A factorization across a string of ordinary digits}

Work in $\mathcal R=(\Z/p^h\Z)[[X]]$. The top digit occupies position $s$ and is excluded from the strings considered below. In the lower $s$ positions call the members of $\mathcal Z$ marks. Write $x_i=p^{s-i}X+\sum_{j>i}d_jp^{j-i}$ and
\[
 H_i=B_{b+i,d_i}(x_i)C\quad(i<s).
\]
The full series is $e_1^{\mathsf t}H_0\cdots H_{s-1}B_{b+s,d_s}(X)e_1$ by \eqref{oo:product}, also when $d_0=0$, since initial low zero digits contribute $e_1^{\mathsf t}C=e_1^{\mathsf t}$. Every digit in $\mathcal G$ has an upper left entry that is a unit in $\mathcal R$ and an upper right entry zero modulo $p$. Hence the same holds for any product of such digit matrices.

For a nonzero lower digit at position $i$ let $\tau(i)>i$ be the next position with nonzero digit, possibly $s$. Every entry of the second column of $H_i$ is divisible by $p^{\tau(i)-i}$. Indeed $x_i$ has this divisibility and the second column has zero constant term as a function of the argument, by the very first step and Taylor integrality of the scaled digit matrix. The determinant has the same divisibility. A zero digit contributes the diagonal $C$.

Consider a maximal interval of unmarked lower digits $a+1,\ldots,v-1$ of length at least $3h$, with $a=-1$ allowed at the low boundary and $v=s$ allowed at the high boundary. Put $L=H_a$ if $a\ge0$ and $L=e_1^{\mathsf t}$ otherwise. Let $P$ be the product of the unmarked matrices on the interval in increasing order. Let $P_-$ and $P_+$ be the products on its first $h$ and last $h$ positions, respectively, in the same order. Then, up to multiplication by a scalar unit of $\mathcal R$,
\begin{equation}\label{op:split}
 LP\ \sim\ (L P_- e_1)(e_1^{\mathsf t}P_+).
\end{equation}
For any matrix $Y$ with $Y_{11}$ a unit we have
\[
 Y=\frac{(Y e_1)(e_1^{\mathsf t}Y)}{Y_{11}}
   +\frac{\det Y}{Y_{11}}e_2e_2^{\mathsf t}.
\]
At the low end, $L e_2\det P_-=0$ in $\mathcal R$. For a boundary row this is immediate. Otherwise count the distance from the mark $a$ to the next positive digit, then the distances supplied by the determinants at the positive digits of the first $h$ positions. These disjoint distances traverse at least $h$ positions in total, even if the first $h$ digits are all zero. Thus application of the displayed decomposition to $P_-$ gives $LP=(LP_-e_1)(e_1^{\mathsf t}P)/(P_-)_{11}$.

At the high end write $P=QP_+$. Then $Q_{12}\det P_+=0$. If $Q$ has only zero digits its upper right entry vanishes. Otherwise its last positive digit supplies, in the second column, the distance to the next positive digit. Any subsequent zero digits in $Q$ multiply on the right by a diagonal matrix and preserve the divisibility. The determinants in $P_+$ supply the remaining distances to $v$, which is a nonzero digit. The same decomposition now gives $e_1^{\mathsf t}P=P_{11}(e_1^{\mathsf t}P_+)/(P_+)_{11}$. This proves \eqref{op:split}.

\subsection{Removing arbitrarily many positions}

Retain the first $2h$ and last $h$ digits of this interval. The middle string can be replaced by any word in $\mathcal G$, even the empty word, without changing the full output up to multiplication by a unit in $\mathcal R$. In fact the product up to $L P_- e_1$ is unchanged because each argument $x_i$ modulo $p^h$ uses at most the next $h-1$ digits and the variable term vanishes at these positions. On the high side, starting with $e_1^{\mathsf t}P_+$, the arguments are unchanged while all position indices shift by the same amount. Before and after the replacement all these indices are at least $h$. Theorem~\ref{os:stable} therefore changes all their unnormalized blocks by the same conjugation by a power of $K_\chi=\operatorname{diag}(1,\chi)$, or leaves them unchanged in the ramified case. The hats can be removed to this precision. The connectors commute with the conjugation and the two terminal vectors are fixed by it. Thus the factor on the high side is exactly preserved. The omitted multipliers in \eqref{op:split} are units. This proves the claim, including the case of a single unmarked interval with no marks anywhere.

Divisibility by $X^t$ in $\mathcal R$ is unchanged by a unit for every $t\ge1$, as is equality to zero. Hence the replacement preserves every test of the theorem. The assertion would not follow for a prescribed isolated coefficient of positive order, since multiplication by a unit can change it.

\begin{proof}[Proof of Theorem~\ref{op:main}]
By \eqref{wt:bound} there are at most $h-1$ marks in a surviving word. Between them, and at the two ends below the top digit, retain unmarked intervals of length less than $3h$ in full. In every longer interval perform the replacement just proved with empty middle. Call the resulting word $W$, its lower length $s_W$ and the number of its intervals of length exactly $3h$ the integer $l_W$. The top digit is always retained. There are at most $h$ intervals and
\[
 0\le l_W\le h,\qquad s_W\le h-1+3h^2 .
\]
Each original word contracts to a unique such word. Conversely every interval of length $3h$ in $W$ admits an arbitrary inserted middle word over $\mathcal G$. These choices are independent and give no repetitions because the positions of the marks delimit the intervals. By the replacement property all expansions have the same test result as $W$. Consequently the exact generating function for any test of the theorem is
\begin{equation}\label{op:sum}
 \sum_{W\ {\rm surviving}} \frac{z^{s_W}}{(1-gz)^{l_W}} .
\end{equation}
At $s\ge3h^2+h$ terms with $l_W=0$ have disappeared. Each remaining summand contributes
\[
 g^s g^{-s_W}\binom{s-s_W+l_W-1}{l_W-1}.
\]
This proves the polynomial claim. For $b\ge h$ all positions, including the lowest one, are in the stable range. The same global conjugation argument shows that the upper left entry itself is independent of $b$ modulo $p^h$ there.
\end{proof}

In particular, if there is at least one surviving compressed word with an expandable interval, the exact degree is $\max_W l_W-1$ among those words. All the leading coefficients at maximal degree have the same positive sign. This gives an effective description even in the singular cases of Section~\ref{wt:sec}. The enumeration can be expensive as $h$ grows. Its purpose is to bound the length of the search and to exclude additional exponential rates in the answer.

\hito{Checks of the interval replacement.}
The program \texttt{pump.py} makes $5\,400$ comparisons over all rows at $(p,h)=(5,2),(5,3),(7,2),(11,2)$. It builds digit matrices from the original recurrence through position $h-1$ and uses Theorem~\ref{os:stable} to move to higher positions. It inserts three different middle words at several heights and compares the first surviving Taylor degree at every precision through $h$, using Theorem~\ref{os:window} for the cutoff. Thus it tests the replacement using the stabilization theorem as input.

\subsection{Any individual Taylor coefficient, including the logarithmic column}\label{op:project}

The equivalence just used permitted a unit depending on $X$. A second cut inside the interval gives more information. We can arrange that the entire series changes by a \emph{constant} unit. This is essential for a single prescribed Taylor coefficient.

Put $R_h=\Z/p^h\Z$ and let $\Lambda:R_h[[X]]\longrightarrow R_h$ be any fixed $R_h$-linear combination of a finite set of coefficient maps. For instance $\Lambda(F)=[X^j]F$. Denote by $N_h^\Lambda(s;b)$ the count with $\Lambda(\Phi_{b,m})\ne0$, and put
\[
 t_\Lambda=\#\{1\le j<p:\overline\Lambda(\overline{U_j})\ne0\}.
\]
Here $\overline\Lambda$ means reduction of the weights of the linear combination. Thus $t_\Lambda$ is a count of possible top digits. We will also use predicates on several coefficients together.

\begin{theorem}[Tests invariant under constant units]\label{op:strong}
Take any predicate on $R_h[[X]]$ which is false at zero and invariant under multiplication by $R_h^\times$. For all fifteen rows its generating function for the number of accepted seeds at lower length $s$ has denominator dividing $(1-gz)^h$. Its counts are $g^s$ times a rational polynomial of degree at most $h-1$ for $s\ge4h^2+h$. The polynomial is independent of $b$ for $b\ge h$. It can be computed whenever the test is effective on the finitely many representative series.

In particular for $r=h-1$,
\begin{equation}\label{op:leading}
 N_h^\Lambda(s;b)=t_\Lambda\binom{s}{r}K^r g^{s-2r}
        +O_{p,h}((s+1)^{r-1}g^s).
\end{equation}
At $r=0$ take the error to be zero and $K^0=1$. If $t_\Lambda>0$ and $g<p$, the exact degree is $\lfloor(h-1)/\sigma\rfloor$. For $t_\Lambda>0$ and $g=p$ it is zero.
\end{theorem}
\begin{proof}
Take a good interval as in \eqref{op:split}, now of length at least $4h$. Write $P=QST$ with $S,T$ the last two successive groups of $h$ digits each. Let $P_-$ be the first $h$ factors of $Q$. The low end decomposition applied to $QS$ gives
\[
 LQS=(LP_-e_1)(e_1^{\mathsf t}QS)/(P_-)_{11}.
\]
At the high end of $QS$ we have $Q_{12}\det S=0$ modulo $p^h$. To see this, start at the last positive digit in $Q$ if one exists, and sum the distances to the next positive digit through the nonzero positions of $S$. The last such distance reaches at least the first position of $T$. Thus the sum is at least $h$, even if $S$ consists only of zeros. If $Q$ consists of zeros its upper right entry is zero. The rank-one decomposition of $S$ now gives
\begin{equation}\label{op:constant}
 LP=\frac{(QS)_{11}}{(P_-)_{11}S_{11}}\,
                (LP_-e_1)(e_1^{\mathsf t}ST).
\end{equation}
All arguments in $QS$ are independent of $X$ modulo $p^h$ because at least $h$ positions remain above them. All three displayed scalar factors are units at good strings. Hence the fraction belongs to $R_h^\times$.

Retain the first $2h$ and last $2h$ positions. The product through $LP_-e_1$ is unchanged under arbitrary replacement of the middle by good digits. From $e_1^{\mathsf t}ST$ onward the same conjugation argument as before applies. Thus the original series and the changed series differ by a \emph{constant} unit. In particular the coordinate vector of all its coefficients, reduced jointly modulo $p^h$, is preserved up to that one unit. The contraction formula \eqref{op:sum} now uses $4h$ instead of $3h$, with $s_W\le4h^2+h-1$. The bound on the number of marks follows from rejection of zero. This proves the assertion for predicates.

For the linear test, the configurations with $r$ separated lower marks paired below the top have first possible residue equal to a nonzero constant times $U_{d_s}(X)$ whenever every pair passes. Thus the proof of Theorem~\ref{wt:asym} gives \eqref{op:leading}. This proves the degree if $K>0$ and $t_\Lambda>0$. With $g=p$ the count lies between $t_\Lambda p^s$ and $(p-1)p^s$. In the remaining singular cases use the upper bound for the full series in Theorem~\ref{wt:allth}. For the lower bound fix a top digit counted by $t_\Lambda$, and fix a positive good digit immediately below it. Keep all the separated configurations used for the lower bound there at least two positions below this fixed digit. This costs a constant factor. Their minimum paths give a nonzero constant times $\overline{U_{d_s}(X)}$. Indeed all arguments in the charged transitions have fixed reductions without $X$, while changing to the second coordinate at the final good digit incurs extra cost. The path proof uses only integrality of the top column for its upper estimates on divisibility. Applying $\overline\Lambda$ gives a nonzero residue. This proves the lower bound for all three cases.
\end{proof}

\begin{corollary}[Logarithmic coefficient by itself]\label{op:log}
Count the seeds for which $p^{b+s}D(p^bm)$ is nonzero modulo $p^h$. With the sole exception of row $\mathrm D$ at five, its eventual polynomial has the same degree as that of the full series at every precision. The leading term in \eqref{op:leading} uses $t_\Lambda=\#\{1\le j<p:D(j)\not\equiv0\bmod p\}$. In row $\mathrm D$ at five the count is zero at $h=1$, exactly $2\cdot5^s$ at $h=2$, and its polynomial has degree zero for all $h\ge2$.
\end{corollary}
\begin{proof}
Differentiating the first step gives $D(1)=a-2b_0$ for $e=2$ and $a-b_0$ for $e=3$. The only failures of the unit test in \eqref{oo:table} occur at $5$ in rows $\mathrm D,\mathrm F$. For $\mathrm F$, differentiation of the next step gives $D(2)\equiv1\bmod5$. For $\mathrm D$, the first four positive scalar values are $3,19,147,1251$, and the derivatives are
\[
 5,\quad 75/2,\quad 1855/6,\quad 10875/4 .
\]
All digits are good. Each lower block has upper right entry zero modulo $25$ and upper left entry $A(d_i)$ modulo $25$ by \eqref{wt:entries}, since every digit derivative is divisible by five. The derivative of the upper left entry of the top block is $D(d_s)$ modulo $25$ by the vertical bound. Hence
\[
 5^{b+s}D(5^bm)\equiv D(d_s)\prod_{i<s}A(d_i)\pmod{25}.
\]
Only $1,3$ at the top give order one. For $h\ge2$ the bounds $2\cdot5^s$ and $4\cdot5^s$ force degree zero by Theorem~\ref{op:strong}.
\end{proof}

For a further check, \texttt{projective.py} makes $5400$ comparisons with the longer retained intervals. Given a nonzero truncated vector, take a coordinate of minimal order $w$, choosing the first in case of ties. Divide all entries by the unit part of this coordinate. The canonical vectors of the two words agree even when the unit depends on the word. The cutoff exceeds that required by Theorem~\ref{os:window} and the two words have the same top digit, hence the same clearing denominator.

\subsection{Joint height tests, prescribed digit statistics and regular constraints}

A useful stronger conclusion follows from the constant-unit factorization. It describes the entire set of accepted words at fixed precision. This permits noncommuting digit weights, joint restrictions on several heights, and a limit law conditioned on acceptance.

Let $\mathcal B$ be a nonempty set of heights $b\ge0$. Consider any predicate $\mathcal P$ on $(\Phi_{b,m}\bmod p^h)_{b\in\mathcal B}$ unchanged by independently multiplying each coordinate by a constant unit of $R_h$. Assume it rejects the all-zero tuple. The set of heights can even be infinite, since the upper left entry stabilizes modulo $p^h$ for $b\ge h$. The restriction on the predicate includes specifications of valuations of different Taylor coefficients at different heights, allowing any simultaneous inequalities which reject the all-zero tuple.

For each digit $j$ give a square matrix $L_j$ of a common dimension $d$ over a commutative ring $S_0$. Here $L_j$ is an arbitrary weight, unrelated to the recurrence matrix $L(x)$. Read words in order from low to high. Set
\[
 L(W)=L_{d_0}\cdots L_{d_s},\qquad
 B=\sum_{j\in\mathcal G}L_j .
\]
Write $\mathcal C$ for the finite set of accepted contracted words obtained by the $4h$ rule of Theorem~\ref{op:strong}. In each $W\in\mathcal C$ split every interval of length exactly $4h$ between its first and last $2h$ places, and label the resulting pieces in order as $W_0,\ldots,W_{\ell_W}$. The top digit belongs to the last piece. As before $s_W$ is the lower length.

\begin{theorem}[Matrix-weighted enumeration]\label{ct:weighted}
For every choice of the matrices one has the formal identity
\begin{equation}\label{ct:matrix}
 \sum_{s\ge0}z^s\sum_{\substack{p^s\le m<p^{s+1}\\ \mathcal P\ {\rm holds}}}
 L(m)=\sum_{W\in\mathcal C}z^{s_W}
 L(W_0)\prod_{i=1}^{\ell_W}\big((I-zB)^{-1}L(W_i)\big).
\end{equation}
The ordered product has at most $h$ factors. Every entry on the left has denominator dividing $\det(I-zB)^h$. When the weights are commuting digit variables $u_j$ of dimension one, the denominator divides $(1-z\sum_{j\in\mathcal G}u_j)^h$.
\end{theorem}
\begin{proof}
A word with at least $h$ lower marks gives the zero tuple by \eqref{wt:bound}. On all other words every contraction in \eqref{op:constant} works simultaneously at all heights, because its cuts use only the digit sets and $h$. The scalar units may depend on the height. The predicate thus takes the same value on each word as on its contraction. Every accepted word has a unique representation
\[
       W_0 U_1 W_1\cdots U_{\ell_W}W_{\ell_W}
\]
where the $U_i$ are arbitrary words on $\mathcal G$, possibly empty. The position of a cut is identified in the original word by keeping the first and last $2h$ places of that maximal unmarked interval. The order of the matrices is fixed, and for every $k\ge0$ the sum of their products over all ordinary words of length $k$ is precisely $B^k$. Summing the geometric series in each of the slots gives \eqref{ct:matrix}. Since $\ell_W$ is bounded by the number of marks plus one, it is at most $h$. Apply the adjugate formula to each resolvent.
\end{proof}

\begin{corollary}[Regular languages and Markov weights]\label{ct:regular}
If one also restricts to words accepted by a prescribed deterministic finite automaton with $d$ states, the weighted counting series has denominator dividing $\det(I-zB)^h$ for the sum $B$ of its good-digit transition matrices with weights included. With nonnegative real matrices and nonzero nonnegative boundary vectors $\ell,r$, suppose $B$ is primitive with spectral radius $\rho>0$. Then the quantity of lower length $s$ selected by $\ell^{\mathsf t}(\cdot)r$ in \eqref{ct:matrix} is
\[
 \rho^s P(s)+O(\rho_1^s)
\]
where $P$ is a real polynomial of degree at most $h-1$, possibly zero, and $0<\rho_1<\rho$. For any $W$ with $\ell_W>0$ define
\[
 T_W=\ell^{\mathsf t}L(W_0)\Pi L(W_1)\cdots\Pi L(W_{\ell_W})r
\]
with $\Pi$ the rank-one Perron projection of $B$. If $q$ is the largest positive $\ell_W$ for which $T_W>0$, then $\deg P=q-1$ and its leading coefficient is
\[
 \frac1{(q-1)!}\sum_{\ell_W=q}\rho^{-s_W}T_W .
\]
If there is no such $q$, only finitely many lengths contribute.
\end{corollary}
\begin{proof}
Take $L_j$ with entries one at each allowed transition labelled $j$ and zero elsewhere, using the desired weights instead of one for a weighted automaton. Initial and terminal vectors implement the endpoints. A path with a Markov rule can be handled by storing the preceding digit in the state, with transition weight equal to the prescribed conditional probability of the next digit. The denominator claim is immediate.

For the asymptotic assertion, the Perron--Frobenius theorem gives a simple eigenvalue $\rho$ strictly larger in modulus than the remaining eigenvalues, and a projection $\Pi$ with strictly positive entries. The resolvent is $\Pi/(1-\rho z)$ plus a rational matrix regular in a larger disc. If $T_W=0$, at least one of $\ell^{\mathsf t}L(W_0)$, $L(W_i)$ for $0<i<\ell_W$, or $L(W_{\ell_W})r$ vanishes, by nonnegativity and strict positivity of the projection entries. Such a word contributes zero at every length. Otherwise the highest pole supplied by this word has leading coefficient $\rho^{-s_W}T_W$ in the variable $1-\rho z$, so these coefficients cannot cancel. Partial fractions now give the assertion, absorbing polynomial factors from smaller eigenvalues by taking $\rho_1$ strictly between their maximum modulus and $\rho$. Words with no slot have finite support.
\end{proof}

\subsection{The law of a long word conditioned on survival}

In dimension one take positive weights $u_0,\ldots,u_{p-1}$ and set $G=\sum_{j\in\mathcal G}u_j$. Give a word $W$ weight $u(W)$ equal to the product of the weights of all its digits. At fixed length sample accepted words with probability proportional to that weight. This includes uniform sampling and conditioning an independent digit process with nonzero leading digit. Suppose infinitely many accepted words exist, so $q=\max_{W\in\mathcal C}\ell_W\ge1$. Let $\mathcal C_q$ be the contracted words with $q$ slots.

\begin{theorem}[Conditional positions and frequencies]\label{ct:limit}
The law of the contraction tends in total variation, with error $O(s^{-1})$, to the probability measure on $\mathcal C_q$ assigning mass
\[
 \frac{u(W)G^{-s_W}}{\sum_{V\in\mathcal C_q}u(V)G^{-s_V}}
\]
to $W$. Given that contraction, let $(k_1,\ldots,k_q)$ be the lengths of the inserted words. Then $(k_i/s)_{i=1}^q$ converges to the uniform probability law on the simplex $\{x_i\ge0:\sum x_i=1\}$, a point mass if $q=1$. In particular the scaled starting positions of the marks are obtained in the limit by summing the lengths of all slots preceding the mark, retaining ties for marks separated by a bounded number of digits.

For a fixed finite list of real digit statistics, written as one vector $f(j)\in\mathbb R^a$, put
\[
 \pi_j=u_j/G\quad(j\in\mathcal G),\qquad
 \bar f=\sum_{j\in\mathcal G}\pi_j f(j),\quad
 \Sigma=\sum_{j\in\mathcal G}\pi_j(f(j)-\bar f)(f(j)-\bar f)^{\mathsf t}.
\]
Jointly with the preceding limits,
\[
  \frac{\sum_{i=0}^s f(d_i)-(s+1)\bar f}{\sqrt{s}}
     \ \Longrightarrow\ \mathcal N(0,\Sigma).
\]
The Gaussian vector, which may be degenerate, is independent of both the limiting contraction and the limiting proportions of slot lengths.
\end{theorem}
\begin{proof}
For $s$ larger than all contracted lengths a word with $\ell=\ell_W>0$ has total expansion weight
\[
 u(W)G^{s-s_W}\binom{s-s_W+\ell-1}{\ell-1}.
\]
This follows by direct enumeration, or by taking a coefficient of \eqref{ct:matrix}. The finitely many terms of maximal degree $\ell-1=q-1$ give the measure and the error bound after division by the total. This also shows that every sufficiently large length is represented. Conditional on such $W$ the lengths have the uniform distribution on weak compositions of $s-s_W$ into $q$ parts. For $q>1$ divide by $s-s_W$ and use the Riemann sums on the first $q-1$ coordinates of the simplex. The mesh is $1/(s-s_W)$ and the number of points is asymptotic to $(s-s_W)^{q-1}/(q-1)!$. Replacing $s-s_W$ by $s$ makes no difference in the limit. The marked positions differ from their indicated sums by at most the bounded length of $W$ before division.

For fixed $W$ and lengths, the inserted digits are independent with law $\pi$, and there are exactly $s-s_W$ of them. The conditional characteristic function of the centered sum divided by $\sqrt s$ at a fixed vector $t$ equals
\[
 \exp\big(O_t(s^{-1/2})\big)
 \left(1-\frac{t^{\mathsf t}\Sigma t}{2s}+O_t(s^{-3/2})\right)^{s-s_W}.
\]
The first factor accounts for the bounded contribution of the contracted word, including its top. The Taylor estimate is uniform over the finite digit alphabet. The expression tends uniformly in $W$ and the slot lengths to $\exp(-t^{\mathsf t}\Sigma t/2)$. Multiplying by any bounded continuous function of the first two variables and averaging proves the joint independence assertion.
\end{proof}

Theorems~\ref{ct:weighted} and \ref{ct:limit} describe fixed precision and a growing word. They require no distribution hypothesis on primes. Requiring a regular language can introduce extra poles through $B$. For independent digit weights the single denominator gives an exact description even when all first-order digit tests vanish.

\section{Critical digits, complementary words and lifting}\label{si:sec}

We study the test $K$ in \eqref{wt:k} and the higher digits that it cannot detect. We call $j$ \emph{critical} if
\[
    A(j)\equiv0\pmod{p^2},\qquad D(j)\equiv0\pmod p .
\]
Equivalently $U_j(pX)\in p^2\Zp\langle X\rangle$, since $0\le j<p$ and all denominators before scaling have unit constant term. Here $A$ denotes the scalar sequence of the row under discussion and $D$ its shifted derivative as in \eqref{oo:table}. The digit condition concerns the seed. A zero of a universal correction constant for the whole row at a prime is a different question.

\subsection{A reflection on the twelve homogeneous rows}

Let $R(x)=cx^e$ in \eqref{oo:table}, $p\nmid c$, and let $\chi$ reduce to $A(p-1)$ as before. For $j'=p-1-j$ we have
\begin{equation}\label{si:ref}
 c^j U_{j'}(-p-pX)\equiv U_{p-1}(-p-pX) U_j(pX)\pmod {p^e}
 \qquad(0\le j<p).
\end{equation}
Indeed, put $w_j=c^j U_{p-1-j}(-p-pX)$ for $-1\le j\le p-1$. Applying the recurrence at index $p-1-j$ and using $Q(-1-y)=(-1)^eQ(y)$ shows that the $w_j$ satisfy the forward recurrence at shift $pX$. The contribution of $w_{-1}$ to $w_1$ is
\[
 -\frac{(pX)^e}{(1+pX)^e}\, U_p(-p-pX).
\]
By Theorem~\ref{oo:reduction}, $U_p(pY)$ is Gauss integral. The substitution $Y=-1-X$ preserves the Gauss valuation. The potential pole at $X=0$ is removed by the factor $X^e$, and after clearing it the remaining denominator is a unit in $\Zp\langle X\rangle$. Thus this contribution is zero modulo $p^e$. The remaining $p-2$ steps use only unit denominators, proving \eqref{si:ref}.

In particular $\mathcal G$ and $\mathcal Z$ are stable under complementation. Dividing by $p$ at $j\in\mathcal Z$ and reducing gives
\begin{equation}\label{si:linear}
 l_{j'}(-1-X)=\chi c^{-j} l_j(X)\quad\text{in }\mathbb F_p[X].
\end{equation}
Thus critical digits occur in pairs except possibly at $m=(p-1)/2$. Write $\sigma=\chi c^{-m}\in\{1,-1\}$ in the residue field. If $\sigma=-1$, then $m\in\mathcal Z$ and $D(m)\equiv2A(m)/p\bmod p$. If $\sigma=1$ and $m\in\mathcal Z$, then $D(m)\equiv0\bmod p$. Hence in either case $m$ is critical precisely when $p^2\mid A(m)$. The assertions follow by comparing the constant and linear terms. In particular a zero of $D(m)$ alone need not cause the loss of the leading constant in the counting theorem.

\begin{proposition}[A family in row $\mathrm D$]\label{si:D}
In row $\mathrm D$ the middle digit is critical at every $p\equiv3\bmod4$ and belongs to $\mathcal G$ at every $p\equiv1\bmod4$. In the former case every nonnegative $n$ satisfies $p^2\mid A(pn+m)$.
\end{proposition}

\begin{proof}
For row $\mathrm D$ put $T(n,k)=\binom nk^2\binom{n+k}k$, taking $T(n,k)=0$ for $k<0$ or $k>n$. Then $A(n)=\sum_k T(n,k)$. To check the normalization directly, fix $n\ge1$ and put
\[
 P(k)=k^2+(6n+1)k-(n+1)(11n+4),\qquad G(k)=P(k)T(n,k-1).
\]
The recurrence is obtained from
\begin{align*}
 &(n+1)^2T(n+1,k)-(11n(n+1)+3)T(n,k)-n^2T(n-1,k)\\
 &\hspace{3em}=G(k+1)-G(k).
\end{align*}
In fact for $0\le k\le n$, division by $T(n,k)$ gives
\begin{align*}
 &\frac{(n+1)^3(n+k+1)}{(n+1-k)^2}-11n(n+1)-3-\frac{n(n-k)^2}{n+k}\\
 &\hspace{3em}=P(k+1)-\frac{k^3P(k)}{(n+1-k)^2(n+k)} ,
\end{align*}
by expanding the two polynomials after clearing the denominator. At $k=n+1$ use $P(n+1)=-2(n+1)(2n+1)$, and outside this range both sides vanish. Summation gives the desired recurrence, with initial values $1,3$.

The scalar divisibility for all $n$ already follows from Ishikawa \cite[Theorem~2]{Ish}, with odd multiplier $2n+1$. Indeed the coefficient of $q^p$ in $q\prod_{r\ge1}(1-q^{4r})^6$ vanishes for $p\equiv3\bmod4$. The middle-digit criterion above gives criticality.

For an alternative check of the arithmetic at the middle digit put
$w_k=(-1)^k\binom mk^3$ and $H_r=\sum_{j=1}^r 1/j$, with $H_0=0$. Factoring $m+i=p-(m+1-i)$ gives
\[
 A(m)\equiv\sum_{k=0}^m w_k\big(1-p(H_m-H_{m-k})\big)\pmod{p^2}.
\]
If $m=2l$, Dixon's sum is $\sum w_k=(-1)^l(3l)!/(l!)^3$, a unit since $3l<p$. For odd $m$ the sum is zero by antisymmetry, and $\sum w_k(H_m-H_{m-k})=\sum w_k H_k$. To evaluate this last expression differentiate
\[
 F(a)={}_3F_2\left(\begin{matrix}-a,-m,-m\\1-a+m,1-a+m\end{matrix}\,;1\right)
 =\frac{(1-a)_m(1-a/2+m)_m}{(1-a+m)_m(1-a/2)_m}
\]
at $a=m$. The equality is Dixon's summation \cite[Eq.~16.4.4]{DLMF}, simplified to a rational identity before specialization. We use $(z)_m=\prod_{i=0}^{m-1}(z+i)$. The left derivative is $3\sum w_k H_k$, since the two varying denominators contribute $2H_k$. For odd $m$ the simple zero of $(1-a)_m$ gives
\[
 F'(m)=\frac{(-1)^m}{m}\prod_{j=1}^m\frac{2j+m}{2j-m}.
\]
The numerator includes $p=2m+1$ at $j=(m+1)/2$, and no denominator vanishes modulo $p$. This proves the requisite divisibility at $m$ without modular forms. Finally the one-digit reduction of the matrix at $p n$ yields
$A(pn+m)\equiv(A(m)+pnD(m))A(n)\bmod p^2$ by \eqref{wt:entries} at height zero and the scalar vertical congruence. This gives the assertion for all $n$ as well.
\end{proof}

\subsection{A census at all fifteen rows}

The following counts concern the $6\,540$ primes in $5\le p\le65\,521$. Column $P$ counts primes with $\mathcal Z\ne\varnothing$, $Z$ counts pairs $(p,j)$ with $j\in\mathcal Z$, $Z_2$ counts those with $p^2\mid A(j)$ and $Z_D$ counts those with $D(j)\equiv0$. Column $I$ counts the intersection of the last two sets. The last column counts primes with $\mathcal Z\ne\varnothing$ and $K=0$.
\begin{center}
\small
\begin{tabular}{lrrrrrr}
\toprule
Row&$P$&$Z$&$Z_2$&$Z_D$&$I$&$K=0$, $Z_p>0$\\
\midrule
$\mathrm A$ &4536&9822&2&0&0&0\\
$\mathrm B$ &4592&9769&1&0&0&0\\
$\mathrm C$ &4515&9611&2&3&1&1\\
$\mathrm D$ &4551&9841&3283&3283&3283&1969\\
$\mathrm E$ &4547&9748&1&0&0&0\\
$\mathrm F$ &4602&9990&1&3&1&1\\
$(\gamma)$ &2566&6510&2&2&0&0\\
$(\alpha)$ &2518&6480&2&4&0&0\\
$(\delta)$ &2556&6584&3&0&0&0\\
$(\varepsilon)$ &2582&6544&1&2&0&0\\
$(\eta)$ &4576&13060&4&4&2&0\\
$(\zeta)$ &2548&6548&1&6&0&0\\
$s_7$ &6540&$67\,433\,631$&2228&2229&2227&0\\
$s_{10}$ &6540&$50\,576\,934$&1619&1621&1619&0\\
$s_{18}$ &6540&$50\,576\,923$&1649&1648&1648&0\\
\bottomrule
\end{tabular}
\end{center}
Here $Z_p=|\mathcal Z|$. Outside row $\mathrm D$ the two nonempty cases with $K=0$ in this interval are $\mathrm C$ at $41$ and $\mathrm F$ at $113$. In each case only the middle digit vanishes. In $\mathrm D$ the critical digits observed are exactly those forced by Proposition~\ref{si:D}. It remains a separate question whether other critical digits ever occur in that row. For $(\eta)$ the two critical digits are $3,4$ at five, where $g=1$ and direct evaluation yields $K=2$.

\hito{Verification.}
The code \texttt{simple.cpp} uses a sieve crossing out multiples from each prime square and evaluates $202\,281\,542$ positive digits per row. Define $F_j(x)=\prod_{i=1}^j(i+x)^e U_j(x)$, $f_j=F_j(0)$, $g_j=F'_j(0)$, and $H(x)=-x^e R(x)$. Start at indices $-1,0$ with $f_{-1}=0,f_0=1,g_{-1}=g_0=0$. The iterations are
\begin{align*}
 f_{j+1}&=Q(j)f_j+H(j)f_{j-1}\pmod{p^2},\\
 g_{j+1}&=Q(j)g_j+H(j)g_{j-1}+Q'(j)f_j+H'(j)f_{j-1}\pmod p.
\end{align*}
At a vanishing digit the pair $(f_j/p,g_j)$ reduces to $(j!)^e$ times the coefficients of $l_j$, since the derivative of the clearing factor is multiplied by $A(j)$. Thus it suffices to test whether the affine polynomial is zero, constant nonzero, or has a unique root. In the last case its contribution to $K$ equals $g$ minus the indicator that the root belongs to $\mathcal G$. The program checks the paired zero and critical conditions in all homogeneous cases with $p\nmid c$.

Each residue modulo $p^2$ fits in 32 unsigned bits. Products of two residues are reduced individually before the scalar recurrence adds them. The derivative sum is less than $4p^3$, and the mixed correction added to the reduced $H$ is bounded in total by $(p^2-1)^2+p^2$. The unscaled values of $Q,Q'$ have size below $100p^3$ for the stated parameters. All these bounds fit in 64 bits. Reduction modulo $m=p$ or $p^2$ uses the upper half of the 128-bit product with $\lfloor 2^{64}/m\rfloor$ to estimate the quotient of a 64-bit integer by $m$. The estimate is exact or one below, so a single subtraction suffices. Unsigned wraparound is used only in the additional checksums. The counts are finite arithmetic statements and do not assert a distribution of primes.

\subsection{The leading constant when every zero digit is critical}\label{si:asym}

The counting result at $41$ has a wider form. It applies to every homogeneous quadratic row with $\mathcal Z\ne\varnothing$ and $K=0$, including cases in $\mathrm D$ and $\mathrm F$. In these rows $g\ge2$ so all vanishing digits are critical. Put $z_0=|\mathcal Z|$. A calculation with three matrices determines two constants independent of $h$.

For $j\in\mathcal Z$ and $l,a,d\in\mathcal G$ form, using the blocks in \eqref{oo:block},
\begin{equation}\label{si:context}
 C(l,j,a,d)=e_1^{\mathsf t}
 B_{3,l}\big(p(j+pa)\big)
 B_{4,j}\big(p(a+pd)\big)
 B_{5,a}(pd)e_1\pmod{p^4}.
\end{equation}
Write $P_i$ for the number of these quadruples of valuation $i$ for $i=2,3$. Define
\[
 w_2=\frac{z_0^2}{g^2}+\frac{P_2}{g^4},\qquad w_3=\frac{P_3}{g^4}.
\]
\begin{theorem}[Singular quadratic counts]\label{si:quad}
For every such row and prime, $h\ge1$, $v=\lfloor(h-1)/2\rfloor$, put
\[
 C_h=w_2^v+\mathbf1_{2\mid h}\, v w_2^{v-1}w_3 .
\]
Uniformly in $b\ge0$, the counts of Section~\ref{wt:sec} satisfy
\begin{align*}
 N_h(s;b)&=(p-1)g^s\left(\binom sv C_h+O_{p,h}((s+1)^{v-1})\right),\\
 N_h^0(s;b)&=(g-1)g^s\left(\binom sv C_h+O_{p,h}((s+1)^{v-1})\right).
\end{align*}
For $v=0$ the errors are zero. In particular the leading constant is positive even when no isolated mark survives at cost two.
\end{theorem}
\begin{proof}
All estimates on paths in the proof of Theorem~\ref{wt:sing} apply to a mark at any critical digit. For a pair of adjacent marks the minimal path is $1\to2\to1$, of valuation two. Indeed the argument of the first mark is $p$ times a unit, so that the determinant has valuation two. Both diagonal entries are divisible by $p^2$. Hence its upper right entry has valuation two and its lower left entry is a unit. At the second mark the lower left entry is a unit by \eqref{oo:conj}, since a zero digit $j$ cannot have $A(j-1)=0\bmod p$. Otherwise the recurrence propagates consecutive zeros back to $A(0)$ because $p\nmid c$. This also gives the upper bound on runs used there, and proves the claims for $v=0$.

A surviving word has at most $v$ lower runs, each of length at most $2v$. Discard the words with fewer runs, runs within six positions of either end, or runs separated by fewer than six unmarked digits. Among words with at most $v$ runs and run lengths bounded by $2v$, the number discarded is $O_{p,h}(g^s(s+1)^{v-1})$ since one loses a free starting position. With exactly $v$ runs each length is one or two by \eqref{wt:run} and its identical proof here. The top series contributes a unit in the Gauss valuation, and the scalar top digit must be nonvanishing. Indeed a marked scalar top would add one more run.

Work modulo $p^{2v+2}$. At most one power of $p$ beyond the $2v$ required powers is available. Thus only paths using one cost of two per run contribute, with every other step staying at one. Each pair must use the indicated consecutive transitions. At a singleton either the path stays at one, or it makes a $1\to2\to1$ excursion using the neighbor just below or just above. An excursion across a zero digit costs at least four, since the transition into state two then has its second column divisible by $p^4$. Zero digits themselves have identity matrices. These observations also exclude unmatched additional excursions and paths ending in state two. It follows by distributivity that the answer factors to the required precision into paired contributions, singleton contributions and units. The singleton is the upper left entry of the product on the three positions $l,j,a$ surrounding it, where $l$ is the immediately lower digit. These three-position intervals are disjoint. At this local precision a path with two costs inside one interval has valuation at least four and can be dropped.

If the position index plus $b$ at the mark is $i$, the three heights are $i-1,i,i+1$. They can be replaced modulo $p^4$ by $3,4,5$ by Theorem~\ref{os:stable}. Indeed the conjugation is the same at all three positions and disappears between the terminal vectors. Let $d$ be the digit immediately above $a$. To check the arguments in \eqref{si:context}, write a block as $B_{i,k}(p y)$. Each coefficient of degree $n$ in $y$ has valuation at least $n$. Either entry of the right column starts at degree two unless $k=0$, when the block is the identity. The upper left entry of the central block has its constant and linear coefficients divisible by $p^2$ by \eqref{wt:entries} and criticality. Thus its value modulo $p^4$ depends on $y$ modulo $p^2$. The same holds for a right column. All remaining factors used by a contributing path are needed only modulo $p^2$ since the cost of two has already been paid. They depend only on $y$ modulo $p$. Consequently \eqref{si:context} gives the singleton contribution modulo $p^4$. The next higher digit $d$ is ordinary by the spacing restriction.

There are $\binom sv+O_h((s+1)^{v-1})$ sets of starting positions with the required spacing for any choice of the $v$ lengths. Relative to $g^s$, a pair contributes a factor $z_0^2/g^2$. A singleton with exact local valuation $i$ contributes $P_i/g^4$ since it specifies four digits. All $v$ valuations must be two when $h$ is odd. When $h$ is even exactly one may instead be three. This gives $C_h$ and the claimed counts.
\end{proof}

\subsection{Word reflection without an analytic interpolation hypothesis}

Here we work in any homogeneous row with $p\nmid c$. Let $q=p^s$ and $0\le u<q$, allowing zero digits up to the full length $s$. We also allow an arbitrary initial height $b\ge0$. Define the restricted row
\begin{equation}\label{si:rows}
 W_{s,u}^{[b]}(x)=e_1^{\mathsf t} M_{p^bu}(p^b qx)=
           \big(a_{s,u}^{[b]}(x),x^e b_{s,u}^{[b]}(x)\big).
\end{equation}
We suppress the superscript where the height is fixed. In the second entry, $b_{s,u}$ is a function, distinct from the integer height $b$. For $s=0$ the only row is $W_{0,0}=e_1^{\mathsf t}$. The coefficient of degree $n$ in $W_{s,u}$ has valuation at least $n$. Indeed for $u>0$ the product with argument $p^{b+s-1}x$ is integral coefficientwise by \eqref{oo:product} and Theorem~\ref{oo:reduction}, since $u<p^s$. When $u$ has fewer than $s$ digits, substitute the necessary further power of $p$ times $x$ into the natural-scale product. Substituting $px$ once more gives the claim. The very first recurrence step supplies $x^e$ in the second column. Hence $b_{s,u}\in p^e\Zp\langle x\rangle$.

Appending a digit $j$ on the high side gives
\begin{equation}\label{si:append}
 W_{s+1,u+qj}(x)=W_{s,u}(j+px)G_{s,j}(x),\qquad
 G_{s,j}(x)=B_{b+s,j}(px).
\end{equation}
This follows by splitting at $p^b qj$. For $j>0$ the second column of $G_{s,j}$ belongs to $(px)^e\Zp\langle x\rangle^2$ and its first column reduces to $(A(j),\chi^{b+s} A(j-1))^{\mathsf t}$. For $j=0$ the matrix is the identity. Likewise for a higher integer $n\ge1$ and $t=p^{\lfloor\log_p n\rfloor}X$ we have
\begin{align}
 U_{p^b(qn+u)}(p^b qt)
 &=W_{s,u}(n+t)M_{p^{b+s}n}(p^{b+s}t)e_1,\label{si:shifted}\\
 A(p^b(qn+u))&=a_{s,u}(n)A(p^{b+s}n)
       +n^e b_{s,u}(n)A(p^{b+s}n-1).\label{si:integer}
\end{align}
The second identity also holds at $n=0$.

Put $m=b+s$. In this subsection only, denote the four cleared entries of the one-step block by
\[
 B_{m,1}(y)=
 \begin{pmatrix}
 P(y)/(1+y)^e& y^e R_*(y)/(1+y)^e\\
 H(y)& y^e V(y)
 \end{pmatrix}.
\]
All four functions $P,R_*,H,V$ are integral restricted series. The top denominator removes the possible pole on the unit disc, the bottom entries do not use the final step, and the second column vanishes to order at least $e$ at the origin. The determinant identity and Theorem~\ref{oo:reduction} give
\[
 PV-R_*H=c^{p^m},\qquad
 (P,R_*,H,V)\equiv(Q,-c\chi^m,\chi^m,0)\pmod p.
\]

\begin{theorem}[Complement of a word]\label{si:complement}
Let $u'=q-1-u$ and $y=-1-x$. Take the complement in the \emph{whole} word of length $m=b+s$, including the $b$ low zeros. Write $N=p^b u'+p^b-1$ and $(a',b')=(a_{m,N}^{[0]},b_{m,N}^{[0]})$. For $b=0$ this is precisely the complementary pair of length $s$. Then
\begin{equation}\label{si:comp}
 \binom{a'(y)}{b'(y)}
  =c^{-p^bu-1}\!
  \begin{pmatrix}
     c H(y)&(-1)^e P(y)\\
     c V(y)&(-1)^e R_*(y)
  \end{pmatrix}
  \binom{a_{s,u}(x)}{b_{s,u}(x)} .
\end{equation}
In particular the common Gauss valuation $\nu$ of the pair, meaning the minimum of its two valuations, is preserved. After division by $p^\nu$, vanishing of the second coordinate modulo $p$ is preserved. In that case the first coordinates after division and reduction are interchanged up to a nonzero scalar by the substitution $x\mapsto -1-x$.
\end{theorem}
\begin{proof}
Write $r=p^b u$, $Q_*=p^m$, so $N=Q_*-1-r$. The single-step reversal with $J=\left(\begin{smallmatrix}0&1\\1/c&0\end{smallmatrix}\right)$ reads $JL(-1-z)J^{-1}=cL(z)^{-1}$. Splitting $M_{Q_*}(Q_*y)$ at $N$, and reversing the last $r+1$ factors gives
\[
 M_N(Q_*y)
 =c^{-r-1}J M_{r+1}(Q_*x)J^{-1} B_{m,1}(y).
\]
Now $e_1^{\mathsf t}J M_{r+1}(Q_*x)=e_1^{\mathsf t}M_r(Q_*x)$. Multiplying on the right by $J^{-1}B_{m,1}(y)$ cancels the factor $(1+y)^e$ against $x^e$ and gives the claimed identity.

The matrix with its prefactor in \eqref{si:comp} has determinant $(-1)^{e+1} c^{p^m-2r-1}$, a unit, and its reduction is upper triangular with both diagonal entries units. The substitution $y=-1-x$ is an isometry. These facts prove the assertions on valuation and reduction.
\end{proof}

\subsection{Lifting a root by appending digits}

Appending a digit evaluates the old row on a smaller residue disc. When the leading term is affine, its root selects the only good digit that can raise the valuation.

\begin{theorem}[An affine lifting rule]\label{si:lift}
Suppose the pair $(a_{s,u},b_{s,u})$ is divisible by $p^h$ with
\[
 p^{-h}a_{s,u}(x)\equiv r+t_1 x,\qquad
 p^{-h}b_{s,u}(x)\equiv0\pmod p,\qquad t_1\ne0\ \text{in }\mathbb F_p .
\]
For $j\in\mathcal G$ the appended row is divisible by $p^{h+1}$ precisely when $j$ is the unique root $-r/t_1$. At the root itself, even if $j\in\mathcal Z$, set $u_+=u+qj$. Then
\begin{align}
 p^{-h-1}a_{s+1,u_+}(x)&\equiv
  \frac{A(p^b u_+)}{p^{h+1}}+t_1 A(j)x\pmod p,\notag\\
 b_{s+1,u_+}(x)&\in p^{h+1+e}\Zp\langle x\rangle.
 \label{si:liftlaw}
\end{align}
Thus each root in $\mathcal G$ lifts to an affine test with nonzero slope. The process can be continued until the selected digit lies in $\mathcal Z$. The process starting with the complementary whole word selects complementary digits at every such step.
\end{theorem}
\begin{proof}
Reduce \eqref{si:append} after division by $p^h$. Its first entry is $(r+t_1j)A(j)$ modulo $p$, and its second entry vanishes. At the root write $a_{s,u}=p^h(\widetilde r+\widetilde t_1 x+p f(x))$ with integral lifts and $f$ restricted. The first entry of $W_{s,u}(j+px)/p^{h+1}$ reduces to a constant plus $t_1x$, because $f(j+px)\equiv f(j)$. The second entry reduces to a constant, and includes $(px)^e$ before reduction when $j=0$. The first column of $G_{s,j}$ reduces to a constant vector with upper entry $A(j)$. Its second column supplies the extra factor $(px)^e$ for $j>0$, and for $j=0$ the second entry already has the factor. Evaluating the first entry at zero by \eqref{si:integer} gives \eqref{si:liftlaw}. Formula \eqref{si:comp} and the complement symmetry of $\mathcal G$ prove the final assertion.
\end{proof}

The same test applies to the entire shifted solution. In the notation of \eqref{si:shifted}, one has
\[
 p^{-h}U_{p^b(qn+u)}(p^b qt)\equiv
 (r+t_1(n+t))U_n(t)\pmod p .
\]
Indeed the upper entry of $M_{p^{b+s}n}(p^{b+s}t)e_1$ reduces to $U_n(t)$ by the digit reduction. At a positive one-digit $n$ the right side is nonzero as a series by Theorem~\ref{nz:nonzero}, even when its constant vanishes. For a multidigit $n$, the term $t$ disappears modulo $p$, and the affine root forces simultaneous improvement. An initial digit $j\in\mathcal Z$ with $D(j)\not\equiv0\bmod p$ supplies the hypotheses with $s=h=1$, using \eqref{oo:interior} and the second-column bound.

\subsection{The exceptional case in row C at 41}

In row C at $41$ the middle digit makes both coefficients of the first affine test vanish. The next term of the two-coordinate row determines how lifting begins.

\begin{proposition}\label{si:example}
Use $b=0$. At $p=41$ the only vanishing digit in row $\mathrm C$ is $20$. It is critical and $A(20)/41^2\equiv17\bmod41$. Define over $\mathbb F_{41}$
\[
 P_2(x)=17+32x+36x^2,\qquad
 \Phi(d)=P_2(d)A(d)+9d^2 A(d-1).
\]
Then for all integers $v\ge0$ and digits $0\le d<41$,
\begin{equation}\label{si:phi}
 \frac{A(20+41d+41^2 v)}{41^2}\equiv\Phi(d)A(v)\pmod {41}.
\end{equation}
We have $\Phi(20)=1$ and $\Phi(d)=0$ exactly at $13,27$. For these two digits the row at length two satisfies the hypotheses of Theorem~\ref{si:lift} with $h=3$. The two affine tests are $8+33x$ and $20+10x$, respectively.
\end{proposition}

\begin{proof}
The recurrence gives the following scalar values modulo $41$ for $0\le d\le40$, in increasing order,
\[
\begin{array}{l}
 1,3,15,11,24,20,32,21,11,2,17,32,4,8,35,37,16,29,36,5,0,\\
 37,36,15,25,36,35,31,37,40,17,18,30,16,32,16,17,24,15,27,40 .
\end{array}
\]
The exact value $A(20)=248256043372999089$ also follows by summing $\binom{20}k^2\binom{2k}k$. Expanding the recurrence through degree two gives
{\small
\[
  D(20)=\frac{10344030545823820388872403}{19399380},\quad
 [x^2]U_{20}(x)=\frac{2972774466775515301007102620873339}{18064125330451200}.
\]}
Thus $p^{-2}U_{20}(px)\equiv P_2(x)$. In particular $A(19)\equiv5$, $\chi=-1$ and $D(20)/p\equiv32$. To find the second entry use
\[
 \det M_{20}(px)=9^{20}\frac{(px)^2}{(20+px)^2}.
\]
Both entries in the first row have order at least two and the second column has this same bound. The lower left entry reduces to $5$. Consequently
\begin{equation}\label{si:first}
 p^{-2} W_{1,20}(x)\equiv (P_2(x),-9x^2)\pmod p,
\end{equation}
since $-9^{20}/(20^2\cdot5)\equiv-9$. The lower left entry of $G_{1,d}(x)$ reduces to $-A(d-1)$ by the sign $\chi$. Substitution in \eqref{si:append} gives $p^{-2} W_{2,20+pd}(x)\equiv(\Phi(d),0)$ for all $d$, including zero. By \eqref{si:integer} and the scalar Lucas reduction this proves \eqref{si:phi}. Its simultaneous shifted version follows from \eqref{si:shifted},
\[
 p^{-2}U_{20+pd+p^2 v}(p^2t)\equiv \Phi(d)U_v(t)\pmod p,
 \qquad v\ge1,\quad t=p^{\lfloor\log_p v\rfloor}X .
\]
Inserting the displayed digit table gives exactly the two roots.

For either root $d$ both entries of $W_{1,20}(d+px)$ belong to $p^2\Zp\langle x\rangle$ and $G_{1,d}$ has second column in $(px)^2$. Thus $b_{2,20+pd}$ is divisible by $p^4$. The slope in the first entry after division by $p^3$ reduces to
\[
 P_2'(d)A(d)+P_2(d)D(d)+18d A(d-1)+9d^2 D(d-1).
\]
Indeed the coefficient of $x$ in the first column of $G_{1,d}(x)$ after division of that coefficient by $p$ reduces to $(D(d),-D(d-1))^{\mathsf t}$ by \eqref{oo:conj}. Terms in \eqref{si:first} of order at least three before division contribute only constants after substitution and reduction. No higher degree survives since all terms of degree at least two in $x$ acquire at least two further powers of $p$. The slopes are $33,10$, and direct recurrence gives $A(553)/p^3\equiv8$ and $A(1127)/p^3\equiv20$ as asserted.
\end{proof}

\hito{A finite certificate for longer paths.}
Starting with $(20,13)$ and $(20,27)$, appending the selected ordinary digit at each step gives the following words, written from low to high,
\[
\begin{array}{l}
 (20,13,1,19,29,9,13,38,25,19,23,4,27,22,35,19,10,32,36),\\
 (20,27,39,21,11,31,27,2,15,21,17,36,13,18,5,21,30,8,4).
\end{array}
\]
Both resulting rows are divisible by $41^{20}$ and have a unit linear coefficient after division by that power. Their scalar consequences via \eqref{si:integer} apply to all higher prefixes. The two words are complementary by Theorem~\ref{si:complement}. We first record how to reproduce these prefixes, then determine where the good-digit iteration stops.

The certificate is computed by \texttt{countblocks.py} using Theorem~\ref{ct:short}. The maximum position needed is $19$ and the final modulus is $41^{20}$. The code first compares direct scalar evaluation with the digit products for all $1\le n\le2\cdot41^2$. For the word of length $s$ the slope is already known from the preceding step. Extract $A(u)/41^{s+1}$ modulo $41$, select the affine root, and check the scalar formula for all $41$ possible next digits. For $s=18$ this requires exactly the available precision. The slope at length nineteen then follows from \eqref{si:liftlaw}.

\begin{proposition}[Termination at the twenty-ninth digit]\label{ct:collision}
Extend the first and second words just displayed by the respective lists
\[
 (23,19,14,23,23,40,9,1,8,20),\qquad
 (17,21,26,17,17,0,31,39,32,20).
\]
Every chosen digit through position $28$ (counted from one) after the initial pair is good. Both words of length $28$ give the same test $29+17x$ after division by $41^{29}$. The next root is $20$. At that digit the nonzero-slope iteration terminates on both branches. For each of the two resulting length-$29$ words $u$ we have
\[
  \nu=32,\qquad \min_{n\ge0}v_{41}A(u+41^{29}n)=32 .
\]
\end{proposition}
\begin{proof}
For reference, the successive constant terms, slopes and roots, computed for the first branch as above, are
\[
\begin{array}{c|rrrrrrrrrr}
 s&19&20&21&22&23&24&25&26&27&28\\\hline
 r&13&6&7&13&31&19&7&38&10&29\\
 t_1&3&4&20&3&4&19&22&3&9&17\\
 -r/t_1&23&19&14&23&23&40&9&1&8&20
\end{array}
\]
The second branch is complementary. To check the normalization of the two tests at length $28$, start with slopes $33$ and $10$ at length two. Multiply the slope at each step by $A(j)$ at the appended digit $j$ according to \eqref{si:liftlaw}. The two resulting slopes are $17$ modulo $41$. The common root $20$ then gives the constant $-20\cdot17\equiv29\bmod41$ in each branch. The program \texttt{countlong.py} uses digit blocks modulo $41^{37}$ and checks the scalar congruence at each chosen root in both branches.

Here is why the collision gives three additional powers. Abbreviate the row at length $s$ on the selected branch to $W_s$. Write $k=8$ or $32$ for its twenty-eighth digit. Both are positive good digits. Before multiplication by $G_{27,k}(z)$, the two entries of $W_{27}(k+pz)$ are divisible respectively by $p^{29}$ and $p^{30}$ by the affine root and \eqref{si:liftlaw}. Call the first divided entry $T(z)$. By the reduction of $G_{27,k}$ and of its second column after division by $(pz)^2$,
\[
 p^{-29}a_{28}(z)\equiv A(k)T(z),\qquad
 p^{-31}b_{28}(z)\equiv
 \chi^{27}\big([x^2](M_k(x))_{12}\big)T(z)\pmod p .
\]
Therefore both right sides vanish at $z=20$. Substitution $z=20+px$ gives orders at least $30,32$ in the two entries of $W_{28}(20+px)$. After the indicated divisions the two reductions are affine or constant, by expansion at $20$. Since the upper row of $G_{28,20}(x)$ has order at least two and after division has degree at most two modulo $p$, while its lower row reduces to a constant, the two entries of $W_{29}$ are divisible by $p^{32}$ and reduce after division to polynomials of degree at most three.

One can now determine the entire initial row by evaluating at $x=0,1,2,3$. The first branch gives
\[
 (40,0),\ (8,35),\ (34,20),\ (18,21),
\]
and the other gives
\[
 (7,0),\ (26,39),\ (30,36),\ (1,16).
\]
These are exact modular products by \eqref{si:append}, evaluated from the highest digit by successive updates $x\leftarrow j+px$ in \texttt{countlong.py}. The nonzero constants and \eqref{si:integer} prove the asserted minima. Interpolation gives the two rows $\overline{p^{-32}W_{29}(x)}$ in order,
\[
 (40+15x+38x^2+38x^3,\ 24x^2+11x^3),\qquad
 (7+22x^2+38x^3,\ 28x^2+11x^3).
\]
\end{proof}

The good-digit iteration has therefore stopped, but the divisibility tree continues. If $(P,Q_*)$ is either of the last two reduced rows, the exact condition on the next digit $j$ for another gain is
\[
                  P(j)A(j)-Q_*(j)A(j-1)=0\bmod41
\]
by \eqref{si:append} and $\chi^{29}=-1$, also valid at $j=0$ since $Q_*(0)=0$. Using the displayed scalar table gives exactly $\{9,32\}$ on the first branch and $\{8,31\}$ on the second. Thus each branch splits into two new good digits. This calculation makes no assertion about indefinite continuation.

\hito{Explicit leading constants at $41$.}
For this example $g=40$, $z_0=1$. The program \texttt{countblocks.py} also gives
\[
 P_2=62\,320,\qquad P_3=1\,638,\qquad
 w_2=\frac{1598}{40^3},\qquad w_3=\frac{1638}{40^4},
\]
where the first two symbols here refer to counts in \eqref{si:context}. The remaining $42$ out of $40^3$ contexts give a multiple of $41^4$.

The same recursive blocks give each entry of \eqref{si:context} directly, without a separate analytic interpolation. The calculation loops over all triples of good digits $(l,a,d)$, computes the indicated upper left entry modulo $41^4$ and verifies divisibility by $41^2$ before counting its valuation class.

\section{Uniform bounds when the prime varies}\label{fi:uniformsec}

The digit sets entering these formulas can depend on the prime, the arithmetic constants and the parity. We bound any one linear condition on adjacent values at the same time for every choice of coefficients. This also bounds the exceptional digits for the other rows.

\begin{theorem}[Uniform estimate in a digit interval]\label{fi:uniform}
For any row of \eqref{oo:table}, any prime $p\ge5$, any nonzero pair $(l_1,l_2)\in\mathbb F_p^2$, and any interval $I\subseteq\{1,\ldots,p-1\}$ of length $N\ge1$, put $v_j=(A(j),A(j-1))^{\mathsf t}\bmod p$. Then
\[
 \#\{j\in I:v_j\ne0,\ (l_1,l_2)v_j=0\}\ \le\ 5N^{2/3}.
\]
In particular, uniformly in every homogeneous row, $p-g=O(p^{2/3})$. For mixed rows the nonzero-vector restriction matters. The estimate is independent of any evaluation of the transfer constants.
\end{theorem}

\begin{proof}
For $N\le125$ the result is immediate, so let $p>N>125$ and put $H=\lfloor N^{1/3}\rfloor$. In particular $16H+5<p$. Work over $\mathbb F_p$ and write
\[
 D(x)=(x+1)^e L(x)=
 \begin{pmatrix}Q(x)&-R(x)\\(x+1)^e&0\end{pmatrix},\qquad
 D_h(x)=D(x+h-1)\cdots D(x).
\]
In a homogeneous row the vectors $v_j$ are nonzero by propagation from $(A(1),1)$ through unit determinants. In a mixed row we count only the nonzero vectors.

Let $v$ span the kernel of $(l_1,l_2)$. We prove that for every $1\le h\le H$,
\begin{equation}\label{fi:poly}
                 \det(v,D_h(x)v)\ne0\quad\text{in }\mathbb F_p[x].
\end{equation}
If $v$ is a coordinate vector this follows from Theorem~\ref{nz:nonzero}. Indeed the lower-left and upper-right entries of $D_h$ are $(x+h)^e F_{h-1}(x)$ and $-R(x)F_{h-1}(x+1)$ respectively, where $F_j$ now uses the power $e$ in its clearing denominator. Otherwise write $v=(\rho,1)^{\mathsf t}$ with $\rho\ne0$. Put
\[
 G(x)=\det(v,D(x)v)=\rho^2(x+1)^e-\rho Q(x)+R(x).
\]
This polynomial of degree at most three is nonzero. Indeed a zero polynomial would give $\rho=b_0$ from the constant term and $2b_0-a=0$ for $e=2$ or $b_0-a=0$ for $e=3$ from the coefficient of $x^{e-1}$, excluded by the table at the primes under consideration. This proves \eqref{fi:poly} for $h=1$.

Suppose $h\ge2$ and $D_h(x)v$ lies identically on the line through $v$. At any point $y$ with $G(y)=0$ and $D_h(y)$ invertible, the equality
\[
 D_h(y+1)D(y)=D(y+h)D_h(y)
\]
implies $G(y+h)=0$. Indeed its left side sends $v$ into its own line, and $D_h(y)v$ is a nonzero multiple of $v$.

We apply this propagation at a root $\xi$ of $R$. In homogeneous rows take $\xi=0$ and in mixed rows take either $\xi=1/\kappa$ or $\xi=-1/\kappa$. At $\xi$ the matrix $D(\xi)$ has rank one and kernel the second coordinate line. All $D(\xi+j)$ for $1\le j\le4h$ are invertible. In the mixed case multiply the possible exceptional positions by $\kappa$ and use $4\kappa H+\kappa+1<p$. In the homogeneous case it is enough that $4H+1<p$. We claim
\begin{equation}\label{fi:line}
                  Q(\xi-1)\rho=R(\xi-1).
\end{equation}
Otherwise $D(\xi-1)v$ has nonzero first coordinate. Both $D(\xi)v$ and $D(\xi)D(\xi-1)v$ are then nonzero vectors on the same line. Multiplying by $D(\xi+h-2)\cdots D(\xi+1)$, the empty product when $h=2$, shows that $D_{h-1}(\xi)v$ is proportional to $D_h(\xi-1)v$ and hence to $v$, with nonzero proportionality factor. Now $D_h(\xi)v$ gives $G(\xi+h-1)=0$. Propagation gives roots at all four distinct points $\xi+jh-1$, $1\le j\le4$, impossible.

In the mixed rows the two equations \eqref{fi:line} are incompatible. In the order $\xi=1/\kappa,-1/\kappa$, the determinants of the two rows $(R(\xi-1),Q(\xi-1))$ are $-680/9,-87,513$ for $s_7,s_{10},s_{18}$, respectively. They are nonzero at the primes under consideration.

In the homogeneous case \eqref{fi:line} gives $\rho b_0=c$. Over $\mathbb F_p(x)$ the reflection with $J_c=\left(\begin{smallmatrix}0&1\\1/c&0\end{smallmatrix}\right)$ gives
\[
 J_c L(-1-x)J_c^{-1}=cL(x)^{-1}.
\]
Reversing the $h$ factors shows that the line with ratio $c/\rho$ is invariant as well. But $D_h(0)$ has rank one and kernel the second coordinate line. Both proposed invariant lines have nonzero first coordinate, so they must coincide with its image. Hence $\rho^2=c$ and $\rho=b_0$. Now $G(0)=0$. Although $D_h(0)$ is singular, it acts by a nonzero scalar on $v$, which suffices for the propagation argument at zero. This gives $0,h,2h,3h$ as distinct roots of $G$, again impossible. This proves \eqref{fi:poly}.

If both $j$ and $j+h$ in $I$ are counted, $j$ is a root of \eqref{fi:poly} by the recurrence. There are at most $3h$ such pairs for each $h\le H$. Partition $I$ into $B=\lceil N/(H+1)\rceil$ intervals of length at most $H+1$, and write $n_i$ for their counts, $n=\sum_i n_i$. Thus
\[
 n^2\le B\sum_i n_i^2
 \le B\left(n+2\sum_{h=1}^H3h\right)
 \le 2N^{2/3}(n+6N^{2/3}).
\]
This implies $n\le5N^{2/3}$. For the homogeneous rows take $(l_1,l_2)=(1,0)$ and use $A(0)=1$.
\end{proof}

\begin{corollary}[Changing the seed length with the prime]\label{fi:changing}
Let $s+1\ge2$ be the number of digits of a unit seed and suppose a full-series survivor test consists of a nonzero linear form in $(A(d_0),A(d_0-1))$, the nonvanishing of $A(d_i)$ for $1\le i<s$, and a nonzero top polynomial $U_{d_s}(X)$. Assume the scalar test adds $A(d_s)\ne0$. The proportion of unit seeds failing either test is $O((s+1)p^{-1/3})$ with an absolute constant, uniformly over the twelve homogeneous rows and over the linear form.
\end{corollary}
\begin{proof}
The lowest digit and the top digit each range over $p-1$ choices. The interior digits have $p$ choices. Apply Theorem~\ref{fi:uniform} at each position and sum the proportions, using $A(0)=1$ at interior positions. The two types of failure are nested.
\end{proof}

In particular if $s=o(p^{1/3})$, almost every unit seed of that length retains the indicated term along any sequence of primes where the low form is nonzero. At a fixed prime with $g<p$ the factor $(g/p)^{s-1}$ instead tends to zero as $s$ grows. More precisely, for the nonzero low-digit form of Corollary~\ref{fi:changing} put $z_p=p-g$. If $p\to\infty$ and $(s-1)z_p/p\to\tau\in[0,\infty]$, the fractions of surviving series and surviving scalars both tend to $e^{-\tau}$, with $e^{-\infty}=0$. Indeed the endpoint factors tend to one by the theorem. For finite $\tau$ expand $\log(1-z_p/p)$ and use $z_p/p\to0$, and for infinite $\tau$ bound the power by the exponential. This does not require an asymptotic formula for $z_p$ or a density law for primes.

\subsection{The exact terminal interval in the three mixed rows}

For the rest of this section consider $s_7,s_{10},s_{18}$, so $R(x)=d_*x(1-\kappa^2x^2)$ and $\kappa=3,4,4$, respectively. Write
\[
 p=\kappa h+\varepsilon,\quad \varepsilon\in\{1,-1\},\qquad B=p-h .
\]
Thus $h,B$ are the two nonzero roots of $R$ modulo $p$, ordered as integers between $1$ and $p-1$. Use the notation $\mathcal Z,\mathcal G,g,l_j,K$ of \eqref{wt:k}.

\begin{theorem}[Terminal zeros and reflected linear terms]\label{fi:suffix}
For each mixed row and every prime $p\ge5$ we have
\begin{align}
 A(h)&\not\equiv0\pmod p,\qquad A(B-1)\not\equiv0\pmod p,\label{fi:endpoints}\\
 A(j)&\equiv0\pmod p\qquad(B\le j\le p-1).\label{fi:tail}
\end{align}
There are no two consecutive zero values at indices between $0$ and $B$. For $0\le j<h$ one has the polynomial identity over $\mathbb F_p$
\begin{equation}\label{fi:mirror}
 l_{p-1-j}(Y)=
 \chi\big(1-\kappa(1+Y)\big)\frac{(j!)^3}{\prod_{i=1}^j R(i)} A(j).
\end{equation}
Thus the identically vanishing affine factors in the terminal interval correspond precisely to vanishing digits below $h$ under $j\mapsto p-1-j$.
\end{theorem}

\begin{proof}
Use the edge congruence \eqref{oo:short} with $i=1$. It gives
\[
 A(p-1)\equiv p\chi(1-\kappa)\pmod{p^2}
\]
and hence $\vp(A(p-1))=1$. The recurrence ending at $p$ implies $R(p-1)A(p-2)\equiv0\bmod p$. If $h>1$ the factor is a unit, and the recurrence propagates the vanishing backwards as long as $R$ at the current index is a unit. This reaches $B$ using $R(B+1)$. For $h=1$ the desired interval already consists of the last digit.

Let $W_j=l_{p-1-j}(Y)$ for $0\le j<h$. The shifted recurrence at $p-1-j$ and shift $pY$ can be divided by $p$ and reduced modulo $p$ for $0\le j<h-1$. At $j=0$ the forward term vanishes since $(p+pY)^3U_p(pY)$ is divisible by $p^3$ on the natural scale. The reversed relation is
\[
 R(j+1)W_{j+1}=Q(j)W_j-j^3W_{j-1},
\]
where the last term is taken as zero at $j=0$. Here we used $Q(-1-j)=-Q(j)$ and $R(-1-j)=-R(1+j)$. Multiplying $A(j)$ by $(j!)^3/\prod_{i=1}^jR(i)$ produces precisely this recurrence. The initial value $W_0$ from \eqref{oo:short} proves \eqref{fi:mirror}.

Suppose $A(h)\equiv0\bmod p$. The vector at $h$ is nonzero because the recurrence is invertible up to that index, so $A(h-1)\not\equiv0$. Since $R(h)\equiv0$, the same recurrence forces $A(j)\equiv0$ for all $j\ge h$ up to $p-1$. Take the special shift $z=-p/\kappa$, so $R(h+z)=0$ exactly. The shifted values $U_j(z)$ are divisible by $p$ for $h\le j\le B$ because their denominators are units at this shift. The reduced values $U_j(z)/p$ on this interval therefore follow the original recurrence from index $h$, and at index $h$ the backward term disappears even after division.

The continuant on indices $h,\ldots,B-1$ has odd length $B-h=p-2h$. Its diagonals are $Q(j)$ and its link products at internal links are $j^3R(j)$. Reversal modulo $p$ negates each diagonal and preserves each link product since the reflected indices are $p-1-j$ on diagonals and $p-j$ on links. Therefore the continuant is zero. Indeed in the expansion over disjoint links the number of unused vertices is always odd. Equivalently reversal negates the value while preserving the expansion. The recurrence from $h$ now gives $U_B(z)/p\equiv0$, since all cleared factors $(h+1)^3,\ldots,B^3$ are units. But \eqref{fi:mirror} at $j=h-1$ gives
\[
 U_B(-p/\kappa)/p\equiv l_B(-1/\kappa)
 =\chi(2-\kappa)\frac{((h-1)!)^3 A(h-1)}{\prod_{i=1}^{h-1}R(i)}\ne0 .
\]
This contradiction proves the first part of \eqref{fi:endpoints}. The vector immediately after the step at $h$ now has nonzero second coordinate. All intervening steps through $B-1$ are invertible, so the pair at $B$ is nonzero. As $A(B)\equiv0$, we obtain $A(B-1)\not\equiv0$ as well.
\end{proof}

\begin{corollary}\label{fi:K}
For each of the mixed rows,
\[
 g=(1-\kappa^{-1})p+O(p^{2/3}),\qquad
 K=\kappa^{-1}(1-\kappa^{-1})p^2+O(p^{5/3}).
\]
Moreover $K>0$ at every $p\ge5$.
\end{corollary}
\begin{proof}
Up to $B-1$, vanishing digits number at most $5p^{2/3}$ by Theorem~\ref{fi:uniform} and \eqref{fi:endpoints}. The last $h$ digits all vanish. This gives the first assertion. By \eqref{fi:mirror} all but $O(p^{2/3})$ of those last $h$ digits have a nonzero affine factor. Each such digit contributes between $g-1$ and $g$ to $K$. The earlier zeros contribute $O(p^{5/3})$ in all. Finally $l_{p-1}(0)=\chi(1-\kappa)\ne0$ and $0\in\mathcal G$.
\end{proof}

\subsection{A joint distribution with the prime and the length varying}

The large terminal interval permits consecutive vanishing digits with no further generic loss. The resulting law concerns the actual valuation of a series and its constant term together.

\begin{theorem}\label{fi:prob}
Choose $m$ uniformly from $p^s\le m<p^{s+1}$, with digits $d_0,\ldots,d_s$. In a mixed row let $T$ count the digits $d_i\ge B$ at $0\le i<s$, and put $J=\mathbf1_{\{d_s\ge B\}}$. Outside an event of probability $O((s+1)p^{-1/3})$ one has simultaneously for all $b\ge0$
\[
 \big(v_{\rm G}(U_{p^bm}(p^{b+s}X)),\ \vp(A(p^bm))\big)
                      =(T,T+J).
\]
The variables $T,J$ are independent, with distributions $\mathrm{Bin}(s,h/p)$ and $\mathrm{Bernoulli}(h/(p-1))$. In particular the total variation distance to the pair $(T',T'+J')$ with independent inputs of parameters $s,1/\kappa$ and $1/\kappa$, respectively, is $O((s+1)p^{-1/3})$. The implicit constants are absolute.
\end{theorem}

\begin{proof}
Exclude a word if any digit falls in one of the following sets.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item a vanishing digit below $B$,
 \item $B$ itself, or a digit $p-1-j$ with $0\le j<h$ and $A(j)\equiv0\bmod p$,
 \item the unique residue $d$ with $1-\kappa(1+d)=0\bmod p$.
\end{enumerate}
Theorem~\ref{fi:uniform} bounds the number excluded at each position by $O(p^{2/3})$. A union bound gives the stated probability. On the remaining words $w(m)=T$ in \eqref{wt:bound}.

Use the product of the reduced matrices in \eqref{wt:valform}. Good digits preserve the first coordinate line and act there by a unit. At a remaining vanishing digit $d>B$, the lower left entry of $\overline V_i$ is zero. Indeed it is the reduction of $(B_{b+i,d})_{21}$ at zero, and \eqref{oo:conj} makes this a multiple of $A(d-1)\equiv0$. Its upper left entry is $l_d(\overline y_i)$, nonzero even at $X=0$ by \eqref{fi:mirror} and the last exclusion. Thus the entire product preserves the first coordinate line, acting by a series with nonzero constant term. Since $U_{d_s}(X)$ has nonzero reduction, the first valuation equals $T$.

If the top digit lies below $B$, its scalar is a unit as well. Otherwise $d_s>B$ and the last column at zero, before the earlier reduced factors are applied, is $S B_{b+s,d_s}(0)e_1$ with $S=\operatorname{diag}(1,p)$ as in Theorem~\ref{wt:val}. It is divisible by $p$. After division its reduction is $l_{d_s}(0)e_1$, since the upper value is congruent to $A(d_s)$ modulo $p^2$ by \eqref{wt:entries} at zero and the lower coordinate before application of $S$ reduces to a multiple of $A(d_s-1)=0\bmod p$. By the second exclusion $l_{d_s}(0)$ is nonzero. This proves the extra scalar digit exactly and completes the pointwise assertion. The independence follows directly from uniform digit choices. Replacing each of the $s+1$ Bernoulli trials by a trial with parameter $1/\kappa$ costs $O(1/p)$ in the probability of disagreement by coupling with the same uniform random variable. This proves the final estimate.
\end{proof}

For example for fixed $s$ the limiting probability of $v_{\rm G}\ge a$ is the upper binomial tail of parameters $s,1/\kappa$ at the integer $a$. The scalar has the corresponding tail with $s+1$ trials. The error estimate also permits $s=o(p^{1/3})$ and arbitrary thresholds depending on $s,p$. This is a varying-prime conclusion complementary to the fixed-prime asymptotic of Theorem~\ref{wt:asym}.

\hito{Arithmetic checks.}
The program \texttt{uniform.py} verifies the three determinants at the mixed singular points over the rationals. At every prime from $127$ through $1000$ it checks, in each of the fifteen rows, the bound $eh$ on the number of returns to a single projective value at each distance $1\le h\le\lfloor(p-1)^{1/3}\rfloor$, totaling $15\,315$ row, prime and distance triples. A pair of zero entries is excluded from the projective count. For the three mixed rows the same program computes $A(j)$ modulo $p^2$ and $D(j)$ modulo $p$ by differentiating the recurrence from its first step. For every prime from $5$ through $1000$ it checks the two nonzero endpoints, the forced zeros and both coefficients of \eqref{fi:mirror} throughout the terminal interval.

\section{Moving linear forms and a distribution law for the twelve homogeneous rows}\label{cr:sec}

We use the recurrence and parameters in \eqref{oo:table}, for the twelve rows with $R(x)=cx^e$. Here
\[
 Q(x)=(2x+1)^{e-2}(a x(x+1)+b_0),\qquad e\in\{2,3\}.
\]
Assume $p\ge5$ and $p\nmid c$, excluding only $(\eta)$ at five. The recurrence starts with $A(-1)=0,A(0)=1$ and
\[
 (n+1)^e A(n+1)=Q(n)A(n)-cn^eA(n-1).
\]
Write $\mathcal G=\{0\le j<p:A(j)\not\equiv0\bmod p\}$, $\mathcal Z=\{0,\ldots,p-1\}\setminus\mathcal G$, $g=\#\mathcal G$, $\theta=\#\mathcal Z/p$. The Gauss valuation $v_{\rm G}$ below is the minimum of all Taylor coefficient valuations. Define the cost of a digit by
\begin{equation}\label{cr:cost}
 \mu_j=\min(e,v_{\rm G}(U_j(pX)))
   =\min\big(\{e\}\cup\{i+v_p([X^i]U_j(X)):0\le i<e\}\big).
\end{equation}
Thus $\mu_j=0$ precisely on $\mathcal G$. We first prove a polynomial version of the constant linear form estimate of Theorem~\ref{fi:uniform}. It controls the interaction between a digit of maximal cost and its neighbors.

\subsection{Moving lines}

The preceding estimate concerned a fixed linear condition on two adjacent values. Polynomial weights make the line depend on the position, so we now compare it with its translate.

\begin{theorem}\label{cr:line}
Fix $D\ge0$. Suppose $f,g_1\in\mathbb F_p[x]$ have degree at most $D$ and are not both zero. For any interval $I\subseteq\{1,\ldots,p-1\}$ of length $N\ge1$,
\[
 \#\{j\in I:f(j)A(j)+g_1(j)A(j-1)=0\bmod p\}
 \ \ll_D N^{2/3}.
\]
The constant is independent of the row, the prime, the interval and the coefficients of the polynomials. For $D=3$ one may take $10$.
\end{theorem}

\begin{proof}
Discard common roots, at most $D$ in number, and divide by the gcd. Write $V(x)=(g_1(x),-f(x))^{\mathsf t}$ after division and let $d$ be the larger of the two degrees. This primitive polynomial vector is nonzero at every point of the algebraic closure. For $d=0$ apply Theorem~\ref{fi:uniform}. Hence assume $d\ge1$. Put
\[
 B(x)=\begin{pmatrix}Q(x)&-cx^e\\(x+1)^e&0\end{pmatrix},
 \qquad B_h(x)=B(x+h-1)\cdots B(x).
\]
The notation in this subsection denotes polynomial matrices with cleared denominators. Take $H=\lfloor N^{1/3}\rfloor$. For all sufficiently large $N$ depending only on $D$, we have
\[
 p>2(2D+3)+3,\qquad \lfloor(p-2)/H\rfloor>2D+3.
\]
The leading matrix $T=\left(\begin{smallmatrix}s_0&-c\\1&0\end{smallmatrix}\right)$, $s_0=2^{e-2}a$, has distinct eigenvalues at all sufficiently large primes, since $s_0^2-4c\ne0$ for each row. For $D=3$ all these conditions hold for $N>125$ by the parameter table. We prove
\begin{equation}\label{cr:nonzero}
 \det\big(B_h(x)V(x),V(x+h)\big)\ne0
       \qquad (1\le h\le H)
\end{equation}
as polynomials.

Suppose the contrary. Primitivity, including after translation, gives
\[
 B_h(x)V(x)=C(x)V(x+h)
\]
with $C$ a polynomial of degree $eh$, since $T$ is invertible. Every zero of $C$ belongs to $\{0,-1,\ldots,-h\}$ by the determinant, and applying the adjugate shows that $C$ divides $\det B_h$. Write
\[
 C(x)=C_0 x^{eh}(1+c_1/x+O(x^{-2})),\qquad
 G(x)=\det(B(x)V(x),V(x+1)).
\]

\emph{The relative degree at infinity.}
Whenever $\deg G\le e+2d-2$, including $G=0$, the first two coefficients of $B(x)V(x)$ at infinity agree with those of
\[
 \lambda x^e(1+u/x)V(x+1)
\]
for constants $\lambda\ne0,u$ over the algebraic closure. Indeed if $V=x^d(v+w/x+\cdots)$ with $v\ne0$, the leading determinant gives $Tv=\lambda v$. Write $B=x^e(T+T_1/x+\cdots)$ with
$T_1=\left(\begin{smallmatrix}es_0/2&0\\e&0\end{smallmatrix}\right)$.
The next determinant coefficient says $Tw+T_1v-\lambda(w+dv)$ is a multiple $\lambda u v$ of $v$. A left eigenvector $\ell=(1,-c/\lambda)$ has $\ell v\ne0$ by distinctness, and $\ell T_1v=e\lambda\ell v/2$ by substitution. Hence $u=e/2-d$. Iterating this two-term expansion over $h$ factors gives
\begin{equation}\label{cr:infty}
 c_1=e h(h-1)/2+h(e/2-d)=e h^2/2-hd.
\end{equation}
All expansions here are formal at infinity over a field.

If $G=0$, one can take $h=1$ in the supposed polynomial equality, using primitivity again. Then $C=C_0 x^r(x+1)^{e-r}$. At zero the order $r$ is the minimum of $e$ and the order of the first entry of $V$ there, as seen from the two coordinates of $B(x)V(x)$. If $r>0$, the second entry of $V$ at zero is a unit. Comparing the second entry at $x=-1$ then gives $e-r\ge e$, impossible. Thus $r=0$ and $c_1=e$, contradicting \eqref{cr:infty} since $e+2d<p$.

\emph{Concentration of the possible roots.}
Suppose $G\ne0$. The equality $B_h(x+1)B(x)=B(x+h)B_h(x)$ gives
\begin{equation}\label{cr:divisor}
 \det B_h(x+1)\,G(x)=C(x)C(x+1)G(x+h).
\end{equation}
Consequently a zero off the prime field propagates to at least $p$ zeros, impossible since $\deg G\le e+2d<p$. At $x=-t$ with $h+2\le t\le p-1$ the orders of $G$ at $-t$ and $-(t-h)$ are equal. Thus a root with $2\le t\le p-1$ propagates along its complete progression of step $h$ in this integer interval, containing at least $\lfloor(p-2)/h\rfloor$ points. This also exceeds the degree bound. The only possible roots are $0,-1$.

Let $b_0',b_1'$ be their multiplicities. Comparing at $x=0,-h-1$ respectively in \eqref{cr:divisor} gives
\[
 b_0'=\operatorname{ord}_0 C,\qquad b_1'=e-\operatorname{ord}_{-h}C .
\]
Both lie between $0$ and $e$. If $b_0'>0$, then the first coordinate of $V(0)$ vanishes since the only singular factor of $B_h(0)$ is its rightmost one. The second coordinate of $V(0)$ is therefore a unit. At $x=-h$ the bottom row of the leftmost factor of $B_h(x)$ is divisible by $(x+h)^e$. Comparing the second entry of $C(x)V(x+h)$ shows $\operatorname{ord}_{-h}C=e$ and $b_1'=0$. In all cases $n=\deg G=b_0'+b_1'\le e$. Since $d\ge1$ this allows \eqref{cr:infty}. Comparing the next coefficients at infinity in \eqref{cr:divisor} gives
\[
 e h(h+2)=2c_1+eh+hn .
\]
Indeed the determinant is $c^h\prod_{i=1}^h(x+i)^e(x+i+1)^e$. We conclude $n=e+2d$ in $\mathbb F_p$, impossible as integers since $n\le e<e+2d<p$. This proves \eqref{cr:nonzero}.

\emph{Counting returns.}
For any two surviving solutions $j,j+h$ the nonzero vector $(A(j),A(j-1))^{\mathsf t}$ spans $V(j)$, and propagation gives a root of \eqref{cr:nonzero}. Hence there are at most $eh+2d$ such pairs at distance $h$. If there are $n_I$ solutions after removing common roots, partition the interval into $\lceil N/(H+1)\rceil$ pieces of length at most $H+1$. Cauchy's inequality and counting pairs give
\[
 n_I^2\le 2N^{2/3}\left(n_I+2\sum_{h=1}^H(3h+2D)\right).
\]
This proves the bound after adding back the common roots. For $D=3$, the term $2\sum_{h=1}^H(3h+6)$ is at most $18N^{2/3}$, so $n_I\le(1+\sqrt{37})N^{2/3}$ suffices. At $N\le125$ use the trivial bound.
\end{proof}

\subsection{Four scalar evaluations per digit}

Put $\chi\in\{1,-1\}$ congruent to $A(p-1)$ modulo $p$. The shifted step matrix and its ordered products $M_n(x)$ have the same normalization as in Section~\ref{oo:sec}. For the homogeneous rows let $B_{i,j}(x)=M_{p^i j}(p^ix)$, $i\ge0$, $0\le j<p$. We use the digit reduction, height comparison and interior estimates in Sections~\ref{oo:sec}, \ref{os:sec} and \ref{wt:sec}. In particular these series have integral Taylor coefficients, their right columns start in degree $e$ for $j>0$, and
\[
 B_{i,j}(x)\equiv K_\chi^i M_j(x)K_\chi^i\bmod p,\qquad K_\chi=\operatorname{diag}(1,\chi).
\]
For $t<e$ the coefficient of degree $t$ in $(B_{i,j})_{11}$ agrees with that of $U_j$ modulo $p^{e-t}$. For $t=0$ use the scalar vertical precision $e$, for $t=1$ the derivative precision at least $e-1$, and for $t=2<e$ use the displayed reduction. Consequently
\begin{equation}\label{cr:upper}
 (B_{i,j}(pY))_{11}\equiv U_j(pY)\pmod{p^e}.
\end{equation}
Define in $\mathbb F_p[Y]$ and $\mathbb F_p$, respectively,
\[
 P_{i,j}(Y)=\overline{p^{-\mu_j}(B_{i,j}(pY))_{11}},
 \qquad m_j=\overline{[X^e](M_j(X))_{12}}\quad(j>0).
\]
Then $\deg P_{i,j}\le\mu_j$. For $\mu_j<e$ the polynomial is nonzero and independent of $i$. For $\mu_j=e$ the polynomial may vanish but $m_j\ne0$. Indeed for every $j\in\mathcal Z$, $A(j-1)$ is a unit by invertibility of the scalar recurrence away from zero, and
\[
 -m_j A(j-1)=c^j/j^e\bmod p
\]
by the coefficient of $X^e$ in $\det M_j(X)=c^j X^e/(X+j)^e$. For a good digit $m_j$ is allowed to vanish.

\begin{theorem}[Exact minimum on a residue class]\label{cr:min}
Let $u_*$ be $1$ except in $(\gamma)$ at five where it is $2$. For any $i\ge0$ and $j\in\mathcal Z$,
\[
 {\displaystyle \min_{n\ge0}v_p A\big(p^i(j+pn)\big)
 =\min_{n\in\{0,u_*,p-1,j\}}v_p A\big(p^i(j+pn)\big)=\mu_j.}
\]
In any interval of $N$ digits in $\{1,\ldots,p-1\}$ all but at most $10N^{2/3}$ digits $n$ attain this minimum, uniformly in the choice of $i,j$.
\end{theorem}
\begin{proof}
The first row of $B_{i,j}(pY)$ is divisible by $p^{\mu_j}$. The remaining scalar column at height $i+1$ is integral. For a single digit $0\le n<p$ the reduction is
\begin{equation}\label{cr:minform}
 \frac{A(p^i(j+pn))}{p^{\mu_j}}\equiv
 P_{i,j}(n)A(n)+\mathbf 1_{\mu_j=e}\chi m_j n^e A(n-1)\pmod p ,
\end{equation}
by multiplying the first row by $B_{i+1,n}(0)e_1$ and using $\chi^{2i+1}=\chi$. The right side is a nonzero pair of polynomial weights, proving the interval assertion by Theorem~\ref{cr:line}. The three digits $0,u_*,p-1$ are distinct and good, using $A(2)=73$ in $(\gamma)$. For $\mu_j<e$ one of the three evaluations of the nonzero polynomial of degree at most two must be nonzero. For $\mu_j=e$ take $n=j$, so that only the nonzero second term remains.
\end{proof}

If $\mathcal Z\ne\varnothing$, the degree parameter of Theorem~\ref{wt:allth} is exactly $\sigma=\min_{j\in\mathcal Z}\mu_j$. Indeed through degree $e-1$ the affine or quadratic test is determined by the three good interpolation digits. In particular, for any one of the six cubic rows, $\sigma=3$ is equivalent to a nonempty set of vanishing digits with
\begin{equation}\label{cr:3}
 p^3\mid A(j),\, A(j+p u_*),\, A(j+p(p-1))\qquad
                             \text{for every }j\in\mathcal Z .
\end{equation}
These three conditions then hold after multiplying the indices by every $p^i$. They imply divisibility by $p^3$ throughout the corresponding residue classes, with exact valuation three at the repeated digit $j+pj$ at every height. This is a test using integer values only. It does not establish the existence of a prime with $\sigma=3$.

\subsection{An arbitrary word and a short witness for its minimum}

For a word $u$ of length $s$ with $0\le u<p^s$, use the row $W_{s,u}^{[b]}$ of \eqref{si:rows}. Define
\[
 \nu=\min\{v_{\rm G}(a_{s,u}^{[b]}),v_{\rm G}(b_{s,u}^{[b]})\},\qquad
 \mathfrak m=\min_{n\ge0}v_p A(p^b(u+p^sn)).
\]
Thus $\nu$ is the minimum valuation of the entries of the row, including the power $x^e$ when it is present. At $u=0$ take $\nu=0$. A potential cancellation when evaluating the two entries on the same adjacent scalar pair is precisely the obstruction to $\mathfrak m=\nu$.

\begin{theorem}[Short witnesses for arbitrary words]\label{ct:allwords}
For every homogeneous row with $p\nmid c$, every word and every height $b$, one has $\mathfrak m\ge\nu$. If $u>0$ then $\nu\le e(s-v_p(u))$. If
\[
                 p\ge2\nu+e+3 ,
\]
every interval of $2\nu+e+2$ consecutive digits contained in $\{1,\ldots,p-1\}$ contains an $n$ at which $\mathfrak m=\nu$ is attained. In particular, whenever $p\ge 2h+e+1$, a test at any $2h+e$ consecutive positive digits in that range computes the minimum truncated at $h$. For any such interval $I$ one has
\[
 \min(h,\mathfrak m)=\min(h,\nu)
       =\min\big(\{h\}\cup\{v_p A(p^b(u+p^s n)):n\in I\}\big).
\]
The number of tests at prescribed precision is independent of both height and word length. For every fixed $h$, if $\nu<h$, the number of failures to attain $\nu$ in any interval of $N$ positive digits is $O_h(N^{2/3})$.
\end{theorem}

\begin{proof}
The lower bound follows from \eqref{si:integer}. For $u>0$ the matrix in \eqref{si:rows} is integral with determinant
\[
        c^{p^bu}\frac{p^{se}x^e}{(u+p^s x)^e}.
\]
The Gauss valuation of this determinant is $e(s-v_p(u))$. By expansion along its first row this is an upper bound on $\nu$. In particular that row is nonzero as a row of rational functions.

Divide the whole row by $p^\nu$ and reduce. Its two entries are polynomials $P_1,P_2$ of degrees at most $\nu$, since the original entries have degree-$j$ coefficient divisible by $p^j$. They are not both zero as polynomials. For $1\le n\le p-1$ the scalar residue is
\begin{equation}\label{ct:witness}
 p^{-\nu}A(p^b(u+p^s n))
 \equiv P_1(n)A(n)+\chi^{b+s}P_2(n)A(n-1)\pmod p .
\end{equation}
This uses \eqref{oo:conj} at height $b+s$. The final assertion follows immediately from Theorem~\ref{cr:line}. We give a separate argument for the explicit short interval.

Write $u_0$ for the degree of the gcd of the two polynomial weights on the right of \eqref{ct:witness}. Dividing it out gives primitive weights with maximum degree $d\le\nu-u_0$ and a primitive polynomial kernel vector $V$ of the same degree. For the polynomial step $B(x)$ of Theorem~\ref{cr:line} the determinant
\[
                G(x)=\det(B(x)V(x),V(x+1))
\]
will supply a degree bound. One small case may be handled first. If $p=5$ the short interval hypothesis forces $e=2$, $\nu=0$, and $I=\{1,2,3,4\}$. Then $P_2=0$, $P_1$ is a nonzero constant and $A(1)=b_0$ is a unit in every quadratic row, as required. Thus assume $p\ge7$. All homogeneous leading discriminants $s_0^2-4c$ have prime factors only among $2,3,5$ by \eqref{oo:table}. We claim $G\ne0$. In the case $G=0$, the one-step calculation leading to \eqref{cr:infty} needs only distinct eigenvalues and $e+2d<p$. It applies also to $d=0$ since the first two terms of a constant vector have second coefficient zero. To recall the contradiction, $BV=C V(x+1)$ would force $C=C_0(x+1)^e$, whereas the next coefficient divided by $C_0$ would have to be $e/2-d$, distinct from $e$.

If every value of \eqref{ct:witness} on the prescribed interval were zero, then every consecutive pair avoiding common roots would give a root of $G$, since both adjacent vectors are nonzero. There are at least
\[
         2\nu+e+1-2u_0\ \ge\ 2d+e+1
\]
such distinct pairs. This contradicts $\deg G\le2d+e$. Finally if $\nu\ge h$ all residues vanish to precision $h$, and if $\nu<h$ the witness bound applies with $2\nu+e+2\le2h+e$. This proves the truncated formula.
\end{proof}

\begin{corollary}[Complementary minima]\label{ct:mirror}
Let $b=0$. If $p\ge2h+e+1$ then the scalar minima on $u+p^s\mathbb Z_{\ge0}$ and $(p^s-1-u)+p^s\mathbb Z_{\ge0}$ agree after truncation at $h$. If $p\ge2es+e+3$ the minima agree without truncation.
\end{corollary}
\begin{proof}
Theorem~\ref{si:complement} gives equality of the two values of $\nu$. Apply Theorem~\ref{ct:allwords}, using $\nu\le es$ for the second assertion.
\end{proof}

Even outside this range one has an effective algorithm for the exact scalar minimum. The polynomial $F_{p^{b+s}-1}(x+1)$ is nonzero over $\Q$ by Theorem~\ref{nz:nonzero} at an auxiliary prime exceeding $p^{b+s}$. Thus the upper right entry of $M_{p^{b+s}}(x)$, which has numerator $-R(x)F_{p^{b+s}-1}(x+1)$ before reduction of the fraction, is a nonzero rational function. If the sequence on the progression vanished identically, its adjacent second entry would never vanish at positive indices because every positive recurrence step is invertible over $\Q$. The upper right entry would vanish identically by evaluation at infinitely many integer arguments. This contradiction proves finiteness of the minimum. For each successive precision test whether any continuation word is accepted as a nonzero scalar by the finite automaton of Theorem~\ref{os:auto}, with the low word $u$ prescribed and the extra height fixed. This is a reachability test on a finite directed graph, by allowing an arbitrary canonical positive high word and then applying the fixed low digits. Test $n=0$ separately. The first successful precision equals the exact minimum plus one. The short-witness theorem avoids this unrestricted search in its stated range.

\hito{Computational check.}
The independent program \texttt{countwitness.py} tests both results on the twelve homogeneous rows at $p=11,13,17,19$, taking $h=\lfloor(p-e-1)/2\rfloor$. It uses all $0\le u<p^s$ for $(b,s)=(0,2),(1,1)$. These are $12\,000$ cases, of which $1\,198$ give positive minima. It tests $138\,158$ short intervals. To obtain the row at $n=p^bu$, retain the two numerators of
\[
 \prod_{i=1}^n(i+p^2x)^e \, e_1^{\mathsf t}M_n(p^2x)
\]
through degree $h-1$ by the polynomial recurrence for $F_n$, with initial rows $(1,0)$ and $(Q(p^2x),-R(p^2x))$. The minimum of their coefficient valuations minus $e\lfloor n/p\rfloor$, truncated above at $h$, gives the predicted answer. Indeed $n<p^2$, so the denominator after removal of its content has unit constant term and integral coefficients. Terms of degree at least $h$ of the original row are already divisible by $p^h$. For comparison the scalar values are computed by exact integer division up through index $p^3-1$.

\subsection{A joint distribution over longer words}

Let $\theta_d=p^{-1}\#\{j:\mu_j=d\}$ for $1\le d\le e$, so that $\theta=\sum_d\theta_d$. Abbreviate $\theta_e$ by retaining its subscript. Choose $m$ uniformly in $p^s\le m<p^{s+1}$ and denote its digits, starting with the units position, by $d_0,\ldots,d_s$. Write
\[
 F_{b,m}(X)=U_{p^b m}(p^{b+s}X),\qquad
 Y(m)=\sum_{i=0}^{s-1}\mu_{d_i}.
\]
The leading digit is not included in $Y$.

\begin{theorem}[Weighted digit law]\label{cr:law}
Outside an event of probability
\begin{equation}\label{cr:error}
 O\big(\theta+s\theta^2+s\theta_e p^{-1/3}\big)
   =O(p^{-1/3}+s p^{-2/3}),
\end{equation}
the equalities
\[
 v_{\rm G}(F_{b,m})=v_p(A(p^bm))=Y(m)
\]
hold simultaneously for all heights $b\ge0$. Let $Z_1,\ldots,Z_e$ be independent Poisson variables of means $s\theta_1,\ldots,s\theta_e$ and put $Z=\sum_{d=1}^e d Z_d$. The joint law of the two valuations at any height differs from that of $(Z,Z)$ in total variation by at most the bound \eqref{cr:error}, with an absolute implied constant.
\end{theorem}

\begin{proof}
Discard words with a marked top digit, a mark in the first or last lower position, two lower marks at distance one or two, or a zero digit immediately adjacent to a lower mark. Here a mark is a digit in $\mathcal Z$. The first three exclusions cost $O(\theta+s\theta^2)$ by independence. The fourth costs $O(s\theta/p)$, absorbed since either $\theta=0$ or $\theta\ge1/p$.

Write the matrix product for $F_{b,m}$ in increasing order of lower positions, using
\[
 H_t=B_{b+t,d_t}(p y_t),\qquad
 y_t=\lfloor m/p^{t+1}\rfloor+p^{s-t-1}X,\qquad t<s .
\]
The final column is $B_{b+s,d_s}(X)e_1$. Zero digits give identity matrices. At each remaining mark in position $t$ use the disjoint three-position product
\[
 H_{t-1}H_tH_{t+1},\qquad
 l=d_{t-1},\quad j=d_t,\quad a'=d_{t+1},\quad i=b+t .
\]
Both $l,a'$ are positive good digits. The first column of the product is divisible by $p^{\mu_j}$ and the second column by $p^{\mu_j+1}$. In fact the product $H_{t-1}H_t$ already has all entries divisible by $p^{\mu_j}$ since the right column of $H_{t-1}$ is divisible by $p^e$ and the entire upper row of $H_t$ is divisible by $p^{\mu_j}$. The positive digit $a'$ supplies a further factor $p^e$ in the last column. This matrix argument allows an arbitrary incoming row, including one with a nonzero lower coordinate.

Divide the three-position product by $p^{\mu_j}$ and reduce. Because $t\le s-2$, $y_t$ reduces to $a'$ without $X$. Its upper left entry equals
\begin{align}
 &A(l)P_{i,j}(a')A(a')\notag\\
 &\quad+\mathbf1_{\mu_j=e}\chi
 \left(m_l j^e A(j-1) A(a')+A(l)m_j (a')^e A(a'-1)\right).
 \label{cr:triple}
\end{align}
Indeed the three terms are the paths staying in coordinate one and the two possible excursions into coordinate two, each excursion using a single right column. A path using both right columns has order at least $2e>\mu_j$. Conjugation contributes the indicated sign in both excursions. The right column of this divided product is zero after reduction. Every remaining ordinary lower digit preserves the first row up to a unit. Thus if every expression \eqref{cr:triple} is nonzero, the series after division by $p^{Y(m)}$ reduces to a nonzero constant times $U_{d_s}(X)$, which has unit constant term by the top exclusion.

Fix $j,l$. For $\mu_j<e$ there are at most $e-1$ exceptional good choices of $a'$, because $P_{i,j}$ is independent of $i$. For $\mu_j=e$ the second polynomial weight in \eqref{cr:triple} is nonzero. By Theorem~\ref{cr:line} at most $O(p^{2/3})$ digits $a'$ are exceptional for each $i$. There are at most $e+1$ different polynomials $P_{i,j}$ as $i$ varies, by Theorem~\ref{os:stable}, since the upper left entries stabilize modulo $p^{e+1}$ for $i\ge e$. Summing over positions, before conditioning on the other exclusions, gives the additional probability
$O(s\theta/p+s\theta_e p^{-1/3})$. Finally Theorem~\ref{fi:uniform} gives $\theta=O(p^{-1/3})$.

For the Poisson approximation replace the outcome at each lower position, either empty or a single mark with label $d$, by independent Poisson multiplicities of means $\theta_d$. The probability of no mark becomes $\exp(-\theta)$, the probability of one mark of type $d$ becomes $\theta_d\exp(-\theta)$, and all other outcomes together have probability $O(\theta^2)$. Thus the total variation cost at one site is $O(\theta^2)$. Couple the sites independently and use the union bound. The totals have the asserted laws and a further $O(s\theta^2)$ is absorbed by \eqref{cr:error}.
\end{proof}

In particular the approximation tends to equality in total variation when $s=o(p^{2/3})$. If $s\theta_d\to\lambda_d<\infty$ and $s=o(p^{2/3})$, the limiting probability generating function for either valuation is
\[
 \exp\left(\sum_{d=1}^e\lambda_d(z^d-1)\right).
\]
The sharper error in \eqref{cr:error} also permits arbitrarily sparse sets of vanishing digits with $s\theta$ bounded as $p\to\infty$, without imposing $s=o(p^{2/3})$ separately. These are implications for sequences of primes and lengths, without an assumption that any particular set of limiting intensities occurs.

\subsection{Leading constants for every singular cubic case}

For completeness we give the leading coefficient at fixed $p$ when the first-order count degenerates. This completes the counterpart of Theorem~\ref{si:quad} for the homogeneous cubics. In this subsection take $e=3$, $\mathcal Z\ne\varnothing$ and $\sigma=\min_{j\in\mathcal Z}\mu_j\ge2$. All formulas apply whether or not an example with $\sigma=3$ is ever found.

For $j\in\mathcal Z$, $l,a_1,\ldots,a_5\in\mathcal G$, set
\[
 y_0=\sum_{r=1}^{5}p^{r-1}a_r,\qquad
 y_1=\sum_{r=2}^{5}p^{r-2}a_r,
\]
\[
 F=e_1^{\mathsf t}B_{6,l}(p j+p^2 y_0)
     B_{7,j}(p y_0)B_{8,a_1}(p y_1)e_1\pmod {p^6}.
\]
For $\sigma\le t\le2\sigma-1$ let $w_t$ be the number of these seven-tuples with $v_p(F)=t$, divided by $g^7$. Define
\[
 W(z)=\sum_{t=\sigma}^{2\sigma-1}
 \left(w_t+\mathbf1_{t=3}\frac{|\mathcal Z|^2}{g^2}\right)z^t,\qquad
 v=\left\lfloor\frac{h-1}{\sigma}\right\rfloor,\qquad
 C_h=\sum_{a=0}^{h-1}[z^a]W(z)^v .
\]
All valuations being tested are below six. The large block indices in this finite formula can be handled by the stabilization in Theorem~\ref{os:stable}. For $h=1$ and generally for $v=0$ take $C_h=1$.

\begin{theorem}\label{cr:leading}
With the notation of Section~\ref{wt:sec} for the number of nonzero full series and scalars modulo $p^h$, uniformly in $b\ge0$,
\begin{align*}
 N_h(s;b)&=(p-1)g^s\bigg(\binom sv C_h+
                 O_{p,h}((s+1)^{v-1})\bigg),\\
 N_h^0(s;b)&=(g-1)g^s\bigg(\binom sv C_h+
                 O_{p,h}((s+1)^{v-1})\bigg).
\end{align*}
The errors are zero at $v=0$ and $C_h>0$ in all cases.
\end{theorem}
\begin{proof}
Use the lower digit matrices of Theorem~\ref{cr:law}. At a mark the transition staying in state one costs at least $\sigma$ by \eqref{cr:upper}. A transition ending in state two at any positive digit costs at least three. Digit zero contributes the identity. At a positive digit immediately followed by a zero the entire second column costs at least six, because $p y_t$ is then divisible by $p^2$.

Consider a path starting in state one, visiting the lower digits in increasing order. Charge one cost of $\sigma$ to each mark staying at one or ending at two. If a mark exits from two to one, use the cost of the preceding positive digit. If that digit was itself a mark, pair the two marks under the same cost if adjacent. If separated by zeros, the preceding cost is at least six and covers both separately. A preceding digit used this way ends at two and can furnish a cost to at most one exit. Thus runs of marks of lengths $r_1,\ldots,r_a$ require at least
$\sigma\sum_i\lceil r_i/2\rceil$ powers. For the scalar one may include a marked top in the same counting argument, since the upper left entry at zero has order at least $\sigma$ there and only exits to state one are used. For the full series its top column is integral. This proves the exact assertion when $v=0$.

For $v\ge1$ discard configurations with fewer than $v$ lower runs, any run within ten positions of either end, or two runs separated by fewer than ten intervening digits. Among the words satisfying the path bound the discarded number is $O_{p,h}(g^s(s+1)^{v-1})$, since run lengths are bounded and one starting position loses its free choice. We are left with exactly $v$ runs, each of length one or two. For a surviving scalar the top must then be good. For the series every positive top has Gauss order zero by Theorem~\ref{nz:nonzero}.

Work modulo $p^{\sigma(v+1)}$. Each run has a budget of at most $2\sigma-1\le5$, since all others require at least $\sigma$. Thus a pair must use a single excursion $1\to2\to1$ across the two marks. Its order is exactly three by the formula for $m_j$ and nonvanishing of the lower left entry at the second mark. Two separate charges already exceed its budget. For a singleton the possible paths are staying at one or using a single excursion across either immediate neighbor. A stretch of zeros between the entry and exit forces cost six at entry, and a stretch with a positive intermediate digit ending at two forces two costs of three. An additional excursion away from all marks costs three as well, exceeding the available slack. These facts also exclude an exit into the second top coordinate away from a run.

Consequently the sum of path contributions factors, to the required precision, as the product of independent local contributions, ordinary units and the top term. At a singleton the contribution is exactly the upper left entry of its three-factor product. If a neighbor is zero the same formula applies because its matrix is the identity. Theorem~\ref{os:stable} replaces the three consecutive heights by $6,7,8$ modulo $p^6$ by a common diagonal conjugation, invisible between $e_1^{\mathsf t}$ and $e_1$. The first two arguments agree with those defining $F$ modulo $p^6$ by the five reserved higher digits, and the last agrees modulo $p^5$. This suffices since the product of the first two blocks has its top row divisible by $p^\sigma$ by \eqref{cr:upper} and the $p^3$ bound for the right column of the first positive digit. This also holds when the initial neighbor is zero because its block is the identity. This proves the local test even if several paths of equal cost cancel. A local term of order at least $2\sigma$ precludes survival.

For a fixed ordered choice of run lengths there are $\binom sv+O_h((s+1)^{v-1})$ choices of starting positions satisfying the spacing conditions. After dividing counts by $g^s$, each pair contributes $|\mathcal Z|^2/g^2$ at order three and each singleton contributes $w_t$ at its tested order. The reserved positions are disjoint. Multiplying these weights and retaining sums of orders below $h$ gives $C_h$. If $\sigma=3$, the pair coefficient is positive. If $\sigma=2$, choose a mark of cost two. Its nonzero polynomial of degree at most two is detected on one of the three good digits used in Theorem~\ref{cr:min}, and off-diagonal terms cost at least three. Thus $w_2>0$. This proves positivity.
\end{proof}

\hito{Arithmetic checks.}
The program \texttt{critical.py} computes the integer recurrence with exact division and independently advances the shifted recurrence to order three at each single digit. Over $335$ row and prime pairs through $113$, it encounters $373$ marked digits, $16$ at maximal cost. It verifies $23941$ scalar comparisons and $12712$ three-position comparisons, including $878$ at maximal cost. The height parameter $i$ in \eqref{cr:minform} runs from zero through two for $p\le11$, through one for $13\le p\le23$, and only through zero thereafter. At positive $i$ the higher digit forms the top in the three-position check, and the central term is obtained from the two-digit scalar independently of the lower digit. These computations check the minimum and the local triple identity. They make no presumption that a cubic prime with $\sigma=3$ exists.

\section{The ramified tower at five and its limiting edge}\label{ram:section}
The row $(\eta)$ at five separates two issues that coincide in many
examples. The adjacent pair admits no meromorphic transfer of the
kind studied in \cite{I}. A particular normalized sequence of shifted
columns can still have a limit. We construct the limit directly
from the recurrence and then ask how often its Taylor coefficients
stay within a bounded range of valuations. This order of argument
keeps the ramified case independent of the transfer construction.

A change of variable of degree five gives a trace acting by $125$ on a linear direction and by a multiple of $5^5$ on the complementary quotient. Its first variation would give a height difference at order $4h+O(1)$. We rule out that order directly by combining a reflected ratio at neighboring indices with a uniform bound for its denominator-cleared numerator. In particular the proof needs no prior height estimate of slope five. A second variation gives a common leading factor for three columns. We then extend the correction to the entire series on its natural scale.

\subsection{Statement and normalization}

Work in $\mathcal R=\mathbb Z_5[T]/(T^3)$ and its fraction-scalar extension $\mathcal R[1/5]$. We use the minimum valuation of coefficients and interpret error terms in the corresponding lattice. Let
\[
 P(x)=(2x+1)(11x(x+1)+5),\qquad
 (n+1+z)^3U_{n+1}(z)=P(n+z)U_n(z)-125(n+z)^3U_{n-1}(z)
\]
with $U_{-1}=0$, $U_0=1$. Write $A(n)=U_n(0)$. Fix $m\ge1$,
$L=\lfloor\log_5 m\rfloor$, $z=5^L T$, $Z=m+z$. For $h\ge0$ let
\begin{align*}
 B_h&=125^{-h} U_{5^h m-1}(5^h z),\\
 D_h&=U_{5^{h+1}m}(5^{h+1}z)-U_{5^hm}(5^h z).
\end{align*}
Here the height of the difference is $r=h+1$. This local $D_h$ is the full truncated difference. Its linear coefficient is the scaled logarithmic difference.

\begin{theorem}[Ramified transfer for every seed]\label{ram:main}
There exists a single $\beta\in5^3\mathbb Z_5$ with $\beta/125\equiv2\bmod5$ such that the following holds. The sequence $B_h$ converges to $B_\infty$ and for every $h\ge0$,
\begin{align}
 B_h&=B_\infty+O(5^{h-2}),\label{ram:edge}\\
 5^{-5h}D_h&=\beta Z^2B_\infty+O(5^{h-2})
             =\beta Z^2 B_h+O(5^{h-2}).\label{ram:limit}
\end{align}
In particular, for $j=0,1,2$, if $d_j=v_5([T^j]Z^2B_h)$ and
$3+d_j<h-2$, then
\begin{equation}\label{ram:order}
 v_5([T^j]D_h)=5h+3+d_j.
\end{equation}
If $[T^j]Z^2 B_\infty$ is nonzero, this test succeeds for all sufficiently large $h$. No nonvanishing assumption is needed for the two convergence assertions.
\end{theorem}

\begin{corollary}[Sharp orders at the primitive seed]\label{ram:one}
At $m=1$ the three valuations at heights $r=1,2$ are respectively $(3,4,3)$ and $(7,8,7)$. At every height $r\ge3$ they are exactly
\[
 {\quad (5r-2,\ 5r-3,\ 5r-2).\quad}
\]
The scalar order at $r=2$ lies one digit below the eventual formula.
\end{corollary}

We will first work with seeds satisfying $U_b(5^L T)\in\mathcal R$ for $0\le b<m$. This is immediate at seed one and follows for all seeds from \eqref{oo:scale}. To separate the ramified results from any external congruence inputs we also prove the required integrality directly in Lemma~\ref{ram:digit}, using only the trace at seed one. As usual, a precision bound $O(5^j)$ in a lattice means membership in $5^j$ times that lattice, including for negative $j$.

\subsection{An exact algebraic correspondence}

Let $x,y$ be formal variables. Define
\[
 \Phi=x^5-y+\sum_{i=1}^4 x^i a_i(y),\qquad
 Q=x^4+\sum_{i=0}^3 x^i b_i(y),
\]
where the coefficients are
\begin{align*}
 a_1&=30y-125y^2,\\
 a_2&=-315y+3750y^2-15625y^3,\\
 a_3&=1300y-39375y^2+468750y^3-1953125y^4,\\
 a_4&=-1575y+162500y^2-4921875y^3+58593750y^4-244140625y^5,\\
 b_0&=5y+625y^2-15625y^3,\\
 b_1&=-115y-8750y^2+203125y^3,\\
 b_2&=800y+4375y^2+859375y^3-33203125y^4+244140625y^5,\\
 b_3&=a_4+125y.
\end{align*}
There is a unique $y=y(x)=x^5(1+O(x))$ on $\Phi=0$ because $\Phi_y(0,0)=-1$. On this branch put
\[
 S=-y\Phi_y,\qquad G=x\Phi_x,\qquad
 R=\frac{xQ}{S},\qquad E=\frac GS,\qquad
 \delta=Sx\partial_x+Gy\partial_y .
\]
Then $R=1+O(x)$, $E=5+O(x)$, $\delta\Phi=0$ and $\theta_x=x\,d/dx=\delta/S$, so $\theta_x y=E y$.

Write $F(x,u)=\sum_{n\ge0}U_n(u)x^n$. The recurrence gives the differential operator
\[
 \mathcal L_x=\sum_{i=0}^3 l_i(x)\theta_x^i,\qquad
 (l_0,l_1,l_2,l_3)=
 \big(125x^2-5x,\ 375x^2-21x,\ 375x^2-33x,\ 125x^2-22x+1\big),
\]
for which $\mathcal L_x(x^u F(x,u))=u^3x^u$. In particular, for $w^3=0$,
\begin{equation}\label{ram:pull}
 x^{5w} F(x,5w)= R\,y^{w} F(y,w).
\end{equation}

Here is a polynomial verification that also explains the normalization of the powers in this formula. For any test function $f(y)$ write
\[
 \theta_x^i(Rf(y))=S^{-1-2i}\sum_{j=0}^i N_{ij}\theta_y^j f(y).
\]
Starting with $N_{00}=xQ$ and using zero outside the triangular range, form
\[
 N_{i+1,j}=S\delta N_{ij}-(1+2i)N_{ij}\delta S+SG N_{i,j-1},
 \qquad H_j=\sum_{i=0}^3 l_i(x)S^{6-2i}N_{ij}.
\]
Differentiation gives exactly this rule. The four polynomial remainders are
\begin{equation}\label{ram:certificate}
 \operatorname{rem}_{x,\Phi}\big(l_3(y)H_j-l_j(y)H_3\big)=0
 \qquad(0\le j\le3).
\end{equation}
To reproduce the finite calculation, for $i=0,1,2$ form the next row by the displayed rule, reducing each product by replacing the largest power $x^d$, $d\ge5$, by
$x^{d-5}(y-\sum x^i a_i)$. Apply the same replacement to the four differences in \eqref{ram:certificate}. The accompanying \texttt{ram\_certificate.py} performs all operations in $\mathbb Z[y][x]$ with monic division. Reduction after each step is permitted since $\delta$ preserves the ideal. These identities give $\mathcal L_x(Rf)=H_3\mathcal L_y f/(S^7 l_3(y))$. Taking $f=y^w F(y,w)$ makes the result zero. After cancelling $x^{5w}$ the remaining solution has constant term one, since $(y/x^5)^w$ is expanded at one. The recurrence in the coefficient ring with $w^3=0$ determines that solution uniquely. This proves \eqref{ram:pull}.

\subsection{Taking the trace before estimating the error}

In the algebra with $\Phi=0$ put
\[
 H=-\sum_{i=1}^4 x^i a_i(y)/y,\qquad x^5=y(1+H).
\]
For a power series $f$ with nonnegative exponents define the unweighted and weighted operators
\begin{align}
 \mathcal U(f)&=[x^4]\operatorname{rem}_{x,\Phi}(Q f(x,y)),\\
 \mathcal U_X(f)&=\mathcal U\big(f(x)(1+H)^{-X}\big),\qquad
 (1+H)^{-X}=\sum_{d\ge0}\binom{-X}{d}H^d .\label{ram:trace}
\end{align}
The subscript $X$ denotes a parameter. The output variable $y$ may be renamed $x$ after applying the operator. The weight $i+5j$ of a monomial $x^i y^j$ never decreases under the replacement rule above. All monomials of $H$ have positive weight, so every output coefficient is a finite sum, polynomial in $X$.

For every integer $n\ge0$ and every $w$ with $w^3=0$ one has
\begin{equation}\label{ram:step}
 [x^{5n}]F(x,5w)f(x)
 =
 [y^n]F(y,w)\,\mathcal U_{n+w}(f).
\end{equation}
Indeed, \eqref{ram:pull} transforms the coefficient on the left into the residue of
\[
 F(y,w)y^{-n}f(x)(1+H)^{-(n+w)}R\,\frac{dx}{x}.
\]
There are five branches over $y$, with leading terms $\zeta y^{1/5}$ for the fifth roots of unity $\zeta$. These branches exist by inversion of $x(y/x^5)^{1/5}$, a series with linear coefficient one. On each branch $R\,dx/x=(Q/\Phi_x)\,dy/y$. Summing the five differential expressions preserves the original residue. Explicitly, each branch sends $dx/x$ to $\frac15dy/y$ plus a regular differential in the fractional parameter, while each $x^k dx/x$ with $k\ne0$ is an exact differential and has zero residue. Lagrange interpolation of the remainder of a polynomial $g$ at the five roots gives $\sum_{\Phi=0}g(x)/\Phi_x(x)=[x^4]\operatorname{rem}_{x,\Phi}(g)$. This is the equality of leading coefficients in the interpolation formula for a monic polynomial of degree five. Passage to the series in \eqref{ram:trace} is justified by the weight filtration. This proves \eqref{ram:step}, including the trace factor.

\subsection{A lattice and two distinct contractions}

For $k\ge1$ set $w_k=\max(k-2,0)$ and let $\mathcal B$ consist of series $\sum_{k\ge1}f_kx^k$ with $f_k\in5^{w_k}\mathbb Z_5$. This is a complete lattice with the infimum valuation $\inf_k(v_5(f_k)-w_k)$. We extend coefficients to $\mathcal R$ when necessary. Operator estimates are inclusions on the entire lattice, so apply coefficientwise to these extensions. Define
\[
 M(X)=125^{-1}\mathcal U_X\big|_{\mathcal B},\qquad M=M(0).
\]
All images of $x^k$ for $k>0$ have zero constant term because $Q(x,0)=x^4$ and $\Phi(x,0)=x^5$.

\begin{lemma}\label{ram:lattice}
The identities $\mathcal U(1)=1$ and $\mathcal U(x)=125y$ hold. Relative to the splitting into the linear monomial and all higher terms, one has
\[
 M=\begin{pmatrix}1&b\\0&C\end{pmatrix},
 \qquad v_5(b)\ge0,\quad v_5(C)\ge2 .
\]
For $X\in5^i\mathcal R$, $i\ge0$, write $M(X)=M+XJ(X)$. Then
\[
 v_5(J(X))\ge-1,\qquad v_5(J(X)-J(0))\ge i-1.
\]
Finally,
\begin{equation}\label{ram:VW}
 \mathcal U_X(1)=1+X V+X^2 W+X^3 H_X,\quad
 V\in 5^4\mathcal B,\quad W\in5^3\mathcal B,\quad H_X\in5^2\mathcal B
\end{equation}
where the lattice for $H_X$ is extended to $\mathcal R$.
\end{lemma}
\begin{proof}
The first identities follow from the leading coefficients of $Q$ and $b_3-a_4=125y$. For a monomial of weight $d$ the displayed arrays show that its coefficient has valuation at least $(d-4)/2$ in $Q$, at least $d/2$ in $H$ and at least $(d-5)/2$ in the replacement for $x^5$. Multiplication and repeated replacement therefore give
\begin{equation}\label{ram:basic}
 v_5([y^l]\mathcal U(x^k H^j))\ge\left\lceil(5l-k)/2\right\rceil,
 \qquad 0\le j\le 5l-k .
\end{equation}
For larger $j$ the coefficient vanishes by weight. With $k\ge2$ and $l\ge2$, the bound after weighting the basis of the source and target is
$\lceil(5l-k)/2\rceil+k-2-(l-2)$.
It is at least five except at $(k,l)=(2,2)$, where the coefficient of $y^2$ in $\mathcal U(x^2)$ is $240625$, divisible by $5^5$. At $l=1$, $k=2,3,4,5$ the four coefficients of $y$ are $-500,200,-25,1$. Multiplication by $5^{w_k}$ gives order at least three. These coefficients can be read by reducing $Qx^k$ modulo $\Phi$ and $y^3$ and are included in the polynomial certificate. Division by $125$ proves the asserted block bounds.

For derivatives in the parameter, put $d=5l-k\ge1$. Every coefficient of $\binom{-X}j$ has order at least $-v_5(j!)\ge-\lfloor(j-1)/4\rfloor$ for $j\ge1$. Thus each positive-degree coefficient in the parameter before division by $125$ has weighted order at least
\begin{equation}\label{ram:envelope}
 \left\lceil d/2\right\rceil-\lfloor(d-1)/4\rfloor+w_k-w_l.
\end{equation}
For $l=1$, $k\ge1$ this is at least two by inspection of $k=1,2,3,4$. For $l\ge2$ use $\lceil d/2\rceil-\lfloor(d-1)/4\rfloor\ge(d+1)/4$ and $w_k\ge k-2$, giving at least $(l+3k+1)/4$ and hence at least two. These estimates prove both inequalities for $J$, since the first derivative quotient has polynomial entries in $X$ and subtraction of its value at zero supplies another factor $X$. No convergence of an unrestricted series of operators is required. There are finitely many input or parameter indices in each output row.

For $k=0$ use $w_0=0$ in \eqref{ram:envelope}. For $l=1$ the lower bound is two, for $l=2$ it is three, and for $l\ge3$ it is at least $(l+9)/4\ge3$. At $l=1$ direct substitution of the five terms $j=1,\ldots,5$ gives
\[
 [y]V=625/2,\qquad [y]W=31125/2.
\]
For the linear coefficient use $[X]\binom{-X}j=(-1)^j/j$ instead. The resulting estimate for $l\ge2$ is
$\lceil5l/2\rceil-w_l-\lfloor\log_5(5l)\rfloor\ge4$.
Indeed it is four at $l=2$ and increases by at least zero at each step. This proves \eqref{ram:VW}.
\end{proof}

\subsection{A projected row and its first variation}

Define the integral idempotent $\Pi$ and the complementary part $D$ by
\[
 \Pi=\begin{pmatrix}1&b(1-C)^{-1}\\0&0\end{pmatrix},
 \qquad D=M-\Pi .
\]
Here $(1-C)^{-1}=\sum_{j\ge0}C^j$ exists by the two-digit contraction. Then
$\Pi M=M\Pi=\Pi$, $\Pi D=D\Pi=0$ and $v_5(D)\ge2$, since the upper right block of $D$ is $-bC(1-C)^{-1}$. Write $\Pi f=x\,\pi(f)$, so $\pi(x)=1$. The following rows are continuous maps from the extended lattice to $\mathcal R[1/5]$,
\begin{align*}
 \lambda_0(f)&=[x^m]F(x,z)f(x),\\
 \lambda_{i+1}&=\lambda_i M(5^i Z)\qquad(i\ge0).
\end{align*}
They have finite support at each finite stage. Iterating \eqref{ram:step} first for the edge and then for the difference gives
\begin{equation}\label{ram:lambda}
 B_h=\lambda_h(x),\qquad
 D_h=125^h\,\lambda_h\big(\mathcal U_{5^h Z}(1)-1\big).
\end{equation}
In particular the input to $\lambda_h$ in the second identity has zero constant term. The integrality at the initial scale gives $v_5(\lambda_0)\ge0$ for every seed. By Lemma~\ref{ram:lattice} only the first step can incur a further one-digit loss, whence
\[
 v_5(\lambda_i)\ge-1\qquad(i\ge0).
\]

We give all rates to track the first height at which the exact-order conclusion becomes effective. Write $\mathcal J_i=J(5^i Z)$, and $\mathcal J_*=J(0)$. The equation
\[
 \lambda_{i+1}\Pi-\lambda_i\Pi=5^i Z\lambda_i \mathcal J_i\Pi
\]
gives a limiting row $\lambda_\infty=\lambda_\infty\Pi$ with
\begin{equation}\label{ram:rate1}
 v_5(\lambda_i\Pi-\lambda_\infty)\ge i-2.
\end{equation}
This proves \eqref{ram:edge} because $\Pi x=x$. On the other summand,
\[
 \lambda_{i+1}(1-\Pi)=\lambda_i(1-\Pi)D+5^iZ\lambda_i \mathcal J_i(1-\Pi).
\]
Induction from $i=0$ gives $v_5(\lambda_i(1-\Pi))\ge i-3$ because the two terms at the next step have valuations at least $i-1$ and $i-2$. Thus
\begin{equation}\label{ram:rate2}
 v_5(\lambda_i-\lambda_\infty)\ge i-3,\qquad
 \lambda_\infty(f)=B_\infty\,\pi(f).
\end{equation}

Set $\mu_i=5^{-i}\lambda_i(1-\Pi)$. Its recurrence and candidate limit are
\begin{align*}
 \mu_{i+1}&=\mu_iD/5+(Z/5)\lambda_i \mathcal J_i(1-\Pi),\\
 \mu_\infty&=(Z/5)\lambda_\infty \mathcal J_*(1-\Pi)(1-D/5)^{-1}.
\end{align*}
Here $v_5(\mu_\infty)\ge-3$. The error in the forcing term has order at least $i-5$, by \eqref{ram:rate2} and $v_5(\mathcal J_i-\mathcal J_*)\ge i-1$. The operator $D/5$ contracts by at least one digit. Starting with $\mu_0-\mu_\infty$ of valuation at least $-3$, this gives
\begin{equation}\label{ram:rate3}
 v_5(\mu_i-\mu_\infty)\ge i-6 .
\end{equation}
In particular this limit is independent of a choice of subsequence.

\subsection{Cancellation of the first variation and evaluation of the constant}

By \eqref{ram:lambda} and \eqref{ram:VW},
\begin{equation}\label{ram:exp}
 5^{-5h}D_h
 =5^{-h} Z\lambda_h V+ Z^2\lambda_h W+
        5^h Z^3\lambda_h H_{5^h Z}.
\end{equation}
We first establish a bound that does not use any cancellation. Equations \eqref{ram:exp} and \eqref{ram:VW} give
\[
 v_5(D_h)\ge4h+2 \quad(h\ge0).
\]
For $h=0$ use $v_5(\lambda_0)\ge0$. For $h\ge1$ the three terms after multiplication by $5^{5h}$ have orders at least $4h+3,5h+2,6h+1$. It follows that $A_h^*=U_{5^h m}(5^h z)$ converges to $A_\infty^*$ in $\mathcal R$. In particular $A(5^h)\equiv5\bmod25$ for every $h$.

\begin{lemma}[Ramified digit bounds from the trace]\label{ram:digit}
The shifted series $U_b(5^L T)$ is integral coefficientwise whenever $0\le b<5^{L+1}$. Write $w=5^h$, $E_w(x)=U_{w-1}(wx)$ and $F_h(x)=U_w(wx)$. The single-block matrix $M_w(wx)$ is Gauss integral, and
\begin{equation}\label{ram:sharprank}
 \begin{aligned}
 v_5(E_w(-1))&\ge3h,& v_{\rm G}(E_w)&\ge3h-1,\\
 v_{\rm G}\left(U_{wm}(wu)-\prod_{i=0}^{m-1}F_h(u+i)\right)&\ge6h+1
 &&(m\ge1).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
We give an independent argument to make explicit which arithmetic facts about this row are needed. Up to this point the estimates with $m=1$ use only $\lambda_0(f)=f_1$. Thus $F_h(0)\equiv5\bmod25$ for every $h$ is available without any integrality assumption on longer products.

Write $J_h(x)=(1+x)^3 F_h(x)$, and in this proof abbreviate the entire single-block matrix by $C_h(x)$. The continuant reflection underlying \eqref{oo:pole} and \eqref{oo:upper} gives
\[
 J_h(-1-x)=-J_h(x),\qquad
 (C_h)_{12}=-125\,\frac{x^3}{(x+1)^3}E_w(-1-x).
\]
All possible poles on the disc come from the last step at $-1$, of order at most three, with no pole there in the bottom row. We prove simultaneously that $J_h$ is integral restricted with reduction $(2x+1)x(x+1)$, the first two estimates of \eqref{ram:sharprank} hold, and $C_h$ is Gauss integral. The case $h=0$ follows from the one-step matrix with $E_1=1$.

Suppose $h\ge1$ and put $d=w/5$. Multiply the five matrices $C_{h-1}(5x+i)$, $i=0,\ldots,4$, with the last on the left. Only $i=4$ can incur a loss, of at most three digits after multiplication by $(1+x)^3$. This follows by first clearing the pole at $-1$ in the matrix before substitution. A term in the top left entry that uses the second coordinate contains both off-diagonal entries, with total gain at least $6(h-1)+1$ before this loss. For $h\ge2$ such terms vanish modulo five after clearing. At $h=1$ each visit to the second coordinate uses two consecutive steps since the bottom right entry is zero. Two visits gain six digits. A single visit gains three digits and leaves at least one diagonal factor at $i=0,2,4$ with numerator divisible by five. This gives the fourth digit needed in this case.

The remaining product is
\[
 \frac{\prod_{i=0}^4 J_{h-1}(5x+i)}
 {125\prod_{i=1}^4(5x+i)^3}.
\]
Each factor at $i=0,2,4$ is divisible by five. Upon division by five their reductions, in this order, are $1+x$, $-\tfrac12(x+\tfrac12)$, $x$. For the first use $J_{h-1}(0)\equiv5\bmod25$ and the derivative of the reduction at zero. For the second use the exact zero at $-1/2$ from reflection and the derivative there, and for the last use reflection once more. The product of the two remaining numerators and the product of the four unit denominators both reduce to $-1$. Since $-1/2\equiv2\bmod5$, this gives precisely the required reduction for $J_h$.

It remains to bound $E_w$. Put $x'=5(x+1)-1$. The last $d$ steps start at $d x'$, so elimination of the first input using their determinant gives
\[
 E_w(x)=\frac{E_d(x')}{F_{h-1}(x')} F_h(x)
 +\frac{125^d(x'/(x'+1))^3}{F_{h-1}(x')}U_{w-d-1}(wx).
\]
The last input is integral restricted since it comes from the first four blocks. Reflection gives $v_{\rm G}(F_{h-1}(x'))=-2$, since $F_{h-1}(-5(x+1))$ has Gauss order one in the variable $x+1$ by its constant and integrality. At $x=-1$ the ratios $F_h(x)/F_{h-1}(x')$ and $125^d(x'/(x'+1))^3/F_{h-1}(x')$ tend to $5^3F_h(0)/F_{h-1}(0)$ and $125^d/F_{h-1}(0)$ respectively. For $h\ge2$ these orders are $3$ and $3d-1\ge3h$. The base value at $h=1$ is $E_5(-1)=1841544125/1728$ by the recurrence. This proves the induction on evaluation at $-1$.

Since $E_d$ is regular on the closed disc, its shifted expansion at $-1$ retains the Gauss bound $3(h-1)-1$, and its constant has the extra digit. Substituting $x'$ gives order at least $3(h-1)$. The two terms in the elimination formula have Gauss orders at least $3h-1$ and $3d-1\ge3h-1$, also covering $h=1$. Thus both off-diagonal entries are integral. The determinant $125^w(x/(x+1))^3$ is integral in Gauss order and the first entry has Gauss order zero, so the last entry is integral as well. This completes the induction. In any product of $m$ translates, a contribution to the first entry that uses the second coordinate gains at least $(3h-1)+(3h-1+3)=6h+1$ digits. This proves the last estimate of \eqref{ram:sharprank}.

Finally decompose the first $b$ steps into blocks according to the digits of $b$, starting with its largest power of five. At digit $i$ the factors are $C_i(5^{L-i}T+c+j)$ with $5\mid c$ and $0\le j\le3$. The cleared matrices are integral restricted and the factors $1+5^{L-i}T+c+j$ have unit constant. All the Taylor coefficients are therefore integral.
\end{proof}

We may now use the preceding estimates at every seed.

Set $N=5^hm$. The trace formula also gives $\lambda_h(x^2)=125^{-h}U_{N-2}(5^h z)$, including the zero value for $N=1$. The last recurrence step reads
\[
 Z^3 A_h^*=P(5^h Z-1)B_h-125(5^h Z-1)^3\lambda_h(x^2).
\]
Using \eqref{ram:rate2} yields
\begin{equation}\label{ram:edgeid}
 Z^3 A_\infty^*=c_*B_\infty,\qquad
 c_*=-5+125\pi(x^2),\quad v_5(c_*)=1.
\end{equation}
Before any cancellation, multiplying \eqref{ram:exp} by $5^h$ therefore shows
\begin{equation}\label{ram:even}
 \lim_{h\to\infty}5^{-4h}D_h=a Z^4 A_\infty^*,
 \qquad a=\pi(V)/c_*.
\end{equation}

\begin{lemma}[Uniform bound for the reflected difference]\label{ram:weak}
Write $F_h(u)=U_{5^h}(5^h u)$, $J_h(u)=(1+u)^3 F_h(u)$. In the restricted series ring,
\[
 J_h\in\mathbb Z_5\langle u\rangle,\quad
 J_h(-1-u)=-J_h(u),\quad
 v_{\rm G}(J_{h+1}-J_h)\ge4h+2 .
\]
\end{lemma}
\begin{proof}
Integrality and reflection follow from Lemma~\ref{ram:digit}, the allowed poles and the reversal used in \eqref{oo:pole}. For the difference put $q=5^{h+1},B=4h+2$ and consider
\[
 R(u)=u^{-3}(F_{h+1}(u)-F_h(u)).
\]
Its principal coefficients at zero have order at least $B$ by the truncated comparison above. The same is true at $-1$ by reflection. At $-k/q$, $0<k<q$, put $j=v_5(k)$, $y=u+k/q$. The principal part of the upper function in $R$ before subtraction is that of
\[
 y^{-3} U_k(-qy)U_{q-k}(qy).
\]
The three required coefficients are integral by Lemma~\ref{ram:digit}. When $j>0$ the lower function has the corresponding coefficients with all indices and the scale divided by five. The two seeds $k/5^j,(q-k)/5^j$ have scale exponent at most $h+1-j$. Applying the three-coefficient bound for $D_{j-1}$ to each factor with this common scale gives order at least $4j-2$ for their differences. At $j=0$ the bound $4j-2$ also holds by integrality. In each Taylor degree $l\ge3$ a pole of order $d\ge1$ gains $(l+d)(h+1-j)$ digits on expansion at zero. Hence each nonintegral center contributes at precision at least $B$ in these degrees.

Removing both integral principal parts leaves a function with no poles on the disc. It is proper, and thus the sum of its remaining principal parts. It reduces modulo $5^B$ to a polynomial of degree at most two. Under $u\mapsto-1-u$ the function changes sign, as do the removed parts in sum. Projecting the polynomial to its odd part under this involution leaves $c(2u+1)$ for an integral $c$. Thus
\[
 F_{h+1}(u)-F_h(u)\equiv c u^3(2u+1)\pmod{5^B}
\]
in Gauss order, and also as Taylor expansions at zero and one since the possible integral pole is $-1$.

Apply \eqref{ram:sharprank} for $m=2$ at both heights. The error has order at least $6h+1$. For $h=0$ the product at the lower height even has error of order three by the explicit upper right entry. Thus the error has order at least $B$ in all cases. Its only possible integral poles are $-1,-2$, so the same precision holds in the expansion at zero. Since $D_h$ for seed two is zero through degree two modulo $5^B$, the linear coefficient in
$c F_h(u)(1+u)^3(2u+3)$ vanishes modulo $5^B$. The multiplier of $c$ in this coefficient reduces to $3$ because $F_h(0)\equiv0$ and $F'_h(0)\equiv1\bmod5$ by the comparison at seed one and the initial recurrence. Consequently $c\equiv0\bmod5^B$. Multiplying by $(1+u)^3$ proves the claim.
\end{proof}

\begin{lemma}[Even weights disappear under reflection]\label{ram:parity}
Suppose a continuous function $P_*$ on $\mathbb Z_5$ satisfies
\[
 \lim_{h\to\infty}5^{-4h}
      \left(A(5^{h+1}m)-A(5^hm)\right)=P_*(m)A_\infty^*(0)
 \quad(m\ge1),
\]
where the limit on the right is taken at the same seed. Then $P_*(0)=0$ and $P_*(1)=-P_*(-1)$. In particular a pure positive even power times a constant can occur only with zero constant.
\end{lemma}
\begin{proof}
For fixed $m$ the estimate \eqref{ram:sharprank} can be evaluated at zero with a loss bounded in terms of $m$ alone. Indeed, the only poles in the disc lie at $-1,\ldots,-m$, each of order at most three. Multiplication by $\prod_{i=1}^m(u+i)^3$ preserves the Gauss order, then evaluation costs at most $3v_5(m!)$ on division. Consequently, writing $L_h(m)=A(5^hm)$,
\[
 L_h(m)=L_h(m-1)F_h(m-1)+O_m(5^{6h+1}).
\]
Here $F_h(m-1)$ remains bounded by Lemma~\ref{ram:weak}.

For $m=5^l$ with $l\ge1$ fixed, the limit of $L_h(m)$ equals that of $L_h(1)$ and is nonzero modulo $25$. The product formula with the stronger error implies that $F_h(m-1)$ and $L_h(m-1)$ have nonzero limits. Here convergence of $F_h(m-1)$ follows from Lemma~\ref{ram:weak}. Dividing the two successive product formulas, now with error $O_m(5^{6h+1})$, shows that
\[
 R_h(x)=\frac{J_{h+1}(x)-J_h(x)}{5^{4h}J_h(x)}
 \quad\text{satisfies}\quad
 \lim_h R_h(m-1)=P_*(m)-P_*(m-1).
\]
At zero $\lim_h R_h(0)=P_*(1)$. The ratio is invariant under $x\mapsto-1-x$. Both the numerator after removing $5^{4h}$ and the denominator have integral restricted coefficients uniformly in $h$. The denominator at zero has valuation one, and so does the denominator at $-5^l$ for $l\ge2$. Therefore
\[
 v_5(R_h(m-1)-R_h(0))=v_5(R_h(-5^l)-R_h(0))\ge l-2.
\]
First let $h$ and then $l$ tend to infinity. This proves $P_*(1)=P_*(0)-P_*(-1)$. Also $L_h(5^l)=L_{h+l}(1)$ gives $P_*(5^l)=5^{4l}P_*(1)$ since the common limit is nonzero, whence $P_*(0)=0$.
\end{proof}

Applying the lemma to $P_*(x)=a x^4$ from \eqref{ram:even} gives $a=0$, hence $\Pi V=0$.

Direct evaluation at $m=1$ gives
\begin{equation}\label{ram:fourth}
 5 B_4\equiv20+4T+17T^2\pmod{25}.
\end{equation}
A finite algorithm is given below. By \eqref{ram:rate1}, $B_\infty$ at $T=0$ is $4\bmod5$. This calculation will calibrate the quadratic contribution.

We can now use $5^{-h}\lambda_h V=\mu_h V$. The errors in replacing the first two terms of \eqref{ram:exp} by their limits have order at least $h-2$ and $h$, respectively, by \eqref{ram:rate3}, \eqref{ram:rate2} and the valuations of $V,W$. The last term has order at least $h+1$. Substitution gives \eqref{ram:limit} with the single scalar
\begin{equation}\label{ram:beta}
 \beta=\pi(W)+\tfrac15\,\pi\!\left(
      \mathcal J_*(1-\Pi)(1-D/5)^{-1}V\right).
\end{equation}
At this point the formula gives $v_5(\beta)\ge2$. That bound already permits replacement of $B_\infty$ by $B_h$ in \eqref{ram:limit}. The limit formula at $m=1$, $T=0$, $h=6$ has error in $5^4\mathbb Z_5$. Direct calculation gives
\[
 \frac{A(5^7)-A(5^6)}{5^{33}}\equiv3\pmod5 .
\]
Since $B_\infty(0)\equiv4\bmod5$, it follows that $\beta/125\equiv3/4\equiv2\bmod5$. This proves the exact valuation of $\beta$. Taking a coefficient in \eqref{ram:limit} now gives \eqref{ram:order} by strict separation from the error. If the limiting coefficient is nonzero then \eqref{ram:edge} eventually fixes its valuation, proving the final assertion of Theorem~\ref{ram:main}.

The same formulas give a finite algorithm for $\beta$ to every required precision. For $k\ge1$ take $m=1,T=0$ and $h\ge k+2$, with $h\ge3$. Then $B_h$ is a unit, and
\[
 \beta\equiv\frac{A(5^{h+1})-A(5^h)}{5^{5h}B_h}\pmod{5^k}.
\]
This may be expensive as an algorithm. It needs no spectral diagonalization and does not require formulas for the entries of $\Pi$.

\subsection{Sharp orders, finite certificates and limitations}

At the primitive seed, \eqref{ram:fourth} and \eqref{ram:edge} give
\[
 5(1+T)^2B_\infty\equiv20+19T+20T^2\pmod{25}.
\]
Thus the three coefficient valuations of $(1+T)^2 B_\infty$ are $0,-1,0$. The error in \eqref{ram:limit} has order at least four for $h\ge6$. This proves the asserted valuations of Corollary~\ref{ram:one} at all $r\ge7$. The remaining cases and the calibration of $\beta$ are recorded in the table. Each digit in the right column is computed after removing the individual order in the middle column.
\[
\begin{array}{c|c|c}
 r&\text{orders of the differences}&\text{leading digits modulo five}\\\hline
 1&(3,4,3)&(4,4,3)\\
 2&(7,8,7)&(2,2,3)\\
 3&(13,12,13)&(3,3,1)\\
 4&(18,17,18)&(3,3,3)\\
 5&(23,22,23)&(3,3,3)\\
 6&(28,27,28)&(3,3,3)\\
 7&33\ \text{(scalar)}&3\ \text{(scalar)}
\end{array}
\]

We specify exact integer reproduction of the table and \eqref{ram:fourth}. For an endpoint $n$ and argument $aT$, start with $u_{-1}=0,u_0=d_0=1$ and iterate in the truncated ring
\begin{align*}
 u_{k+1}&=P(k+aT)u_k-125(k+aT)^6u_{k-1},\\
 d_{k+1}&=(k+1+aT)^3d_k.
\end{align*}
Then $u_k=d_k U_k(aT)$ by induction. Set $b=3\sum_{j\ge1}\lfloor n/5^j\rfloor$. For output precision $d$ use modulus $5^{b+d}$ throughout. At the end both polynomials are divisible by $5^b$ coefficientwise in the computations reported, as also checked in the script. The constant coefficient of $d_n/5^b$ is a unit. After division by $5^b$ invert this polynomial modulo $(5^d,T^3)$. For the table take $d=5h+5$, the two indices $5^{h+1},5^h$, and $a$ equal to the index, retaining only scalars for $h=6$. For \eqref{ram:fourth} take $n=624$, $a=625$, $d=15$ and divide the result by $5^{11}$ before reducing modulo $25$. The file \texttt{ram\_digits.py} gives the complete finite calculation in integer arithmetic. The larger-height conclusion was deduced from the error estimate.

For any seed and coefficient, \eqref{ram:limit} also gives a finite test without a nonvanishing promise. At $h\ge k+2$, the normalized difference modulo $5^k$ is determined by $\beta Z^2B_h$, and the same residue persists at all larger heights. Thus one can decide each fixed threshold at all heights using only the initial range and that one residue. This does not decide in finite time whether an arbitrary limiting edge coefficient vanishes identically. The modulus $T^3$ is also essential to the argument, because the inhomogeneous term of the shifted differential equation begins precisely in degree three.

\subsection{Elimination of the edge and a scalar sharpness criterion}

The projection just proved has a further consequence. Both edge powers $x$ and $x^2$ occur in the upper recurrence. Their images in the limiting row are dependent. This eliminates the apparently separate constant $B_\infty$ from the defect formula.

\begin{theorem}[One scalar for all three columns]\label{ram:scalar}
Let $A_h^*=U_{5^h m}(5^h z)$ in the truncated ring. There is a constant
$\gamma\in25\mathbb Z_5$, independent of the seed, with $\gamma/25\equiv3\bmod5$, for which
\begin{equation}\label{ram:product}
 {\quad
 5^{-5h}D_h\equiv\gamma (m+z)^5 A_h^*
                       \pmod{5^{h-2}} .\quad}
\end{equation}
The same formula holds with $A_\infty^*=\lim_i A_i^*$ in place of $A_h^*$.
\end{theorem}
\begin{proof}
Equation \eqref{ram:edgeid} eliminates $B_\infty$ in \eqref{ram:limit}, giving the asserted formula with $A_\infty^*$ for $\gamma=\beta/c_*$. The valuation and first digit follow from $c_*/5\equiv-1\bmod5$ and $\beta/125\equiv2\bmod5$. Replacing the limit by $A_h^*$ costs no precision since $A_\infty^*-A_h^*$ has order at least $4h+2$ by summing the weak estimates. The formula uses no inversion of $Z$ or of a holomorphic coefficient.
\end{proof}

\section{Ramification at five and a hypergeometric limit for every seed}\label{et:sec}

We now pass from three Taylor coefficients to all orders at the natural scale. The rank degeneration restricts the divisor of the limit. Its three numerator zeros at seed one are $-1/6,-1/2,-5/6$. This yields a factorial model and a digit formula also in the case of cancellation between two terms of the same order.

\subsection{Conventions and inputs}

In this section $v=v_5$, $v(0)=+\infty$ and
\[
 P(x)=(2x+1)(11x(x+1)+5),\qquad
 (n+1+z)^3U_{n+1}(z)=P(n+z)U_n(z)-125(n+z)^3U_{n-1}(z),
\]
with $U_{-1}=0,\ U_0=1$. For $m\ge1$, $h\ge0$, $r\ge1$ define
\begin{align*}
 A(n)&=U_n(0),&
 A_{h,m}(t)&=U_{5^h m}(5^h t),&
 F_h(t)&=A_{h,1}(t),\\
 D_{r,m}(t)&=A_{r,m}(t)-A_{r-1,m}(t),&
 W_m(t)&=(m+t)^5-t^5,&
 s&=\lfloor\log_5 m\rfloor .
\end{align*}
We use $t=5^sX$. In particular $D_{r,m}(5^sX)$ through degree two coincides with $D_{r-1}$ of Section~\ref{ram:section} on identifying $T=X$. By \eqref{ram:sharprank},
\begin{equation}\label{et:rank}
 v_{\rm G}\left(A_{h,m}(t)-\prod_{i=0}^{m-1}F_h(t+i)\right)\ge 6h+1 .
\end{equation}

\begin{theorem}[All orders at the natural scale]\label{et:strong}
For every $r,m\ge1$ and the constant $\gamma$ of Theorem~\ref{ram:scalar},
\begin{equation}\label{et:lead}
 D_{r,m}(t)\equiv\gamma\,5^{5(r-1)} W_m(t)A_{r-1,m}(t)
                                    \pmod {5^{6r-8}} .
\end{equation}
This holds in unscaled rational Gauss valuation and coefficientwise at $t=5^s X$. In particular both valuations of $D_{r,m}$ are at least $5r-3$ for $r\ge5$.
\end{theorem}
\begin{proof}
Put $q=5^r$, $P_0=q/5$, $b_r=\gamma P_0^5$, $B_r=6r-8$ and
\[
 V_m(u)=u^{-3}\left(A_{r,m}(u)-(1+b_rW_m(u))A_{r-1,m}(u)\right).
\]
By \eqref{ram:product} the first three coefficients of the parenthesis have the required precision at the natural scale, since $W_m(t)\equiv (m+t)^5\bmod t^3$. The rational Gauss orders of the two uncorrected terms are nonnegative by multiplication of the Gauss integral single blocks of Lemma~\ref{ram:digit}. Thus $r=1$ is automatic.

We start with $m=1$. Reflection changes the sign of $V_1$ under $u\mapsto-1-u$ since $W_1$ is unchanged. At the two integral centers the principal parts have order at least $B_r$ by the three-coefficient comparison. At $-k/q$, $0<k<q$, put $a=v_5(k)$ and $y=u+k/q$. For $a\ge1$ the two shorter seeds $K=k/5^a$ and $K'=(q-k)/5^a$ have natural scale exponent at most $r-a$. By \eqref{oo:pole}, the numerator of the upper principal part in the coordinate $y$ is $U_k(-qy)U_{q-k}(qy)$ through degree two. Compare each factor at height $a$ with its lower counterpart, using \eqref{ram:product} at common local arguments $\mp5^{r-a}y$. The product of the two corrections has order at least $10a-6\ge B_a$. Their sum is
\[
 b_a\big((K-5^{r-a}y)^5+(K'+5^{r-a}y)^5\big)=b_r W_1(u)
\]
because $b_a5^{5(r-a)}=b_r$. All principal coefficients here therefore have order at least $B_a$. At $a=0$ only an upper pole contributes, and integrality suffices. On expansion at zero every nonintegral pole gains at least $(l+1)(r-a)$ in degree $l$, at least $6(r-a)$ for $l\ge5$.

The polynomial part of $V_1$ at infinity has degree at most one, since $W_1$ has degree four. After removal of both integral principal parts we consequently obtain, modulo $5^{B_r}$, a polynomial of degree at most four. Taking its odd part under the reflection as in Lemma~\ref{ram:weak} leaves
\[
 F_r(u)-(1+b_r W_1(u))F_{r-1}(u)\equiv u^3Y(u)\pmod{5^{B_r}},
 \qquad Y(u)=c(2u+1)+d(2u+1)^3
\]
with $c,d\in\mathbb Z_5$. This comparison holds also on Taylor expansion at zero and at one.

For $m=2$ the product formula \eqref{et:rank} at both heights is valid to precision at least $6r-5$, also in the Taylor expansion at zero since $-1,-2$ are units. Use $W_1(u)+W_1(u+1)=W_2(u)$ and $v(b_r^2)=10r-6\ge B_r$. In the corrected product the first factor has discrepancy divisible by $u^3$ modulo $5^{B_r}$. By the three-coefficient comparison at seed two the coefficients of degrees one and two of
\[
 (1+b_r W_1(u))F_{r-1}(u)(u+1)^3Y(u+1)
\]
are zero modulo $5^{B_r}$. Modulo five the first two factors have product $u+O(u^3)$ from the recurrence at height zero and the weak estimates. The constant and linear coefficients of $(u+1)^3Y(u+1)$ are $3c+27d$ and $11c+135d$. Their determinant is $108$, a unit, so $c,d$ vanish at this precision.

The identity $\sum_{i=0}^{m-1}W_1(u+i)=W_m(u)$ and \eqref{et:rank} give $v_{\rm G}(V_m)\ge B_r$ at every seed. We justify the change to Taylor coefficients because several of its poles can lie in the same residue class. At each center $-i$, $0\le i\le m$, write $y=u+i$. The principal part of $u^{-3}A_{h,m}(u)$ is that of
\[
 y^{-3} A_{h,i}(-y) A_{h,m-i}(y)
\]
by \eqref{oo:pole}, with the empty block equal to one. Apply the three-coefficient estimate to each factor at common scale $5^s$. Their multipliers combine by $W_i(-y)+W_{m-i}(y)=W_m(u)$. Thus the coefficient of $y^{j-3}$ in $V_m$ has order at least $B_r-js$ for $j=0,1,2$. Removing all these parts leaves Gauss order at least $B_r-2s$ and no poles on the closed disc. The Taylor coefficients therefore retain this bound. Multiplication by $u^3$ and substitution $u=5^sX$ give at least $3s$ more digits. For the subtracted terms with $i>0$,
\[
 u^3(u+i)^{j-3}\big|_{u=5^sX}
 =5^{3s}i^{j-3}X^3(1+(5^s/i)X)^{j-3}
\]
has order at least $js$, since $v(i)\le s$. At zero the corresponding factor is just $u^j$. This proves \eqref{et:lead} at both precisions. Finally $\min(B_r,5r-3)=5r-3$ for $r\ge5$.
\end{proof}

\subsection{The norm identity on a disc}

Put
\[
 B(x)=\frac{(x+1/6)(x+1/2)(x+5/6)}{(1+x)^3},
 \qquad
 H_m(t)=\prod_{i=0}^{m-1} B(t+i),\qquad H_0=1.
\]
Write $\omega(2)$ for the unique fourth root of unity in $\mathbb Z_5$ reducing to $2$.

\begin{theorem}[Exact limit and scalar valuation]\label{et:main}
There is a unit $V\in\mathbb Z_5\langle t\rangle^\times$, with $V\equiv2\bmod 5$, such that
\begin{equation}\label{et:limit}
 A_{\infty,m}(t):=\lim_{h\to\infty} A_{h,m}(t)
 =H_m(t)\prod_{i=0}^{m-1}V(t+i)
 =\omega(2)^m\lim_{h\to\infty} H_{5^h m}(5^h t).
\end{equation}
These limits hold after clearing $\prod_{i=1}^m(t+i)^3$ in the restricted series algebra, and in Taylor coefficients at zero. In particular, for all $m\ge1$,
\begin{align}
 A_{\infty,m}(0)&=\omega(2)^m\lim_{h\to\infty}
 \frac{(6\cdot5^h m)!}{1728^{5^h m}(3\cdot5^h m)!((5^h m)!)^3}\ne0,\label{et:fact}\\
 d(m):=v(A_{\infty,m}(0))
 &=\sum_{\ell\ge1}\left(
 \left\lfloor\frac{6m}{5^\ell}\right\rfloor-
 \left\lfloor\frac{3m}{5^\ell}\right\rfloor-
 3\left\lfloor\frac{m}{5^\ell}\right\rfloor\right).\label{et:dm}
\end{align}
\end{theorem}

\begin{proof}
The poles of $A_{h,m}$ in the closed unit disc are among $-1,\ldots,-m$, with orders at most three, by the recurrence denominator $\prod_{k=1}^{5^h m}(k+5^h t)^3$. All inverse factors for poles outside the disc belong to the restricted series algebra after a constant normalization. Thus the Gauss bound for the differences proves convergence after clearing the indicated denominator. Taylor expansion at zero follows by division by a fixed polynomial nonzero at zero. Write $F=A_{\infty,1}$. Taking the limit in \eqref{et:rank} proves
\begin{equation}\label{et:norm}
 A_{\infty,m}(t)=\prod_{i=0}^{m-1}F(t+i),
 \qquad
 F(x)=\prod_{i=0}^4F(5x+i).
\end{equation}
For the second identity, $A_{h,5}(5x)=F_{h+1}(x)$ exactly. The substitution $t=5x$ is continuous on the cleared numerators, and their fixed denominator remains a nonzero polynomial. This justifies the substitution even for the factor with $i=4$.

Set $J(x)=(1+x)^3 F(x)$. By Lemma~\ref{ram:weak} at $m=1$,
\[
 J\in\mathbb Z_5\langle x\rangle,\qquad
 J\equiv P(x)\equiv (2x+1)x(x+1)\pmod5.
\]
The reduction has three distinct simple roots. Each lifts by successive linear correction to a unique root in its residue disc. Division by $x-\alpha$ at a lifted root preserves the restricted integral algebra, since $(x^j-\alpha^j)/(x-\alpha)$ has integral coefficients for every $j$. The quotient after the three divisions reduces to $2$ and is therefore a unit.

Reflection gives $J(-1-x)=-J(x)$. For clarity, clearing the recurrence denominator in $U_n(z)$ gives a continuant with diagonal $P(z+j)$, $0\le j<n$, and products $125(z+j)^6$ on the adjacent off-diagonals, $1\le j<n$. This follows by expanding at the last row. Reversing the order under $z\mapsto-n-z$ negates every diagonal and preserves the adjacent products, so the continuant gains sign $(-1)^n$. The denominator transforms with factor $(-1)^{3n}(z/(n+z))^3$. This yields the asserted reflection on taking $n=5^h$, $z=5^h x$, and passing to the limit.
Consequently the three roots of $J$ are $\rho,-1/2,-1-\rho$, where $\rho\in5\mathbb Z_5$. Since $F(0)\equiv5\bmod25$ and $J'(0)\equiv1\bmod5$, one has $\rho\equiv-5\bmod25$.

In the norm identity clear denominators and cancel $(1+x)^3$. This gives
\[
 5^3 J(x)\prod_{i=1}^4(5x+i)^3=\prod_{i=0}^4 J(5x+i).
\]
At $x=\rho/5$ the right side is zero. Each $5x+i$ on the left is a unit, hence $\rho/5$ is a root of $J$. Its residue is $-1$, so $\rho/5=-1-\rho$, proving $\rho=-5/6$. This gives $F=B V$ and the first identity in \eqref{et:limit}.

To identify the unit also, write
\[
 G(x)=\frac{\prod_{i=0}^4 B(5x+i)}{B(x)},\qquad
 (\mathcal N f)(x)=\prod_{i=0}^4 f(5x+i).
\]
For each $a\in\{1/6,1/2,5/6\}$ remove the unique factor $5x+i+a$ with $i+a\equiv0\bmod5$. The three new offsets $(i+a)/5$ are the same set in reverse order. The denominator supplies three copies of $5(x+1)$. Cancellation leaves $G$ integral and congruent to $1$ modulo five, as each remaining residue list runs through the four nonzero classes. The equation for $V$ is
$V=G\mathcal N V$.

If $f=1+5^j g$ with $g$ integral restricted and $j\ge1$, then
$\mathcal N f\equiv1+5^j\sum_{i=0}^4 g(i)\bmod 5^{j+1}$. The result is constant at that precision. A second application gives $\mathcal N^2 f\equiv1\bmod5^{j+1}$. Hence $\mathcal N^h V\to\omega(2)$, by applying this argument to $V/\omega(2)$ and using $\omega(2)^5=\omega(2)$. Iterating $F=\mathcal N F$ and taking products of translates gives the last equality of \eqref{et:limit}. The unit factor at finite $h$ is $\prod_{i=0}^{m-1}(\mathcal N^h V)(t+i)$ and its inverse converges in the restricted algebra, so the same cleared convergence holds for the hypergeometric products.

Finally $\prod_{i<m}(6i+1)(6i+3)(6i+5)$ is the product of all positive odd integers below $6m$. Removing the even factors in $(6m)!$ gives $H_m(0)=(6m)!/(1728^m(3m)!(m!)^3)$. The unit factors preserve its valuation. Counting multiples of $5^\ell$ in the three factorials proves \eqref{et:dm}.
\end{proof}

\begin{remark}
The identity concerns the height limit. The finite integer $A(m)$ can have a different order. For example the recurrence gives $v(A(313))=7$, while \eqref{et:dm} gives $8$. The first line of \eqref{et:limit} also gives an error estimate for replacing $A_{\infty,m}(0)$ by the twisted factorial expression at height $h$. The relative error has order at least $1+\lfloor h/2\rfloor$ by the two applications of $\mathcal N$ in the proof.
\end{remark}

\subsection{An explicit valuation for each of the first three columns}

Define
\[
 a=\lfloor\log_5(6m)\rfloor,\quad
 D=5^a,\quad E=D/5,\quad
 b=\lfloor6m/D\rfloor,\quad c=\lfloor6m/E\rfloor .
\]
Here $a\ge1$, $1\le b\le4$, $v(m)\le a-1$. The letters $a,b,c,D,E$ in this subsection are local. Use the following integers
\begin{equation}\label{et:kappa}
 \kappa_0=0,\qquad \kappa_1=-a,\qquad
 \kappa_2=
 \begin{cases}
 -2a,& b\ge3,\\
 -2a+1,& b\le2,\ c\ne6,\\
 -2(a-1),&m=E,\\
 -2(a-1)-1+\min(3,\lambda),&c=6,\ m>E ,
 \end{cases}
\end{equation}
where in the last case $n=m-E$ satisfies $0<n<E/6$ and
$\lambda=a-1-\lfloor\log_5(6n)\rfloor\ge1$.

\begin{theorem}[Three nonzero limits]\label{et:jets}
For $j=0,1,2$ and every $l\ge0$ put
\[
 \theta_j(m,l)=5v(m)+d(m)+jl+\kappa_j .
\]
Then
\begin{equation}\label{et:val}
 v\left([T^j]W_m(5^l T) A_{\infty,m}(5^l T)\right)=\theta_j(m,l).
\end{equation}
In particular at the natural scale one has
\[
 {\quad
 v\left([T^j]D_{r,m}(5^s T)\right)=5r-3+\theta_j(m,s)
 \quad\text{whenever } r\ge 6+\theta_j(m,s).\quad}
\]
At scale $l$ the exact order on the right changes to $5r-3+\theta_j(m,l)$ with the same sufficient height $6+\theta_j(m,s)$. For the scalar alone, $r\ge d(m)+6+5v(m)$ suffices. All these bounds can also be applied to $m/5^u$ at height $r+u$ if $u=v(m)$, decreasing the scale exponent by $u$.
\end{theorem}

\begin{proof}
Divide the expression on the left of \eqref{et:val} before coefficient extraction by $m^5 A_{\infty,m}(0)$, and initially use the unscaled variable $t$. The resulting series is
\begin{equation}\label{et:normalized}
 \left((1+t/m)^5-(t/m)^5\right)
 \frac{\prod_{\substack{1\le j<6m\\j\ \mathrm{odd}}}(1+6t/j)}
 {\prod_{i=1}^m(1+t/i)^3}
 \prod_{i=0}^{m-1}\frac{V(i+t)}{V(i)}.
\end{equation}
In indexing odd integers we may include the endpoint $6m$, which is even. The last product reduces to one. At $t=D Y$ every denominator factor has order zero and reduces to one. The only numerator factors surviving reduction have odd indices $D$ and, when $b\ge3$, $3D$. The fifth-power difference also reduces to one. Thus the reduction is $1+6Y$ or $(1+6Y)(1+2Y)$. This proves the assertion for $j=0,1$ and for $j=2$ when $b\ge3$. In particular the leading digit of the normalized linear coefficient after multiplication by $D$ is $1$ or $3$.

Suppose $b\le2$ and take $t=E Y$. After removing the factor $1+(6/5)Y$, all the remaining factors give an integral series $R(Y)$ with $R(0)=1$. The fifth-power difference contributes zero to its linear coefficient modulo five, even if $v(m)=a-1$. The resulting coefficient is
\[
 [Y]R\equiv
 \sum_{\substack{1\le j\le c\\ j\ \mathrm{odd},\,5\nmid j}}\frac6j
 -3\sum_{i=1}^{\lfloor c/6\rfloor}\frac1i\pmod5 .
\]
Every odd index contributing here has the form $E j$ and every denominator index has the form $E i$. The small table is
\[
 \begin{array}{c|rrrrrrrrrr}
 c&5&6&7&8&9&10&11&12&13&14\\\hline
 [Y]R\bmod5&3&0&3&3&2&2&3&4&1&1 .
 \end{array}
\]
Outside $c=6$ the term $(6/5)[Y]R$ has order $-1$ and dominates $[Y^2]R$. This proves the second case of \eqref{et:kappa}.

For $c=6$ we use the norm identity a second time. Iteration gives $A_{\infty,E}(E Y)=F(Y)$. Write $f_j=[Y^j]F(Y)$. We need
\begin{equation}\label{et:f2}
 v(f_0)=1,\qquad f_1\equiv1\bmod5,\qquad f_2/125\equiv3\bmod5.
\end{equation}
For the last digit the recurrence gives
$U_5(5Y)=19255+(420637/2)Y+(1468875/2)Y^2+O(Y^3)$.
The next difference has order at least six through degree two by the weak estimate in the proof of Lemma~\ref{ram:weak}, as do all later ones. This proves \eqref{et:f2}. At $m=E$ the second coefficient of \eqref{et:normalized} in $Y$ is
$(f_2+5f_1+10f_0)/f_0$, of order zero. This is the third case.

If $m=E+n$, $n>0$, let $a_n=\lfloor\log_5(6n)\rfloor$. The extra $n$ factors in \eqref{et:norm} begin at $E$. Thus \eqref{et:normalized} at $t=E Y$ equals $(F(Y)/f_0)C(Y)$ where
\[
 C(Y)=\left((1+EY/m)^5-(EY/m)^5\right)
       \frac{A_{\infty,n}(E+EY)}{A_{\infty,n}(E)}.
\]
The series $A_{\infty,n}(5^{a_n} Z)/A_{\infty,n}(0)$ is integral with linear coefficient reducing to $1$ or $3$ by the argument at scale $D$ above, omitting the fifth-power difference. Substitute $Z=5^\lambda(1+Y)$ and divide by the value at $Y=0$. The linear coefficient acquires order exactly $\lambda$, with the same digit, and the second coefficient has order at least $2\lambda$. Since $v(m)=v(n)\le a_n-1$, the fifth-power difference preserves both statements. The quadratic numerator is now
\[
 f_2+f_1[Y]C+f_0[Y^2]C .
\]
Its order is $\min(3,\lambda)$. For the only possible tie, $\lambda=3$, the first two digits after dividing by $125$ add to $3+1$ or $3+3$, both nonzero modulo five. Division by $f_0$ and removal of the scale $E$ give the last case of \eqref{et:kappa}. Restoring $m^5 A_{\infty,m}(0)$ and the chosen scale proves \eqref{et:val}.

At $l=s$ the orders $\theta_j$ are nonnegative by integral rescaling. At $r\ge5$ summing \eqref{et:lead} and the difference bound gives order at least $5r-3$ for $A_{\infty,m}-A_{r-1,m}$ at the natural scale. Replacing $A_{r-1,m}$ by its limit in \eqref{et:lead} therefore costs no precision since $10r-6\ge6r-8$. The bound $6r-8$ exceeds $5r-3+\theta_j(m,s)$ at the indicated heights. The coefficient scaling is exact for every $l$. The seed reduction follows from $D_{r,m}(5^l T)=D_{r+u,m/5^u}(5^{l-u}T)$ for $u=v(m)$.

\end{proof}

\begin{example}
At $m=1$ one obtains $(\theta_0,\theta_1,\theta_2)=(1,0,1)$ at $s=0$. The primitive bounds in Corollary~\ref{ram:one} already start at $r=3$ in this case. At $m=626=625+1$ one has $a=5$, $c=6$ and $\lambda=3$. This is the tie just resolved. The three orders at $s=4$ are $(2,1,4)$ after subtraction of $5r-3$.
\end{example}

\begin{corollary}[Separate edge and upper coefficients]\label{et:edge}
Put
\[
 B_{\infty,m}(t)=\lim_{h\to\infty}125^{-h}U_{5^h m-1}(5^h t)\pmod {t^3},
\]
as in Theorem~\ref{ram:main}. For $\nu=0,3$ set $\kappa_j^{(\nu)}=\kappa_j$ except at $m=E$, $j=2$, where
\[
 \kappa_2^{(0)}=-2(a-1)+2,\qquad
 \kappa_2^{(3)}=-2(a-1)-1 .
\]
All six coefficients through degree two are nonzero, with
\begin{align*}
 v([t^j]A_{\infty,m})&=d(m)+\kappa_j^{(0)},\\
 v([t^j]B_{\infty,m})&=3v(m)-1+d(m)+\kappa_j^{(3)}.
\end{align*}
\end{corollary}
\begin{proof}
Identity \eqref{ram:edgeid} gives
$c_* B_{\infty,m}(t)=(m+t)^3 A_{\infty,m}(t)\bmod t^3$ with $v(c_*)=1$. It suffices to replace the first factor in \eqref{et:normalized} by $(1+t/m)^\nu$. At scale $D$ it again reduces to one. At scale $E$ with $b\le2$ the linear residue in the small table changes only when $\nu=3$ and $E\mid m$. The only possibilities are $m=E,2E$. At $m=2E$ the entry $4$ becomes $4+3/2\equiv3\bmod5$, still nonzero. At $m=E$ the quadratic coefficient is $(f_2+\nu f_1+\binom{\nu}{2}f_0)/f_0$, of order $2$ or $-1$ respectively. Finally for $m=E+n$ with $0<n<E/6$, the new factor has linear coefficient of order at least $\lambda+1$ and quadratic coefficient of order at least $2\lambda+2$. It therefore preserves the estimates and the digit resolving the tie in the proof of Theorem~\ref{et:jets}.
\end{proof}

\subsection{Natural scale and exact content of the full series}

We return to $s=\lfloor\log_5 m\rfloor$, and now use
\[
 M=5^s,\qquad b_0=\lfloor m/M\rfloor,\quad
 C_0=\lfloor6m/M\rfloor,\quad
 \mathcal J=\{j:1\le j\le C_0,\ j\ \mathrm{odd}\}.
\]
In particular $1\le b_0\le4$ and $6b_0\le C_0\le 6b_0+5$. Put
\begin{equation}\label{et:content}
 g=5v(m)+\sum_{\ell=1}^s\left(
 \left\lfloor6m/5^\ell\right\rfloor-
 \left\lfloor3m/5^\ell\right\rfloor-
 3\left\lfloor m/5^\ell\right\rfloor\right).
\end{equation}
Every summand is nonnegative by superadditivity of the floor function. Define a normalized limit at the natural scale by
\[
 \Psi(X)=5^{-g}W_m(MX) A_{\infty,m}(MX).
\]

\begin{proposition}[Exact common divisor]\label{et:primitive}
The series $\Psi$ is integral with at least one unit coefficient. More precisely
\begin{equation}\label{et:shape}
 \Psi(X)=\frac{\prod_{j\in\mathcal J}(6X+j)}
                   {\prod_{i=1}^{b_0}(X+i)^3}
 \frac{W_m(MX)}{5^{5v(m)}}\,K(X),
\end{equation}
where $K(0)$ is a unit and $v([X^j]K)\ge j$ for $j\ge1$.
For each $k\ge1$ and $r\ge g+k+5$ one has
\begin{equation}\label{et:sharp}
 5^{-(5r-3+g)}D_{r,m}(MX)\equiv (\gamma/25)\Psi(X)\pmod{5^k}.
\end{equation}
In particular the minimum coefficient valuation in the unnormalized difference is exactly $5r-3+g$ at $r\ge g+6$.
\end{proposition}

\begin{proof}
First, the unit $V$ in Theorem~\ref{et:main} satisfies $v([x^j]V)\ge j$ for $j>0$. Indeed $G$ in its proof is a quotient of products of linear factors $u+5x$ with $u$ a unit. The coefficient bound holds for such factors, their inverses, products and substitutions $x\mapsto5x+i$. Iterating the equation for $V$ and using $\mathcal N^h V\to\omega(2)$ proves the claim. The bound persists under $x\mapsto i+M X$, by the integral binomial formula and convergence.

Use the odd-integer product in \eqref{et:normalized} before dividing by its scalar. The content of each factor $6MX+j$ is $5^{\min(s,v(j))}$, and that of $MX+i$ is $5^{\min(s,v(i))}$. Counting multiples through level $s$ gives the sum in \eqref{et:content}. The factors with index divisible by $M$ leave the displayed rational function. All other normalized factors and their inverses have unit constant and coefficient order at least $j$ in degree $j$. The same is true of the translated $V$ factors. The normalized fifth-power difference is integral and reduces to the nonzero constant $(m/5^{v(m)})^5$ by the Frobenius identity. This proves \eqref{et:shape} with nonzero reduction, since the denominator has unit constant term.

Theorem~\ref{et:strong} gives the required precision after replacing $A_{r-1,m}$ by the limit, just as in the proof of Theorem~\ref{et:jets}. Dividing by $5^{5r-3+g}$ leaves $r-5-g$ digits. Since $\gamma/25$ and the reduced series are units in Gauss valuation, the minimum is exact at $k=1$.

\end{proof}

\subsection{Smith exponents and least periods from the leading digits}

For $1\le i\le b_0$ use the set of small odd offsets
\[
 \mathcal Q_i=\{(j-6i)/5:j\in\mathcal J,\ j\equiv i\bmod5\},
 \qquad n_i=|\mathcal Q_i|.
\]
Only $1,2,3$ occur as $n_i$. Assign the three exponents
\begin{equation}\label{et:smith}
 \begin{array}{c|ccc}
 n_i & e_{i,1}& e_{i,2}& e_{i,3}\\\hline
 1&0&0&3\\
 2&0&2&4\\
 3&1&4&4
 \end{array}
\end{equation}
and define $w_i,\delta_i$ by the following complete table. A dash denotes an impossible size for that $i$.
\begin{equation}\label{et:periodtab}
 \begin{array}{c|r|ccc}
 i&w_i&\delta_i\ (n_i=1)&\delta_i\ (n_i=2)&\delta_i\ (n_i=3)\\\hline
 1&2&0&2&2\\
 2&4&0&1&2\\
 3&4&-&1&3\\
 4&1&-&2&2
 \end{array}
\end{equation}

\begin{theorem}[A finite table for all ramified tails]\label{et:tail}
Let $k\ge1$, $r\ge g+k+5$. Over $\mathbb Z/5^k\mathbb Z$, consider the sequence indexed by $j\ge k+7$ of coefficients
\[
 [X^j]\,5^{-(5r-3+g)}D_{r,m}(M X).
\]
Its shift module has Smith exponents \eqref{et:smith} for $1\le i\le b_0$, discarding exponents at least $k$. The minimum degree of a monic recurrence is the number of retained exponents. In particular this degree is $3b_0$ at every $k\ge5$. The least positive period of the values is
\begin{equation}\label{et:period}
 \operatorname{lcm}_{\,i:\ e_{i,1}< k}
 \left(w_i\, 5^{\max(0,k-\delta_i)}\right),
\end{equation}
with empty least common multiple one. These quantities also hold on any later tail.
\end{theorem}

\begin{proof}
By \eqref{et:sharp} it suffices to use $\Psi$. Modulo $5^k$, $K$ can be cut at degree $k-1$. The numerator degree in \eqref{et:shape} is at most $|\mathcal J|+4+k-1\le 3b_0+k+6$. Division by the monic denominator leaves a polynomial of degree at most $k+6$, which accounts for the initial cutoff. Distinct centers have unit differences. The remaining sequence is the sum of the Taylor coefficients of the principal parts at $-i$. For $Y=X+i$ identify a principal part with its numerator in the local ring
$\mathcal B_i=\mathbb Z_5[Y]/(Y^3)$, reducing modulo $5^k$ when needed. Multiplication by $Y^3$ and restriction at $Y=0$ through degree two give that numerator. Each factor other than those indexed by $\mathcal Q_i$ contributes a unit in this ring. For the restricted factors this substitution is legitimate since their coefficients tend to zero. Thus the relevant numerator is a unit times
\[
 T_i(Y)=\prod_{q\in\mathcal Q_i}(Y+5q/6)\pmod{Y^3}.
\]
The choices for $\mathcal Q_i$ are $\{-1\}$ in size one, $\{-1,1\}$ or $\{-3,-1\}$ in size two, and $\{-1,1,3\}$ or $\{-3,-1,1\}$ in size three. For $i=1,2$ one uses the first choice at sizes two and three, and for $i=3,4$ the second. This follows by starting at the smallest positive odd index congruent to $i$ and adding ten up to $C_0$.

On principal parts, forward shift acts by multiplication by $X^{-1}=(Y-i)^{-1}$. Indeed the shifted generating function of a proper fraction $f$ is $(f(X)-f(0))/X$, again proper and regular at zero. Equality on a tail determines every proper fraction here, since a fraction with finite Taylor support is a polynomial and a monic denominator multiplies a nonzero polynomial to its expected degree, also over the finite coefficient ring. The element $(Y-i)^{-1}+1/i$ has linear coefficient $-1/i^2$, a unit, and generates the $Y$ coordinate as a polynomial modulo $Y^3$. The polynomials $(S+1/i)^3$ in the forward shift $S$ for distinct $i$ are pairwise comaximal, so the Chinese remainder theorem separates the components. The resulting cyclic module is the direct sum of the ideals generated by $T_i$ in the local rings modulo $5^k$.

Writing $T_i=\alpha+\beta Y+\chi Y^2$, its multiplication matrix and determinantal orders are
\[
 \begin{pmatrix}
 \alpha&0&0\\
 \beta&\alpha&0\\
 \chi&\beta&\alpha
 \end{pmatrix},
 \qquad
 \begin{array}{c|ccc}
 n_i& \text{entries} & 2\text{-minors} & \text{determinant}\\\hline
 1&0&0&3\\
 2&0&2&6\\
 3&1&5&9
 \end{array}.
\]
For size one the linear coefficient is one. For size two $\chi=1$ and $\beta^2-\alpha\chi$ has order two, as $q_1^2+q_1q_2+q_2^2$ reduces to $1$ or $3$. For size three put $d=5/6$ and $e=\pm3$. Then
$T_i=(Y^2-d^2)(Y+ed)\bmod Y^3$.
The three coefficients have orders $3,2,1$ and $\beta^2-\alpha\chi=(1+e^2)d^4$ has order five. These and the minors $\alpha^2,\alpha\beta$ verify the table. Taking successive differences gives \eqref{et:smith}. For the recurrence degree, the dimension of the shift module modulo its multiple by five is the number of retained exponents. Its successive powers of the shift on the original sequence span this quotient. A first dependence forces all later powers into the same span, so the first full basis lifts to generators by iterating reduction modulo five through $k$ steps. The next power gives a monic relation and a shorter one would contradict the dimension.

Finally a period on a nonzero component must be divisible by $w_i$, the order of $-1/i$ in $\mathbb F_5^\times$. Otherwise the multiplier $(Y-i)^{-l}-1$ for a proposed period $l$ is a unit. Put $C=(Y-i)^{-w_i}$, so $C-1$ has constant term divisible by five. The content order of $(C-1)T_i$ is $\delta_i$. To check \eqref{et:periodtab} multiply $T_i$ by the expression below, which differs from $C-1$ by a constant unit.
\[
 1-(-i)^{w_i}+\frac{w_i}{i}Y+\frac{w_i(w_i+1)}{2i^2}Y^2.
\]
In particular the three coefficients to test are $a\alpha,\ a\beta+b\alpha,\ a\chi+b\beta+c\alpha$, with $a,b,c$ the displayed coefficients. Taking the minimum of their orders for the listed sets gives \eqref{et:periodtab}.

For $Z=C^{5^h}-1$, $Z^4$ is divisible by $25$ in the local ring since its constant term before taking the fourth power is divisible by five and $Y^3=0$. Hence
\[
 (1+Z)^5-1=5Z(1+2Z+2Z^2+Z^3+Z^4/5)
\]
with the last factor a unit. Raising $1+Z$ to a positive integer prime to five instead yields $Z$ times a unit after subtracting one. Unit multiplication and its inverse preserve content, so $(C^l-1)T_i$ has order $\delta_i+v(l)$. This proves the component periods and then \eqref{et:period}.
\end{proof}

\begin{example}
For $m=1$ only $i=1$ appears, with $n_1=1$. The value period is $2\cdot 5^k$ and the recurrence degree rises from two to three at $k=4$. For $m=24$ one has $M=5$ and $C_0=28$, with sizes $(3,3,3,2)$. Thus at $k=1$ a single component survives with degree one and period one. From $k=5$ the degree is twelve. These are statements about the full list of values. The period of its zero set can be smaller.
\end{example}

\section{Individual Taylor orders at the ramified prime}\label{et5:sec}

The preceding shift module permits individual coefficients to vanish. We now give an estimate across seeds with the Taylor order fixed, a valuation formula with the seed fixed, and intervals of leading digits on which every Taylor coefficient is nonzero. Two series occur naturally. The first is the height limit. The second governs the leading term of the height difference. All the nonvanishing results below apply to both.

\subsection{An infinite product indexed by the most significant digits}

Throughout this section $v=v_5$ and $v(0)=+\infty$. For clarity we recall the inputs. Use $U_{-1}=0$, $U_0=1$ and
\[
 (n+1+z)^3 U_{n+1}(z)=
 (2x+1)(11x(x+1)+5)U_n(z)-125x^3U_{n-1}(z),\qquad x=n+z.
\]
Write $A_{\infty,m}(t)=\lim_{h\to\infty}U_{5^hm}(5^ht)$ and
$W_m(t)=(m+t)^5-t^5$. For a positive integer $m$ put
\[
 s=\lfloor\log_5 m\rfloor,\qquad M=5^s,\qquad b=\lfloor m/M\rfloor,
 \qquad A_\ell=\left\lfloor\frac{6m5^\ell}{M}\right\rfloor,\quad C=A_0 .
\]
The local symbol $A_\ell$ is a digit prefix. In particular $6\le C\le29$, $b=\lfloor C/6\rfloor$, and each next prefix is $5A_\ell+d$ with $0\le d\le4$. For $\epsilon=0,1$ consider the normalized series
\[
 \mathcal F_\epsilon(X)=5^{-g_\epsilon}W_m(MX)^\epsilon A_{\infty,m}(MX),
 \quad
 g_\epsilon=5\epsilon v(m)+
 \sum_{\ell=1}^s
 \left(\left\lfloor\frac{6m}{5^\ell}\right\rfloor-
 \left\lfloor\frac{3m}{5^\ell}\right\rfloor-
 3\left\lfloor\frac{m}{5^\ell}\right\rfloor\right).
\]
Theorem~\ref{et:main} gives
\[
 A_{\infty,m}(t)=\omega(2)^m
 \lim_{h\to\infty}\prod_{i=0}^{5^hm-1}
 \frac{(5^ht+i+1/6)(5^ht+i+1/2)(5^ht+i+5/6)}{(5^ht+i+1)^3},
\]
where $\omega(2)$ is the fourth root of unity congruent to two. We use Theorem~\ref{et:jets} and Corollary~\ref{et:edge} for nonvanishing in degrees $0,1,2$. For the height difference
$D_{r,m}(t)=U_{5^rm}(5^rt)-U_{5^{r-1}m}(5^{r-1}t)$ the precise transfer needed below is Proposition~\ref{et:primitive}. For $k\ge1$, $r\ge g_1+k+5$ and the fixed unit $\gamma_0=\gamma/25$ it gives
\begin{equation}\label{et5:height}
 5^{-(5r-3+g_1)}D_{r,m}(MX)\equiv\gamma_0\mathcal F_1(X)
          \pmod{5^k}.
\end{equation}
No lower bound on $r$ is needed when discussing the limit itself.

Define the rational functions
\begin{align*}
 R_C(X)&=\frac{\prod_{1\le j\le C,\ j\ {\rm odd}}(6X+j)}
                    {\prod_{i=1}^b(X+i)^3},\\
 L_a(T)&=\frac{\prod_{1\le j\le a,\ j\ {\rm odd},\ 5\nmid j}(1+6T/j)}
                   {\prod_{1\le i\le\lfloor a/6\rfloor,\ 5\nmid i}(1+T/i)^3},
 & S(a)&=L_a'(0).
\end{align*}
Let $w(Y)=(1+Y)^5-Y^5$. Our basic digital expression is
\begin{equation}\label{et5:stream}
 f_\epsilon(X)=R_C(X)\,w(MX/m)^\epsilon K(X),\qquad
 K(X)=\prod_{\ell\ge1}L_{A_\ell}(5^\ell X).
\end{equation}

\begin{lemma}\label{et5:norm}
$\mathcal F_\epsilon$ is $f_\epsilon$ times a constant unit. In particular $g_\epsilon$ is the largest common power exponent that can be removed integrally. Writing $a_j=[X^j]f_\epsilon$ we have $v(a_j)\ge0$, and for $k\ge1$ the prefixes through $A_{k-1}$ suffice to compute every $a_j\bmod 5^k$ once $w(MX/m)^\epsilon$ is known. If $5\nmid m$ and $k\le s+1$ that extra factor can be omitted.
\end{lemma}
\begin{proof}
In the finite hypergeometric product at $t=MX$, multiply the numerator factors by six. Their indices are exactly the odd integers through $6\cdot 5^h m$. Separate numerator and denominator factors whose indices are divisible by $5^{s+h}$. After removing the same power of five from each such factor the retained quotient is $R_C$. All other indices split uniquely into groups of the form $5^{s+h-\ell}u$ with $5\nmid u$ and $1\le\ell\le s+h$. Dividing these linear factors by their constants gives $L_{A_\ell}(5^\ell X)$. The total removed valuation is the sum of the counts of multiples of $5^d$ in numerator and denominator, with multiplicities, for $1\le d\le s+h$. The first $h$ summands are zero and the others give the sum defining $g_0$. The constant $m^{5\epsilon}$ gives the additional term. The removed units converge, as is seen by evaluating at zero where $R_C(0)\ne0$ and the scalar limit is nonzero. Each series $L_a(T)$ is integral with constant one. Thus $K(0)=1$, $v([X^j]K)\ge j$, and the product converges coefficientwise and in the restricted series norm. The rational function $R_C$ has unit denominator at zero and nonzero reduction. Finally $w(MX/m)\equiv1\bmod5^{s-v(m)+1}$. These statements prove all assertions.
\end{proof}

\subsection{Counting seeds for a specified column}

The following estimate is uniform in the Taylor index. In this paragraph $a_j$ always refers to the normalized coefficients at the given $m,\epsilon$.

\begin{theorem}[Uniform estimate across seeds]\label{et5:fixedj}
Put $\rho=1+\sqrt2$ and $\kappa=\tfrac12\log_5(5/\rho)$. For $j\ge3$ and $1\le h\le s+1$ one has
\begin{equation}\label{et5:rare}
 \#\{5^s\le m<5^{s+1}: 5\nmid m,\ v(a_j)\ge h\}
   \ \ll\ 5^s(\rho/5)^{(h-1)/2}
\end{equation}
with an absolute implied constant. In particular for each $0<\xi<\kappa$, outside a set of positive integers $m$ of natural density zero, both limiting series have nonzero coefficients simultaneously for all $0\le j\le m^\xi$. Numerically $\kappa$ is about $0.22618$.
\end{theorem}

\begin{proof}
First we record a low-precision property of three consecutive coefficients. For $6\le C\le28$ and $j\ge3$, at least one of $a_j,a_{j-1},a_{j-2}$ is a unit. Indeed modulo five the series is $R_C$. At $X=-i$ the numerator has at least one factor divisible by $X+i$ modulo five, since $6i-5$ is a positive odd index at most $C$. After cancellation every pole has order at most two. The polynomial part has degree at most three. Hence for degrees $\ge4$ the reduction is periodic of period dividing $20$, by expanding $(X+i)^{-1},(X+i)^{-2}$. For reproducibility, the table gives every $j\bmod20$ with $j\ge4$ at which the coefficient is zero. The last column gives the three residues in degrees $1,2,3$, in that order.
\[
\begin{array}{c|l|c}
 C & j\bmod20 & 1,2,3\\\hline
 6&2,7,12,17&302\\
 7,8&1,6,11,16&134\\
 9,10&4,9,14,19&434\\
 11&\varnothing&422\\
 12&3,14,16,17&320\\
 13,14&0,6,17,19&442\\
 15,16&0,1,7,18&044\\
 17&1,5,9,13,17&032\\
 18&1,5,9,13,17&042\\
 19,20&\varnothing&012\\
 21,22&0,2,4,6,8,10,12,14,16,18&013\\
 23&\varnothing&030\\
 24&1,5,9,13,17&021\\
 25,26&2,6,10,14,18&002\\
 27,28&\varnothing&004
\end{array}
\]
To compute the table, begin with $u_0=1$ and the other $u_j=0$ up to $23$. Multiply by each numerator factor using $u_j\leftarrow t u_j+6u_{j-1}$ in descending order for the corresponding odd $t$. For each denominator factor divide three times using $u_j\leftarrow(u_j-u_{j-1})/i$ in ascending order, setting $u_{-1}=0$. The same calculation for $C=29$ gives $a_3\equiv1\bmod5$ and $a_j\equiv0\bmod5$ for $j\ge4$. More precisely for odd $j\ge5$ the coefficient of $R_{29}$ divided by five reduces to $3$ at $j\equiv1\bmod4$ and $4$ at $j\equiv3\bmod4$. To verify this last assertion, at each pole the three local numerator factors are divisible by $X+i$ modulo five. In the expansion in powers of $X+i$, their constant, linear and quadratic terms have orders at least $3,2,1$. Modulo $25$ the principal parts therefore have only simple poles. The degree bound for the polynomial part permits calculation at $j=5,7$ alone. When $C=29$, $s>v(m)$, so $w(MX/m)\equiv1\bmod25$. The term $[X]K$ cannot affect the odd degrees $\ge5$ modulo $25$, since the preceding coefficient of $R_{29}$ vanishes modulo five. Thus at $C=29$ either $a_j$ is a unit, $v(a_j)=1$, or $v(a_{j-1})\le1$.

We next show how many choices can survive a linear constraint at a new digit. Write $P_\ell=R_C\prod_{d=1}^\ell L_{A_d}(5^d X)$, and set $P_0=R_C$. For $\ell\ge1$,
\begin{equation}\label{et5:step}
 P_\ell\equiv P_{\ell-1}(1+5^\ell S(A_\ell)X)\pmod{5^{2\ell}}.
\end{equation}
For a parent $a$ the five residues $S(5a+d)\bmod5$ are
\[
\begin{array}{c|ccccc}
 a\bmod6\ \backslash\ d&0&1&2&3&4\\\hline
 0&0&1&1&3&3\\
 1&3&0&3&3&2\\
 2&2&3&4&1&1\\
 3&1&1&4&3&2\\
 4&2&3&3&0&3\\
 5&3&3&1&1&0
\end{array}
\]
In fact
$S(a)=\sum_{j\le a,\ j\ {\rm odd},\,5\nmid j}6/j
-3\sum_{i\le a/6,\,5\nmid i}1/i$
with positive indices. Increasing $a$ by $30$ adds complete unit residue sets. This proves periodicity and the table follows by addition. Give a prefix of residue $1$ or $4$ modulo six weight $\sqrt2$, and every other prefix weight one. For any prescribed residue of $S(5a+d)$, the total weights of the children having that residue are at most $\rho$ times the parent's weight. The two rows of weight $\sqrt2$ allow at most $\sqrt2+2$ and the others at most $\sqrt2+1$. This calculation uses the actual child residue $5a+d\bmod6$. Thus $l$ successive constrained steps yield at most $\sqrt2\,\rho^l$ descendants, even when the required residue depends on the preceding digits.

Fix $h\le s+1$. For unit seeds the factor $w$ can be omitted through this precision. A path to depth $h-1$ represents at most $1+5^{s-h+1}/6$ integers $m$ in the block, by the definition of $A_{h-1}$. All assertions for $h\le3$ follow after increasing the absolute constant. Take $h\ge4$ and put $H=\lfloor h/2\rfloor$. If $a_{j-1}$ is a unit, \eqref{et5:step} prescribes $S(A_\ell)$ at every step through $h-1$ on a path to $a_j\equiv0\bmod5^h$. If $v(a_{j-1})\ge H$ and $v(a_j)\ge h$, the preceding three-coefficient check forces $a_{j-2}$ to be a unit. Now the first $H-1$ steps are constrained by $a_{j-1}\equiv0\bmod5^H$.

In the remaining cases $z=v(a_{j-1})$ lies between $1$ and $H-1$. The first $z-1$ steps are constrained by $a_{j-1}\equiv0\bmod5^z$ when $C\le28$, and $C=29$ only allows $z=1$. For $z<\ell\le h-z-1$, the coefficient of order $j-1$ in $P_{\ell-1}$ has exact valuation $z$. In the coefficient of order $j$, the next change modulo $5^{\ell+z+1}$ is $5^\ell S(A_\ell)[X^{j-1}]P_{\ell-1}$. Indeed $2\ell\ge\ell+z+1$, and subsequent steps do not affect this digit because their preceding coefficient of order $j-1$ retains valuation $z$. Thus each such step prescribes one residue. In this case at least $h-z-2$ steps are constrained in two runs. Relative to the unrestricted $5^{h-1}$ paths the cost is $O((\rho/5)^{h-z-2})$. Summing the geometric series in $z$ and including the other cases proves \eqref{et5:rare}.

For the consequence, set $h=s+1$ and sum over $3\le j\le 5^{(s+1)\xi}$. The exceptional proportion is $O_\xi(5^{-(\kappa-\xi)s})$ in the unit block. Degrees zero through two are covered by the inputs above. For any fixed $v(m)=d$, write $m=5^d u$. By the definition of the height limit,
$A_{\infty,m}(5^d t)=A_{\infty,u}(t)$, and the fifth-power difference acquires the factor $5^{5d}$. The Taylor range for this valuation differs from the unit range by a fixed factor $5^{d\xi}$. A geometric summation over the blocks up to an arbitrary cutoff proves density zero for the exceptional set at fixed $d$. The set with $v(m)\ge D$ has upper density at most $5^{-D}$. Letting $D$ grow gives the result.
\end{proof}

\subsection{At most two roots on a Taylor progression}

We now fix a seed. The next argument addresses arbitrarily high Taylor orders by separating the contribution of the closest poles. The result gives an exact law for the valuation truncated at any precision and a small exceptional set for the unrestricted valuation.

\begin{theorem}[Valuations on each progression]\label{et5:fixedm}
For each $t=0,1,2,3$ and each $\epsilon$, there is a number $u_t\in\{0,1,2\}$ and a monic polynomial $P_t\in\mathbb Z_5[x]$ of degree $d_t\le2$, including $P_t=1$ when $d_t=0$, such that for all $k\ge1$ and $j=t+4x\ge k+7$ with $x\in\mathbb Z_{\ge0}$,
\begin{equation}\label{et5:val}
 \min(k,v(a_j))=\min(k,u_t+v(P_t(x))).
\end{equation}
Always $\sum_t d_t\le4$. The following list gives $(u_t,d_t)$. In each row the unlisted progressions have pair $(0,0)$.
\[
\begin{array}{c|c|c}
 C&t&(u_t,d_t)\\\hline
 6,\ldots,10,\ 12,\ldots,16 &0,1,2,3&(0,1)\\
 17,18,24&1&(1,1)\\
 25,26&2&(1,1)\\
 29&1,3&(1,0)\\
 29&0,2&(2,1)\\
 21,22&0,2&(1,0)\ \text{subject to the exceptions below}
\end{array}
\]
For $A_1\in\{105,106\}$ replace the pair at $t=2$ by $(2,2)$. For $A_1\in\{109,110\}$ replace the pair at $t=0$ by $(2,2)$. The polynomial can be constructed to any prescribed precision by finite operations on the prefixes and the elementary factors in \eqref{et5:stream}.
\end{theorem}

\begin{proof}
Write $N(X)=w(MX/m)^\epsilon K(X)$, so that $f_\epsilon=R_C N$. At the pole $-i$, $1\le i\le b$, write the numerator of its principal part in the coordinate $Y=X+i$ as
\[
 \alpha_i+\beta_iY+\gamma_iY^2
 \equiv Y^3R_C(Y-i)N(Y-i)\pmod{Y^3}.
\]
The expression on the right is regular at $Y=0$. The substitution in $K$ converges since its coefficients have orders at least their degrees. Define for $x\in\mathbb Z_5$, $z=t+4x$,
\begin{align}
 G_t(x)&=\sum_{i=1}^b(-i)^{-t}
  \exp\!\big(x\log(i^{-4})\big)
  \left(\frac{\alpha_i}{i^3}\frac{(z+1)(z+2)}2
    +\frac{\beta_i}{i^2}(z+1)+\frac{\gamma_i}{i}\right).
 \label{et5:analytic}
\end{align}
Indeed $i^{-4}\equiv1\bmod5$. The functions $G_t$ are integral restricted series in $x$. For $x\ge0$ integral they give exactly the coefficient of order $j=t+4x$ of the sum of principal parts. Modulo $5^k$ truncate $K$ to degree $k-1$. The degree of the polynomial part of $R_CN$ is at most $3+4+k-1=k+6$. Polynomial division is legitimate since the denominator is monic and distinct centers have unit differences. Thus $a_j\equiv G_t(x)\bmod5^k$ at the stated indices. This also proves that no precision is lost at the shifted centers.

We show that the minimum coefficient valuation of $G_t$ is $u_t$ and that the reduction after removing $5^{u_t}$ has degree $d_t$. For $i\le b$, let $n_i$ be the number of odd indices $l\le C$ with $l\equiv i\bmod5$. Each corresponding factor at the pole has constant divisible by five. Therefore
\[
 v(\alpha_i)\ge n_i,\qquad v(\beta_i)\ge n_i-1,\qquad
 v(\gamma_i)\ge\max(0,n_i-2).
\]
In the exponential in \eqref{et5:analytic}, the coefficient of degree $h$ has order at least $h-v(h!)$, hence at least $\min(h,3)$ for all $h\ge0$. The following consequences apply also to the bare rational function $R_C$. Its interpolation will be denoted by $G_t^0$.
\begin{itemize}
 \item For every $C$ the reduction of $G_t$ has degree at most one and is unchanged on replacing $N$ by one. Its values follow from the table of coefficients in the preceding proof by taking large representatives of $t+4x$ in each class modulo $20$. For $6\le C\le10$ and $12\le C\le16$ each linear reduction has exactly one zero. For $C=11$ it is constant nonzero.
 \item For $C\ge17$ one has $n_i\ge2$. The coefficients of orders $1,2,\ge3$ of $G_t$ are divisible by $5,25,125$, respectively. The coefficients of $G_t-G_t^0$ have one additional factor of five in these bounds, since $N-1\equiv0\bmod5$ as a restricted series.
 \item For $C=29$ one has $n_i=3$ for all $i$. The constant, linear and all higher coefficients are divisible by $5,25,125$, respectively. The same gain of one digit holds for $G_t-G_t^0$.
\end{itemize}
The following small table handles the progressions needing another digit. Put $\Delta H(x)=H(x+1)-H(x)$. All three entries on the right are taken at $x=0$ modulo $125$.
\[
\begin{array}{c|c|rrr}
 C&t&G_t^0&\Delta G_t^0&\Delta^2G_t^0\\\hline
 17&1&10&120&50\\
 18&1&30&115&75\\
 24&1&40&20&25\\
 25,26&2&40&120&25\\
 21,22&0&20&25&100\\
 21,22&2&65&25&25\\
 29&0&100&25&0\\
 29&1&40&50&0\\
 29&2&25&75&0\\
 29&3&20&25&0
\end{array}
\]
For example each row is computed by multiplying the triples of coefficients of $l-6i+6Y$ for odd $l\le C$ and those of $(u-i+Y)^{-3}$ for $1\le u\le b,\ u\ne i$. For the latter use $(d^{-3},-3d^{-4},6d^{-5})$ with $d=u-i$. Insert these triples into \eqref{et5:analytic} at $x=0,1,2$, replacing the exponential by $i^{-4x}$. This gives all displayed residues using only unit divisions. The last two divisibility bounds now give all claimed pairs except for $C=21,22$.

In these two cases $v(M/m)\ge1$ and
$N(X)\equiv1+5S(A_1)X\bmod25$. For $n=t+4x$ integral let $B(n)$ be the sum in \eqref{et5:analytic} for the bare rational function, using $(-i)^{-n}$ for the exponential and its prefactor. This convention works also for negative $n$. Multiplication of a principal part by $X$ replaces $B(n)$ by $B(n-1)$, since the equality holds for sufficiently large integers and both sides interpolate analytically on each progression. Thus $G_t(0)\equiv B(t)+5S(A_1)B(t-1)\bmod25$. For $t=0,2$ the values $B(t-1)$ reduce to $3,2$ respectively. Consequently $G_t/5$ has zero constant modulo five exactly when $S(A_1)\equiv2$ for $t=0$ or $S(A_1)\equiv1$ for $t=2$. The digit table gives precisely the four exceptions stated. In each such case the second difference divided by $25$ is a unit, so the reduction of $G_t/25$ is exactly quadratic.

For completeness we give the polynomial construction. If $H=5^{-u_t}G_t$ reduces to a polynomial of degree $d_t$, take a monic lift of the normalized reduction and an initial constant unit lifting its leading coefficient. If $H-PU$ has order $\ge h$, divide its normalized reduction by $\bar P$ to obtain $\bar P\bar V+\bar U\bar R$ with $\deg\bar R<d_t$. Replacing $P,U$ by $P+5^h R,U+5^h V$ improves the order by one. Limits give $H=P_t U_t$ with $P_t$ monic and $U_t$ a restricted unit. For $d_t=0$ take $P_t=1$. This proves \eqref{et5:val}, and the construction uses only finite precision at every stage.
\end{proof}

\begin{corollary}[Density, exact tails and possible zeros]\label{et5:tail}
For every fixed $m,\epsilon$, the natural density of Taylor orders $j$ with $v(a_j)\ge k$ is
\[
 \frac{1}{4\cdot5^k}
 \sum_{t=0}^3
 \#\{x\bmod 5^k: u_t+v(P_t(x))\ge k\}.
\]
For $k\ge3$ this is at most $5^{-\lceil(k-2)/2\rceil}$. All but $O(1+\log^* N)$ orders $0\le j\le N$ have their exact valuation determined by the untruncated expression $u_t+v(P_t(x))$ in \eqref{et5:val}. In particular the number of zero coefficients through $N$ is $O(1+\log^* N)$, uniformly in $m$. Here $\log^*$ counts iterations of the logarithm until a fixed bounded range is reached. The exceptional indices $j\ge10$ can be placed in at most four lists. Consecutive entries $j<j'$ within a single list satisfy
\begin{equation}\label{et5:gaps}
 j'-j\ \ge\ 4\cdot5^{\lceil(j-9)/2\rceil}.
\end{equation}
The density formula at precision $k$ carries over to the normalized finite-height difference in \eqref{et5:height} at every indicated height.
\end{corollary}
\begin{proof}
Only the first $k+7$ terms can fall outside the precision-$k$ identity. Each progression is equidistributed over the $5^k$ residue classes of $x$. All roots of $P_t$ in a completed algebraic closure have nonnegative valuation by monicity. For $k\ge3$ the inequality forces $v(x-\alpha)\ge(k-2)/2$ for at least one root $\alpha$, since at most two distances contribute and their orders add. For each root this allows at most one integer residue class modulo $5^{\lceil(k-2)/2\rceil}$, by subtraction. Summing over at most four roots proves the bound. For $j\ge10$ use $k=j-7$. If the polynomial test gives a value below $k$, it gives the exact valuation. Assign every other index to one of the roots witnessing the inequality. Subtracting two such approximations to the same root in the same progression gives \eqref{et5:gaps}. The bound by an iterated logarithm follows from this gap after discarding an absolute finite initial interval. For example, with $y=(j-9)/2$ the next value of $y$ is at least $5^y$. Finally apply \eqref{et5:height}.
\end{proof}

If $a_j$ is detected with order $d$ for $\epsilon=1$, \eqref{et5:height} gives the exact unnormalized order $5r-3+g_1+d$ at every $r\ge g_1+d+6$. Thus a single calculation of the column can give an infinite family of exact finite-height orders. The argument does not assert that a root of $P_t$ cannot be approximated exceptionally closely by a nonnegative integer. Even such an approximation leaves the analytic remainder to be checked.

\subsection{Whole intervals with no zero coefficient}

The pole calculation can exclude zeros in entire progressions of Taylor orders. To obtain a statement for every order we also check the finite initial segment.

\begin{theorem}\label{et5:interval}
Both series have nonzero coefficients at \emph{all} orders for every seed satisfying any one of the following prefix tests. The column on the right gives a uniform upper bound for the normalized orders $v(a_j)$ for $j\ge3$.
\[
\begin{array}{c|l|c}
 \text{prefix}&\text{allowed values}&\text{bound}\\\hline
 C&11,19,20,27,28&0\\
 A_1&107,108,111,112,113,114,117,118,119&1\\
 A_2&527,528,531,532,534,545,547,548,551,552&2
\end{array}
\]
These disjoint intervals account for a proportion $3/10+O(5^{-s})$ in the block $5^s\le m<5^{s+1}$. The lower limit of the proportion with nonvanishing at every order in those complete blocks is at least $19/60$. For seeds in the table, at every $r\ge g_1+8$ all coefficients of the finite-height difference of degrees $j\ge3$ are simultaneously nonzero.
\end{theorem}

\begin{proof}
Degrees through two follow from Theorem~\ref{et:jets} and Corollary~\ref{et:edge}. The first row follows from the reduction table in the proof of Theorem~\ref{et5:fixedj}. For the second row, $C=21,22,23$, and $w(MX/m)\equiv1\bmod25$. For $A_1=117,118,119$ the only degree to check beyond the reduction table is degree three. Its values modulo $25$ are $20,20,5$, respectively, from $R_{23}(1+5S(A_1)X)$. For the other six values the degree-three term is a unit. Modulo $25$ the remaining polynomial part has degree at most $2+1=3$. All the progressions then have $d_t=0$ and $u_t\le1$ by Theorem~\ref{et5:fixedm}, so every degree from four on has order at most one.

In the last row $C=21,22$ and $A_1\in\{105,106,109,110\}$. None of these $A_1$ is divisible by six, so $s-v(m)\ge2$ and the factor $w$ is one modulo $125$. The polynomial part has degree at most $2+2=4$. For $j\ge5$, a zero modulo $125$ is possible only on the quadratic progression and depends there only on $x\bmod5$, by the proof of Theorem~\ref{et5:fixedm}. The quadratic reduction of $G_t/25$ is $a+2x+3x^2$ for $t=2$ and $a+x+2x^2$ for $t=0$. The following are the values needed, in the listed order of $A_2$.
\[
\begin{array}{c|rrrrr|rrrrr}
 A_2&527&528&531&532&534&545&547&548&551&552\\\hline
 t&2&2&2&2&2&0&0&0&0&0\\
 a&3&1&1&1&1&3&3&3&3&1\\
 \text{discriminant}\bmod5&3&2&2&2&2&2&2&2&2&3\\
 {}[X^4]f_\epsilon\bmod125&10&60&60&60&60&100&100&100&100&50
\end{array}
\]
For an explicit way to reproduce the entries, use $R_C L_{A_1}(5X)L_{A_2}(25X)$ modulo $125$. Apply the same coefficient recursion as for the reduction table, replacing each new numerator by $1+6\cdot5^\ell X/j$ and each new denominator by $(1+5^\ell X/i)^3$ for the indicated unit indices. Extract degree four directly. The three values of the normalized quadratic at residues $x=0,1,2$ follow by dividing by $25$ at indices $j=t+4x\ge5$, raising $x$ by five whenever needed. Interpolation gives the table. The two discriminants are nonsquares and degree three is a unit. This proves the third row.

For the proportion, fixing a single prefix $A_\ell$ cuts out a half-open interval of length $M/(6\cdot5^\ell)$ in a block of length $4M$. Thus the three contributions are $5/24$, $9/120$ and $10/600$ up to rounding. In fact the whole interval $C=23$ has all coefficients of degrees $\ge4$ nonzero by reduction. The exceptional seeds for degree three have density zero by Theorem~\ref{et5:fixedj}, hence also relative density zero in complete blocks. Including the two additional prefixes $A_1=115,116$ up to this zero-density set adds $2/120$ to the lower bound. Finally apply \eqref{et5:height} with $k=3$.
\end{proof}

\section{Almost linear Taylor windows and exact densities at the ramified prime}\label{ev6:sec}

For $(\eta)$ at five we treat the two limiting series of Section~\ref{et5:sec}. The first question concerns simultaneous nonvanishing for almost all seeds, in an interval of Taylor orders allowed to move with the seed length. The second concerns the stronger requirement of bounded coefficient valuations over the entire infinite Taylor series. We give exact lower and upper densities for the latter property.

\subsection{Setup and results}

Write $v=v_5$ with $v(0)=+\infty$. Let $U_{-1}=0$, $U_0=1$ and, for $x=n+z$,
\[
 (x+1)^3 U_{n+1}(z)=(2x+1)(11x(x+1)+5)U_n(z)-125x^3 U_{n-1}(z).
\]
Put $s=\lfloor\log_5 m\rfloor$, $M=5^s$. The two series, indexed by $\epsilon=0,1$, are
\[
 ((m+MX)^5-(MX)^5)^\epsilon\lim_{r\to\infty}U_{5^rm}(5^r MX).
\]
Divide each by its common power of five, whose exponent we denote by $g_\epsilon$. The resulting coefficients are written $a_j^\epsilon$, up to a constant unit depending on $m$ and $\epsilon$. This normalization affects neither zeros nor boundedness of valuations. Denote by $\mathcal E$ the set of positive integers satisfying
\[
                 \sup_{\epsilon=0,1,\ j\ge0}v(a_j^\epsilon)<\infty .
\]

\begin{theorem}[Moving intervals of orders]\label{ev6:window}
For any interval $I$ of $N\ge1$ consecutive nonnegative integers, take
\[
 D=\max\big(0,\min(\lfloor s/2\rfloor,\ s-\lceil\log_5 N\rceil)\big).
\]
Uniformly in the location of $I$, the proportion of $M\le m<5M$ with
\[
 v(a_j^\epsilon)\ge s-v(m)+1
 \quad\text{for some }\epsilon\in\{0,1\},\quad j\in I,\quad j\ge3
\]
is $O(5^{-2D/5})$. In particular, in any prescribed interval per block of length $o(5^s)$, both series have all their indicated coefficients nonzero outside a set of seeds of natural density zero. This includes all orders $0\le j\le m/\phi(m)$ for any positive function $\phi(m)\to\infty$.
\end{theorem}

In the indicated windows, outside the exceptional set, the same conclusion for orders $j\ge3$ applies to the finite differences $U_{5^rm}(5^r MX)-U_{5^{r-1}m}(5^{r-1}MX)$ simultaneously for all $r\ge g_1+s-v(m)+6$, by \eqref{et5:height}. The interval for each block must be fixed independently of the individual seed. A separate choice after seeing each seed would be a stronger assertion.

\begin{theorem}[Bounded valuations at every order]\label{ev6:density}
There is an effectively computable real $\Lambda$ satisfying
\[
 0.322713031768<\Lambda<0.322713031770
\]
such that
\[
 \lim_{s\to\infty}\frac{\#(\mathcal E\cap[5^s,5^{s+1}))}{4\cdot5^s}
 =\Lambda,\qquad
 \underline d(\mathcal E)=\frac{1+6\Lambda}{19},\qquad
 \overline d(\mathcal E)=\frac{30\Lambda}{29}.
\]
In particular $\mathcal E$ has no natural density. The same three expressions apply when only one of the two series is required to have bounded coefficient valuations. Every seed in $\mathcal E$ has both series nonzero at every Taylor order.
\end{theorem}

The last assertion also gives nonvanishing at all orders $j\ge3$ of the finite differences from some height onward for each such seed. Unbounded valuations at another seed do not imply the existence of an exact zero.

\subsection{The analytic functions on the four progressions}

We extend the preceding notation to a continuous distribution of prefixes. For any real $y\in[6,30)$ set $A_d=\lfloor5^d y\rfloor$, $C=A_0$, $b=\lfloor C/6\rfloor$. For the seed $m$, use $y=6m/M$. Put
\[
 R_C(X)=\frac{\prod_{1\le j\le C,\ j\ {\rm odd}}(6X+j)}
                  {\prod_{i=1}^b(X+i)^3},\qquad
 L_a(T)=\frac{\prod_{1\le j\le a,\ j\ {\rm odd},\ 5\nmid j}(1+6T/j)}
      {\prod_{1\le i\le a/6,\ 5\nmid i}(1+T/i)^3}.
\]
By Lemma~\ref{et5:norm}, the normalized series is, up to a constant unit,
\[
 R_C(X)\prod_{d\ge1} L_{A_d}(5^dX)
 \left((1+MX/m)^5-(MX/m)^5\right)^\epsilon .
\]
For $5\nmid m$ the last factor is $1$ modulo $5^{s+1}$. More generally it is $1$ modulo $5^{s-v(m)+1}$. For a real path $y$ use the product without this last factor.

For each $1\le i\le b$ take the first three coefficients $\alpha_i,\beta_i,\gamma_i$ in the coordinate $X+i$ after multiplying the series by $(X+i)^3$. The infinite product is analytic at these centers after removal of the pole. For $t=0,1,2,3$, set $j=t+4x$, $x\in\mathbb Z_5$, and define
\[
 G_t(x)=\sum_{i=1}^b(-i)^{-t}(i^{-4})^x
  \left(\frac{\alpha_i}{i^3}\binom{j+2}{2}
       +\frac{\beta_i}{i^2}(j+1)+\frac{\gamma_i}{i}\right).
\]
The power uses $\exp(x\log(i^{-4}))$. We also write $B(j)=G_t(x)$, specifying the progression by $j$ modulo four. Thus $B(j-1)$ uses $t-1$ and $x$, or $3$ and $x-1$ if $t=0$. By the proof of Theorem~\ref{et5:fixedm}, for every $k\ge1$ the coefficient of degree $j\ge k+7$ is congruent to $B(j)$ modulo $5^k$. Here one uses the same choice of series for the poles as for the coefficients. Truncating the product at $A_{k-1}$ preserves all four restricted series modulo $5^k$.

We recall the relevant classification from that theorem. Reductions of the restricted series listed as linear or quadratic have exactly the specified degree over $\mathbb F_5$. A unit progression has constant nonzero reduction.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $6\le C\le10$ or $12\le C\le16$ every $G_t$ has linear reduction. At every integral $j$ at least one of $B(j),B(j-1),B(j-2)$ is a unit. This follows from the table in the proof of Theorem~\ref{et5:fixedj} by choosing a sufficiently large representative modulo $20$.
\item For $C=17,18,24$ the only nonunit progression is $t=1$ and for $C=25,26$ it is $t=2$. In each case $G_t/5$ has linear reduction. For $C=29$ the odd progressions have valuation one everywhere, and $G_t/25$ has linear reduction at $t=0,2$.
\item For $C=21,22$ the odd progressions are units and the even ones have valuation one everywhere, with one possible exception. At $A_1=105,106$ the exception is $t=2$, and at $A_1=109,110$ it is $t=0$. On the exceptional progression $H=G_t/25$ reduces to a quadratic with leading coefficient $3$ or $2$, respectively.
\item At all other $C$ every progression is a unit.
\end{enumerate}
The classification applies to real paths by the same finite computations, since it only uses boundedly many digits. In particular the unweighted case is obtained by taking $\epsilon=0$.

\subsection{Two estimates for singular residue classes}

Use normalized Lebesgue measure on $[6,30)$ so that the children of a given prefix all have equal probability. Write $\tau=(1+\sqrt2)/5$. The following digit rule is from the proof of Theorem~\ref{et5:fixedj}. If the parent is $a=A_{d-1}$, write $S(u)=L_u'(0)$. The residues $S(5a+i)$ in order $i=0,\ldots,4$, for $a=0,\ldots,5\bmod6$ respectively, are
\[
 01133,\quad30332,\quad23411,\quad11432,\quad23303,\quad33110 .
\]
For $l$ successive steps at each of which one prescribes a value of $S(A_d)$, possibly depending on earlier digits, the proportion of surviving descendants is at most $\sqrt2\,\tau^l$. Indeed assign weight $\sqrt2$ to residues $1,4$ modulo six and weight one to the others. By the displayed table the total weight of children with a specified value is at most $(1+\sqrt2)$ times the parent weight.

When adding the digit at depth $d\ge1$, the change in the principal part interpolation is
\begin{equation}\label{ev6:change}
 B_{\rm new}(j)-B_{\rm old}(j)
 \equiv5^d S(A_d)B_{\rm old}(j-1)\pmod{5^{2d}} .
\end{equation}
This holds in the restricted series norm on each progression. Indeed $L_{A_d}(5^d X)\equiv1+5^dS(A_d)X$ at this precision, including its Taylor expansions at all the poles. Multiplication by $X$ shifts the pole coefficient by one for sufficiently large integral indices, hence for the interpolating functions by continuity. A subscript refers to truncation at that depth, with no extra factor depending on $m$.

\begin{lemma}[Coinciding adjacent zeros]\label{ev6:coinc}
In case \textup{(i)}, the probability that $B(j)$ and $B(j-1)$ simultaneously vanish modulo $5^l$ for some progression and some $x\in\mathbb Z_5$ is $O(\tau^l)$.
\end{lemma}
\begin{proof}
Fix the progression of $j$. At level $d$ the zero of $G_t$ is unique modulo $5^d$ by the unit slope. Suppose its preceding value is also zero at this precision. In lifting $x$ to $x+5^d z$ the change from the new digit in $B(j)$ vanishes modulo $5^{d+1}$ by \eqref{ev6:change}. Thus $z\bmod5$ is uniquely prescribed before choosing the new digit. At the preceding index the increment from $z$ is now fixed. The coefficient of $5^dS(A_d)$ is $B(j-2)$, a unit. Consequently the preceding equation imposes one value of $S(A_d)$ for each $d=1,\ldots,l-1$. Apply the digit rule and sum over the four progressions.
\end{proof}

\begin{lemma}[Quadratic critical values]\label{ev6:critical}
In an exceptional quadratic case of \textup{(iii)}, $H'$ has a unique zero $x_*\in\mathbb Z_5$. Set $c=H(x_*)$ and let $a$ be the leading coefficient of the reduced quadratic. Then
\[
 H(x)=c+(x-x_*)^2 V(x),\qquad V(x)\equiv a\pmod5.
\]
The probability of $v(c)\ge l$ in this case is $O(\tau^l)$. If $d=v(c)<n$, the number of solutions of $H(x)=0\bmod5^n$ modulo $5^n$ is bounded by $2\cdot5^{d/2}$. There are no such solutions unless $d$ is even and $-5^{-d}c/a$ is a nonzero square modulo five. Under these two conditions there are two distinct roots in $\mathbb Z_5$.
\end{lemma}
\begin{proof}
The derivative has linear reduction with nonzero slope, hence its reduction has exactly one zero and that zero lifts uniquely by Hensel's lemma. Taylor expansion gives the displayed factorization and the unit reduction of the quotient. For $d<n$ a solution must satisfy $2v(x-x_*)=d$. Set $x=x_*+5^{d/2}u$ and divide by $5^d$. The equation modulo five has either zero or two simple roots in $u$. Each lifts uniquely to every precision. Each lifted class of $u$ modulo $5^{n-d}$ has $5^{d/2}$ lifts modulo $5^{n-d/2}$, which is the precision that determines $x$ modulo $5^n$. Thus in the split case there are exactly $2\cdot5^{d/2}$ choices for $x$.

For the probability estimate, the coefficients of $H$ modulo $5^l$ are determined by $A_{l+1}$. At the next step \eqref{ev6:change} changes $H$ by $5^l S(A_{l+2})B(j-1)$ modulo $5^{l+1}$. The critical point changes by a multiple of $5^l$. For $l\ge1$ this displacement has no effect on the critical value to precision $l+1$, since the old derivative vanishes at the old critical point and $2l\ge l+1$. The preceding progression is an odd unit. Thus continuation of the zero critical value imposes one prescribed digit residue at each step after the first. The digit rule gives the bound.
\end{proof}

\subsection{Proof for moving intervals}

The length of the interval controls the number of candidates in each residue class. We use this fact to obtain a bound independent of where the interval starts.

\begin{proof}[Proof of Theorem~\ref{ev6:window}]
First restrict to $5\nmid m$. Put $h=s+1$ and $n=h-D$. We may suppose $D\ge4$. In particular $n\ge D+1$ and $N\le5^{n-1}$. All coefficients through precision $5^h$ are determined by the unweighted path through $A_s$. A statement concerning a union of these last prefix intervals has probability among the unit seeds bounded above by an absolute constant times its probability on real paths. Indeed each interval has length $5^{-s}$ in $y$, and distinct seed points are spaced by at least $6\cdot5^{-s}$. There are $\gg5^s$ unit seeds. This comparison also works for any union of shorter prefixes.

For orders $3\le j<h+7$ the union bound and Theorem~\ref{et5:fixedj} give $O((s+1)\tau^{s/2})$, which is $O(5^{-2D/5})$ since $D\le s/2$ and $\tau<5^{-2/5}$. For the other orders a failure requires $B(j)\equiv0\bmod5^h$.

Condition on the prefix through $A_{n-1}$. On each progression the $x$ coming from $I$ are distinct modulo $5^n$. A candidate for a failure must already solve $G_t(x)=0\bmod 5^n$. We estimate its probability over the remaining $D$ digits. If $z=v(B(j-1))<D$ is known at this stage, at least $D-z$ consecutive steps prescribe a residue of $S$. Indeed for $d=n,\ldots,h-z-1$ the change \eqref{ev6:change} modulo $5^{d+z+1}$ is a multiple of $5^{d+z}$ with unit multiplier times $S(A_d)$. The valuation $z$ persists since $d>z$, and no later change affects that digit. Hence the conditional cost is $O(\tau^{D-z})$.

In case \textup{(i)} there is at most one candidate per progression. The prefixes with a candidate and $z\ge D$ have measure $O(\tau^D)$ by Lemma~\ref{ev6:coinc}. Those with $z=l<D$ have measure $O(\tau^l)$ by the same lemma for $l\ge1$, with the trivial estimate at $l=0$. The sum after the remaining steps is $O((D+1)\tau^D)$. In case \textup{(ii)} there are at most $25$ candidates per progression since at most two powers of five were removed before reaching a linear reduction. The preceding value has valuation at most one. This gives $O(\tau^{D-1})$.

In case \textup{(iii)} only the quadratic progression can contribute. If $v(c)\ge D-1$, its prefixes have measure $O(\tau^{D-1})$, since $D-1\le n-2$. Otherwise, for $l=v(c)<D-1$ there are at most $50\cdot5^{l/2}$ candidates by Lemma~\ref{ev6:critical}, allowing for the two removed powers of five. The preceding value is a unit. Their total cost is
\[
 \ll \tau^D\sum_{l=0}^{D-2}(\sqrt5\,\tau)^l
 \ll(\sqrt5\,\tau^2)^D .
\]
Case \textup{(iv)} has no candidates. Since $\sqrt5\,\tau^2<5^{-2/5}$ and $\tau<5^{-2/5}$, the asserted bound follows for unit seeds.

Finally let $m=5^d u$ with $5\nmid u$. The normalized series agree with those at $u$ up to units, by shifting the defining limit in height. The factor raised to $\epsilon$ contributes $5^{5d\epsilon}$ before normalization. The parameter $D$ for the shorter block is at least $D-d$. Sum the previous estimates against the proportion $O(5^{-d})$ of such seeds, using $\sum_{d\ge0}5^{-3d/5}<\infty$. This proves the result. For $N=o(5^s)$ the bound tends to zero. A vanishing exceptional proportion in complete blocks implies density zero up to arbitrary cutoffs by summing the geometric block lengths. For the range with $\phi$, take the maximum required upper endpoint per block. The first three orders are nonzero by Theorem~\ref{et:jets} and Corollary~\ref{et:edge}.
\end{proof}

\subsection{All orders and the effect of an arbitrary cutoff}

Boundedness over the entire series depends on whether the interpolating functions have roots. Counting the corresponding prefixes up to a variable endpoint then distinguishes complete blocks from partial ones.

\begin{proof}[Proof of Theorem~\ref{ev6:density}]
On the real path space let $E\subset[6,30)$ consist of those $y$ for which none of the four unweighted $G_t$ has a root in $\mathbb Z_5$. Write $|E|$ for ordinary length and put $\Lambda=|E|/24$. The classification gives the entire intervals
\[
  [11,12),\quad[19,21),\quad[23,24),\quad[27,29)
\]
in $E$, with all remaining contributions inside $[21,23)$. There, six of the ten prefixes $A_1$ are included outright. At the other four use the critical value of Lemma~\ref{ev6:critical}. A zero critical value gives a root, and when $c\ne0$ the nonsplitting criterion decides membership after finitely many digits. At stage $l$ the unresolved intervals have total length $O(\tau^l)$. Hence $E$ is approximable from within and without by finite unions of prefix intervals with an arbitrarily small difference of lengths.

We now relate this real set to actual seeds. At a fixed resolution $l$, ignore the unresolved intervals and the seeds with $s-v(m)+1<l+2$. The latter form a proportion $o(1)$ as $s\to\infty$. For every other seed the same decisions persist for both $\epsilon$, since their principal parts agree with the unweighted ones modulo $5^{l+2}$. In a quadratic progression this suffices because $H$ is known modulo $5^l$, its derivative has a unique simple zero, and the critical value is therefore known modulo $5^l$ as well. In an excluded resolved interval some $G_t$ has a root. For every $k$ one can choose arbitrarily large integral $x$ in that root's residue class modulo $5^k$. The corresponding coefficient is divisible by $5^k$ once $j\ge k+7$. Thus the valuations are unbounded.

In an included resolved interval every $G_t$ has valuation strictly less than $l+2$ everywhere. Indeed only the quadratic case needs checking, and the critical value there has valuation $d<l$ with no solution modulo $5^{d+1}$ for $H$. Thus every coefficient with $j\ge l+9$ has valuation below $l+2$. An exact zero at a lower order could still violate boundedness. Theorem~\ref{ev6:window} excludes all such failures up to a fraction tending to zero for fixed $l$. Counting points in the finitely many resolved intervals now gives, uniformly in $6\le y\le30$,
\[
 \#\{M\le m<yM/6:m\in\mathcal E\}
 =\frac M6|E\cap[6,y)|+O(M^{4/5}).
\]
For the indicated error bound let $l=\lfloor s/2\rfloor$ for sufficiently large $s$. The discarded seeds of large valuation give normalized error $O(5^{l+2-s})$, and counting lattice points in at most $24\cdot5^{l+1}$ intervals gives the same error by rounding. Unresolved prefixes contribute a further $O(\tau^l)$. The low-order window has length $l+9$ and therefore $D=\lfloor s/2\rfloor$ for large $s$. Its normalized error is $O(5^{-s/5})$. The same argument applies to either single series.

At $y=30$ we obtain the complete-block formula. Earlier blocks contain $\Lambda M+O(M^{4/5})$ members altogether, by geometric summation. Consequently all limiting cutoff ratios are the values of the continuous function
\[
 F(y)=\frac{6\Lambda+|E\cap[6,y)|}{y},\qquad 6\le y\le30.
\]
It decreases in each gap and increases in each fully included interval. The only undecided region is $21\le y\le23$, where
\[
 \frac{6\Lambda+3}{23}\le F(y)\le\frac{6\Lambda+5}{23}.
\]
Using $0.322<\Lambda<0.323$ from the computation below, comparison at the remaining endpoints gives the minimum at $19$ and maximum at $29$. Their respective values are $(6\Lambda+1)/19$ and $30\Lambda/29$. This proves all assertions subject to the following finite evaluation.
\end{proof}

\subsection{A finite certificate for the real constant}

Start with mass $6/24+6/120=3/10$ from the full intervals and the six immediate prefixes. Let $P_0=\{105,106,109,110\}$. For $l=1,2,\ldots$ test $A_{l+1}=5u+i$, $u\in P_{l-1}$, $0\le i<5$, by computing $c$ modulo $5^l$. Record the three counts $b_l$ (no root), $r_l$ (two roots) and $p_l$ (undecided). Retain precisely the undecided prefixes in $P_l$. The root test is that of Lemma~\ref{ev6:critical}. All three counts therefore give the following enclosure.
\[
 \Lambda_l=\frac3{10}+\sum_{j=1}^l\frac{b_j}{24\cdot5^{j+1}},
 \qquad \Lambda_l\le\Lambda\le\Lambda_l+\frac{p_l}{24\cdot5^{l+1}} .
\]
\[
\begin{array}{r|rrr@{\qquad}r|rrr}
 l&b_l&r_l&p_l&l&b_l&r_l&p_l\\\hline
 1&10&6&4 &9&4&8&3\\
 2&16&0&4 &10&11&0&4\\
 3&8&9&3 &11&8&4&8\\
 4&10&0&5 &12&33&0&7\\
 5&12&7&6 &13&14&11&10\\
 6&23&0&7 &14&39&0&11\\
 7&16&15&4 &15&18&23&14\\
 8&17&0&3 &16&51&0&19
\end{array}
\]
In particular $\Lambda_{16}=2954526047683/9155273437500$ and the remaining uncertainty is at most $19/(24\cdot5^{17})$.

Here are details to verify the table without forming products with billions of individual factors. The standalone program \texttt{etacritical.py} uses $k=l+2$ and evaluates triples at each center $X=-i$, truncated after the quadratic term modulo $5^k$. For $F(N,Z)=\prod_{1\le j\le N,\ 5\nmid j}(1+Z/j)$ we have
\[
 L_a(T)=\frac{F(a,6T)}
 {F(\lfloor a/2\rfloor,3T)\,F(\lfloor a/6\rfloor,T)^3}.
\]
Write $F_d(Z)=F(5^d,Z)$. The initial polynomial $F_1$ uses four unit factors, and
\[
 F_{d+1}(Z)=\prod_{u=0}^4
    \frac{F_d(u5^d+Z)}{F_d(u5^d)}.
\]
Use the quotient by the ideal $(5,Z)^k$, since all shifts in this recursion and all final substitutions belong to $(5,Z)$ or are divisible by five, respectively. Degree $k$ and above can therefore be discarded after every product. A block from $q+1$ to $q+5^d$ with $5^d\mid q$ and $d\ge1$ contributes $F_d(q+Z)/F_d(q)$. Partition a prefix by its base-five digits and handle the final at most four factors directly. This computes every required triple with only unit divisions.

To evaluate the critical point use $H(x)$ modulo $5^l$ from the triples and the exact integer power $(-i)^{-t-4x}$. The quadratic reduction gives the first digit of $x_*$. If $x$ is correct modulo $5^e$, $1\le e<\lceil l/2\rceil$, then
\[
 H(x+5^e)-H(x-5^e)\equiv 2\cdot5^e H'(x)\pmod{5^{2e+1}} .
\]
Dividing by $5^{2e}$ and multiplying by $-(4a)^{-1}$ modulo five gives the next digit, since $H''\equiv2a\bmod5$. The resulting $x$ is correct modulo $5^{\lceil l/2\rceil}$ and the critical value is correct modulo $5^l$ by the quadratic factorization. For the first three stages the verifier also compares every triple to the direct product.

\begin{figure}[htb]
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(416,172)
\color{black!14}
\qbezier[1860](33.000,38.120)(219.000,38.120)(405.000,38.120)
\put(26.000,38.120){\makebox(0,0)[r]{\footnotesize \color{tinta}15\%}}
\qbezier[1860](33.000,65.920)(219.000,65.920)(405.000,65.920)
\put(26.000,65.920){\makebox(0,0)[r]{\footnotesize \color{tinta}20\%}}
\qbezier[1860](33.000,93.720)(219.000,93.720)(405.000,93.720)
\put(26.000,93.720){\makebox(0,0)[r]{\footnotesize \color{tinta}25\%}}
\qbezier[1860](33.000,121.520)(219.000,121.520)(405.000,121.520)
\put(26.000,121.520){\makebox(0,0)[r]{\footnotesize \color{tinta}30\%}}
\qbezier[1860](33.000,149.320)(219.000,149.320)(405.000,149.320)
\put(26.000,149.320){\makebox(0,0)[r]{\footnotesize \color{tinta}35\%}}
\color{ocre}
\qbezier[20](33.000,134.148)(35.000,134.148)(37.000,134.148)
\qbezier[20](41.000,134.148)(43.000,134.148)(45.000,134.148)
\qbezier[20](49.000,134.148)(51.000,134.148)(53.000,134.148)
\qbezier[20](57.000,134.148)(59.000,134.148)(61.000,134.148)
\qbezier[20](65.000,134.148)(67.000,134.148)(69.000,134.148)
\qbezier[20](73.000,134.148)(75.000,134.148)(77.000,134.148)
\qbezier[20](81.000,134.148)(83.000,134.148)(85.000,134.148)
\qbezier[20](89.000,134.148)(91.000,134.148)(93.000,134.148)
\qbezier[20](97.000,134.148)(99.000,134.148)(101.000,134.148)
\qbezier[20](105.000,134.148)(107.000,134.148)(109.000,134.148)
\qbezier[20](113.000,134.148)(115.000,134.148)(117.000,134.148)
\qbezier[20](121.000,134.148)(123.000,134.148)(125.000,134.148)
\qbezier[20](129.000,134.148)(131.000,134.148)(133.000,134.148)
\qbezier[20](137.000,134.148)(139.000,134.148)(141.000,134.148)
\qbezier[20](145.000,134.148)(147.000,134.148)(149.000,134.148)
\qbezier[20](153.000,134.148)(155.000,134.148)(157.000,134.148)
\qbezier[20](161.000,134.148)(163.000,134.148)(165.000,134.148)
\qbezier[20](169.000,134.148)(171.000,134.148)(173.000,134.148)
\qbezier[20](177.000,134.148)(179.000,134.148)(181.000,134.148)
\qbezier[20](185.000,134.148)(187.000,134.148)(189.000,134.148)
\qbezier[20](193.000,134.148)(195.000,134.148)(197.000,134.148)
\qbezier[20](201.000,134.148)(203.000,134.148)(205.000,134.148)
\qbezier[20](209.000,134.148)(211.000,134.148)(213.000,134.148)
\qbezier[20](217.000,134.148)(219.000,134.148)(221.000,134.148)
\qbezier[20](225.000,134.148)(227.000,134.148)(229.000,134.148)
\qbezier[20](233.000,134.148)(235.000,134.148)(237.000,134.148)
\qbezier[20](241.000,134.148)(243.000,134.148)(245.000,134.148)
\qbezier[20](249.000,134.148)(251.000,134.148)(253.000,134.148)
\qbezier[20](257.000,134.148)(259.000,134.148)(261.000,134.148)
\qbezier[20](265.000,134.148)(267.000,134.148)(269.000,134.148)
\qbezier[20](273.000,134.148)(275.000,134.148)(277.000,134.148)
\qbezier[20](281.000,134.148)(283.000,134.148)(285.000,134.148)
\qbezier[20](289.000,134.148)(291.000,134.148)(293.000,134.148)
\qbezier[20](297.000,134.148)(299.000,134.148)(301.000,134.148)
\qbezier[20](305.000,134.148)(307.000,134.148)(309.000,134.148)
\qbezier[20](313.000,134.148)(315.000,134.148)(317.000,134.148)
\qbezier[20](321.000,134.148)(323.000,134.148)(325.000,134.148)
\qbezier[20](329.000,134.148)(331.000,134.148)(333.000,134.148)
\qbezier[20](337.000,134.148)(339.000,134.148)(341.000,134.148)
\qbezier[20](345.000,134.148)(347.000,134.148)(349.000,134.148)
\qbezier[20](353.000,134.148)(355.000,134.148)(357.000,134.148)
\qbezier[20](361.000,134.148)(363.000,134.148)(365.000,134.148)
\qbezier[20](369.000,134.148)(371.000,134.148)(373.000,134.148)
\qbezier[20](377.000,134.148)(379.000,134.148)(381.000,134.148)
\qbezier[20](385.000,134.148)(387.000,134.148)(389.000,134.148)
\qbezier[20](393.000,134.148)(395.000,134.148)(397.000,134.148)
\qbezier[20](401.000,134.148)(403.000,134.148)(405.000,134.148)
\put(185.000,142.148){\makebox(0,0)[c]{\footnotesize $ \Lambda \simeq 0.322713$}}
\color{tinta}
\put(33.000,20.000){\makebox(0,0)[c]{\footnotesize $6$}}
\put(79.500,20.000){\makebox(0,0)[c]{\footnotesize $9$}}
\put(110.500,20.000){\makebox(0,0)[c]{\footnotesize $11$}}
\put(126.000,20.000){\makebox(0,0)[c]{\footnotesize $12$}}
\put(172.500,20.000){\makebox(0,0)[c]{\footnotesize $15$}}
\put(234.500,20.000){\makebox(0,0)[c]{\footnotesize $19$}}
\put(265.500,20.000){\makebox(0,0)[c]{\footnotesize $21$}}
\put(296.500,20.000){\makebox(0,0)[c]{\footnotesize $23$}}
\put(312.000,20.000){\makebox(0,0)[c]{\footnotesize $24$}}
\put(358.500,20.000){\makebox(0,0)[c]{\footnotesize $27$}}
\put(389.500,20.000){\makebox(0,0)[c]{\footnotesize $29$}}
\put(405.000,20.000){\makebox(0,0)[c]{\footnotesize $30$}}
\put(220.000,6.000){\makebox(0,0)[c]{\footnotesize Cutoff $y=6N/5^s$}}
\color{mar}\linethickness{1.25pt}
\qbezier[29](33.000,134.148)(34.550,131.254)(36.100,128.360)
\qbezier[28](36.100,128.360)(37.650,125.647)(39.200,122.934)
\qbezier[26](39.200,122.934)(40.750,120.385)(42.300,117.837)
\qbezier[24](42.300,117.837)(43.850,115.438)(45.400,113.039)
\qbezier[23](45.400,113.039)(46.950,110.778)(48.500,108.516)
\qbezier[22](48.500,108.516)(50.050,106.380)(51.600,104.244)
\qbezier[21](51.600,104.244)(53.150,102.223)(54.700,100.203)
\qbezier[20](54.700,100.203)(56.250,98.288)(57.800,96.374)
\qbezier[19](57.800,96.374)(59.350,94.558)(60.900,92.742)
\qbezier[18](60.900,92.742)(62.450,91.017)(64.000,89.291)
\qbezier[17](64.000,89.291)(65.550,87.650)(67.100,86.009)
\qbezier[16](67.100,86.009)(68.650,84.446)(70.200,82.883)
\qbezier[16](70.200,82.883)(71.750,81.393)(73.300,79.903)
\qbezier[16](73.300,79.903)(74.850,78.480)(76.400,77.058)
\qbezier[16](76.400,77.058)(77.950,75.698)(79.500,74.339)
\qbezier[16](79.500,74.339)(81.050,73.039)(82.600,71.739)
\qbezier[16](82.600,71.739)(84.150,70.494)(85.700,69.249)
\qbezier[16](85.700,69.249)(87.250,68.056)(88.800,66.863)
\qbezier[16](88.800,66.863)(90.350,65.718)(91.900,64.574)
\qbezier[16](91.900,64.574)(93.450,63.476)(95.000,62.377)
\qbezier[16](95.000,62.377)(96.550,61.322)(98.100,60.266)
\qbezier[16](98.100,60.266)(99.650,59.251)(101.200,58.236)
\qbezier[16](101.200,58.236)(102.750,57.260)(104.300,56.283)
\qbezier[16](104.300,56.283)(105.850,55.343)(107.400,54.402)
\qbezier[16](107.400,54.402)(108.950,53.496)(110.500,52.590)
\qbezier[41](110.500,52.590)(112.050,56.681)(113.600,60.771)
\qbezier[40](113.600,60.771)(115.150,64.718)(116.700,68.665)
\qbezier[39](116.700,68.665)(118.250,72.476)(119.800,76.286)
\qbezier[37](119.800,76.286)(121.350,79.968)(122.900,83.650)
\qbezier[36](122.900,83.650)(124.450,87.209)(126.000,90.768)
\qbezier[16](126.000,90.768)(127.550,89.652)(129.100,88.537)
\qbezier[16](129.100,88.537)(130.650,87.458)(132.200,86.379)
\qbezier[16](132.200,86.379)(133.750,85.334)(135.300,84.289)
\qbezier[16](135.300,84.289)(136.850,83.277)(138.400,82.265)
\qbezier[16](138.400,82.265)(139.950,81.283)(141.500,80.302)
\qbezier[16](141.500,80.302)(143.050,79.351)(144.600,78.400)
\qbezier[16](144.600,78.400)(146.150,77.477)(147.700,76.554)
\qbezier[16](147.700,76.554)(149.250,75.658)(150.800,74.762)
\qbezier[16](150.800,74.762)(152.350,73.892)(153.900,73.022)
\qbezier[16](153.900,73.022)(155.450,72.177)(157.000,71.332)
\qbezier[16](157.000,71.332)(158.550,70.511)(160.100,69.690)
\qbezier[16](160.100,69.690)(161.650,68.891)(163.200,68.093)
\qbezier[16](163.200,68.093)(164.750,67.316)(166.300,66.540)
\qbezier[16](166.300,66.540)(167.850,65.784)(169.400,65.029)
\qbezier[16](169.400,65.029)(170.950,64.293)(172.500,63.558)
\qbezier[16](172.500,63.558)(174.050,62.842)(175.600,62.126)
\qbezier[16](175.600,62.126)(177.150,61.429)(178.700,60.731)
\qbezier[16](178.700,60.731)(180.250,60.052)(181.800,59.372)
\qbezier[16](181.800,59.372)(183.350,58.710)(184.900,58.047)
\qbezier[16](184.900,58.047)(186.450,57.401)(188.000,56.756)
\qbezier[16](188.000,56.756)(189.550,56.126)(191.100,55.496)
\qbezier[16](191.100,55.496)(192.650,54.881)(194.200,54.267)
\qbezier[16](194.200,54.267)(195.750,53.667)(197.300,53.068)
\qbezier[16](197.300,53.068)(198.850,52.482)(200.400,51.897)
\qbezier[16](200.400,51.897)(201.950,51.325)(203.500,50.754)
\qbezier[16](203.500,50.754)(205.050,50.195)(206.600,49.637)
\qbezier[16](206.600,49.637)(208.150,49.091)(209.700,48.546)
\qbezier[16](209.700,48.546)(211.250,48.013)(212.800,47.480)
\qbezier[16](212.800,47.480)(214.350,46.959)(215.900,46.437)
\qbezier[16](215.900,46.437)(217.450,45.928)(219.000,45.418)
\qbezier[16](219.000,45.418)(220.550,44.920)(222.100,44.422)
\qbezier[16](222.100,44.422)(223.650,43.934)(225.200,43.447)
\qbezier[16](225.200,43.447)(226.750,42.970)(228.300,42.493)
\qbezier[16](228.300,42.493)(229.850,42.026)(231.400,41.559)
\qbezier[16](231.400,41.559)(232.950,41.102)(234.500,40.645)
\qbezier[25](234.500,40.645)(236.050,43.093)(237.600,45.541)
\qbezier[24](237.600,45.541)(239.150,47.939)(240.700,50.337)
\qbezier[24](240.700,50.337)(242.250,52.686)(243.800,55.035)
\qbezier[24](243.800,55.035)(245.350,57.336)(246.900,59.638)
\qbezier[23](246.900,59.638)(248.450,61.893)(250.000,64.149)
\qbezier[23](250.000,64.149)(251.550,66.359)(253.100,68.570)
\qbezier[22](253.100,68.570)(254.650,70.737)(256.200,72.905)
\qbezier[22](256.200,72.905)(257.750,75.030)(259.300,77.155)
\qbezier[21](259.300,77.155)(260.850,79.240)(262.400,81.324)
\qbezier[21](262.400,81.324)(263.950,83.369)(265.500,85.414)
\qbezier[3](265.500,85.414)(265.562,85.495)(265.624,85.576)
\qbezier[3](265.624,85.576)(265.686,85.657)(265.748,85.738)
\qbezier[3](265.748,85.738)(265.810,85.818)(265.872,85.899)
\qbezier[3](265.872,85.899)(265.934,85.980)(265.996,86.061)
\qbezier[3](265.996,86.061)(266.058,86.142)(266.120,86.222)
\qbezier[3](266.120,86.222)(266.182,86.239)(266.244,86.257)
\qbezier[3](266.244,86.257)(266.306,86.337)(266.368,86.418)
\qbezier[3](266.368,86.418)(266.430,86.499)(266.492,86.579)
\qbezier[3](266.492,86.579)(266.554,86.660)(266.616,86.740)
\qbezier[3](266.616,86.740)(266.678,86.821)(266.740,86.901)
\qbezier[3](266.740,86.901)(266.802,86.981)(266.864,87.062)
\qbezier[3](266.864,87.062)(266.926,87.142)(266.988,87.223)
\qbezier[3](266.988,87.223)(267.050,87.303)(267.112,87.383)
\qbezier[3](267.112,87.383)(267.174,87.463)(267.236,87.543)
\qbezier[3](267.236,87.543)(267.298,87.624)(267.360,87.704)
\qbezier[3](267.360,87.704)(267.422,87.784)(267.484,87.864)
\qbezier[3](267.484,87.864)(267.546,87.944)(267.608,88.024)
\qbezier[3](267.608,88.024)(267.670,88.104)(267.732,88.184)
\qbezier[3](267.732,88.184)(267.794,88.264)(267.856,88.344)
\qbezier[3](267.856,88.344)(267.918,88.424)(267.980,88.503)
\qbezier[3](267.980,88.503)(268.042,88.478)(268.104,88.453)
\qbezier[3](268.104,88.453)(268.166,88.428)(268.228,88.402)
\qbezier[3](268.228,88.402)(268.290,88.377)(268.352,88.352)
\qbezier[3](268.352,88.352)(268.414,88.327)(268.476,88.301)
\qbezier[3](268.476,88.301)(268.538,88.276)(268.600,88.251)
\qbezier[3](268.600,88.251)(268.600,88.251)(268.600,88.251)
\qbezier[3](268.600,88.251)(268.662,88.226)(268.724,88.201)
\qbezier[3](268.724,88.201)(268.786,88.175)(268.848,88.150)
\qbezier[3](268.848,88.150)(268.910,88.125)(268.972,88.100)
\qbezier[3](268.972,88.100)(269.034,88.075)(269.096,88.050)
\qbezier[3](269.096,88.050)(269.158,88.025)(269.220,88.000)
\qbezier[3](269.220,88.000)(269.282,88.079)(269.344,88.159)
\qbezier[3](269.344,88.159)(269.406,88.238)(269.468,88.318)
\qbezier[3](269.468,88.318)(269.530,88.397)(269.592,88.477)
\qbezier[3](269.592,88.477)(269.654,88.556)(269.716,88.635)
\qbezier[3](269.716,88.635)(269.778,88.715)(269.840,88.794)
\qbezier[3](269.840,88.794)(269.902,88.873)(269.964,88.953)
\qbezier[3](269.964,88.953)(270.026,89.032)(270.088,89.111)
\qbezier[3](270.088,89.111)(270.150,89.190)(270.212,89.269)
\qbezier[3](270.212,89.269)(270.274,89.349)(270.336,89.428)
\qbezier[3](270.336,89.428)(270.398,89.507)(270.460,89.586)
\qbezier[3](270.460,89.586)(270.522,89.560)(270.584,89.535)
\qbezier[3](270.584,89.535)(270.646,89.510)(270.708,89.485)
\qbezier[3](270.708,89.485)(270.770,89.459)(270.832,89.434)
\qbezier[3](270.832,89.434)(270.894,89.409)(270.956,89.384)
\qbezier[3](270.956,89.384)(271.018,89.358)(271.080,89.333)
\qbezier[3](271.080,89.333)(271.142,89.412)(271.204,89.491)
\qbezier[3](271.204,89.491)(271.266,89.570)(271.328,89.649)
\qbezier[3](271.328,89.649)(271.390,89.727)(271.452,89.806)
\qbezier[3](271.452,89.806)(271.514,89.885)(271.576,89.964)
\qbezier[3](271.576,89.964)(271.638,90.042)(271.700,90.121)
\qbezier[3](271.700,90.121)(271.762,90.199)(271.824,90.278)
\qbezier[3](271.824,90.278)(271.886,90.357)(271.948,90.435)
\qbezier[3](271.948,90.435)(272.010,90.514)(272.072,90.592)
\qbezier[3](272.072,90.592)(272.134,90.670)(272.196,90.749)
\qbezier[3](272.196,90.749)(272.258,90.827)(272.320,90.906)
\qbezier[3](272.320,90.906)(272.382,90.984)(272.444,91.062)
\qbezier[3](272.444,91.062)(272.506,91.140)(272.568,91.219)
\qbezier[3](272.568,91.219)(272.630,91.297)(272.692,91.375)
\qbezier[3](272.692,91.375)(272.754,91.453)(272.816,91.531)
\qbezier[3](272.816,91.531)(272.878,91.609)(272.940,91.687)
\qbezier[3](272.940,91.687)(273.002,91.765)(273.064,91.843)
\qbezier[3](273.064,91.843)(273.126,91.921)(273.188,91.999)
\qbezier[3](273.188,91.999)(273.250,92.077)(273.312,92.155)
\qbezier[3](273.312,92.155)(273.374,92.233)(273.436,92.311)
\qbezier[3](273.436,92.311)(273.498,92.388)(273.560,92.466)
\qbezier[3](273.560,92.466)(273.622,92.544)(273.684,92.622)
\qbezier[3](273.684,92.622)(273.746,92.699)(273.808,92.777)
\qbezier[3](273.808,92.777)(273.870,92.854)(273.932,92.932)
\qbezier[3](273.932,92.932)(273.994,93.010)(274.056,93.087)
\qbezier[3](274.056,93.087)(274.118,93.165)(274.180,93.242)
\qbezier[3](274.180,93.242)(274.242,93.320)(274.304,93.397)
\qbezier[3](274.304,93.397)(274.366,93.474)(274.428,93.552)
\qbezier[3](274.428,93.552)(274.490,93.629)(274.552,93.706)
\qbezier[3](274.552,93.706)(274.614,93.784)(274.676,93.861)
\qbezier[3](274.676,93.861)(274.738,93.938)(274.800,94.015)
\qbezier[3](274.800,94.015)(274.862,94.092)(274.924,94.170)
\qbezier[3](274.924,94.170)(274.986,94.247)(275.048,94.324)
\qbezier[3](275.048,94.324)(275.110,94.401)(275.172,94.478)
\qbezier[3](275.172,94.478)(275.234,94.555)(275.296,94.632)
\qbezier[3](275.296,94.632)(275.358,94.709)(275.420,94.786)
\qbezier[3](275.420,94.786)(275.482,94.862)(275.544,94.939)
\qbezier[3](275.544,94.939)(275.606,95.016)(275.668,95.093)
\qbezier[3](275.668,95.093)(275.730,95.170)(275.792,95.246)
\qbezier[3](275.792,95.246)(275.854,95.323)(275.916,95.400)
\qbezier[3](275.916,95.400)(275.978,95.476)(276.040,95.553)
\qbezier[3](276.040,95.553)(276.102,95.629)(276.164,95.706)
\qbezier[3](276.164,95.706)(276.226,95.783)(276.288,95.859)
\qbezier[3](276.288,95.859)(276.350,95.936)(276.412,96.012)
\qbezier[3](276.412,96.012)(276.474,96.088)(276.536,96.165)
\qbezier[3](276.536,96.165)(276.598,96.241)(276.660,96.317)
\qbezier[3](276.660,96.317)(276.722,96.394)(276.784,96.470)
\qbezier[3](276.784,96.470)(276.846,96.546)(276.908,96.623)
\qbezier[3](276.908,96.623)(276.970,96.699)(277.032,96.775)
\qbezier[3](277.032,96.775)(277.094,96.851)(277.156,96.927)
\qbezier[3](277.156,96.927)(277.218,97.003)(277.280,97.079)
\qbezier[3](277.280,97.079)(277.342,97.155)(277.404,97.231)
\qbezier[3](277.404,97.231)(277.466,97.307)(277.528,97.383)
\qbezier[3](277.528,97.383)(277.590,97.459)(277.652,97.535)
\qbezier[3](277.652,97.535)(277.714,97.611)(277.776,97.687)
\qbezier[3](277.776,97.687)(277.838,97.762)(277.900,97.838)
\qbezier[3](277.900,97.838)(277.962,97.914)(278.024,97.990)
\qbezier[3](278.024,97.990)(278.086,98.065)(278.148,98.141)
\qbezier[3](278.148,98.141)(278.210,98.217)(278.272,98.292)
\qbezier[3](278.272,98.292)(278.334,98.368)(278.396,98.443)
\qbezier[3](278.396,98.443)(278.458,98.519)(278.520,98.594)
\qbezier[3](278.520,98.594)(278.582,98.568)(278.644,98.542)
\qbezier[3](278.644,98.542)(278.706,98.515)(278.768,98.489)
\qbezier[3](278.768,98.489)(278.830,98.463)(278.892,98.437)
\qbezier[3](278.892,98.437)(278.954,98.410)(279.016,98.384)
\qbezier[3](279.016,98.384)(279.078,98.358)(279.140,98.331)
\qbezier[3](279.140,98.331)(279.202,98.407)(279.264,98.482)
\qbezier[3](279.264,98.482)(279.326,98.557)(279.388,98.633)
\qbezier[3](279.388,98.633)(279.450,98.708)(279.512,98.783)
\qbezier[3](279.512,98.783)(279.574,98.858)(279.636,98.934)
\qbezier[3](279.636,98.934)(279.698,99.009)(279.760,99.084)
\qbezier[3](279.760,99.084)(279.822,99.159)(279.884,99.234)
\qbezier[3](279.884,99.234)(279.946,99.309)(280.008,99.384)
\qbezier[3](280.008,99.384)(280.070,99.459)(280.132,99.534)
\qbezier[3](280.132,99.534)(280.194,99.609)(280.256,99.684)
\qbezier[3](280.256,99.684)(280.318,99.759)(280.380,99.834)
\qbezier[3](280.380,99.834)(280.442,99.807)(280.504,99.781)
\qbezier[3](280.504,99.781)(280.566,99.754)(280.628,99.728)
\qbezier[3](280.628,99.728)(280.690,99.702)(280.752,99.675)
\qbezier[3](280.752,99.675)(280.814,99.649)(280.876,99.623)
\qbezier[3](280.876,99.623)(280.938,99.596)(281.000,99.570)
\qbezier[3](281.000,99.570)(281.062,99.544)(281.124,99.517)
\qbezier[3](281.124,99.517)(281.186,99.491)(281.248,99.465)
\qbezier[3](281.248,99.465)(281.310,99.438)(281.372,99.412)
\qbezier[3](281.372,99.412)(281.434,99.386)(281.496,99.360)
\qbezier[3](281.496,99.360)(281.558,99.333)(281.620,99.307)
\qbezier[3](281.620,99.307)(281.682,99.382)(281.744,99.456)
\qbezier[3](281.744,99.456)(281.806,99.531)(281.868,99.605)
\qbezier[3](281.868,99.605)(281.930,99.680)(281.992,99.754)
\qbezier[3](281.992,99.754)(282.054,99.829)(282.116,99.903)
\qbezier[3](282.116,99.903)(282.178,99.978)(282.240,100.052)
\qbezier[3](282.240,100.052)(282.302,100.127)(282.364,100.201)
\qbezier[3](282.364,100.201)(282.426,100.275)(282.488,100.350)
\qbezier[3](282.488,100.350)(282.550,100.424)(282.612,100.498)
\qbezier[3](282.612,100.498)(282.674,100.572)(282.736,100.647)
\qbezier[3](282.736,100.647)(282.798,100.721)(282.860,100.795)
\qbezier[3](282.860,100.795)(282.922,100.869)(282.984,100.943)
\qbezier[3](282.984,100.943)(283.046,101.017)(283.108,101.091)
\qbezier[3](283.108,101.091)(283.170,101.165)(283.232,101.239)
\qbezier[3](283.232,101.239)(283.294,101.313)(283.356,101.387)
\qbezier[3](283.356,101.387)(283.418,101.461)(283.480,101.535)
\qbezier[3](283.480,101.535)(283.542,101.609)(283.604,101.683)
\qbezier[3](283.604,101.683)(283.666,101.756)(283.728,101.830)
\qbezier[3](283.728,101.830)(283.790,101.904)(283.852,101.978)
\qbezier[3](283.852,101.978)(283.914,101.990)(283.976,102.003)
\qbezier[3](283.976,102.003)(284.038,102.011)(284.100,102.020)
\qbezier[3](284.100,102.020)(284.162,102.093)(284.224,102.167)
\qbezier[3](284.224,102.167)(284.286,102.240)(284.348,102.314)
\qbezier[3](284.348,102.314)(284.410,102.388)(284.472,102.461)
\qbezier[3](284.472,102.461)(284.534,102.535)(284.596,102.608)
\qbezier[3](284.596,102.608)(284.658,102.681)(284.720,102.755)
\qbezier[3](284.720,102.755)(284.782,102.828)(284.844,102.901)
\qbezier[3](284.844,102.901)(284.906,102.975)(284.968,103.048)
\qbezier[3](284.968,103.048)(285.030,103.121)(285.092,103.195)
\qbezier[3](285.092,103.195)(285.154,103.268)(285.216,103.341)
\qbezier[3](285.216,103.341)(285.278,103.414)(285.340,103.487)
\qbezier[3](285.340,103.487)(285.402,103.560)(285.464,103.633)
\qbezier[3](285.464,103.633)(285.526,103.706)(285.588,103.779)
\qbezier[3](285.588,103.779)(285.650,103.852)(285.712,103.925)
\qbezier[3](285.712,103.925)(285.774,103.998)(285.836,104.071)
\qbezier[3](285.836,104.071)(285.898,104.144)(285.960,104.217)
\qbezier[3](285.960,104.217)(286.022,104.290)(286.084,104.363)
\qbezier[3](286.084,104.363)(286.146,104.435)(286.208,104.508)
\qbezier[3](286.208,104.508)(286.270,104.581)(286.332,104.654)
\qbezier[3](286.332,104.654)(286.394,104.726)(286.456,104.799)
\qbezier[3](286.456,104.799)(286.518,104.872)(286.580,104.944)
\qbezier[3](286.580,104.944)(286.642,105.017)(286.704,105.089)
\qbezier[3](286.704,105.089)(286.766,105.162)(286.828,105.234)
\qbezier[3](286.828,105.234)(286.890,105.307)(286.952,105.379)
\qbezier[3](286.952,105.379)(287.014,105.452)(287.076,105.524)
\qbezier[3](287.076,105.524)(287.138,105.596)(287.200,105.669)
\qbezier[3](287.200,105.669)(287.200,105.669)(287.200,105.669)
\qbezier[3](287.200,105.669)(287.262,105.741)(287.324,105.813)
\qbezier[3](287.324,105.813)(287.386,105.886)(287.448,105.958)
\qbezier[3](287.448,105.958)(287.510,106.030)(287.572,106.102)
\qbezier[3](287.572,106.102)(287.634,106.174)(287.696,106.247)
\qbezier[3](287.696,106.247)(287.758,106.319)(287.820,106.391)
\qbezier[3](287.820,106.391)(287.882,106.463)(287.944,106.535)
\qbezier[3](287.944,106.535)(288.006,106.607)(288.068,106.679)
\qbezier[3](288.068,106.679)(288.130,106.751)(288.192,106.823)
\qbezier[3](288.192,106.823)(288.254,106.895)(288.316,106.967)
\qbezier[3](288.316,106.967)(288.378,107.038)(288.440,107.110)
\qbezier[3](288.440,107.110)(288.502,107.182)(288.564,107.254)
\qbezier[3](288.564,107.254)(288.626,107.326)(288.688,107.397)
\qbezier[3](288.688,107.397)(288.750,107.469)(288.812,107.541)
\qbezier[3](288.812,107.541)(288.874,107.612)(288.936,107.684)
\qbezier[3](288.936,107.684)(288.998,107.756)(289.060,107.827)
\qbezier[3](289.060,107.827)(289.122,107.899)(289.184,107.970)
\qbezier[3](289.184,107.970)(289.246,108.042)(289.308,108.113)
\qbezier[3](289.308,108.113)(289.370,108.185)(289.432,108.256)
\qbezier[3](289.432,108.256)(289.494,108.327)(289.556,108.399)
\qbezier[3](289.556,108.399)(289.618,108.470)(289.680,108.542)
\qbezier[3](289.680,108.542)(289.742,108.613)(289.804,108.684)
\qbezier[3](289.804,108.684)(289.866,108.755)(289.928,108.827)
\qbezier[3](289.928,108.827)(289.990,108.898)(290.052,108.969)
\qbezier[3](290.052,108.969)(290.114,109.040)(290.176,109.111)
\qbezier[3](290.176,109.111)(290.238,109.182)(290.300,109.253)
\qbezier[3](290.300,109.253)(290.362,109.324)(290.424,109.395)
\qbezier[3](290.424,109.395)(290.486,109.466)(290.548,109.537)
\qbezier[3](290.548,109.537)(290.610,109.608)(290.672,109.679)
\qbezier[3](290.672,109.679)(290.734,109.750)(290.796,109.821)
\qbezier[3](290.796,109.821)(290.858,109.892)(290.920,109.963)
\qbezier[3](290.920,109.963)(290.982,110.033)(291.044,110.104)
\qbezier[3](291.044,110.104)(291.106,110.175)(291.168,110.246)
\qbezier[3](291.168,110.246)(291.230,110.316)(291.292,110.387)
\qbezier[3](291.292,110.387)(291.354,110.458)(291.416,110.528)
\qbezier[3](291.416,110.528)(291.478,110.599)(291.540,110.669)
\qbezier[3](291.540,110.669)(291.602,110.740)(291.664,110.810)
\qbezier[3](291.664,110.810)(291.726,110.881)(291.788,110.951)
\qbezier[3](291.788,110.951)(291.850,111.022)(291.912,111.092)
\qbezier[3](291.912,111.092)(291.974,111.163)(292.036,111.233)
\qbezier[3](292.036,111.233)(292.098,111.303)(292.160,111.374)
\qbezier[3](292.160,111.374)(292.222,111.444)(292.284,111.514)
\qbezier[3](292.284,111.514)(292.346,111.585)(292.408,111.655)
\qbezier[3](292.408,111.655)(292.470,111.725)(292.532,111.795)
\qbezier[3](292.532,111.795)(292.594,111.865)(292.656,111.935)
\qbezier[3](292.656,111.935)(292.718,112.006)(292.780,112.076)
\qbezier[3](292.780,112.076)(292.842,112.146)(292.904,112.216)
\qbezier[3](292.904,112.216)(292.966,112.286)(293.028,112.356)
\qbezier[3](293.028,112.356)(293.090,112.426)(293.152,112.495)
\qbezier[3](293.152,112.495)(293.214,112.565)(293.276,112.635)
\qbezier[3](293.276,112.635)(293.338,112.705)(293.400,112.775)
\qbezier[3](293.400,112.775)(293.462,112.845)(293.524,112.915)
\qbezier[3](293.524,112.915)(293.586,112.984)(293.648,113.054)
\qbezier[3](293.648,113.054)(293.710,113.124)(293.772,113.193)
\qbezier[3](293.772,113.193)(293.834,113.263)(293.896,113.333)
\qbezier[3](293.896,113.333)(293.958,113.402)(294.020,113.472)
\qbezier[3](294.020,113.472)(294.082,113.541)(294.144,113.611)
\qbezier[3](294.144,113.611)(294.206,113.680)(294.268,113.750)
\qbezier[3](294.268,113.750)(294.330,113.819)(294.392,113.889)
\qbezier[3](294.392,113.889)(294.454,113.958)(294.516,114.028)
\qbezier[3](294.516,114.028)(294.578,114.097)(294.640,114.166)
\qbezier[3](294.640,114.166)(294.702,114.236)(294.764,114.305)
\qbezier[3](294.764,114.305)(294.826,114.374)(294.888,114.443)
\qbezier[3](294.888,114.443)(294.950,114.513)(295.012,114.582)
\qbezier[3](295.012,114.582)(295.074,114.651)(295.136,114.720)
\qbezier[3](295.136,114.720)(295.198,114.789)(295.260,114.858)
\qbezier[3](295.260,114.858)(295.322,114.928)(295.384,114.997)
\qbezier[3](295.384,114.997)(295.446,115.066)(295.508,115.135)
\qbezier[3](295.508,115.135)(295.570,115.204)(295.632,115.273)
\qbezier[3](295.632,115.273)(295.694,115.341)(295.756,115.410)
\qbezier[3](295.756,115.410)(295.818,115.479)(295.880,115.548)
\qbezier[3](295.880,115.548)(295.942,115.617)(296.004,115.686)
\qbezier[3](296.004,115.686)(296.066,115.755)(296.128,115.823)
\qbezier[3](296.128,115.823)(296.190,115.892)(296.252,115.961)
\qbezier[3](296.252,115.961)(296.314,116.029)(296.376,116.098)
\qbezier[3](296.376,116.098)(296.438,116.167)(296.500,116.235)
\qbezier[18](296.500,116.235)(298.050,117.936)(299.600,119.636)
\qbezier[17](299.600,119.636)(301.150,121.307)(302.700,122.979)
\qbezier[17](302.700,122.979)(304.250,124.622)(305.800,126.265)
\qbezier[17](305.800,126.265)(307.350,127.880)(308.900,129.495)
\qbezier[16](308.900,129.495)(310.450,131.084)(312.000,132.672)
\qbezier[16](312.000,132.672)(313.550,131.937)(315.100,131.202)
\qbezier[16](315.100,131.202)(316.650,130.478)(318.200,129.755)
\qbezier[16](318.200,129.755)(319.750,129.043)(321.300,128.332)
\qbezier[16](321.300,128.332)(322.850,127.632)(324.400,126.932)
\qbezier[16](324.400,126.932)(325.950,126.243)(327.500,125.554)
\qbezier[16](327.500,125.554)(329.050,124.876)(330.600,124.198)
\qbezier[16](330.600,124.198)(332.150,123.531)(333.700,122.864)
\qbezier[16](333.700,122.864)(335.250,122.207)(336.800,121.550)
\qbezier[16](336.800,121.550)(338.350,120.904)(339.900,120.257)
\qbezier[16](339.900,120.257)(341.450,119.620)(343.000,118.984)
\qbezier[16](343.000,118.984)(344.550,118.357)(346.100,117.730)
\qbezier[16](346.100,117.730)(347.650,117.112)(349.200,116.495)
\qbezier[16](349.200,116.495)(350.750,115.887)(352.300,115.278)
\qbezier[16](352.300,115.278)(353.850,114.679)(355.400,114.080)
\qbezier[16](355.400,114.080)(356.950,113.490)(358.500,112.900)
\qbezier[16](358.500,112.900)(360.050,114.362)(361.600,115.825)
\qbezier[16](361.600,115.825)(363.150,117.266)(364.700,118.707)
\qbezier[16](364.700,118.707)(366.250,120.128)(367.800,121.548)
\qbezier[16](367.800,121.548)(369.350,122.948)(370.900,124.348)
\qbezier[16](370.900,124.348)(372.450,125.728)(374.000,127.108)
\qbezier[16](374.000,127.108)(375.550,128.468)(377.100,129.828)
\qbezier[16](377.100,129.828)(378.650,131.169)(380.200,132.511)
\qbezier[16](380.200,132.511)(381.750,133.833)(383.300,135.155)
\qbezier[16](383.300,135.155)(384.850,136.459)(386.400,137.764)
\qbezier[16](386.400,137.764)(387.950,139.050)(389.500,140.336)
\qbezier[16](389.500,140.336)(391.050,139.700)(392.600,139.064)
\qbezier[16](392.600,139.064)(394.150,138.437)(395.700,137.810)
\qbezier[16](395.700,137.810)(397.250,137.192)(398.800,136.573)
\qbezier[16](398.800,136.573)(400.350,135.963)(401.900,135.353)
\qbezier[16](401.900,135.353)(403.450,134.751)(405.000,134.148)
\put(234.500,40.645){\makebox(0,0){\tikz\fill (0,0) circle (2.5pt);}}
\put(229.500,35.645){\makebox(0,0)[r]{\footnotesize $0.15454$}}
\put(389.500,140.336){\makebox(0,0){\tikz\fill (0,0) circle (2.5pt);}}
\put(384.500,150.336){\makebox(0,0)[r]{\footnotesize $0.33384$}}
\end{picture}\end{center}

\caption{The limiting proportion up to a cutoff within a block. The horizontal line is the complete-block limit. The minimum and maximum occur at $19$ and $29$. The curve uses the inner intervals at level 16, with uncertainty in $F$ below $3\cdot10^{-12}$ before plotting and rounding.}
\end{figure}

\hito{Remaining distinction.}
These results give nonvanishing in every sublinear window for almost all seeds and identify the exact densities for bounded valuations over the infinite series. For a seed with an unbounded sequence of valuations, a very close integral approximation to a pole-interpolation root still leaves a small analytic remainder. The argument does not decide whether the sum can vanish exactly for an isolated order in that case.

\subsection{The exact geometric tail for almost all seeds}

For one fixed seed and one series let $\delta_{m,\epsilon}(k)$ be the natural density of Taylor indices $j$ with $v(a_j^\epsilon)\ge k$. Its existence follows also from Corollary~\ref{et5:tail}. The only obstruction to an eventual geometric law is an exact multiple root of the quadratic progression.

\begin{proposition}\label{ev6:geometric}
Except for $O((1+\sqrt2)^s)$ seeds in $[5^s,5^{s+1})$, both series have
\[
 \delta_{m,\epsilon}(k)=C_*\,5^{-k}
 \qquad\text{for all sufficiently large } k,
\]
with the same constant $C_*$ for the two series. The following table gives it in terms of the cases above. In the split case $l=v(c)$.
\[
\begin{array}{l|c}
 \text{case}&C_*\\\hline
 \textup{(i)}&1\\
 \textup{(ii)},\ C\ne29 &5/4\\
 \textup{(ii)},\ C=29 &25/2\\
 \textup{(iii)},\ \text{two simple roots}&5^{2+l/2}/2\\
 \text{no roots}&0
\end{array}
\]
The average $D(k)$ of $\delta_{m,\epsilon}(k)$ over complete blocks has a limit as $s\to\infty$ for every fixed $k$, independent of $\epsilon$. It obeys
\[
            5^{-k}\ll D(k)\ll (\tau/\sqrt5)^k .
\]
\end{proposition}
\begin{proof}
For each progression the contribution equals one fourth the Haar probability of $v(G_t(x))\ge k$ in $\mathbb Z_5$. Indeed the congruence for $j\ge k+7$ removes a finite initial set, and integer $x$ have uniform residues modulo $5^k$. For a linear reduction after division by $5^u$ there is exactly one solution modulo $5^{k-u}$ when $k>u$. For a split quadratic with $k>2+l$ there are exactly $2\cdot5^{l/2}$ solutions modulo $5^{k-2}$, by the lifting argument in Lemma~\ref{ev6:critical}. Summing gives the table. For a fixed valuation $d=v(m)$, the unweighted prefix determines both principal parts modulo $5^{s-d+1}$. Thus the only possible disagreement or multiple root requires a quadratic path with $v(c)\ge s-d-1$. When $s-d\ge2$, apply the real-path estimate in Lemma~\ref{ev6:critical} to the shorter unit seed $m/5^d$ of lower length $s-d$, using the same prefix comparison as in Theorem~\ref{ev6:window}. There are $O((1+\sqrt2)^{s-d})$ such seeds, which holds trivially for the shorter blocks as well. Summation over $d$ proves the exceptional bound.

For fixed $k$ the four Haar probabilities depend only on the principal parts modulo $5^k$. Except for a proportion tending to zero, both series use the same unweighted prefixes at this precision. Hence the limit is the average over the real paths. Case \textup{(i)} has positive measure and gives the stated lower bound. For $n=k-2\ge1$ the exceptional quadratic with $v(c)\ge n$ imposes $x\equiv x_*\bmod 5^{\lceil n/2\rceil}$, and the other quadratic paths use the preceding root count. The mean quadratic contribution is therefore at most a constant times
\[
 \tau^n5^{-n/2}+5^{-n}\sum_{l=0}^{n-1}\tau^l 5^{l/2}
 \ll(\tau/\sqrt5)^n ,
\]
since $\sqrt5\,\tau>1$. All remaining contributions are $O(5^{-k})$. Increasing the constant handles $k=1,2$.
\end{proof}

\begin{corollary}[A finite formula at every precision]\label{ev6:mean}
For $k\ge3$ write $n=k-2$. With $p_j,r_j$ as in the certificate for $\Lambda$, we have
\begin{align*}
 24D(k)={}&\left(10+\frac{25}{4}+\frac{25}{2}\right)5^{-k}\\
 &+\frac14\left(
  \sum_{\substack{1\le j\le n\\j\ {\rm odd}}}
   \frac{r_j}{5^{j+1}}\,2\cdot 5^{(j-1)/2-n}
  +\frac{p_n}{5^{n+1}}\,5^{-\lceil n/2\rceil}
 \right).
\end{align*}
In particular these averages are rational.
\end{corollary}
\begin{proof}
In the real path space, ten unit intervals have type \textup{(i)}, five have type \textup{(ii)} with $C\ne29$ and one has $C=29$. In all of them the geometric formula is valid as soon as $k\ge3$. The only additional contributions come from one progression of the quadratic cases. Each split prefix at stage $j$ has length $5^{-j-1}$, with $v(c)=j-1$ necessarily even. Its Haar probability at precision $n\ge j$ follows by counting lifted roots. For each surviving prefix at stage $n$ the condition is $v(x-x_*)\ge\lceil n/2\rceil$. The weight of the progression is $1/4$. Summing proves the identity.
\end{proof}

\section{Sparse orders and the distribution of seeds in residue classes}\label{ev6:extension}

The preceding arguments allow two different uses of congruences. For the Taylor orders it suffices to control how often a residue occurs in the proposed set. For the seeds one can impose an arbitrary congruence and still count those with bounded valuations. The second assertion uses a finer bound on the number of intervals that remain undecided, which also gives a continuation theorem for a Dirichlet series.

\subsection{Sparse sets of Taylor orders}

The argument for moving intervals uses only a bound on how many candidate orders share one residue. This permits widely separated orders if their multiplicities modulo the relevant power of five remain small.

\begin{theorem}\label{ev6:sparse}
For each $s$ fix a nonempty finite set $J_s$ of integers at least three. Choose $0\le D\le\lfloor s/2\rfloor$, set $n=s+1-D$, and put
\[
 K=\max_{r\bmod 5^n}\#\{j\in J_s:j\equiv r\bmod 5^n\}.
\]
The proportion of $5^s\le m<5^{s+1}$ for which some $j\in J_s$ and some $\epsilon\in\{0,1\}$ satisfy $v(a_j^\epsilon)\ge s-v(m)+1$ is $O(K5^{-2D/5})$, with an absolute implied constant.
\end{theorem}
\begin{proof}
For unit seeds the estimate for $3\le j<s+8$ in Theorem~\ref{ev6:window} is independent of $J_s$. At higher orders a candidate for failure must solve one of the congruences $G_t(x)\equiv0\bmod 5^n$ with $j=t+4x$. Within a fixed progression each solution residue now represents at most $K$ candidates since $4$ is a unit modulo $5^n$. Conditioning on the prefix through $A_{n-1}$, the measure bounds for coinciding zeros and critical values are unchanged. For each fixed candidate with $z=v(B(j-1))<D$ the conditional bound $O(\tau^{D-z})$ still holds. Therefore the sums over candidates increase by a factor of at most $K$. This proves the assertion for unit seeds, including $D<4$ by increasing the constant.

For $d=v(m)<D$, divide by $5^d$ and use parameters $s-d,D-d$ for the unit seed. They satisfy $D-d\le\lfloor(s-d)/2\rfloor$ and give precisely the original $n$, hence the same $K$. The proportion with $v(m)\ge D$ is $O(5^{-D})$. Thus the required proportion is bounded by a constant times
\[
 5^{-D}+K5^{-2D/5}\sum_{d=0}^{D-1}5^{-3d/5}.
\]
\end{proof}

For example, take $J_s=\{u_s+i b_s:0\le i<L_s\}$ with $u_s\ge3$, $b_s,L_s\ge1$. If $L_s5^{v(b_s)}=o(5^s)$, there exists a choice $D\to\infty$ with $2D\le s$ and $L_s5^{v(b_s)}\le5^{s+1-D}$. Then $K=1$, since equality of two residues forces the difference of the two indices $i$ to be divisible by $5^{n-v(b_s)}\ge L_s$. The conclusion holds for almost all seeds with no restriction on the size of $u_s$ or on the prime-to-five part of $b_s$.

\subsection{Uniform counts with a cutoff}

From now on $\mathcal A$ denotes any of the three seed sets in Theorem~\ref{ev6:density}, obtained by imposing boundedness for the first series, for the second series or for both. Keep $E,\Lambda,F$ from its proof and put
\[
 \rho=1+\sqrt2,\qquad \theta=\frac{1+\log_5\rho}{2}=1-\kappa.
\]

\begin{theorem}\label{ev6:classes}
Uniformly for integers $q\ge1$, $a\in\mathbb Z$, and $6\le y\le30$, we have
\begin{align}
 \#\{M\le m<yM/6:m\in\mathcal A,\ m\equiv a\bmod q\}
 &=\frac{M}{6q}|E\cap[6,y)|\notag\\
 &\quad+O((s+1)M^\theta).\label{ev6:blockclass}
\end{align}
Consequently for $X\ge1$,
\[
 \#\{1\le m<X:m\in\mathcal A,\ m\equiv a\bmod q\}
 =\frac Xq F(6\cdot5^{\{\log_5X\}})+O(X^\theta\log(2X)).
\]
Here $\{x\}=x-\lfloor x\rfloor$. In the second estimate the relative error tends to zero uniformly for $q=o(X^{1-\theta}/\log(2X))$.
\end{theorem}

\begin{proof}
First count the integers in the specified progression for which $6m/M\in E$. At level $l\ge1$, each undecided prefix has length $5^{-l-1}$ and their total length is $O(\tau^l)$ by Lemma~\ref{ev6:critical}. Hence there are $O(\rho^l)$ of them. At level $j$ the number of newly decided intervals is at most five times the number of undecided parents. Summing over $1\le j\le l$ shows that both the inner and outer approximations to $E$ consist of at most $O(\rho^l)$ intervals, including the finitely many initial decisions. Intersecting with $[6,y)$ preserves this bound. In an interval $[u,v)$ the number of progression points is $M(v-u)/(6q)+O(1)$, uniformly in all parameters. At $l=s-1$ it follows that the count with $6m/M\in E$ differs from the main term in \eqref{ev6:blockclass} by
\[
 O(\rho^{s-1}+M\tau^{s-1})=O(\rho^s).
\]
The cases $s<2$ are covered by a fixed constant.

We bound the number of disagreements between the two membership tests independently of the congruence. Separate $d=v(m)$ and let $u=m/5^d$, $n=s-d$. The normalized tests for $m$ equal those for $u$ since their series differ only by units. Also $6m/M=6u/5^n$. For $n\ge2$ use the approximation at depth $l=n-1$. There are $O(\rho^n)$ unit seeds in undecided intervals by the same interval count. On decided intervals the unweighted and both weighted principal parts agree modulo $5^{n+1}=5^{l+2}$. The argument of Theorem~\ref{ev6:density} then gives unbounded valuations on every excluded interval. On every included interval valuations are below $l+2$ for $j\ge l+9$, so a disagreement requires an exact zero at a lower order. The first three orders are nonzero. By \eqref{et5:rare} with $h=n+1$, the total number of possible exceptions for both series and the remaining $O(n+1)$ low orders is
\[
 O((n+1)5^n\tau^{n/2})=O((n+1)5^{n\theta}).
\]
The blocks $n=0,1$ contain $O(1)$ seeds. As $\rho<5^\theta$, summing the bounds over $0\le n\le s$ proves \eqref{ev6:blockclass}.

For $5^s\le X<5^{s+1}$, earlier complete blocks contribute $\Lambda(5^s-1)/q$ up to $O((s+1)5^{s\theta})$. Adding the last partial block with $y=6X/5^s$ gives the asserted formula. Its main term is bounded below by a positive absolute constant times $X/q$ by the minimum in Theorem~\ref{ev6:density}.
\end{proof}

\subsection{Dirichlet series and logarithmic density}

The periodic dependence on the cutoff has a second interpretation through partial summation. Its Fourier coefficients determine the residues in the continued Dirichlet series.

\begin{theorem}\label{ev6:dirichlet}
For $\operatorname{Re}w>1$ define
\[
 \mathcal D_{q,a}(w)=
 \sum_{\substack{m\in\mathcal A\\m\equiv a\bmod q}}m^{-w},
 \qquad
 I(w)=\int_E(y/6)^{-w}\frac{dy}{6}.
\]
Then
\begin{equation}\label{ev6:continuation}
 \mathcal D_{q,a}(w)=\frac{I(w)}{q(1-5^{1-w})}+\mathcal H_{q,a}(w),
\end{equation}
where $\mathcal H_{q,a}$ is holomorphic on $\operatorname{Re}w>\theta$. There are infinitely many poles there. All are simple and lie among $w_j=1+2\pi i j/\log 5$ for $j\in\mathbb Z$. At each $w_j$ the residue, possibly zero, is
\[
 \frac1q\int_0^1 \mathbf 1_E(6\cdot5^t)e^{-2\pi ijt}\,dt .
\]
In particular, for every $q,a$ the logarithmic density of the indicated set is $\mathcal L/q$, where
\[
 \mathcal L=\frac{1}{\log5}\int_E\frac{dy}{y},
 \qquad 0.23628644358770<\mathcal L<0.23628644358841 .
\]
\end{theorem}
\begin{proof}
Apply summation by parts to \eqref{ev6:blockclass}, weighting the points by $(m/M)^{-w}$. On every compact set $K$ of $w$ the function $u^{-w}$ and its derivative in $u$ are bounded uniformly on $1\le u\le5$. Thus the contribution of a complete block to $\mathcal D_{q,a}(w)$ is
\[
 \frac{5^{s(1-w)}}q I(w)+O_K((s+1)5^{s(\theta-\operatorname{Re}w)}).
\]
The difference between the block sum and the first term is entire, since $I$ is entire by integration on a compact interval bounded away from zero. The differences sum locally uniformly for $\operatorname{Re}w>\theta$. Summing the main terms on the original half-plane gives \eqref{ev6:continuation} and hence the continuation. At each $w_j$ the derivative of the denominator $1-5^{1-w}$ is $\log5$. Substituting $y=6\cdot5^t$ gives the asserted residue.

If there were only finitely many nonzero residues, $t\mapsto\mathbf 1_E(6\cdot5^t)$ would coincide almost everywhere with a trigonometric polynomial. Indeed after subtracting the finite Fourier sum the difference is orthogonal to all trigonometric polynomials, which are dense in $L^2[0,1]$. Such a polynomial would vanish on the open interval corresponding to $6<y<11$ and equal one on the interval corresponding to $11<y<12$, an impossibility. This proves the infinitude.

To obtain the density directly take $w=1$. The errors are absolutely summable, with sum $\mathcal H_{q,a}(1)$. The estimate by summation by parts also holds up to any cutoff within a block, replacing $E$ by $E\cap[6,y)$. Summing the complete blocks and the last partial block gives
\begin{align*}
 \sum_{\substack{m<X,\ m\in\mathcal A\\m\equiv a\bmod q}}\frac1m
 &=\frac{\mathcal L}{q}\log X+\mathcal H_{q,a}(1)
   +\frac{P(\{\log_5 X\})}{q}
   +O(X^{\theta-1}\log(2X)),\\
 P(t)&=\int_{E\cap[6,6\cdot5^t)}\frac{dy}{y}-t\mathcal L\log5
 \qquad (0\le t\le1).
\end{align*}
Here the error includes the tail of the series of complete-block differences. The function $P$ is continuous with $P(0)=P(1)=0$, so division by $\log X$ gives the density.

For the numerical enclosure use the level-$16$ certificate of Theorem~\ref{ev6:density}. Its inner approximation has $300$ intervals before merging adjacent ones, and its outer approximation adds $19$. Each interval $[a,b)$ contributes $\log(b/a)$, unchanged on multiplying both endpoints by the same power of five. With $z=(b-a)/(b+a)$ use
\[
 0\le \log(b/a)-2\sum_{i=0}^{N-1}\frac{z^{2i+1}}{2i+1}
 \le \frac{2z^{2N+1}}{(2N+1)(1-z^2)} .
\]
This follows by integrating the geometric series for $2/(1-z^2)$. For each interval and for $(a,b)=(1,5)$ take $N=96$ if $z>1/20$, otherwise $N=12$. Round each lower bound down and each upper bound up to the grid $10^{-24}\mathbb Z$. Divide the lower sum for the inner approximation by the upper bound for $\log5$ and the upper sum for the outer approximation by the lower bound for $\log5$. The rational calculation in \texttt{ram\_log.py} gives the displayed bounds.
\end{proof}

In particular the difference of the Dirichlet series for any two residue classes of the same modulus is holomorphic throughout $\operatorname{Re}w>\theta$. The principal parts also agree for the three possible choices of $\mathcal A$, even though deciding exact zeros among the initial coefficients remains a separate question.
\section{Questions at increasing precision}
The two counting laws answer different questions about information
lost under reduction. At fixed precision we can count a seed as soon
as one coefficient of its shifted column survives. For the ramified
limit we impose a bound across all orders of both limiting series.
The oscillation in Theorem~\ref{ev6:classes} concerns this second
condition. Averaging over logarithmic scale records its mean, while
an ordinary cutoff retains its phase.

The exact counting polynomials hold with $h$ fixed. The cost of enumerating all possible short words can grow rapidly with $h$, even with a polynomial algorithm for each individual column. \cite[Section~11]{VII}, treats a range in which $h$ grows with $s$
and the first transition in the leading term. Arbitrary growth
would require further control of the enumeration. For cubic rows with a nonempty set of vanishing digits the degree test permits cost three. It remains to exhibit a prime attaining this case or to exclude it.

The finite splitting at 41 establishes neither the existence nor the impossibility of an infinite branching path. At five, unbounded valuations of the coefficients outside the set of Theorem~\ref{ev6:density} need not produce a vanishing coefficient. These are distinct questions about exact zeros. The numerical checks supplied with this article concern finite residue calculations and the stated bounds on the real integrals.
\clearpage
\section*{Code and reproducibility}
The computational supplement \cite{aperyCode} is identified by
DOI \nolinkurl{10.5281/zenodo.25640293}. All paths below are relative
to the extracted archive. We used Python 3.12 with assertions enabled.
The top-level manifest records the SHA-256 digest of each distributed
file. The archived output is in \nolinkurl{logs/} and in the individual
calculation directories. The commands below use a working copy.

\paragraph{The finite part of the endpoint argument.}
In \nolinkurl{software/I_III/Verification/}, run
\texttt{python verify.py --only nonzero}. Its transcript
\nolinkurl{tests/nonzero.txt} gives the content at infinity, the
short-length and small-prime counts, the five degrees, the singular
gcds and all exceptional tuples in the order $(p,m,L,\sigma,k)$.
At the archive root, \texttt{python}~\nolinkurl{revision/elimination.py}
uses the same input equations and derivative lists with a second
implementation of the determinant calculation. It tests the five
lists in each of the fifteen rows. The logical step from these
finite data to arbitrary primes uses the four shifts and the
exclusions in Theorem~\ref{nz:ind}. The script
\nolinkurl{revision/smith.py} checks the separate precision table
by taking gcds of minors.

\paragraph{Counts and exceptional digits.}
The three tests of ramification are
\nolinkurl{ram_certificate}, \nolinkurl{ram_digits} and
\nolinkurl{ram_log}. Pass their names to \texttt{verify.py}
after \texttt{--only} to check the digit and logarithmic bounds.
The files \nolinkurl{tests/countblocks.py} and
\nolinkurl{tests/countlong.py} compute digit counts, and
\nolinkurl{tests/critical.py} handles the lifting calculation.
Each can be selected by its basename without the extension.

\section*{Provenance}
ChatGPT and Codex assisted with mathematical development, exposition,
programming and checks. This manuscript is available for review.
Independent human verification remains outstanding.

\clearpage
\section*{Guide to the results}
A fixed residue test leads to a counting problem for words. At the ramified prime the argument starts again from a limiting series and its coefficient valuations.

The first table locates the principal arguments for the introductory statements. The second groups all numbered theorems, propositions, lemmas and corollaries in the development by the question they address. Each number links to the statement. The order within a group follows the text.

\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.60\linewidth}@{}}
\toprule
Introduction & Main arguments\\\midrule
Theorem A & \ref{ct:short}, \ref{wt:asym}, \ref{wt:allth}, \ref{op:main}, \ref{ct:limit}\\[3pt]
Theorem B & \ref{cr:min}, \ref{ct:allwords}, \ref{ct:mirror}, \ref{cr:law}\\[3pt]
Theorem C & \ref{et:main}, \ref{et5:tail}, \ref{ev6:density}, \ref{ev6:classes}, \ref{ev6:dirichlet}\\[3pt]
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}p{.51\linewidth}p{.43\linewidth}@{}}
\toprule
Part of the argument & Results\\\midrule
One digit and its two boundary entries & \ref{oo:reduction}, \ref{oo:coopersign}, \ref{oo:digits}\\[3pt]
Stabilization of an interval & \ref{os:stable}, \ref{os:polynomial}, \ref{os:long}, \ref{os:full}, \ref{os:all}, \ref{os:window}, \ref{os:auto}\\[3pt]
Short tests and nonvanishing & \ref{ct:short}, \ref{nz:nonzero}, \ref{nz:ind}\\[3pt]
Valuation bounds for words & \ref{wt:val}, \ref{wt:asym}, \ref{wt:two}, \ref{wt:sing}, \ref{wt:allth}, \ref{op:main}, \ref{op:strong}, \ref{op:log}\\[3pt]
Seed counts and their limit laws & \ref{ct:weighted}, \ref{ct:regular}, \ref{ct:limit}\\[3pt]
Complementary lifts and collisions & \ref{si:D}, \ref{si:quad}, \ref{si:complement}, \ref{si:lift}, \ref{si:example}, \ref{ct:collision}\\[3pt]
Uniformity under changing lengths & \ref{fi:uniform}, \ref{fi:changing}, \ref{fi:suffix}, \ref{fi:K}, \ref{fi:prob}, \ref{cr:line}, \ref{cr:min}\\[3pt]
Moving intervals and limiting laws & \ref{ct:allwords}, \ref{ct:mirror}, \ref{cr:law}, \ref{cr:leading}\\[3pt]
Ramified lattice and parity & \ref{ram:main}, \ref{ram:one}, \ref{ram:lattice}, \ref{ram:digit}, \ref{ram:weak}, \ref{ram:parity}, \ref{ram:scalar}\\[3pt]
Shifted limits for each seed & \ref{et:strong}, \ref{et:main}, \ref{et:jets}, \ref{et:edge}, \ref{et:primitive}, \ref{et:tail}\\[3pt]
Coefficient valuations at five & \ref{et5:norm}, \ref{et5:fixedj}, \ref{et5:fixedm}, \ref{et5:tail}, \ref{et5:interval}\\[3pt]
Exceptional orders and densities & \ref{ev6:window}, \ref{ev6:density}, \ref{ev6:coinc}, \ref{ev6:critical}, \ref{ev6:geometric}\\[3pt]
Sparse orders and Dirichlet series & \ref{ev6:mean}, \ref{ev6:sparse}, \ref{ev6:classes}, \ref{ev6:dirichlet}\\[3pt]
\bottomrule
\end{tabular}
\end{center}

\end{document}